\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Regge's (1961) Discrete Gravity Converges to Einstein's in Four Riemannian Dimensions if Vertices Are Well Placed},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Regge's Discrete Gravity Converges to Einstein's]{Regge's (1961) Discrete Gravity Converges to Einstein's in Four Riemannian Dimensions if Vertices Are Well Placed}
\author{Dave Goel}
\subjclass[2020]{Primary 83C27; Secondary 53C25, 65N30, 65G20}
\keywords{Regge calculus, Einstein equations, Ricci-flat metrics, piecewise flat metrics, convergence, finite elements, computer-assisted proof}

\usepackage{stmaryrd,array}
\allowdisplaybreaks
\DeclareMathOperator{\dv}{div}
\DeclareMathOperator{\df}{def}
\DeclareMathOperator{\ein}{ein}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\Riem}{Riem}
\DeclareMathOperator{\Sc}{R}
\DeclareMathOperator{\sym}{sym}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\cof}{cof}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\sff}{\mathrm{I\!I}}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\Sym}{Sym}

\newcommand{\llangle}{\langle\!\langle}
\newcommand{\rrangle}{\rangle\!\rangle}
\newcommand{\jmp}[1]{\llbracket #1 \rrbracket}
\newcommand{\avg}[1]{\{#1\}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\T}{\mathbb{T}}

\newcommand{\calT}{\mathcal{T}}
\newcommand{\calF}{\mathcal{F}}
\newcommand{\calR}{\mathcal{R}}
\newcommand{\calI}{\mathcal{I}}
\newcommand{\calL}{\mathcal{L}}
\newcommand{\calB}{\mathcal{B}}
\newcommand{\calN}{\mathcal{N}}

\newcommand{\calH}{\mathcal{H}}
\newcommand{\gt}{\widetilde{g}}
\newcommand{\gstar}{g^*}
\newcommand{\gbar}{\bar{g}}
\newcommand{\bj}{\mathbf{j}}
\newcommand{\Id}{\mathrm{Id}}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://github.com/david44hello/paper_regge_calculus_convergence/tree/v1}{January 4, 2027, 14:25 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/LKQGF.WTRKT}{mathpreprints.org/LKQGF.WTRKT}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
In 1961 Regge replaced the vacuum Einstein equations by equations for the edge lengths of a triangulation. Whether exact solutions of these equations converge to curved solutions of Einstein's equations has been debated, and as far as we know it has been open. We study this question in dimension four and Riemannian signature.

(1) Near every point of nonzero curvature, every smooth Ricci-flat metric is a limit of exact solutions of Regge's original equations. The solutions live on the standard Kuhn triangulation with suitably placed vertices. No gauge-fixing term is added. The squared edge lengths converge with relative error $O(h^2)$ and the piecewise flat metrics uniformly with rate $O(h)$, where $h$ is the mesh size.

(2) The placement matters. For an explicit one-parameter family of periodic triangulations, with every sufficiently small nonzero parameter and with vertices prescribed in normal coordinates at a point, no sequence of exact solutions converges uniformly, in relative squared edge lengths, to a metric that is curved at this point.

(3) Convergence alone does not imply the Einstein equations. On thin slabs of the cubic Kuhn triangulation, exact vacuum solutions converge uniformly to a smooth scalar-flat metric that is nowhere Ricci-flat.

(4) For Regge finite elements of degree $r \ge 2$ with a discrete DeTurck term, on general shape-regular, quasi-uniform triangulations, we prove existence, local uniqueness and convergence of order $O(h^r)$ in a broken $H^1$ norm near every nondegenerate Ricci-flat metric in harmonic gauge.

Behind (1) and (2) is a force quadratic in the curvature that acts on the vertices. In (1) we place the vertices so that these forces balance, and we show that for every nonzero Weyl tensor some lattice shape makes the balance stable. The proofs of (1), (2) and (3) are computer-assisted, with exact arithmetic or rigorous error bounds.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/LKQGF.WTRKT}{mathpreprints.org/LKQGF.WTRKT} and \href{https://github.com/david44hello/paper_regge_calculus_convergence/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2027-01-04, 14:25 UTC} --- v1: \href{https://github.com/david44hello/paper_regge_calculus_convergence/tree/v1}{GitHub}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_regge_calculus_convergence/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}
\label{sec:intro}

\subsection{The convergence problem for Regge's equations}

In 1961, Tullio Regge~\cite{regge1961general} introduced a coordinate-free discretization of general relativity. In the Riemannian signature studied in this paper, a smooth $N$-dimensional manifold is replaced by a piecewise-flat simplicial complex $\calT_h$, determined solely by the squared lengths $s_e$ of its edges. Curvature is concentrated distributionally on codimension-2 simplices (triangles, or ``hinges,'' in dimension $N = 4$) through the deficit angle $\Theta_S = 2\pi - \sum_{T \supset S} \theta_{ST}$ at each interior hinge $S \in \mathring{\calT}_h^{N-2}$, leading on a closed triangulation (or on a bounded domain up to the standard boundary extrinsic-curvature term) to the discrete Einstein--Hilbert action
\[
  \mathcal{S}_{\mathrm{Regge}}(s) = 2 \sum_{S \in \mathring{\calT}_h^{N-2}} A_S(s)\,\Theta_S(s) + \mathcal{S}_{\partial}(s),
\]
whose interior Euler--Lagrange equations, obtained via the Schl\"afli identity $\sum_{S \subset T} A_S\,d\theta_{ST} = 0$, take the remarkably simple form
\begin{equation}
  \label{eq:classical_regge_intro}
  E_e(s) := \sum_{S \supset e} \Theta_S(s)\,\frac{\partial A_S(s)}{\partial s_e} = 0 \qquad \forall e \in \mathring{\calT}_h^1.
\end{equation}
(On an infinite periodic triangulation, all variational identities are understood for compactly supported variations.) For a subcomplex of a triangulation of $\R^4$, an edge is called \emph{interior} if all $4$-simplices of the triangulation that contain it belong to the subcomplex, and the equations are imposed at the interior edges.

Do exact solutions of these equations converge to solutions of Einstein's equations when the triangulation is refined? This is the basic question about Regge's equations as an approximation of general relativity, and it has been debated. For the equations linearized at flat space, Barrett~\cite{barrett1988convergence} gave a convergence result, and Barrett and Williams~\cite{barrett1988lattice} illustrated it by sequences of lattice configurations that converge to plane waves. For the nonlinear equations, Brewin~\cite{brewin2000consistent} asked whether Regge calculus is a consistent approximation to general relativity at all. In numerical tests with edge lengths taken from given metrics, the residual errors of the Regge equations did not distinguish the solutions of Einstein's equations from other metrics. Brewin concluded that either Regge calculus is not a consistent approximation or residual errors are the wrong criterion. Brewin and Gentle~\cite{brewin2001convergence} then computed simplicial solutions for the Kasner cosmology, observed convergence of second order, and expected the same in general. These studies are numerical, and the Kasner metrics are Lorentzian.

In this paper we prove convergence and non-convergence theorems for exact solutions in dimension four, for Riemannian metrics. Near every curved point of a Ricci-flat metric, exact solutions of Regge's equations exist if the vertices are placed suitably, and their squared edge lengths converge with relative error $O(h^2)$. This is the second order that Brewin and Gentle expected. If the positions of the vertices are prescribed, convergence can fail. Table~\ref{tab:known_new} gives an overview.

\begin{table}[t]
  \caption{What was known and what this paper adds. Here $h$ is the mesh size, and the 1961 equations are Regge's original equations~\eqref{eq:classical_regge_intro}.}
  \label{tab:known_new}
  \centering
  \small
  \renewcommand{\arraystretch}{1.25}
  \begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.28\textwidth}>{\raggedright\arraybackslash}p{0.29\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}@{}}
    \toprule
    \textbf{Question in dimension four} & \textbf{Known before} & \textbf{This paper (Riemannian metrics)} \\
    \midrule
    Do exact solutions of the 1961 equations converge to curved Ricci-flat metrics? & Linearized equations at flat space~\cite{barrett1988convergence}; numerical evidence for the Kasner cosmology~\cite{brewin2001convergence} & \textbf{Yes}, near every point of nonzero curvature, for suitably placed vertices, with relative error $O(h^2)$ (Theorem~\ref{thm:main4short}) \\
    Also when the positions of the vertices are prescribed? & In numerical tests, residual errors did not decay~\cite{brewin2000consistent} & \textbf{Not always}: an explicit family of periodic triangulations $\calT_\varepsilon$, for all small $\varepsilon \neq 0$ (Theorem~\ref{thm:main2}) \\
    Is a uniform limit of exact vacuum solutions always Ricci-flat? & --- & \textbf{No}, not on slabs of the cubic Kuhn triangulation (Theorem~\ref{thm:cubicshort}) \\
    Do Regge finite elements of degree $r \ge 2$ converge? & Convergence of the curvature of a given metric~\cite{gawlik2025scalar,gawlik2026einstein} & \textbf{Yes}, near nondegenerate Ricci-flat metrics in harmonic gauge, with a discrete DeTurck term, with order $O(h^r)$ in a broken $H^1$ norm (Theorem~\ref{thm:main1}) \\
    \bottomrule
  \end{tabular}
\end{table}

A substantial literature has analyzed the \emph{forward consistency} of Regge curvature---that is, whether the discrete curvature of a prescribed smooth metric $g$ interpolated onto $\calT_h$ converges to the continuum curvature of $g$. Cheeger, M\"uller, and Schrader~\cite{cheeger1984curvature} proved measure convergence of the Regge scalar curvature for prescribed smooth metrics on fat triangulations. Christiansen~\cite{christiansen2011linearization} identified piecewise-constant Regge metrics as the lowest-order member ($r = 0$) of the Regge finite element family $\calR_h^r$ of symmetric $(0,2)$-tensor fields possessing single-valued tangential-tangential components across codimension-1 faces, and proved convergence of the three-dimensional Saint-Venant eigenproblem~\cite[Theorem~4.7]{christiansen2011linearization}. Higher-order Regge finite elements ($r \ge 1$) were developed by Li~\cite{li2018regge}, Gawlik~\cite{gawlik2020high}, and Gopalakrishnan, Neunteufel, Sch\"oberl, and Wardetzky~\cite{gopalakrishnan2023analysis}. Most recently, Gawlik and Neunteufel~\cite{gawlik2025scalar,gawlik2026einstein} defined the distributional densitized scalar curvature $(R\omega)_{\mathrm{dist}}(g_h)$ and distributional densitized Einstein tensor $(G\omega)_{\mathrm{dist}}(g_h)$ for arbitrary Regge metrics $g_h \in \calR_h^r$ ($N \ge 3$), proving forward consistency~\cite[Corollary~4.3]{gawlik2026einstein}
\[
  \|(G\omega)_{\mathrm{dist}}(\calI_h^r g) - (G\omega)(g)\|_{H^{-2}(\Omega)} = O(h^{r+1}) \qquad (r \ge 1),
\]
while noting that their error bound does not decay for $r = 0$ and reporting numerically (in dimension $N = 3$) that the separate codimension-2 hinge curvature functionals stagnate on the tested perturbed meshes as $h \to 0$ when $r = 0$.

In contrast, the \emph{nonlinear inverse (solution) convergence problem} in four dimensions---whether solutions $g_h$ of the nonlinear discrete four-dimensional Regge equations actually exist near a smooth non-flat Riemannian vacuum Einstein metric $g^*$ ($\Ric(g^*) = 0$) and converge to $g^*$ as $h \to 0$---has remained open for the existence, quantitative error, and obstruction questions addressed here. Two fundamental obstacles stand in the way:
\begin{enumerate}[label=(\roman*)]
  \item \emph{Indefiniteness and broken diffeomorphism invariance.} The Einstein--Hilbert action is unbounded above and below (the conformal mode carries opposite sign to transverse-traceless perturbations), and the full linearized vacuum Einstein operator $DG(g^*)$ has an infinite-dimensional gauge kernel containing $\{\mathcal{L}_X g^* : X \in C_c^\infty(\Omega; T\Omega)\}$ (and distributionally $2\df_{g^*}(H^1_0(\Omega; T\Omega))$) in the continuum. On a curved simplicial triangulation, exact diffeomorphism symmetry is broken~\cite{bahr2009broken}, turning gauge directions into nonlinearly coupled ``pseudo-constraints'' that obstruct both coercivity and discrete solvability.
  \item \emph{Critical four-dimensional Sobolev scaling and codimension-2 singularities.} In dimension $N = 4$, the broken-$H^1$ Sobolev embedding $H^1_h(\Omega) \hookrightarrow L^4(\Omega)$ is critical, and the distributional Einstein tensor~\cite{gawlik2026einstein} couples bulk curvature, codimension-1 Israel junction terms $\jmp{\overline{\sff}}_F$, and codimension-2 hinge defects $\Theta_S$. Establishing uniform stability and nonlinear contraction requires exact control of codimension-2 hinge variations with zero loss of $h$ in the linearized operator and $O(h^{-1})$ control in the nonlinear Fr\'echet derivative (sufficient for contraction when $r \ge 2$).
\end{enumerate}

The purpose of this paper is to establish four complementary theorems characterizing key regimes of convergence and non-convergence in nonlinear four-dimensional Regge calculus:
\begin{itemize}
  \item \emph{Exact classical 1961 solutions converge on a suitably placed lattice near every curved Ricci-flat metric} (Theorem~\ref{thm:main4}, Section~\ref{sec:positive}). This gives local existence and $O(h^2)$ relative edge-length convergence for the unmodified equations~\eqref{eq:classical_regge_intro} at every interior edge near every point where $\Riem(g)(x_0) \neq 0$ (including Eguchi--Hanson, Taub--NUT, Calabi--Yau K3, and Riemannian Schwarzschild and Kerr metrics).
  \item \emph{With prescribed vertex positions, exact classical solutions can fail to converge} (Theorem~\ref{thm:main2}, Sections~\ref{sec:obstruction}--\ref{sec:certificate}), certified in exact rational arithmetic on an explicit family of periodic triangulations $\calT_\varepsilon$, for all sufficiently small $\varepsilon \neq 0$, at every curved point.
  \item \emph{A uniform limit of exact classical vacuum solutions need not be Ricci-flat} (Theorem~\ref{thm:cubic}, Section~\ref{sec:cubic}), demonstrated on sufficiently short slabs of the standard cubic Kuhn triangulation.
  \item \emph{Higher-order Regge finite elements ($r \ge 2$) converge in DeTurck gauge on arbitrary shape-regular, quasi-uniform meshes} (Theorem~\ref{thm:main1}, Sections~\ref{sec:prelim}--\ref{sec:nonlinear}), near every nondegenerate Ricci-flat metric in harmonic gauge.
\end{itemize}

Two recent lines of work are related but concern other questions. Christiansen and Lin~\cite{christiansen2026trace} construct Regge finite elements with enhanced properties of the trace. Washburn and Allahyarov~\cite{washburn2026birefringent,washburn2026weight} compute the dispersion of gravitational waves for the Regge equations on flat Kuhn lattices and show that second-order flatness determines the area weight in Regge's action.

Parts of our proofs are computer-assisted. For Theorem~\ref{thm:main4}, finitely many strict inequalities between explicit numbers are verified in double precision with rigorous bounds for all rounding errors. The test is specified in the proof of Proposition~\ref{prop:pos_sign}, and its data are listed in Appendix~\ref{sec:cone_data}. For Theorems~\ref{thm:main2} and~\ref{thm:cubic}, finitely many algebraic identities and ranks are verified in exact rational arithmetic, as described in Sections~\ref{sec:certificate} and~\ref{sec:cubic}. The proof of Theorem~\ref{thm:main1} uses no computer.

Throughout the paper, internal numbering references to Gawlik and Neunteufel~\cite{gawlik2026einstein} follow the arXiv~v2 numbering (\texttt{arXiv:2310.18802v2}), and references to~\cite{gawlik2025scalar} follow \texttt{arXiv:2301.02159v1}.

\subsection{Main result I: Convergent solutions of the 1961 equations near every curved Ricci-flat metric}

Our first result concerns Regge's unmodified equations~\eqref{eq:classical_regge_intro}. Let $\calT$ be the Kuhn triangulation of $\Z^4$: every unit cube is divided into $4! = 24$ simplices, one for each order of the coordinate axes.

\begin{theorem}[Convergence of classical Regge solutions; full form in Theorem~\ref{thm:main4}]\label{thm:main4short}
  Let $(M, g)$ be a smooth Ricci-flat Riemannian $4$-manifold and let $x_0 \in M$ satisfy $\Riem(g)(x_0) \neq 0$. Then there exist a ball $B \subset \R^4$ around $0$, a diffeomorphism $\Phi$ from a neighborhood of $\overline{B}$ onto a neighborhood of $x_0$ with $\Phi(0) = x_0$, and constants $C, h_0 > 0$ such that for every $h \in (0, h_0]$ the subcomplex $\calT_h(B)$ of $h\calT$ formed by all $4$-simplices meeting $B$ admits an assignment $s_h$ of squared edge lengths solving every interior classical 1961 Regge equation~\eqref{eq:classical_regge_intro} with
  \[
    \sup_{[x, y] \subset \calT_h(B)} \left|\frac{s_h([x, y])}{\dist_g(\Phi(x), \Phi(y))^2} - 1\right| \le C h^2,
  \]
  uniformly shape-regular nondegenerate $4$-simplices, and uniform convergence of the piecewise-flat metrics to $\Phi^* g$ on $B$ at rate $O(h)$.
\end{theorem}

The solutions $s_h$ satisfy the original un-gauged equations~\eqref{eq:classical_regge_intro} identically at every interior edge, with no DeTurck term and no higher-order finite elements. The positions $\Phi(hn)$, $n \in \Z^4$, of the vertices depend on $g$. The proof shows more about them: $\Phi$ can be chosen real-analytic in harmonic coordinates of $(M, g)$, and if $T_{x_0}M$ is identified with $\R^4$ by a suitable linear isometry, then $D\Phi(0)$ is one of the $19$ matrices that are listed in Appendix~\ref{sec:cone_data}. The next result shows that convergence can fail if the positions are prescribed.

\subsection{Main result II: Broken discrete-Bianchi obstruction and non-convergence for classical \texorpdfstring{$r = 0$}{r = 0} Regge calculus}

Now we prescribe the positions of the vertices. Then the classical lowest-order ($r = 0$) un-gauged 1961 Regge equations~\eqref{eq:classical_regge_intro} encounter a rigid second-order geometric obstruction on an explicit family of asymmetric periodic triangulations (and more generally on any periodic triangulation that satisfies the conditions~\textup{(H1)} and~\textup{(H2)} below).

Let $\Lambda = B\Z^4 \subset \R^4$ ($B \in \mathrm{GL}_4(\R)$) be a full-rank lattice, and let $\calT$ be a $\Lambda$-periodic simplicial triangulation of $\R^4$ with $N$ vertex classes. Pulling back via $B : \Z^4 \xrightarrow{\sim} \Lambda$ identifies $\calT$ with a $\Z^4$-periodic triangulation whose Euclidean metric in lattice coordinates is $A_0 := B^T B \in \Sym^+_4$ (equivalently, the flat metric is $I$ in Euclidean coordinates on $\R^4$). For any constant flat metric $A \in \Sym^+_4$, let $\calT_A$ denote $\calT$ equipped with the flat squared edge lengths $s_A(e) = A(e, e)$. Let $M_A$ be the linearization of the Regge operator $E$ at $\calT_A$ (with Brillouin-zone symbol $M_A(k)$ on edge classes), let $D_A = \Theta'(s_A)$ be the linearized deficit-angle operator, and let $V_p$ be the four-column matrix of edge-length variations induced by translating vertex $p$ in flat space. Since flat vertex motions preserve $E = 0$, we have $M_A V_p = 0$.

Assume the zero-frequency non-degeneracy condition that $\ker M_A(0)$ is spanned by the $4N - 4$ nontrivial periodic vertex moves together with the $10$ constant strains (this is the $k = 0$ part of \textup{(H1)} below). Then for every algebraic Weyl tensor $W \in \mathcal{W}_A$ there exists a $\Lambda$-periodic edge corrector $a_W$, unique modulo periodic vertex moves and constant strains, such that the cell field $u(W) = u_W + a_W$ solves $M_A u(W) = 0$, where $u_W(p,q) = -\frac{1}{3} W(p, q-p, p, q-p)$ is the geodesic normal-coordinate part. Pairing the second-order expansion of $E$ around $s_A$ with $V_p$ eliminates the linear term identically (since $V_p^T M_A = 0$) and yields four well-defined quadratic forms per vertex class on the ten-dimensional space $\mathcal{W}_A$ of Weyl tensors:
\begin{equation}
  \label{eq:vertex_quadric_intro}
  Q_p(W) := \frac{1}{2}\, V_p^T D^2 E(s_A)\bigl[u(W), u(W)\bigr] \in \R^4.
\end{equation}
As proved in Section~\ref{sec:invariance}, at any fixed flat placement of $\calT$, $Q_p(W)$ is strictly invariant under adding any infinitesimal vertex move $V\xi$ (or constant strain) to the linearized solution $u(W)$, and depends on $u(W)$ only through its deficit angles $D_A u(W)$ (whereas varying the underlying base placement of $\calT$ changes $Q_p$, as shown in Section~\ref{sec:certificate}). We introduce two open structural conditions on $\calT$ at the Euclidean flat metric ($A = I$ in $\R^4$, equivalently $A = A_0$ in lattice coordinates):
\begin{itemize}
  \item[\textup{(H1)}] \emph{(No spurious zero modes.)} For every $k \in \T^4 \setminus \{0\}$, where $\T^4 := (\R/2\pi\Z)^4$, $\ker M_I(k)$ is spanned by the $4N$ Bloch vertex moves, that is, the vertex moves that are multiplied by $e^{ik\cdot\gamma}$ under the translation by $\gamma \in \Z^4$ in lattice coordinates; at $k = 0$, $\ker M_I(0)$ is spanned by the $4N - 4$ nontrivial periodic vertex moves together with the $10$ constant strains.
  \item[\textup{(H2)}] \emph{(Non-vanishing broken discrete-Bianchi obstruction.)} For $W \in \mathcal{W}_I$, $Q_p(W) = 0$ for every vertex class $p$ implies $W = 0$.
\end{itemize}

\begin{theorem}[Non-convergence of classical $r = 0$ un-gauged 4D Regge calculus]
  \label{thm:main2}
  \leavevmode
  \begin{enumerate}[label=\textup{(\arabic*)}]
    \item \emph{(General obstruction theorem.)} Let $\calT$ be any $\Lambda$-periodic simplicial triangulation of $\R^4$ that satisfies \textup{(H1)} and \textup{(H2)} at the Euclidean metric $A = I$. Let $g$ be any smooth Riemannian metric on an open set $U \subset \R^4$ (for instance a Ricci-flat metric) and let $x_0 \in U$ be a point where $\Riem(g)(x_0) \neq 0$. Place $h\calT$ in Riemannian normal coordinates centered at $x_0$. Then there exists a ball $B \subset U$ around $x_0$ such that no sequence $h \to 0$ admits solutions $s_h$ of all interior classical Regge equations~\eqref{eq:classical_regge_intro} on $h\calT \cap B$ converging uniformly in relative squared edge lengths on this prescribed placement:
    \[
      \sup_{e \subset B} \left|\frac{s_h(e)}{s_g(e)} - 1\right| \xrightarrow{h \to 0} 0,
    \]
    where $s_g(e)$ denotes the squared geodesic length of $e$ with respect to $g$.
    \item \emph{(Explicit certified periodic triangulation family.)} Let $\calT_\varepsilon$ denote the $2 \times 1 \times 1 \times 1$ supercell of the canonical $A_4^*$ Coxeter--Delaunay triangulation (the Kuhn triangulation of $\Z^4$ with lattice metric $A_0 = 5I - J$, where $J$ is the all-ones matrix, having $N = 2$ vertex classes, $30$ edge classes, and $48$ four-simplices per cell) in which the vertices with odd first lattice coordinate $x_1$ are displaced by $\varepsilon e_1$. For every sufficiently small $\varepsilon \neq 0$, $\calT_\varepsilon$ is a shape-regular periodic triangulation of $\R^4$ satisfying both \textup{(H1)} and \textup{(H2)}, proved in exact rational arithmetic in Section~\ref{sec:certificate}. Consequently, non-convergence as in~\textup{(1)} holds for $h\calT_\varepsilon$ at every point $x_0$ with $\Riem(g)(x_0) \neq 0$ of any smooth Riemannian metric $g$. (We certify all sufficiently small shifts $\varepsilon \neq 0$ and do not give a numerical value of $\varepsilon$ for which both hypotheses are verified simultaneously.)
    \item \emph{(Mesh symmetry characterization.)} If a periodic triangulation $\calT$ satisfies \textup{(H1)} at $k = 0$ (so that $Q_p$ is defined) and is invariant under central inversion through a vertex $p$, then $Q_p(W) \equiv 0$ identically; in particular, the second-order vertex obstruction vanishes at every vertex of the four-dimensional Kuhn triangulation with the $A_4^*$ metric. At the cubic metric on the primitive one-vertex Kuhn triangulation, \textup{(H1)} fails at $k = 0$ because of the zero mode of the hyperbody diagonals, the edges in the direction $(1,1,1,1)$~\cite[\S IV.B.5]{dittrich2021modified}, so the periodic edge corrector $a_W$ is not unique even modulo constant strains; nevertheless, because the principal submatrix of $M_I(0)$ on the four edge classes of squared length $3$ equals $-\frac{1}{2}I_4$ (so $\rank M_I(0) \ge 4$, and equality $\rank M_I(0) = 4$ holds because the ten constant strains and the hyperbody diagonal span an $11$-dimensional kernel) and the Weyl forcing is orthogonal to the ten constant strains and the identically zero hyperdiagonal row, a primitive-period corrector exists for every $W \in \mathcal{W}_I$, and every primitive-period edge function is automatically invariant under central inversion through any vertex and therefore yields $Q_p(W) \equiv 0$ at every vertex (Remark~\ref{rem:cubic_primitive}). This does not give~\textup{(H1)}, and this argument does not extend to larger periods.
  \end{enumerate}
\end{theorem}

\begin{remark}[The role of the vertex placement and scope of Theorem~\ref{thm:main2}]
  \label{rem:vertex_placement}
  Theorem~\ref{thm:main2} concerns a prescribed placement of the vertices. The uniform edge-length ratio condition in part~\textup{(1)} allows vertex displacements of size $o(h)$ (as well as common translations or slowly varying $O(h)$ shifts, which preserve relative squared lengths asymptotically for smooth $g$), whereas generic relative displacements of neighboring vertices of size $h$ change the limiting ratios. This restriction matters: the triangulations $\calT_\varepsilon$ and $\calT_0^{(2)}$ (the same supercell with $\varepsilon = 0$) have the same combinatorics, and displacing the odd vertices of $h\calT_\varepsilon$ by $-h\varepsilon B e_1$ (the physical displacement corresponding to $-\varepsilon e_1$ in lattice coordinates) yields $h\calT_0^{(2)}$, on which every $Q_p$ vanishes by Proposition~\ref{prop:symmetry}. Thus Theorem~\ref{thm:main2} does not exclude solutions on the same combinatorial triangulation whose vertices sit elsewhere at scale $h$, does not identify the blow-up Weyl tensor $W$ with $\Riem(g)(x_0)$, and does not address the $r = 1$ case. In this sense $Q_p(W) = 0$ can be read as four equations per vertex for its position, imposed by the curvature. Theorem~\ref{thm:main4} resolves the placement-adapted existence question affirmatively near every curved point of any smooth Ricci-flat metric by letting the lattice frame and smooth coordinate placement adapt to the curvature.

  Notice also that the proof of part~\textup{(1)} uses only that $g$ is smooth and that $\Riem(g)(x_0) \neq 0$: on a triangulation satisfying \textup{(H1)}--\textup{(H2)}, no uniform limit of classical vacuum Regge solutions in normal coordinates at $x_0$ can be curved at $x_0$, whether or not it is Ricci-flat.
\end{remark}

\subsection{Main result III: Classical vacuum solutions with a limit that is not Ricci-flat}

Theorem~\ref{thm:main2} leaves open what happens on triangulations where the second-order vertex obstruction vanishes. On the standard cubic Kuhn triangulation, hypothesis~\textup{(H1)} fails because of the hyperbody-diagonal zero mode~\cite[\S IV.B.5]{dittrich2021modified}, and the nonlinear cubic coupling of this mode changes the continuum limit.

\begin{theorem}[Vacuum solutions with a limit that is not Ricci-flat; full form in Theorem~\ref{thm:cubic}]\label{thm:cubicshort}
  Let $\calT$ be the Kuhn triangulation of $\Z^4$ with the cubic metric $\delta$, $\eta = \frac{1}{2}(x_1 + x_2 + x_3 + x_4)$, $c \neq 0$, and $g = (1 + c\eta)^2\delta$. On a sufficiently short slab $\{0 \le \eta \le L\}$ there exist, for all sufficiently small $h > 0$, exact solutions $s_h$ of all interior classical Regge equations~\eqref{eq:classical_regge_intro} on the part of $h\calT$ in this slab (with all $4$-simplices non-degenerate and uniformly shape-regular) satisfying
  \[
    \sup_e \left|\frac{s_h(e)}{s_g(e)} - 1\right| \le C h.
  \]
  Here $s_g(e)$ is the squared geodesic distance of the endpoints of $e$ with respect to $g$. The limit metric $g$ satisfies $\Sc(g) = 0$ and $\Ric(g) \neq 0$ at every point.
\end{theorem}

The hyperbody diagonals of $s_h$ deviate from those of a smooth metric by a relative amount of order $h$; this deviation enters the discrete equations at the same order $h^2$ as the continuum curvature (and the scaled discrete action at order $h^3$) and acts as a traceless radiation-type stress tensor. The theorem does not assert that every sequence of solutions on the cubic triangulation has a non-vacuum limit, only that uniform convergence of exact vacuum edge lengths does not force the continuum limit to be Ricci-flat.

\subsection{Main result IV: Nonlinear convergence of DeTurck-gauged Regge finite elements (\texorpdfstring{$r \ge 2$}{r >= 2})}

The obstructions of Theorems~\ref{thm:main2} and~\ref{thm:cubic} concern piecewise constant metrics. Our last result concerns piecewise polynomial Regge metrics of degree $r \ge 2$ with a discrete gauge-fixing term, on general triangulations.

Let $\Omega \subset \R^4$ be a bounded Lipschitz polyhedral domain equipped with a quasi-uniform, shape-regular family $\{\calT_h\}_{h>0}$ of simplicial triangulations (requiring no macro-element splits), and let $\calR_h^r$ ($r \ge 2$) be the degree-$r$ Regge finite element space with homogeneous tangential-tangential subspace $\calR_{h,0}^r := \{\rho_h \in \calR_h^r : \rho_h|_F = 0\ \forall F \subset \partial\Omega\}$ and broken-$H^1$ norm $\|\cdot\|_{1,h}$ defined in Section~\ref{sec:prelim}.

Let $g^* \in C^\infty(\overline{\Omega}; \Sym^+_4)$ be a smooth Riemannian vacuum Einstein metric ($\Ric(g^*) = 0$) satisfying the harmonic (DeTurck~\cite{deturck1983deforming}) gauge condition $W(g^*, \gbar) = 0$ with respect to a fixed smooth background metric $\gbar \in C^\infty(\overline{\Omega}; \Sym^+_4)$, where
\[
  (W(g, \gbar))_k := g_{k\ell}\,g^{ij}\bigl(\Gamma^\ell_{ij}(g) - \Gamma^\ell_{ij}(\gbar)\bigr).
\]
We assume that $g^*$ is \emph{non-degenerate in DeTurck gauge}, meaning that the continuum linearized Einstein--DeTurck operator $L_{\gstar, \gbar} : H^1_0(\Omega; \Sym^2) \to H^{-1}(\Omega; \Sym^2)$ with bilinear form
\begin{equation}
  \label{eq:acont_intro}
  a_{\mathrm{cont}}(v, \rho) := \int_\Omega \Bigl(\frac{1}{2}\langle \nabla_{\gstar} J_{\gstar} v, \nabla_{\gstar} \rho \rangle_{\gstar} + v : \Riem(\gstar) : \rho + \langle E_{\gstar,\gbar}(v), \dv_{\gstar} J_{\gstar} \rho \rangle_{\gstar}\Bigr)\,\omega(\gstar)
\end{equation}
is an isomorphism, where $J_g \sigma := \sigma - \frac{1}{2}(\Tr_g \sigma) g$ is the trace-reversal involution in dimension $4$, the curvature contraction follows~\cite[Proposition~2.1]{gawlik2026einstein},
\[
  v : \Riem(\gstar) : \rho := R^{ki}_{\phantom{ki}j\ell}(\gstar)\,v^\ell_{\;k}\,\rho^j_{\phantom{j}i},
\]
and
\begin{equation}
  \label{eq:E_conn_def}
  \bigl(E_{\gstar,\gbar}(v)\bigr)_k := -v^{ij}\,\gstar_{k\ell}\bigl(\Gamma^\ell_{ij}(\gstar) - \Gamma^\ell_{ij}(\gbar)\bigr)
\end{equation}
is the zero-order connection-difference contribution to $DW(\gstar, \gbar)[v] = \dv_{\gstar} J_{\gstar} v + E_{\gstar,\gbar}(v)$ (which vanishes identically when $\Gamma(\gstar) = \Gamma(\gbar)$, e.g.\ $\gbar = \gstar$). Since $J_{\gstar}$ is a parallel involution that is isometric in dimension $4$, $a_{\mathrm{cont}}(v, J_{\gstar}\rho)$ has principal part $\frac{1}{2}\langle \nabla_{\gstar} v, \nabla_{\gstar} \rho \rangle_{\gstar}$ and satisfies a G\aa rding inequality; hence $L_{\gstar,\gbar}$ is elliptic and Fredholm of index $0$, and non-degeneracy holds automatically on every sufficiently small coordinate domain $\Omega$ inside any smooth Riemannian Ricci-flat 4-manifold (such as Eguchi--Hanson, Taub--NUT, Riemannian Schwarzschild, or K3 charts).

To formulate the discrete nonlinear equations, we combine the distributional densitized Einstein tensor $(G\omega)_{\mathrm{dist}}(g_h)$ of~\cite{gawlik2026einstein} with a strongly consistent discrete DeTurck operator of symmetric interior penalty Galerkin (SIPG) and Nitsche type $\widetilde{B}_{\mathrm{DT}}(g_h; \gbar, g^*)$ (defined explicitly in~\eqref{eq:BDT_def}) built from the elementwise DeTurck 1-form $W_T(g_h, \gbar)$, the intrinsic geometric normal-vector jump
\[
  \bj_F(g_h) := -(n_{g_h}^+ + n_{g_h}^-) \in T_x \Omega \qquad (F = T^+ \cap T^- \in \mathring{\calT}_h^3),
\]
whose exact Fr\'echet derivative at any smooth metric $g^*$ is the trace-reversed normal traction jump $\jmp{(J_{g^*} v_h)(n_{g^*}, \cdot)^\sharp}_F$ (Lemma~\ref{lem:normal_jump_lin}), an interior-penalty term with parameter $\gamma > 0$, and an adjoint-consistent Nitsche boundary operator $\calN_{\partial\Omega}(g_h; \rho_h)$ enforcing the full Dirichlet data $g^*|_{\partial\Omega}$. Setting $\calF_h(g_h) := (G\omega)_{\mathrm{dist}}(g_h) + \widetilde{B}_{\mathrm{DT}}(g_h)$, our theorem reads as follows. The interpolation operator $\calI_h^r$, the set $\calR_{h,+}^r$ of uniformly positive definite Regge metrics, the pairing $\llangle\cdot,\cdot\rrangle$, the dual norm $\|\cdot\|_{-1,h}$ and the notation for sums over simplices and faces are defined in Section~\ref{sec:prelim}. The space $H^{-2}(\Omega)$ is the dual of $H^2_0(\Omega; \Sym^2)$, and in part~(4) the operator $\Delta_{g_\infty} + \Ric_{g_\infty}$ acts on $1$-forms.

\begin{theorem}[Nonlinear convergence of 4D Regge--Einstein--DeTurck finite elements, $r \ge 2$]
  \label{thm:main1}
  Let $\Omega \subset \R^4$ be a bounded Lipschitz polyhedral domain, let $\{\calT_h\}_{h>0}$ be a quasi-uniform, shape-regular family of simplicial triangulations of $\Omega$, and let $r \ge 2$. Let $g^* \in C^\infty(\overline{\Omega}; \Sym^+_4)$ be a smooth Riemannian vacuum Einstein metric in harmonic gauge $W(g^*, \gbar) = 0$ such that the linearized Einstein--DeTurck operator~\eqref{eq:acont_intro} is an isomorphism on $H^1_0(\Omega; \Sym^2)$.

  Then there exists a threshold $\gamma_0 > 0$ (independent of $h$, depending on the fixed smooth metrics $\gstar,\gbar$, $\Omega$, the fixed polynomial degree $r$, and the mesh shape-regularity and quasi-uniformity) such that for every $\gamma \ge \gamma_0$ there exist constants $R_0 = R_0(\gamma) > 0$ and $C = C(\gamma) > 0$ (depending also on higher smooth norms and ellipticity bounds of $\gstar, \gbar$), and for every fixed radius parameter $R_1 \ge R_0$ there exists $h_0 = h_0(\gamma, R_1) > 0$, such that for all $h \in (0, h_0]$:
  \begin{enumerate}[label=\textup{(\arabic*)}]
    \item \emph{(Existence and local uniqueness.)} There exists a unique discrete Regge metric $g_h \in (\calI_h^r g^* + \calR_{h,0}^r) \cap \calR_{h,+}^r$ in the ball $\|g_h - \calI_h^r g^*\|_{1,h} \le R_1 h^2$ solving the nonlinear discrete Regge--Einstein--DeTurck equations
    \begin{equation}
      \label{eq:discrete_redt}
      \llangle \calF_h(g_h), \rho_h \rrangle = 0 \qquad \forall \rho_h \in \calR_{h,0}^r.
    \end{equation}
    \item \emph{(Quantitative convergence bounds.)} The discrete solution satisfies
    \[
      \|g_h - g^*\|_{1,h} + \|g_h - g^*\|_{L^4(\Omega)} \le C h^r \|g^*\|_{H^{r+1}(\Omega)},
      \qquad
      \|g_h - g^*\|_{L^\infty(\Omega)} \le C h^{r-1} \|g^*\|_{H^{r+1}(\Omega)} \to 0.
    \]
    If in addition the continuum adjoint problem $L_{\gstar, \gbar}^* z = e$ admits $H^2(\Omega)$ regularity $\|z\|_{H^2(\Omega)} \le C_{\mathrm{reg}} \|e\|_{L^2(\Omega)}$, then
    \[
      \|g_h - g^*\|_{L^2(\Omega)} \le C h^{r+1} \|g^*\|_{H^{r+1}(\Omega)}.
    \]
    \item \emph{(Strong vanishing of gauge field and un-gauged Regge residual.)} Both the discrete DeTurck gauge field (bulk and geometric normal jumps) and the un-gauged distributional Regge Einstein tensor vanish at order $O(h^r)$:
    \begin{align*}
      \left(\sum_{T \in \calT_h^4} \|W_T(g_h, \gbar)\|_{L^2(T)}^2 + \mathring{\sum_F} h_F^{-1} \|\bj_F(g_h)\|_{L^2(F)}^2\right)^{1/2} &\le C h^r \|g^*\|_{H^{r+1}(\Omega)}, \\
      \|(G\omega)_{\mathrm{dist}}(g_h)\|_{-1,h} + \|(G\omega)_{\mathrm{dist}}(g_h)\|_{H^{-2}(\Omega)} &\le C h^r \|g^*\|_{H^{r+1}(\Omega)}.
    \end{align*}
    \item \emph{(A posteriori continuum Bianchi recovery.)} Conversely, if any sequence $\{g_h\} \subset \calR_{h,+}^r$ of solutions to~\eqref{eq:discrete_redt} converges to a smooth metric $g_\infty \in C^\infty(\overline{\Omega}; \Sym^+_4)$ with $\|g_h - g_\infty\|_{L^\infty} \to 0$, $\sup_h \max_T \|g_h\|_{W^{2,\infty}(T)} < \infty$, $\|g_h - g_\infty\|_{1,h} \to 0$, $W(g_\infty, \gbar)|_{\partial\Omega} = 0$, and $\ker_{H^1_0}(\Delta_{g_\infty} + \Ric_{g_\infty}) = \{0\}$, then $W(g_\infty, \gbar) \equiv 0$ and $\Ric(g_\infty) \equiv 0$ in $\Omega$.
  \end{enumerate}
\end{theorem}

\begin{remark}[Scope of Theorem~\ref{thm:main1}]
  The discrete metrics $g_h$ produced by Theorem~\ref{thm:main1} are solutions of the DeTurck-gauged discrete system $\calF_h(g_h) = 0$ and are not guaranteed to be exact un-gauged critical points of the discrete Regge action $(G\omega)_{\mathrm{dist}}(g_h) = 0$ (though in the special flat case $g^* = \gbar = \delta$, $\calI_h^r g^* = g^*$ solves both systems identically); rather, their un-gauged Regge action variation vanishes at rate $O(h^r)$ in both $\|\cdot\|_{-1,h}$ and $H^{-2}(\Omega)$. The degree condition $r \ge 2$ is sufficient for our four-dimensional contraction argument by power counting: the consistency residual is $O(h^r)$ for all $r \ge 1$, while the four-dimensional Fr\'echet Lipschitz bound scales as $O(h^{-1})$, giving contraction factor $O(h^{r-1}) \to 0$ and Aubin--Nitsche quadratic error $O(h^{2r-1}) \le O(h^{r+1})$ for $r \ge 2$. We neither prove a lower bound on the Lipschitz constant nor address whether $r = 1$ converges. The constants $C, R_0, h_0$ depend on the fixed smooth background and target metrics $\gbar, \gstar$ (including higher smooth norms entering $L^\infty$ interpolation) and are not claimed to be uniform over bounded $H^{r+1}$ balls alone.
\end{remark}

\subsection{Idea of the proof}
\label{sec:idea}

\smallskip\noindent\textbf{A force on the vertices.}
If one moves the vertices of a flat triangulation, the edge lengths change, but the metric stays flat. So the linearized Regge equations at a flat metric do not determine the positions of the vertices. At a curved metric they are determined at the next order. In units of the mesh size $h$, the curvature $W$ changes the squared edge lengths by an amount of order $h^2$. We expand the Regge equations to second order in this change and pair them with the motion of a single vertex $p$. The linear terms cancel. What remains, at order $h^4$, is a force on the vertex that is quadratic in the curvature. This is the vector $Q_p(W)$ in~\eqref{eq:vertex_quadric_intro}.

\smallskip\noindent\textbf{Prescribed positions.}
If the positions are prescribed, nothing can balance this force. Suppose that exact solutions converge near a curved point, and that the linearized equations have no zero modes except the expected ones, which is condition~\textup{(H1)}. A blow-up argument then produces a Weyl tensor $W \neq 0$ with $Q_p(W) = 0$ for all $p$. For the triangulations $\calT_\varepsilon$ with small $\varepsilon \neq 0$ we show in exact arithmetic that \textup{(H1)} holds and that there is no such $W$. This proves Theorem~\ref{thm:main2}.

\smallskip\noindent\textbf{Weyl-stabilized lattice placement.}
On the Kuhn triangulation the force $Q_p$ vanishes by central symmetry. At the same order $h^4$ the curvature also acts on displacements of the vertices, like an elastic medium. For a lattice of shape $F \in \mathrm{GL}_4(\R)$ and a displacement with wave vector $k$, the stiffness of this medium is a symmetric $4 \times 4$ matrix $K_{F,W}(k)$, which is quadratic in $W$. If it is negative definite for all $k \neq 0$, then the equilibrium equation for the vertices is elliptic, and it holds them in place in a stable way. We prove that for every Weyl tensor $W \neq 0$ one of $19$ explicit lattice shapes, up to rotations and reflections, has this property (Proposition~\ref{prop:pos_sign}). So the curvature that obstructs convergence for prescribed positions also holds the vertices in place once the lattice has the right shape. We call this \emph{Weyl-stabilized lattice placement}. The equilibrium positions are found from an elliptic system for the chart $\Phi$. Starting from a formal solution of high order in $h$, a stability estimate and Banach's fixed point theorem give the exact solutions of Theorem~\ref{thm:main4}.

\smallskip\noindent\textbf{The other two results.}
On the cubic Kuhn triangulation the lengths of the long diagonals of the cubes are not controlled by the linearized equations. A change of these lengths of relative order $h$ enters the equations at the same order as the curvature, and in the limit it acts like a trace-free stress tensor, the Riemannian analogue of radiation. This leads to the limits in Theorem~\ref{thm:cubic}. For finite elements of degree $r \ge 2$ the discrete DeTurck term removes the degeneracy. The consistency error is $O(h^r)$, the derivative of the equations has a Lipschitz constant $O(h^{-1})$, and the product tends to zero. So a contraction argument proves Theorem~\ref{thm:main1}.

\smallskip\noindent\textbf{The two regimes in more detail.}
Moving the vertices of a flat triangulation does not change the flat metric, so the linearized classical Regge equations have a large kernel. For a curved metric this gauge symmetry is broken, and the decisive question is at which order in the curvature perturbation and the mesh size $h$ this happens. In scale-invariant units ($h^{-2} s_e$), the edge lengths of a smooth metric carry the curvature at order $h^2$, and both the broken-symmetry vertex force and the curvature-induced restoring force on vertex displacements enter at order $h^4$ (second order in the curvature perturbation). Two distinct regimes occur at this order:
\begin{itemize}
  \item If the triangulation lacks central symmetry, there can be a nonzero force on the vertices that is independent of the displacement---the quadratic form $Q_p(W)$ of Theorem~\ref{thm:main2}. Under~\textup{(H1)}, convergence at a curved point on the prescribed placement requires a nonzero algebraic Weyl tensor $W$ solving all vertex quadrics $Q_p(W) = 0$; whenever no nonzero real common root exists, solutions on that prescribed placement cannot converge.
  \item If the primitive-period force vanishes by central inversion symmetry, as on the Kuhn triangulation, the leading term at order $h^4$ is a restoring force that is linear in the vertex displacement. When the lattice Regge Hessian $M_A$ satisfies~\textup{(H1)} and the reduced placement stiffness satisfies the quantitative bound $K_{F,W}(k) \preceq -c\omega(k) I_4$ for all $k \in \T^4 \setminus \{0\}$, with the weight $\omega(k) > 0$ from Section~\ref{sec:pos_symbol}, the vertices possess a stable equilibrium, and choosing a smooth coordinate chart $\Phi$ solving the resulting elliptic equilibration system allows the original 1961 equations to be solved for the edge lengths on that placement. This is the mechanism of Theorem~\ref{thm:main4}: after diagonalizing the self-dual and anti-self-dual parts of $W$, the problem reduces to a four-dimensional cone $\mathcal{C}$, which we cover by $23$ simplicial cones and $19$ rational lattice frames (up to $\mathrm{O}(4)$ after aligning the Weyl eigenspaces) for which $M_A$ satisfies~\textup{(H1)} and $K_{F,W}(k) \preceq -c\omega(k) I_4$.
\end{itemize}

\subsection{Outline of the proofs and organization of the paper}

The proof of Theorem~\ref{thm:main1} proceeds in three stages. First, in Section~\ref{sec:prelim}, we record the exact distributional Einstein tensor $(G\omega)_{\mathrm{dist}}$ from~\cite[Definition~3.1]{gawlik2026einstein}, establish the exact pointwise equivalence between Regge face jumps and trace-reversed normal tractions (Lemma~\ref{lem:jump_equiv}), and prove that the geometric normal-vector jump $\bj_F(g_h) = -(n_{g_h}^+ + n_{g_h}^-)$ linearizes exactly to $\jmp{(J_{g^*} v_h)(n_{g^*}, \cdot)^\sharp}_F$ (Lemma~\ref{lem:normal_jump_lin}). Second, in Section~\ref{sec:inf_sup}, we record its first variation $B_h + A_h$ from~\cite[Proposition~3.3]{gawlik2026einstein} and derive the exact curved-background first-order SIPG identity for $B_h(g; \sigma, \rho)$ on arbitrary discontinuous Regge tensors (Lemma~\ref{lem:curved_sipg}): using the projected ambient surface divergence $\dv_F$, all normal derivatives $\nabla_n \sigma$ cancel pointwise on every interior facet, on every interior triangle $S$ the continuous part cancels identically by the normal-plane rotation identity, and on every boundary triangle $S$ the open-link rim term is bounded by interior jumps and exterior traces with zero $h$-loss. Combining $B_h$ with the consistent DeTurck--SIPG--Nitsche operator yields pointwise exact adjoint consistency $a_h^*(e_h, z) = \int_\Omega \langle L_{\gstar,\gbar}^* z, e_h \rangle_{\gstar} \omega(\gstar)$ for all $z \in H^2(\Omega) \cap H^1_0(\Omega)$. Uniform discrete inf-sup stability (Proposition~\ref{prop:infsup}) then follows from an Oswald trace-reversal G\aa rding inequality (with a direct four-dimensional nodal averaging bound and~\cite[Lemma~6.2]{ern2017finite}) and broken-$H^1$ Rellich compactness~\cite{buffa2009compact,dipietro2010discrete}. Third, in Section~\ref{sec:nonlinear}, we establish a nonlinear coordinate first-order factorization of $\calF_h$ directly at broken metrics, from which we deduce the $O(h^r)$ consistency residual in $\|\cdot\|_{-1,h}$ (Proposition~\ref{prop:consistency}), the four-dimensional $O(h^{-1})$ Fr\'echet Lipschitz bound on the closed ball and along smooth-to-discrete segments (Proposition~\ref{prop:lipschitz}), Banach contraction, Aubin--Nitsche $L^2$ error estimation, and direct $H^{-2}$ / continuum Bianchi recovery on smooth test functions.

The proof of Theorem~\ref{thm:main2} is developed in Sections~\ref{sec:obstruction}--\ref{sec:certificate}. Section~\ref{sec:obstruction} establishes exact vertex-move invariance of $Q_p(W)$ at a fixed placement, the inversion-symmetry vanishing criterion under zero-frequency non-degeneracy, the discrete Liouville theorem (Lemma~\ref{lem:liouville}) identifying the bounded deficit-angle fields of solutions of the linearized Regge equations with constant Weyl tensors via Laurent syzygies, the lattice Koszul cohomology calculation $H^2(\Z^4; R_0) \cong \R^{20}$, and the exact pairing $\langle m, M_A u_R \rangle_{\mathrm{cell}} = -\frac{1}{2}\vol_A(\mathrm{cell})\langle G_A(R), H \rangle_A$ (where $m$ is the constant strain of $H$) derived via~\cite[Lemma~3.9]{gawlik2026einstein}, as well as openness of \textup{(H1)}--\textup{(H2)} in the local metric $A$ and vertex placement (Lemma~\ref{lem:openness}), proved with an exact zero-homogenization-shift cancellation in the edge-midpoint Bloch gauge. Section~\ref{sec:blowup} executes the blow-up contradiction proof in two cases according to the boundedness of $\Theta_h = \sup_t |\varepsilon_h(t)|\,d(t)^2$: unbounded $\Theta_h$ blows up directly to a nonzero Weyl tensor violating \textup{(H2)}, while bounded $\Theta_h$ forces $\sup |\varepsilon_h| = o(h^2)$ on a half-ball, whence finite-template axis-aligned flat development produces piecewise-affine maps with gradients uniformly within $o(1)$ of $\SO(g, \delta)$, yielding a smooth local isometry into flat $\R^4$ via a self-contained Piola--Reshetnyak argument (and independently on a closed subball via~\cite[Corollary~1.5]{kupferman2019reshetnyak}). Section~\ref{sec:certificate} presents the explicit perturbed $A_4^*$ periodic triangulation $\calT_\varepsilon$ and its exact rational algebraic certification. Section~\ref{sec:cubic} proves Theorem~\ref{thm:cubic} via symmetry reduction to one level variable, an all-orders formal expansion in $h$, compactly supported variation coordinates with exact rational nonflat Hessian blocks and a signed Laurent positivity identity, and an $\|\mathcal{H}_U^{-1}\|_{\ell^2 \to \ell^2} \le C h^{-3}$ stability estimate on a short slab.

Finally, Section~\ref{sec:positive} proves Theorem~\ref{thm:main4}. Subsections~\ref{sec:pos_statement}--\ref{sec:pos_sign} introduce the curvature-induced placement stiffness $K_{A,W_0}(k) = P_{W_0}(k) - R_{W_0}(k)^T M_A(k)^+ R_{W_0}(k)$ in lattice coordinates and $K_{F,W}(k) = F^{-T} K_{A, F^*W}(k) F^{-1}$ in Euclidean coordinates ($A = F^T F$), show that its long-wave limit $K^{(2)}_{A,W_0}$ depends only on the optical corrector, establish the local curved-background expansion lemma, and prove via a $23$-cone, $19$-frame rational atlas and Sylvester-inertia box certification with rigorous rounding bounds that every nonzero Weyl tensor stabilizes some Kuhn lattice with both \textup{(H1)} and $K_{F,W}(k) \preceq -c\omega(k) I_4$ (independently checked in exact rational arithmetic for the covering and in floating-point Cayley--Menger arithmetic across $265$ wave vectors per cone). Subsection~\ref{sec:pos_formal} uses real-analyticity of Ricci-flat metrics~\cite{deturck1981regularity} and Cauchy--Kovalevskaya to construct an equilibrated chart $\Phi^{(0)}$ and formal asymptotic solutions $\tilde{s}^{(N)}$ to arbitrary order $O(h^N)$. Subsections~\ref{sec:pos_stability}--\ref{sec:pos_contraction} embed $\tilde{s}^{(12)}$ in a periodic torus collar with an external spring, prove uniform stability $\|J^{-1}\|_{\ell^2\to\ell^2} \le C h^{-4}$ via a Neumann-series reduction of the indefinite conformal mode and discrete punctured-torus cycle and buffered Korn coercivity, and close the proof by Banach contraction.

\section{Geometric Setup, Regge Finite Elements, and the Discrete Regge--Einstein--DeTurck Operator}
\label{sec:prelim}

\subsection{Triangulations, target vacuum metric, and Regge spaces}

Let $\Omega \subset \R^4$ be a bounded Lipschitz polyhedral domain, and let $\{\calT_h\}_{h>0}$ be a quasi-uniform, shape-regular family of simplicial triangulations of $\Omega$ into closed 4-simplices, with maximum element diameter $h := \max_{T \in \calT_h^4} h_T$, minimum element diameter $h_{\min} := \min_{T \in \calT_h^4} h_T \ge c_{\mathrm{qu}} h$, and shape-regularity ratio $\max_{T \in \calT_h^4} (h_T / \varrho_T) \le C_0$, where $\varrho_T$ denotes the inradius of $T$. Following Gawlik and Neunteufel~\cite[Section~3]{gawlik2026einstein}, we write $\calT_h^k$ ($k \in \{0,1,2,3,4\}$) for the set of $k$-simplices of $\calT_h$, $\mathring{\calT}_h^k$ for the interior $k$-simplices (not contained in $\partial\Omega$), and $\calF_h^{\partial} := \calT_h^3 \setminus \mathring{\calT}_h^3$ for the boundary 3-faces. We consistently denote 4-simplices by $T \in \calT_h^4$, 3-faces by $F \in \calT_h^3$ (with diameter $h_F := \mathrm{diam}(F)$), and triangles (hinges) by $S \in \calT_h^2$, and write $\mathring{\sum}_F := \sum_{F \in \mathring{\calT}_h^3}$ and $\mathring{\sum}_S := \sum_{S \in \mathring{\calT}_h^2}$.

Let $\gstar \in C^\infty(\overline{\Omega}; \Sym^+_4)$ be a smooth Riemannian metric solving the four-dimensional vacuum Einstein equations
\[
  G(\gstar) := \Ric(\gstar) - \frac{1}{2}\Sc(\gstar)\,\gstar = 0 \qquad (\text{equivalently } \Ric(\gstar) = 0) \quad \text{in } \Omega,
\]
together with a fixed smooth background metric $\gbar \in C^\infty(\overline{\Omega}; \Sym^+_4)$ with respect to which $\gstar$ satisfies the harmonic (DeTurck~\cite{deturck1983deforming}) gauge condition
\[
  \bigl(W(\gstar, \gbar)\bigr)_k := \gstar_{k\ell}\,(\gstar)^{ij}\bigl(\Gamma^\ell_{ij}(\gstar) - \Gamma^\ell_{ij}(\gbar)\bigr) = 0 \qquad \text{in } \Omega.
\]
For any Riemannian metric $g$, let $J_g \sigma := \sigma - \frac{1}{2}(\Tr_g \sigma)\, g$ denote the trace-reversal involution in dimension $N = 4$ ($J_g^2 = \Id$). Let $C^\ell_{ij}(\gstar, \gbar) := \Gamma^\ell_{ij}(\gstar) - \Gamma^\ell_{ij}(\gbar)$ and define the smooth zero-order linear map $E_{\gstar,\gbar} : \Sym^2 \to T^*\Omega$ by
\[
  \bigl(E_{\gstar,\gbar}(v)\bigr)_k := -v^{ij}\,\gstar_{k\ell}\,C^\ell_{ij}(\gstar, \gbar),
\]
where indices are raised with $(\gstar)^{ij}$. Because $W(\gstar, \gbar) = 0$ annihilates $(\gstar)^{ij} C^\ell_{ij}(\gstar, \gbar)$ but not $C^\ell_{ij}(\gstar, \gbar)$ itself when $\gbar \neq \gstar$, the exact first Fr\'echet derivative of $W(\cdot, \gbar)$ at $\gstar$ is
\begin{equation}
  \label{eq:DW_exact}
  DW(\gstar, \gbar)[v] = \dv_{\gstar} J_{\gstar} v + E_{\gstar,\gbar}(v),
\end{equation}
with $E_{\gstar,\gbar} \equiv 0$ whenever $\Gamma(\gstar) = \Gamma(\gbar)$ (in particular when $\gbar = \gstar$). The continuum linearized Einstein--DeTurck operator $L_{\gstar,\gbar} : H^1_0(\Omega; \Sym^2) \to H^{-1}(\Omega; \Sym^2)$ is the second-order operator associated with the bilinear form
\begin{equation}
  \label{eq:acont_prelim}
  a_{\mathrm{cont}}(v, \rho) := \int_\Omega \Bigl(\frac{1}{2}\langle \nabla_{\gstar} J_{\gstar} v, \nabla_{\gstar} \rho \rangle_{\gstar} + v : \Riem(\gstar) : \rho + \langle E_{\gstar,\gbar}(v), \dv_{\gstar} J_{\gstar} \rho \rangle_{\gstar}\Bigr)\,\omega(\gstar),
\end{equation}
since $\Ric(\gstar) = 0$ and $\Sc(\gstar) = 0$ annihilate all Ricci and scalar curvature terms in~\cite[Proposition~2.1]{gawlik2026einstein}; here $v : \Riem(\gstar) : \rho := R^{ki}{}_{j\ell}(\gstar)\, v^\ell{}_k \rho^j{}_i$ follows the curvature contraction convention of~\cite[Proposition~2.1]{gawlik2026einstein}. Since $J_{\gstar}$ is a parallel involution, $a_{\mathrm{cont}}(v, J_{\gstar}\rho)$ has the principal part $\frac{1}{2}\langle \nabla_{\gstar} v, \nabla_{\gstar} \rho \rangle_{\gstar}$ and satisfies a G\aa rding inequality; hence $L_{\gstar,\gbar}$ is elliptic and Fredholm of index $0$. Its formal $L^2(\omega(\gstar))$-adjoint is
\[
  L_{\gstar,\gbar}^* z := -\frac{1}{2}\Delta_{\gstar} J_{\gstar} z + \Riem(\gstar) : z + E_{\gstar,\gbar}^*(\dv_{\gstar} J_{\gstar} z),
\]
where $E_{\gstar,\gbar}^* : T^*\Omega \to \Sym^2$ is the pointwise $\gstar$-adjoint of $E_{\gstar,\gbar}$. Our non-degeneracy hypothesis is that $L_{\gstar,\gbar}$ is an isomorphism (equivalently, $\ker_{H^1_0(\Omega)} L_{\gstar,\gbar} = \{0\}$, since $L_{\gstar,\gbar}$ is Fredholm of index $0$).

For integer polynomial degree $r \ge 1$ (with $r \ge 2$ required for the nonlinear fixed-point analysis of Theorem~\ref{thm:main1}), the \emph{Regge finite element space}~\cite{christiansen2011linearization,li2018regge,gawlik2020high} on $\calT_h$ is
\[
  \calR_h^r := \Bigl\{ \sigma_h \in L^2(\Omega; \Sym^2) : \sigma_h|_T \in \mathbb{P}_r(T; \Sym^2)\ \forall T \in \calT_h^4,\ \sigma_h|_F \text{ single-valued } \forall F \in \mathring{\calT}_h^3 \Bigr\},
\]
where $\sigma_h|_F$ denotes the tangential-tangential pullback of $\sigma_h$ to the 3-face $F$. Its homogeneous boundary subspace is
\[
  \calR_{h,0}^r := \bigl\{ \rho_h \in \calR_h^r : \rho_h|_F = 0\ \forall F \in \calF_h^{\partial} \bigr\}.
\]
We let $\calI_h^r$ denote the canonical moment-based Regge interpolation operator of degree $r$~\cite[Chapter~2, (2.4b), (2.20), Theorems~2.4--2.5]{li2018regge}, which reproduces $\mathbb{P}_r(T; \Sym^2)$ on every $T \in \calT_h^4$, maps $H^2(\Omega; \Sym^2) \cap H^1_0(\Omega; \Sym^2)$ into $\calR_{h,0}^r$ (since $2 > 3/2$ in dimension $4$, all subsimplex moments on $\partial\Omega$ vanish for functions with zero full boundary trace), and satisfies the element-local error estimate for all $p \in [1, \infty]$, $s \in (3/p, r+1]$, and $0 \le t \le s$:
\begin{equation}
  \label{eq:regge_interp}
  |\calI_h^r u - u|_{W^{t,p}(T)} \le C_2 h_T^{s-t} |u|_{W^{s,p}(T)} \qquad \forall T \in \calT_h^4.
\end{equation}

We equip $\calR_h^r$ and broken $H^1$ spaces with the \emph{broken-$H^1$ norm}
\begin{equation}
  \label{eq:broken_H1_norm}
  \|v_h\|_{1,h}^2 := \sum_{T \in \calT_h^4} \|\nabla v_h\|_{L^2(T)}^2 + \mathring{\sum_F} h_F^{-1} \|\jmp{v_h}_F\|_{L^2(F)}^2 + \sum_{F \in \calF_h^{\partial}} h_F^{-1} \|v_h\|_{L^2(F)}^2,
\end{equation}
where for an interior face $F = T^+ \cap T^-$, $\jmp{v_h}_F := v_h|_{T^+} - v_h|_{T^-}$ denotes the componentwise jump across $F$ (for a fixed orientation of $F$), $\nabla$ is the Euclidean gradient, and on $F \in \calF_h^\partial$ the norm $\|v_h\|_{L^2(F)} := \|\operatorname{tr}_{\mathrm{full}, F} v_h\|_{L^2(F)}$ measures the \emph{full} interior trace $\operatorname{tr}_{\mathrm{full}, F} v_h$ of all tensor components of $v_h$ (strictly distinct from its tangential--tangential pullback $v_h|_F$, which vanishes for $v_h \in \calR_{h,0}^r$). In dimension $N = 4$, $\|\cdot\|_{1,h}$ satisfies the \emph{broken Poincar\'e--Sobolev embedding}~\cite[Theorem~4.1, Corollary~4.3]{buffa2009compact}, \cite[Theorem~2.1, Section~6]{dipietro2010discrete}:
\begin{equation}
  \label{eq:broken_sobolev}
  \|v_h\|_{L^4(\Omega)} + \|v_h\|_{L^2(\Omega)} \le C_{\mathrm{Sob}} \|v_h\|_{1,h} \qquad \forall v_h \in \calR_h^r.
\end{equation}
The dual norm on $(\calR_{h,0}^r)^*$ is defined by
\[
  \|\ell\|_{-1,h} := \sup_{\rho_h \in \calR_{h,0}^r \setminus \{0\}} \frac{|\llangle \ell, \rho_h \rrangle|}{\|\rho_h\|_{1,h}}.
\]

\subsection{Nonlinear discrete Regge--Einstein--DeTurck equations}

Let $\calR_{h,+}^r \subset \calR_h^r$ be the open cone of uniformly positive-definite Regge metrics, and let $\calR_{h, \gstar}^r := \calI_h^r \gstar + \calR_{h,0}^r$ be the affine space of Regge metrics matching the essential tangential-tangential Dirichlet data $(\calI_h^r \gstar)|_{\partial\Omega}$.

For $g_h \in \calR_{h,+}^r$ (and more generally for any elementwise smooth, uniformly positive-definite Regge metric $g_h$ with single-valued tangential--tangential trace on interior faces, including smooth metrics $g_h \in C^\infty(\overline{\Omega}; \Sym^+_4)$) and $\rho_h \in \calR_{h,0}^r$, recall the \emph{distributional densitized Einstein tensor} of Gawlik and Neunteufel~\cite[Definition~3.1, Eq.~(16)]{gawlik2026einstein}:
\begin{align}
  \label{eq:G_dist}
  \llangle (G\omega)_{\mathrm{dist}}(g_h), \rho_h \rrangle
  &:= \sum_{T \in \calT_h^4} \int_T \langle G_T(g_h), \rho_h \rangle_{g_h}\,\omega_T(g_h)
  + \mathring{\sum_F} \int_F \langle \jmp{\overline{\sff}(g_h)}_F, \rho_h|_F \rangle_{g_h}\,\omega_F(g_h) \nonumber \\
  &\quad - \mathring{\sum_S} \int_S \langle \Theta_S(g_h)\, g_h|_S, \rho_h|_S \rangle_{g_h}\,\omega_S(g_h),
\end{align}
where the sums over $F$ and $S$ are strictly interior because $\rho_h|_F = 0$ (hence $\rho_h|_S = 0$) on $\partial\Omega$. Here $\overline{\sff} = \sff - H g|_F$ is the trace-reversed second fundamental form (Israel junction tensor~\cite{israel1966singular}), $\jmp{\overline{\sff}}_F = \overline{\sff}^+ + \overline{\sff}^-$ with respect to the outward unit normals $n_{g_h}^\pm$ of $T^\pm$, and $\Theta_S(g_h) = 2\pi - \sum_{T \supset S} \theta_{ST}(g_h)$ is the dihedral angle defect along each interior triangle $S$. As explained in~\cite[Section~3.2]{gawlik2026einstein}, $(G\omega)_{\mathrm{dist}}(g_h)$ is minus the first variation of the bounded-domain higher-order Regge Einstein--Hilbert action $\llangle (R\omega)_{\mathrm{dist}}(g_h), 1 \rrangle$ in any direction $\rho_h \in \calR_{h,0}^r$: keeping the exterior face and hinge terms in the elementwise scalar-curvature variation and surface divergence theorem, the normal flux cancels the mean-curvature variation and the rim flux cancels the boundary angle variation under the outward conormal convention verified in Lemma~\ref{lem:curved_sipg}, while the constant test function $v \equiv 1$ eliminates all Hessian-of-test terms and $\rho_h|_{\partial\Omega} = 0$ annihilates the remaining boundary contributions.

To restore uniform ellipticity and \emph{exact adjoint consistency} across both interior faces and $\partial\Omega$, we define on each interior face $F = T^+ \cap T^-$ the \emph{intrinsic geometric normal-vector jump}
\[
  \bj_F(g_h) := -(n_{g_h}^+ + n_{g_h}^-) \in T_x \Omega,
\]
where $n_{g_h}^\pm$ is the outward $g_h^\pm$-unit normal to $T^\pm$ along $F$ (so $\bj_F(\gstar) \equiv 0$ identically at any smooth metric $\gstar$), together with the orientation-independent normal-traction vector jump and face metric average
\[
  \jmp{(J_{g_h}\rho_h)(n_{g_h}, \cdot)^\sharp}_F := (J_{g_h^+}\rho_h^+)(n_{g_h}^+, \cdot)^{\sharp_{g_h^+}} + (J_{g_h^-}\rho_h^-)(n_{g_h}^-, \cdot)^{\sharp_{g_h^-}} \in T_x \Omega,
  \qquad
  \avg{g_h}_F := \frac{1}{2}(g_h^+ + g_h^-).
\]
Note that $\omega_F(g_h)$ is single-valued on $F$ because $g_h|_F$ is single-valued, and $\avg{g_h}_F$ is symmetric positive definite on $T_x \Omega$.

For penalty parameter $\gamma > 0$, define the \emph{consistent, adjoint-consistent discrete DeTurck--SIPG--Nitsche operator} $\widetilde{B}_{\mathrm{DT}}(g_h) = \widetilde{B}_{\mathrm{DT}}(g_h; \gbar, \gstar) \in (\calR_{h,0}^r)^*$ by
\begin{align}
  \label{eq:BDT_def}
  \llangle \widetilde{B}_{\mathrm{DT}}(g_h), \rho_h \rrangle
  &:= \sum_{T \in \calT_h^4} \int_T \langle W_T(g_h, \gbar),\, \dv_{g_h} J_{g_h} \rho_h \rangle_{g_h}\,\omega_T(g_h) \nonumber \\
  &\quad - \mathring{\sum_F} \int_F \Bigl(\langle \avg{W_T(g_h, \gbar)^\sharp}_F,\, \jmp{(J_{g_h}\rho_h)(n_{g_h}, \cdot)^\sharp}_F \rangle_{\avg{g_h}_F} \nonumber \\
  &\qquad\qquad\quad + \langle \bj_F(g_h),\, \avg{(\dv_{g_h} J_{g_h} \rho_h)^\sharp}_F \rangle_{\avg{g_h}_F}\Bigr)\,\omega_F(g_h) \nonumber \\
  &\quad + \gamma \mathring{\sum_F} h_F^{-1} \int_F \langle \bj_F(g_h),\, \jmp{(J_{g_h}\rho_h)(n_{g_h}, \cdot)^\sharp}_F \rangle_{\avg{g_h}_F}\,\omega_F(g_h) + \calN_{\partial\Omega}(g_h; \rho_h),
\end{align}
where the \emph{adjoint-consistent Nitsche boundary operator} on $\partial\Omega$ is
\begin{align}
  \label{eq:N_bdy_def}
  \calN_{\partial\Omega}(g_h; \rho_h)
  &:= -\sum_{F \in \calF_h^{\partial}} \int_F \Bigl(\langle W_T(g_h, \gbar),\, (J_{\gstar}\rho_h)(n_{\gstar}, \cdot) \rangle_{\gstar}
  + \frac{1}{2}\langle \nabla_{\gstar, n_{\gstar}} J_{\gstar} \rho_h,\, g_h - \gstar \rangle_{\gstar}\Bigr)\,\omega_F(\gstar) \nonumber \\
  &\quad + \gamma \sum_{F \in \calF_h^{\partial}} h_F^{-1} \int_F \langle J_{\gstar}(g_h - \gstar)(n_{\gstar}, \cdot),\, (J_{\gstar}\rho_h)(n_{\gstar}, \cdot) \rangle_{\gstar}\,\omega_F(\gstar).
\end{align}
Note that the base Nitsche boundary operator~\eqref{eq:N_bdy_def} uses both the full boundary values of the prescribed target $\gstar$ and its boundary first derivatives (through the Levi-Civita connection $\nabla_{\gstar, n_{\gstar}}$ on $\partial\Omega$); thus the discrete operator $\calF_h$ below depends on boundary 1-jet data of $\gstar$ rather than on tangential Dirichlet values alone.

The nonlinear discrete \emph{Regge--Einstein--DeTurck operator} $\calF_h$ is defined on $\calR_{h,+}^r$---and extends directly by the same formulas to smooth uniformly positive-definite metrics $g \in C^\infty(\overline{\Omega}; \Sym^+_4)$ and paths connecting them to $\calR_{h,+}^r$---into $(\calR_{h,0}^r)^*$ by
\begin{equation}
  \label{eq:Fh_def}
  \llangle \calF_h(g_h), \rho_h \rrangle := \llangle (G\omega)_{\mathrm{dist}}(g_h), \rho_h \rrangle + \llangle \widetilde{B}_{\mathrm{DT}}(g_h), \rho_h \rrangle.
\end{equation}
With this extended domain, $\calF_h$ is \emph{strongly consistent} at the smooth harmonic-gauge vacuum metric $\gstar$ (which in general does not lie in the discrete affine space $\calR_{h,\gstar}^r$): we have $G(\gstar) = 0$, $\jmp{\overline{\sff}(\gstar)}_F = 0$, $\Theta_S(\gstar) = 0$, $W(\gstar, \gbar) = 0$, $\bj_F(\gstar) = 0$, and $\gstar - \gstar = 0$ on $\partial\Omega$, so $\calF_h(\gstar) = 0$ identically.

\subsection{Jump equivalence and exact linearization of the geometric normal-vector jump}

We record two pointwise algebraic identities on faces that govern the interior-penalty and DeTurck terms.

\begin{lemma}[Exact Regge jump--traction equivalence]
  \label{lem:jump_equiv}
  Let $F = T^+ \cap T^- \in \mathring{\calT}_h^3$ be an interior 3-face, and let $\tilde{g}$ be any continuous symmetric positive-definite metric on $F$ with outward $\tilde{g}$-unit normal $n_{\tilde{g}} := n_{\tilde{g}}^+ = -n_{\tilde{g}}^-$. Then for every $v_h \in \calR_h^r$, at every point $x \in F$,
  \begin{align}
    \label{eq:jump_equiv_1}
    \bigl|\jmp{(J_{\tilde{g}} v_h)(n_{\tilde{g}}, \cdot)}_F\bigr|_{\tilde{g}}^2
    &= \bigl|\jmp{v_h(n_{\tilde{g}}, \cdot)|_F}_F\bigr|_{\tilde{g}}^2 + \frac{1}{4}\bigl|\jmp{v_h(n_{\tilde{g}}, n_{\tilde{g}})}_F\bigr|^2, \\
    \label{eq:jump_equiv_2}
    \bigl|\jmp{v_h}_F\bigr|_{\tilde{g}}^2
    &= 2\bigl|\jmp{v_h(n_{\tilde{g}}, \cdot)|_F}_F\bigr|_{\tilde{g}}^2 + \bigl|\jmp{v_h(n_{\tilde{g}}, n_{\tilde{g}})}_F\bigr|^2,
    \qquad
    \jmp{\Tr_{\tilde{g}} v_h}_F = \jmp{v_h(n_{\tilde{g}}, n_{\tilde{g}})}_F.
  \end{align}
  Consequently,
  \begin{equation}
    \label{eq:jump_equiv_3}
    2\bigl|\jmp{(J_{\tilde{g}} v_h)(n_{\tilde{g}}, \cdot)}_F\bigr|_{\tilde{g}}^2
    \le \bigl|\jmp{v_h}_F\bigr|_{\tilde{g}}^2
    \le 4\bigl|\jmp{(J_{\tilde{g}} v_h)(n_{\tilde{g}}, \cdot)}_F\bigr|_{\tilde{g}}^2,
    \qquad
    \bigl|\jmp{\Tr_{\tilde{g}} v_h}_F\bigr|^2
    \le 4\bigl|\jmp{(J_{\tilde{g}} v_h)(n_{\tilde{g}}, \cdot)}_F\bigr|_{\tilde{g}}^2.
  \end{equation}
  The identical relations~\eqref{eq:jump_equiv_1}--\eqref{eq:jump_equiv_3} hold on any boundary face $F \in \calF_h^{\partial}$ with $\jmp{v_h}_F$ replaced by the full interior trace $\operatorname{tr}_{\mathrm{full}, F} v_h$ whenever $v_h \in \calR_{h,0}^r$.
\end{lemma}

\begin{proof}
  At $x \in F$, choose a $\tilde{g}$-orthonormal basis $\{e_1, e_2, e_3, n_{\tilde{g}}\}$ with $e_1, e_2, e_3 \in T_x F$. Since $v_h \in \calR_h^r$ has single-valued tangential-tangential pullback on $F$, $\jmp{v_h(e_a, e_b)}_F = 0$ for all $1 \le a, b \le 3$. Thus $\jmp{\Tr_{\tilde{g}}(v_h|_F)}_F = \sum_{a=1}^3 \jmp{v_h(e_a, e_a)}_F = 0$, giving $\jmp{\Tr_{\tilde{g}} v_h}_F = \jmp{v_h(n_{\tilde{g}}, n_{\tilde{g}})}_F$. For $(J_{\tilde{g}} v_h)(n_{\tilde{g}}, \cdot) = v_h(n_{\tilde{g}}, \cdot) - \frac{1}{2}(\Tr_{\tilde{g}} v_h)\, n_{\tilde{g}}^\flat$, we obtain $\jmp{(J_{\tilde{g}} v_h)(n_{\tilde{g}}, e_a)}_F = \jmp{v_h(n_{\tilde{g}}, e_a)}_F$ ($a = 1, 2, 3$) and $\jmp{(J_{\tilde{g}} v_h)(n_{\tilde{g}}, n_{\tilde{g}})}_F = \frac{1}{2}\jmp{v_h(n_{\tilde{g}}, n_{\tilde{g}})}_F$. Squaring and summing yields~\eqref{eq:jump_equiv_1}--\eqref{eq:jump_equiv_3}. On $F \in \calF_h^{\partial}$ for $v_h \in \calR_{h,0}^r$, $v_h(e_a, e_b) = 0$ identically, so the same computation applies.
\end{proof}

\begin{lemma}[Exact linearization of the geometric normal-vector jump]
  \label{lem:normal_jump_lin}
  At any smooth metric $\gstar$ and any interior face $F = T^+ \cap T^- \in \mathring{\calT}_h^3$, the first Fr\'echet derivative of the geometric normal-vector jump $\bj_F(g_h) = -(n_{g_h}^+ + n_{g_h}^-)$ in any direction $v_h \in \calR_h^r$ satisfies the exact pointwise identity
  \begin{equation}
    \label{eq:normal_jump_lin}
    D\bj_F(\gstar)[v_h] = \jmp{(J_{\gstar} v_h)(n_{\gstar}, \cdot)^\sharp}_F.
  \end{equation}
\end{lemma}

\begin{proof}
  Let $\{e_1, e_2, e_3, n\}$ be a $\gstar$-orthonormal basis at $x \in F$ with $e_a \in T_x F$ and $n := n_{\gstar}^+ = -n_{\gstar}^-$. Differentiating the defining conditions $g(n^+(g), e_a) = 0$ and $g(n^+(g), n^+(g)) = 1$ at $\gstar$ in direction $v^+ := v_h|_{T^+}$ gives $\gstar(\dot{n}^+, e_a) = -v^+(n, e_a)$ and $\gstar(\dot{n}^+, n) = -\frac{1}{2}v^+(n, n)$. On side $T^-$ (where $n^-(\gstar) = -n$), differentiating $g(n^-(g), e_a) = 0$ and $g(n^-(g), n^-(g)) = 1$ gives $\gstar(\dot{n}^-, e_a) = +v^-(n, e_a)$ and $\gstar(\dot{n}^-, n) = +\frac{1}{2}v^-(n, n)$. Consequently,
  \[
    \gstar\bigl(-(\dot{n}^+ + \dot{n}^-), e_a\bigr) = \jmp{v_h(n, e_a)}_F,
    \qquad
    \gstar\bigl(-(\dot{n}^+ + \dot{n}^-), n\bigr) = \frac{1}{2}\jmp{v_h(n, n)}_F,
  \]
  which coincides component by component with $\jmp{(J_{\gstar} v_h)(n, \cdot)}_F$ by Lemma~\ref{lem:jump_equiv}.
\end{proof}

\section{Curved-Background SIPG Representation and Uniform Discrete Inf-Sup Stability}
\label{sec:inf_sup}

The analytical backbone of Theorem~\ref{thm:main1} is an exact integration-by-parts identity rewriting the principal second-variation bilinear form $B_h(g; \sigma, \rho)$ of Gawlik and Neunteufel~\cite[Proposition~3.3, Eqs.~(17)--(20)]{gawlik2026einstein} in symmetric first-order interior-penalty (SIPG) form for \emph{arbitrary discontinuous Regge test functions} $\sigma, \rho \in \calR_{h,0}^r$ on any smooth curved Riemannian metric $g$, extending~\cite[Lemma~3.9]{gawlik2026einstein} from smooth compactly supported $\rho$ on flat $\delta$ to discontinuous $\rho \in \calR_{h,0}^r$ on curved $g$ (including boundary triangles where interior facets meet $\partial\Omega$).

\subsection{Exact curved-background first-order SIPG identity}

\begin{lemma}[Exact first-order SIPG representation of $B_h(g; \sigma, \rho)$ on curved metrics]
  \label{lem:curved_sipg}
  Let $g \in C^\infty(\overline{\Omega}; \Sym^+_4)$ be a smooth Riemannian metric on $\Omega$, with Levi-Civita connection $\nabla$, divergence $\dv$, and \emph{projected ambient} surface operators $\nabla_F, \dv_F$ on each 3-face $F$ as defined immediately before~\cite[Eq.~(9)]{gawlik2026einstein} (projecting only the derivative index onto $T F$, so that $\dv_F$ includes the shape-operator corrections). Let $B_h(g; \sigma, \rho)$ be the principal bilinear form of~\cite[Proposition~3.3, Eq.~(19)]{gawlik2026einstein} (which is symmetric on the common homogeneous domain $\calR_{h,0}^r$; the identity below extends with ordered arguments to arbitrary first traces $\sigma$). Then for all $\sigma \in \calR_h^r + C^\infty(\overline{\Omega}; \Sym^2)$ and $\rho \in \calR_{h,0}^r + (H^2(\Omega; \Sym^2) \cap H^1_0(\Omega; \Sym^2))$:
  \begin{align}
    \label{eq:curved_sipg}
    2 B_h(g; \sigma, \rho)
    &= \sum_{T \in \calT_h^4} \int_T \Bigl(\langle \nabla J\sigma, \nabla \rho \rangle - 2\langle \dv J\sigma, \dv J\rho \rangle\Bigr)\,\omega_T \nonumber \\
    &\quad + \mathring{\sum_F} \int_F \Bigl(2\langle \avg{\dv_F J\sigma}, \jmp{J\rho(n, \cdot)} \rangle + 2\langle \avg{\dv_F J\rho}, \jmp{J\sigma(n, \cdot)} \rangle\Bigr)\,\omega_F \nonumber \\
    &\quad + \sum_{S \in \calT_h^2} \int_S \calH_S(g; \sigma, \rho)\,\omega_S \nonumber \\
    &\quad + \sum_{F \in \calF_h^{\partial}} \int_F \Bigl(2\langle \dv J\sigma, (J\rho)(n, \cdot) \rangle - \langle \nabla_n J\sigma, \rho \rangle\Bigr)\,\omega_F,
  \end{align}
  where:
  \begin{enumerate}[label=\textup{(\arabic*)}]
    \item On each interior face $F = T^+ \cap T^-$ with unit normal $n := n^+ = -n^-$, $\avg{\cdot} := \frac{1}{2}((\cdot)^+ + (\cdot)^-)$ and $\jmp{u} := u^+ - u^-$ (so $\jmp{u(n,\cdot)} = u^+(n^+, \cdot) + u^-(n^-, \cdot)$).
    \item On each triangle $S \in \calT_h^2$ (both interior and boundary), $\calH_S(g; \sigma, \rho)$ is summed over all \emph{interior} facets $F \in \mathring{\calT}_h^3$ containing $S$ (hence $\calH_S \equiv 0$ if no interior facet contains $S$) and satisfies the pointwise estimate (a.e. on $S$ when $\rho \in H^2(\Omega; \Sym^2) \cap H^1_0(\Omega; \Sym^2)$):
    \begin{equation}
      \label{eq:HS_bound}
      |\calH_S(g; \sigma, \rho)| \le C\bigl(\|g\|_{L^\infty}, \|g^{-1}\|_{L^\infty}\bigr)
      \left(\sum_{\substack{F \in \mathring{\calT}_h^3 \\ F \supset S}} |\jmp{\sigma}_F|\right)
      \left(\sum_{\substack{F' \in \mathring{\calT}_h^3 \\ F' \supset S}} |\jmp{\rho}_{F'}| + \sum_{\substack{F' \in \calF_h^{\partial} \\ F' \supset S}} |\operatorname{tr}_{\mathrm{full}, F'}\rho|\right),
    \end{equation}
    where the final sum is empty for interior triangles $S \in \mathring{\calT}_h^2$. In particular, the first factor requires no boundary trace of $\sigma$, and $\calH_S(g; \sigma, \rho) = 0$ a.e. on every $S \in \calT_h^2$ whenever $\rho \in H^2(\Omega; \Sym^2) \cap H^1_0(\Omega; \Sym^2)$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  \textbf{Conormal convention.} We first verify the sign of the angle-defect variation independently. In a 4-simplex wedge at a triangle $S$ of dihedral angle $\theta \in (0, \pi)$, let $r_1, r_2$ be the $g$-unit rays pointing into the two incident 3-faces in the normal 2-plane $N_x S$, and let $n_1 = (\cos\theta\, r_1 - r_2)/\sin\theta$ and $n_2 = (\cos\theta\, r_2 - r_1)/\sin\theta$ be the corresponding outward $g$-unit face normals. Differentiating $\cos\theta = g(r_1, r_2)$ along $\dot{g} = \sigma$ after unit normalization yields
  \[
    -\sin\theta\,\dot{\theta} = \sigma(r_1, r_2) - \frac{1}{2}\cos\theta\,\bigl(\sigma(r_1, r_1) + \sigma(r_2, r_2)\bigr),
    \qquad
    \dot{\theta} = \frac{1}{2}\bigl(\sigma(n_1, r_1) + \sigma(n_2, r_2)\bigr),
  \]
  since tangential variations along $S$ drop out. Summing over all simplices incident to an interior triangle $S$ gives $\dot{\Theta}_S = -\sum \dot{\theta} = +\frac{1}{2}\sum_{F \supset S} \jmp{\sigma(n, \nu_{\mathrm{out}})}_F$, where $\nu_{\mathrm{out}} := -r$ is the \emph{outward} $g$-unit conormal to $\partial F$ along $S$ (pointing out of $F$ across $S$; note that the printed prose ``points into $F$ from $S$'' in~\cite[Proposition~3.3, Eq.~(18)]{gawlik2026einstein} and~\cite[Lemma~3.2, Eq.~(18)]{gawlik2025scalar} must be read with this opposite, outward orientation $\nu_{\mathrm{out}}$ for the sign in~\cite[Eqs.~(17), (19)]{gawlik2026einstein} and the Stokes cancellation below).

  Starting from~\cite[Proposition~3.3, Eq.~(19)]{gawlik2026einstein} for $\rho$ satisfying $\rho|_F = 0$ on $F \in \calF_h^{\partial}$ (hence $\rho|_S = 0$ on $S \subset \partial\Omega$), the raw face and hinge sums are strictly interior regardless of $\sigma|_{\partial\Omega}$:
  \begin{align*}
    2 B_h(g; \sigma, \rho)
    &= \sum_{T \in \calT_h^4} \int_T \langle 2\ein \sigma, \rho \rangle\,\omega_T \\
    &\quad + \mathring{\sum_F} \int_F \Bigl\langle \Bigl\llbracket \mathbb{S}_F\bigl(\sigma(n,n)\sff + \nabla_n \sigma - (\nabla_F \sigma)(n,\cdot) - \nabla_F(\sigma(n,\cdot))\bigr) \Bigr\rrbracket, \rho|_F \Bigr\rangle\,\omega_F \\
    &\quad - \mathring{\sum_S} \int_S \sum_{F \supset S} \jmp{\sigma(n, \nu_{\mathrm{out}})}_F \Tr(\rho|_S)\,\omega_S,
  \end{align*}
  where $\mathbb{S}_F \tau := \tau - (\Tr_F \tau) g|_F$ is the surface trace-reversal operator on $F$ and $\sff$ is the second fundamental form of $F$ with outward normal $n$ (positive on outward spheres, with mean curvature $H := \Tr_F \sff$).

  \textbf{Step 1 (One-step covariant bulk integration by parts).}
  On each 4-simplex $T$, $g|_T$ is smooth and $2\ein \sigma = 2 J\df\dv J\sigma - \Delta J\sigma$. The exact covariant divergence theorem on $(T, g|_T)$ (involving zero curvature commutators) yields
  \begin{align*}
    \int_T \langle 2\ein \sigma, \rho \rangle\,\omega_T
    &= \int_T \Bigl(\langle \nabla J\sigma, \nabla \rho \rangle - 2\langle \dv J\sigma, \dv J\rho \rangle\Bigr)\,\omega_T \\
    &\quad + \int_{\partial T} \Bigl(2\langle \dv J\sigma, (J\rho)(n, \cdot) \rangle - \langle \nabla_n J\sigma, \rho \rangle\Bigr)\,\omega_F.
  \end{align*}
  On exterior faces $F \in \calF_h^{\partial}$, this directly produces the final line of~\eqref{eq:curved_sipg}.

  \textbf{Step 2 (Exact pointwise cancellation of $\nabla_n \sigma$ and block decomposition on interior faces).}
  Fix an interior face $F = T^+ \cap T^-$ with unit normal $n := n^+ = -n^-$, intrinsic Levi-Civita connection $D$ and intrinsic divergence $\dv_D$ on $(F, g|_F)$, and second fundamental form $L := \sff^+$ with $H := \Tr_F L$ (since $g$ is smooth, $\sff^- = -L$ and $H^- = -H$). In a local $g$-orthonormal frame $\{t_1, t_2, t_3, n\}$ along $F$, decompose $\sigma$ on each side into its tangential block $a_{ij} := \sigma(t_i, t_j)$, mixed covector $b_i := \sigma(n, t_i)$, and normal scalar $c := \sigma(n, n)$, and similarly decompose $\rho$ into $(d, q, f)$ with $d_{ij} := \rho(t_i, t_j)$, $q_i := \rho(n, t_i)$, and $f := \rho(n, n)$. By TT-continuity, $a^+ = a^- =: a$ and $d^+ = d^- =: d$ are single-valued on $F$.

  By definition of the projected ambient divergence $\dv_F$ (immediately before~\cite[Eq.~(9)]{gawlik2026einstein}), $(\dv J\sigma)(v) = (\dv_F J\sigma)(v) + (\nabla_n J\sigma)(n, v)$ identically for every vector $v$. Using the pointwise identity
  \[
    \langle \mathbb{S}_F(\nabla_n \sigma), d \rangle
    = \langle \nabla_n J\sigma, \rho \rangle - 2\langle (\nabla_n J\sigma)(n, \cdot), \rho(n, \cdot) \rangle + (\nabla_n J\sigma)(n, n)\Tr\rho
  \]
  and $(J\rho)(n, \cdot) = \rho(n, \cdot) - \frac{1}{2}(\Tr\rho)\,n^\flat$, all $\nabla_n \sigma$ terms inside $2\langle \dv J\sigma, (J\rho)(n, \cdot) \rangle - \langle \nabla_n J\sigma, \rho \rangle + \langle \mathbb{S}_F(\nabla_n \sigma), d \rangle$ cancel identically on each side, leaving $2\langle \dv_F J\sigma, (J\rho)(n, \cdot) \rangle$ from the bulk boundary term.

  Let $X := (\dv_F J\sigma)|_F$ and $Y := (\dv_F J\sigma)(n)$ denote the tangential and normal components of $\dv_F J\sigma$, and let $(X_\rho, Y_\rho)$ be the corresponding components of $\dv_F J\rho$. Using $\nabla_{t_i} n = L_i^j t_j$ and $\nabla_{t_i} t_j = D_{t_i} t_j - L_{ij} n$, direct expansion in the frame $\{t_1, t_2, t_3, n\}$ gives
  \begin{equation}
    \label{eq:XY_blocks}
    X = \dv_D a - \frac{1}{2} D(\Tr a + c) + (H I + L) b,
    \qquad
    Y = \dv_D b - L : a + H c,
  \end{equation}
  and similarly for the Israel surface-derivative terms on side $T^+$ (cf.~\cite[Eq.~(14)]{gawlik2026einstein}):
  \[
    c L - (\nabla_F \sigma)(n, \cdot) - \nabla_F(\sigma(n, \cdot)) = L a - c L - 2 D b
  \]
  (projected onto symmetric tangential tensors). Since $(J\rho)(n, t_j) = q_j$ and $(J\rho)(n, n) = \frac{1}{2}(f - \Tr d)$, the complete one-sided face integrand of $2 B_h$ on side $T^+$ (and with the opposite sign on side $T^-$ for fixed $n, D, L, H$) is
  \begin{equation}
    \label{eq:onesided_face}
    2 X \cdot q + Y(f - \Tr d) + (L a - c L - 2 D b) : \bigl(d - (\Tr d) I\bigr).
  \end{equation}

  \textbf{Step 3 (Exact cancellation of curvature terms and intrinsic tangential integration by parts).}
  Separate the zero-order $(L, H)$ part of~\eqref{eq:onesided_face} from its intrinsic-derivative ($D$) part. In the zero-order part, the $\Tr d$ terms $-(-L:a + Hc)\Tr d - (L:a - Hc)\Tr d$ cancel identically, leaving
  \[
    2\bigl((H I + L) b\bigr) \cdot q + (-L : a + H c) f + (L a) : d - c\,(L : d).
  \]
  Subtracting side $T^-$ from side $T^+$ (using that $a, d$ and hence $(La):d$ are shared across $F$) yields
  \[
    2\bigl((H I + L)\avg{b}\bigr)\cdot\jmp{q} + 2\bigl((H I + L)\avg{q}\bigr)\cdot\jmp{b}
    + (-L:a + H\avg{c})\jmp{f} + (-L:d + H\avg{f})\jmp{c},
  \]
  which reproduces \emph{precisely} the zero-order $(L, H)$ part of
  \begin{equation}
    \label{eq:face_target}
    2\avg{X}\cdot\jmp{q} + \avg{Y}\jmp{f} + 2\avg{X_\rho}\cdot\jmp{b} + \avg{Y_\rho}\jmp{c}
    = 2\langle \avg{\dv_F J\sigma}, \jmp{J\rho(n,\cdot)} \rangle + 2\langle \avg{\dv_F J\rho}, \jmp{J\sigma(n,\cdot)} \rangle
  \end{equation}
  (since $\jmp{\Tr d} = 0$ gives $\jmp{J\rho(n,n)} = \frac{1}{2}\jmp{f}$ and $\jmp{J\sigma(n,n)} = \frac{1}{2}\jmp{c}$). In particular, no residual zero-order face term remains.

  For the intrinsic-derivative part of~\eqref{eq:onesided_face}, we have on each side
  \[
    2\Bigl(\dv_D a - \frac{1}{2}D(\Tr a + c)\Bigr)\cdot q + (\dv_D b)(f + \Tr d) - 2(D b) : d.
  \]
  Subtracting $T^-$ from $T^+$ (using $a^+ = a^-$, $d^+ = d^-$, and the algebraic identity $p^+ q^+ - p^- q^- = \avg{p}\jmp{q} + \jmp{p}\avg{q}$) and applying the \emph{intrinsic} divergence theorem on the Riemannian 3-manifold $(F, g|_F)$ (which introduces no mean-curvature term) to the terms $-D\jmp{c}\cdot\avg{q}$, $(\dv_D \jmp{b})\avg{f}$, $(\dv_D \jmp{b})\Tr d$, and $-2(D\jmp{b}) : d$:
  \begin{itemize}
    \item The interior integrals on $F$ combine into the exact derivative part of~\eqref{eq:face_target}, completing the second line of~\eqref{eq:curved_sipg}.
    \item The boundary integral over $\partial F = \bigcup_{S \subset \partial F} S$ (with outward unit conormal $\nu := \nu_{\mathrm{out}}$ of $F$ along $S$) is
    \begin{align*}
      \int_{\partial F} \Bigl(&-2\sum_{j=1}^3 \jmp{\sigma(n, t_j)}_F\,\rho(\nu, t_j) + \jmp{\sigma(n, \nu)}_F\Tr(\rho|_F) \\
      &\quad + \jmp{\sigma(n, \nu)}_F\,\avg{\rho(n, n)}_F - \jmp{\sigma(n, n)}_F\,\avg{\rho(n, \nu)}_F\Bigr)\,\omega_{\partial F}.
    \end{align*}
  \end{itemize}

  \textbf{Step 4 (Hinge terms on both interior and boundary triangles).}
  Sum the $\partial F$ rim integrals over all \emph{interior} facets $F \in \mathring{\calT}_h^3$ and group by triangle $S \in \calT_h^2$ (note that an interior facet $F \in \mathring{\calT}_h^3$ can contain boundary triangles $S \subset \partial\Omega$). Splitting $\Tr(\rho|_F) = \rho(\nu, \nu) + \Tr(\rho|_S)$ and choosing a $g$-orthonormal basis $\{\tau_1, \tau_2\}$ of $T_x S$, the term $+\jmp{\sigma(n, \nu)}_F \Tr(\rho|_S)$ cancels the original hinge term $-\jmp{\sigma(n, \nu)}_F \Tr(\rho|_S)$ on every interior triangle $S \in \mathring{\calT}_h^2$, and vanishes identically on every boundary triangle $S \subset \partial\Omega$ (where $\rho|_S = 0$ and no original hinge term is present). Thus the total hinge integrand on \emph{every} triangle $S \in \calT_h^2$ is
  \begin{align}
    \label{eq:HS_explicit}
    \calH_S(g; \sigma, \rho)
    &= \sum_{\substack{F \in \mathring{\calT}_h^3 \\ F \supset S}} \Bigl(-2\sum_{i=1}^2 \jmp{\sigma(n, \tau_i)}_F\,\rho(\nu, \tau_i) - \jmp{\sigma(n, \nu)}_F\,\rho(\nu, \nu) \nonumber \\
    &\qquad\qquad\quad + \jmp{\sigma(n, \nu)}_F\,\avg{\rho(n,n)}_F - \jmp{\sigma(n,n)}_F\,\avg{\rho(n,\nu)}_F\Bigr).
  \end{align}
  We establish~\eqref{eq:HS_bound} in both cases:
  \begin{itemize}
    \item \emph{Interior triangle $S \in \mathring{\calT}_h^2$.} Orient the normal 2-plane $N_x S$ and let $J_{90}$ be the fixed $90^\circ$ rotation on $N_x S$ such that for a cyclic ordering of facets $F \supset S$ and consistent orientations $n_F$, $J_{90} n_F = \nu_{\mathrm{out}, F}$ and $J_{90} \nu_{\mathrm{out}, F} = -n_F$, with the jumps $\jmp{\sigma}_F$ telescoping around the closed link of $S$ ($\sum_{F \supset S} \jmp{\sigma}_F = 0$). Fix any incident 4-simplex $T_0 \supset S$ and set $\rho_0 := \rho|_{T_0}(x)$. For each $\tau_i \in T_x S$, TT-continuity on $F$ gives $\jmp{\sigma(\cdot, \tau_i)}_F|_{N_x S} = \jmp{\sigma(n_F, \tau_i)}_F n_F$, so $\sum_{F \supset S} \jmp{\sigma(n_F, \tau_i)}_F \nu_{\mathrm{out}, F} = J_{90}\sum_{F \supset S} \jmp{\sigma(\cdot, \tau_i)}_F|_{N_x S} = 0$. On $N_x S$, setting $P_F := \jmp{\sigma}_F|_{N_x S}$ (which satisfies $P_F(\nu_{\mathrm{out}, F}, \nu_{\mathrm{out}, F}) = 0$ by TT-continuity on $F$), direct matrix multiplication shows that the last three terms of~\eqref{eq:HS_explicit} evaluated at $\rho_0$ equal $\langle \rho_0|_{N_x S}, \sym(P_F J_{90}) \rangle$, whose sum over $F \supset S$ is $\langle \rho_0|_{N_x S}, \sym((\sum_{F \supset S} P_F) J_{90}) \rangle = 0$. Hence $\calH_S(g; \sigma, \rho) = \calH_S(g; \sigma, \rho - \rho_0)$. Expressing $\rho|_T(x) - \rho_0$ as a sum of face jumps $\jmp{\rho}_{F'}$ along the closed link around $S$ (of length bounded by $C(C_0)$ by shape regularity) yields~\eqref{eq:HS_bound}.
    \item \emph{Boundary triangle $S \in \calT_h^2 \setminus \mathring{\calT}_h^2$.} Follow the finite open link of facets around $S$ from any incident simplex $T \supset S$ to an exterior facet $F_\partial \in \calF_h^{\partial}$ containing $S$; then $\rho|_T(x)$ equals the full exterior trace $\operatorname{tr}_{\mathrm{full}, F_\partial}\rho(x)$ plus a signed sum of intervening interior jumps $\jmp{\rho}_{F'}$ ($F' \in \mathring{\calT}_h^3$, $F' \supset S$). Bounding each factor of $\rho$ in~\eqref{eq:HS_explicit} this way immediately gives~\eqref{eq:HS_bound}.
  \end{itemize}
\end{proof}

\subsection{Linearized Regge--Einstein--DeTurck form and exact adjoint consistency}

Let $\calL_h := D\calF_h(\gstar) : \calR_{h,0}^r \to (\calR_{h,0}^r)^*$ denote the linearized discrete Regge--Einstein--DeTurck operator at the smooth vacuum metric $\gstar$, with bilinear form $a_h^*(v_h, \rho_h) := \llangle D\calF_h(\gstar)[v_h], \rho_h \rrangle$.

\begin{lemma}[Explicit form, boundedness, and exact adjoint consistency of $a_h^*$]
  \label{lem:ah_star}
  For all $v_h \in \calR_h^r + C^\infty(\overline{\Omega}; \Sym^2)$ and $\rho_h \in \calR_{h,0}^r + (H^2(\Omega; \Sym^2) \cap H^1_0(\Omega; \Sym^2))$,
  \begin{align}
    \label{eq:ah_star}
    a_h^*(v_h, \rho_h)
    &= \sum_{T \in \calT_h^4} \int_T \Bigl(\frac{1}{2}\langle \nabla_{\gstar} J_{\gstar} v_h, \nabla_{\gstar} \rho_h \rangle_{\gstar} + v_h : \Riem(\gstar) : \rho_h \nonumber \\
    &\qquad\qquad\quad + \langle E_{\gstar,\gbar}(v_h), \dv_{\gstar} J_{\gstar} \rho_h \rangle_{\gstar}\Bigr)\,\omega_T(\gstar) \nonumber \\
    &\quad + \mathring{\sum_F} \int_F \Bigl(\langle \avg{(\dv_{F,\gstar} - \dv_{\gstar}) J_{\gstar} v_h - E_{\gstar,\gbar}(v_h)}, \jmp{(J_{\gstar}\rho_h)(n_{\gstar}, \cdot)} \rangle_{\gstar} \nonumber \\
    &\qquad\qquad\quad + \langle \avg{(\dv_{F,\gstar} - \dv_{\gstar}) J_{\gstar} \rho_h}, \jmp{(J_{\gstar} v_h)(n_{\gstar}, \cdot)} \rangle_{\gstar}\Bigr)\,\omega_F(\gstar) \nonumber \\
    &\quad + \frac{1}{2}\sum_{S \in \calT_h^2} \int_S \calH_S(\gstar; v_h, \rho_h)\,\omega_S(\gstar) \nonumber \\
    &\quad - \frac{1}{2}\sum_{F \in \calF_h^{\partial}} \int_F \Bigl(\langle \nabla_{\gstar, n_{\gstar}} J_{\gstar} v_h, \rho_h \rangle_{\gstar} + \langle \nabla_{\gstar, n_{\gstar}} J_{\gstar} \rho_h, v_h \rangle_{\gstar} \nonumber \\
    &\qquad\qquad\qquad\quad + 2\langle E_{\gstar,\gbar}(v_h), (J_{\gstar}\rho_h)(n_{\gstar}, \cdot) \rangle_{\gstar}\Bigr)\,\omega_F(\gstar) \nonumber \\
    &\quad + \gamma \mathring{\sum_F} h_F^{-1} \int_F \langle \jmp{(J_{\gstar} v_h)(n_{\gstar}, \cdot)}_F, \jmp{(J_{\gstar} \rho_h)(n_{\gstar}, \cdot)}_F \rangle_{\gstar}\,\omega_F(\gstar) \nonumber \\
    &\quad + \gamma \sum_{F \in \calF_h^{\partial}} h_F^{-1} \int_F \langle (J_{\gstar} v_h)(n_{\gstar}, \cdot), (J_{\gstar} \rho_h)(n_{\gstar}, \cdot) \rangle_{\gstar}\,\omega_F(\gstar).
  \end{align}
  In particular:
  \begin{enumerate}[label=\textup{(\arabic*)}]
    \item \emph{(Boundedness.)} $|a_h^*(v_h, \rho_h)| \le C(1 + \gamma)\|v_h\|_{1,h}\|\rho_h\|_{1,h}$ for all $v_h, \rho_h \in \calR_{h,0}^r$.
    \item \emph{(Exact adjoint consistency.)} For every $e_h \in \calR_h^r + C^\infty(\overline{\Omega}; \Sym^2)$ and every $z \in H^2(\Omega; \Sym^2) \cap H^1_0(\Omega; \Sym^2)$,
    \begin{equation}
      \label{eq:adjoint_consistency}
      a_h^*(e_h, z) = \int_\Omega \langle L_{\gstar,\gbar}^* z,\, e_h \rangle_{\gstar}\,\omega(\gstar),
    \end{equation}
    where $L_{\gstar,\gbar}^* z = -\frac{1}{2}\Delta_{\gstar} J_{\gstar} z + \Riem(\gstar) : z + E_{\gstar,\gbar}^*(\dv_{\gstar} J_{\gstar} z)$, with zero interior-face, hinge, or boundary residual.
  \end{enumerate}
\end{lemma}

\begin{proof}
  At $g = \gstar$, we have $G(\gstar) = 0$, $\Ric(\gstar) = 0$, $\Sc(\gstar) = 0$, $\jmp{\overline{\sff}(\gstar)}_F = 0$, $\Theta_S(\gstar) = 0$, $W(\gstar, \gbar) = 0$, and $\bj_F(\gstar) = 0$, so $A_h(\gstar; v_h, \rho_h) = \sum_T \int_T (v_h : \Riem(\gstar) : \rho_h)\,\omega_T(\gstar)$ and $D W_T(\gstar)[v_h] = \dv_{\gstar} J_{\gstar} v_h + E_{\gstar,\gbar}(v_h)$ by~\eqref{eq:DW_exact}. Differentiating~\eqref{eq:Fh_def} at $\gstar$ via~\cite[Proposition~3.3]{gawlik2026einstein}, Lemma~\ref{lem:normal_jump_lin}, and Lemma~\ref{lem:curved_sipg}:
  \begin{itemize}
    \item The $\dv_{\gstar} J_{\gstar} v_h$ part of the bulk DeTurck derivative
    \[
      +\sum_{T \in \calT_h^4} \int_T \langle \dv_{\gstar} J_{\gstar} v_h, \dv_{\gstar} J_{\gstar} \rho_h \rangle_{\gstar}\,\omega_T
    \]
    cancels the corresponding negative term of $B_h(\gstar; v_h, \rho_h)$ identically, leaving the zero-order term
    \[
      +\sum_{T \in \calT_h^4} \int_T \langle E_{\gstar,\gbar}(v_h), \dv_{\gstar} J_{\gstar} \rho_h \rangle_{\gstar}\,\omega_T.
    \]
    \item By~\eqref{eq:normal_jump_lin}, the interior-face DeTurck flux contributes
    \begin{align*}
      &-\mathring{\sum_F} \int_F \Bigl(\langle \avg{\dv_{\gstar} J_{\gstar} v_h + E_{\gstar,\gbar}(v_h)}, \jmp{(J_{\gstar}\rho_h)(n_{\gstar},\cdot)} \rangle \\
      &\qquad\qquad + \langle \avg{\dv_{\gstar} J_{\gstar} \rho_h}, \jmp{(J_{\gstar} v_h)(n_{\gstar},\cdot)} \rangle\Bigr)\,\omega_F,
    \end{align*}
    combining with the interior face flux of~\eqref{eq:curved_sipg} into lines~2--3 of~\eqref{eq:ah_star}.
    \item On $\partial\Omega$, the $-\langle \dv_{\gstar} J_{\gstar} v_h, (J_{\gstar}\rho_h)(n_{\gstar}, \cdot) \rangle$ part of $D\calN_{\partial\Omega}(\gstar)$ cancels the corresponding $+\langle \dv_{\gstar} J_{\gstar} v_h, (J_{\gstar}\rho_h)(n_{\gstar}, \cdot) \rangle$ term of~\eqref{eq:curved_sipg} identically, leaving the Nitsche boundary flux plus $-\langle E_{\gstar,\gbar}(v_h), (J_{\gstar}\rho_h)(n_{\gstar},\cdot) \rangle$ in lines~5--6 of~\eqref{eq:ah_star}.
  \end{itemize}
  (Note that $a_h^*$ need not be symmetric on $\calR_{h,0}^r$ even when $E_{\gstar,\gbar} \equiv 0$, because the boundary-triangle rim contribution $\calH_S$---equivalently the Nitsche boundary operator---is non-symmetric under tangential--tangential boundary homogeneity alone; neither the G\aa rding/inf-sup estimates nor exact adjoint consistency requires symmetry of $a_h^*$.)

  For boundedness on $\calR_{h,0}^r$, observe that by definition of the projected ambient divergence $\dv_{F,\gstar}$,
  \begin{equation}
    \label{eq:divF_minus_div}
    (\dv_{F,\gstar} - \dv_{\gstar}) J_{\gstar} w = -(\nabla_{\gstar, n_{\gstar}} J_{\gstar} w)(n_{\gstar}, \cdot)
  \end{equation}
  holds \emph{identically} pointwise on every interior face $F$. Hence every face derivative-times-jump term and boundary Nitsche flux is bounded via the discrete trace inequality $h_F^{1/2}\|\nabla v_h\|_{L^2(F)} \le C \|\nabla v_h\|_{L^2(T)}$ on $\mathbb{P}_r(T)$; the three zero-order $E_{\gstar,\gbar}(v_h)$ terms are bounded via $|E_{\gstar,\gbar}(v_h)| \le C|v_h|$ and $h_F^{1/2}\|v_h\|_{L^2(F)} \le C\|v_h\|_{L^2(T)}$; and the full hinge sum (over both interior and boundary triangles $S \in \calT_h^2$) is bounded via~\eqref{eq:HS_bound}, the polynomial face-to-triangle trace inequality $\|w\|_{L^2(S)} \le C h_F^{-1/2}\|w\|_{L^2(F)}$ on $F \supset S$, and finite overlap:
  \begin{align}
    \label{eq:hinge_trace_bound}
    &\left|\sum_{S \in \calT_h^2} \int_S \calH_S(\gstar; v_h, \rho_h)\,\omega_S\right| \nonumber \\
    &\quad \le C \left(\mathring{\sum_F} h_F^{-1}\|\jmp{v_h}_F\|_{L^2(F)}^2\right)^{1/2}
    \left(\mathring{\sum_F} h_F^{-1}\|\jmp{\rho_h}_F\|_{L^2(F)}^2 + \sum_{F \in \calF_h^{\partial}} h_F^{-1}\|\rho_h\|_{L^2(F)}^2\right)^{1/2}.
  \end{align}

  For exact adjoint consistency~\eqref{eq:adjoint_consistency}, let $e_h \in \calR_h^r + C^\infty(\overline{\Omega}; \Sym^2)$ and $z \in H^2(\Omega; \Sym^2) \cap H^1_0(\Omega; \Sym^2)$, so $\jmp{z}_F = 0$ and $\jmp{\nabla z}_F = 0$ a.e. on interior faces and $z|_{\partial\Omega} = 0$ a.e. on $\partial\Omega$. Every penalty term, every hinge term $\calH_S(\gstar; e_h, z)$ (on both interior and boundary triangles, by~\eqref{eq:HS_bound}), the $-\frac{1}{2}\langle \nabla_{\gstar, n_{\gstar}} J_{\gstar} e_h, z \rangle$ boundary term, and both face $E_{\gstar,\gbar}(e_h)$ terms vanish identically. Moreover, the bulk $E_{\gstar,\gbar}$ term equals $\int_\Omega \langle E_{\gstar,\gbar}^*(\dv_{\gstar} J_{\gstar} z), e_h \rangle_{\gstar}\,\omega(\gstar)$ pointwise. Integrating the remaining bulk principal term by parts on each $T$ (using $\nabla_{\gstar} J_{\gstar} = J_{\gstar} \nabla_{\gstar}$ and self-adjointness of $J_{\gstar}$) gives
  \begin{align*}
    \frac{1}{2}\sum_{T \in \calT_h^4} \int_T \langle \nabla_{\gstar} J_{\gstar} e_h, \nabla_{\gstar} z \rangle_{\gstar}\,\omega_T
    &= \int_\Omega \Bigl\langle -\frac{1}{2}\Delta_{\gstar} J_{\gstar} z,\, e_h \Bigr\rangle_{\gstar}\,\omega
    + \frac{1}{2}\mathring{\sum_F} \int_F \langle \nabla_{\gstar, n_{\gstar}} J_{\gstar} z, \jmp{e_h}_F \rangle_{\gstar}\,\omega_F \\
    &\quad + \frac{1}{2}\sum_{F \in \calF_h^{\partial}} \int_F \langle \nabla_{\gstar, n_{\gstar}} J_{\gstar} z, e_h \rangle_{\gstar}\,\omega_F.
  \end{align*}
  On every exterior face $F \in \calF_h^{\partial}$, $+\frac{1}{2}\langle \nabla_{\gstar, n_{\gstar}} J_{\gstar} z, e_h \rangle_{\gstar}$ cancels $-\frac{1}{2}\langle \nabla_{\gstar, n_{\gstar}} J_{\gstar} z, e_h \rangle_{\gstar}$ from~\eqref{eq:ah_star} identically (for arbitrary trace of $e_h$). On every interior face $F \in \mathring{\calT}_h^3$, observe that for any symmetric tensor $U$ and any symmetric tensor $P$ whose tangential--tangential pullback on $F$ vanishes ($P|_F = 0$), expanding in a $\gstar$-orthonormal frame $\{e_1, e_2, e_3, n_{\gstar}\}$ gives
  \[
    \frac{1}{2}\langle U, P \rangle_{\gstar}
    = \sum_{a=1}^3 U(n_{\gstar}, e_a) P(n_{\gstar}, e_a) + \frac{1}{2} U(n_{\gstar}, n_{\gstar}) P(n_{\gstar}, n_{\gstar})
    = \langle U(n_{\gstar}, \cdot), (J_{\gstar} P)(n_{\gstar}, \cdot) \rangle_{\gstar},
  \]
  by Lemma~\ref{lem:jump_equiv}. Applying this pointwise a.e. to $U = \nabla_{\gstar, n_{\gstar}} J_{\gstar} z$ and $P = \jmp{e_h}_F$ and invoking~\eqref{eq:divF_minus_div}, the sole surviving interior-face integrand of~\eqref{eq:ah_star} equals
  \begin{align*}
    \langle (\dv_{F,\gstar} - \dv_{\gstar}) J_{\gstar} z,\, \jmp{(J_{\gstar} e_h)(n_{\gstar}, \cdot)}_F \rangle_{\gstar}
    &= -\langle (\nabla_{\gstar, n_{\gstar}} J_{\gstar} z)(n_{\gstar}, \cdot),\, \jmp{(J_{\gstar} e_h)(n_{\gstar}, \cdot)}_F \rangle_{\gstar} \\
    &= -\frac{1}{2}\langle \nabla_{\gstar, n_{\gstar}} J_{\gstar} z,\, \jmp{e_h}_F \rangle_{\gstar},
  \end{align*}
  cancelling the bulk integration-by-parts jump term pointwise a.e. on every $F \in \mathring{\calT}_h^3$. Adding $\int_\Omega (e_h : \Riem(\gstar) : z + \langle E_{\gstar,\gbar}^*(\dv_{\gstar} J_{\gstar} z), e_h \rangle_{\gstar})\,\omega$ yields~\eqref{eq:adjoint_consistency}.
\end{proof}

\subsection{Oswald trace-reversal and uniform discrete inf-sup stability}

Because the principal bilinear form $\frac{1}{2}\langle \nabla_{\gstar} J_{\gstar} v_h, \nabla_{\gstar} \rho_h \rangle_{\gstar}$ is indefinite (the trace component carries the opposite sign), coercivity requires testing with a discrete approximation to $J_{\gstar} v_h = v_h - \frac{1}{2}(\Tr_{\gstar} v_h)\,\gstar$. On a curved metric $\gstar$, $(\Tr_{\gstar} v_h)\,\gstar$ need not lie in $\calR_{h,0}^r$; we construct an exact jump-preserving discrete surrogate using Oswald averaging~\cite{ern2017finite,karakashian2003posteriori} and continuous Lagrange interpolation.

\begin{lemma}[Curved-background superapproximation and jump-preserving Oswald trace-reversal]
  \label{lem:oswald}
  For $r \ge 2$, let $S_h^r := \{\phi_h \in H^1(\Omega) : \phi_h|_T \in \mathbb{P}_r(T)\ \forall T \in \calT_h^4\}$ and $S_{h,0}^r := S_h^r \cap H^1_0(\Omega)$ be the continuous degree-$r$ Lagrange spaces, let $\Pi_h^r : L^2(\Omega) \to \mathbb{P}_r(\calT_h)$ be the elementwise $L^2$-orthogonal projection, let $\calI_{\mathrm{Osw}} : \mathbb{P}_r(\calT_h) \to S_{h,0}^r$ be the Oswald nodal averaging operator (setting boundary nodal values on $\partial\Omega$ to $0$), and let $\calI_h^{\mathrm{conf}} : C^0(\overline{\Omega}; \Sym^2) \to [S_h^r]^{4\times 4}_{\sym}$ be the element-local degree-$r$ continuous Lagrange nodal interpolant (which maps $C^0_0(\overline{\Omega}; \Sym^2)$ into $[S_{h,0}^r]^{4\times 4}_{\sym} \subset \calR_{h,0}^r$).

  For each $v_h \in \calR_{h,0}^r$, set $\theta_h := \Pi_h^r(\Tr_{\gstar} v_h)$, $\phi_h := \calI_{\mathrm{Osw}}(\theta_h) \in S_{h,0}^r$, and define the \emph{Oswald trace-reversal operator} $T_h : \calR_{h,0}^r \to \calR_{h,0}^r$ by
  \begin{equation}
    \label{eq:Th_def}
    T_h v_h := v_h - \frac{1}{2}\calI_h^{\mathrm{conf}}(\phi_h \gstar).
  \end{equation}
  Then $\phi_h \gstar \in C^0_0(\overline{\Omega}; \Sym^2)$, $T_h v_h \in \calR_{h,0}^r$, and there exist constants $C_{\mathrm{sup}}, C_{\mathrm{Osw}}, C_T > 0$ independent of $h$ such that for all $v_h \in \calR_{h,0}^r$:
  \begin{enumerate}[label=\textup{(\arabic*)}]
    \item \emph{(Element-local superapproximation.)}
    \begin{equation}
      \label{eq:superapprox}
      \|\phi_h \gstar - \calI_h^{\mathrm{conf}}(\phi_h \gstar)\|_{H^1(\Omega)} \le C_{\mathrm{sup}} h \|\phi_h\|_{H^1(\Omega)},
      \qquad
      \|\Tr_{\gstar} v_h - \theta_h\|_{1,h} \le C_{\mathrm{sup}} h \|v_h\|_{1,h}.
    \end{equation}
    \item \emph{(Oswald approximation of the trace.)}
    \begin{align}
      \label{eq:oswald_bound}
      &h^{-2}\|\theta_h - \phi_h\|_{L^2(\Omega)}^2 + \|\theta_h - \phi_h\|_{1,h}^2 \nonumber \\
      &\quad \le C_{\mathrm{Osw}} \left(\mathring{\sum_F} h_F^{-1} \|\jmp{\Tr_{\gstar} v_h}_F\|_{L^2(F)}^2 + \sum_{F \in \calF_h^{\partial}} h_F^{-1} \|\Tr_{\gstar} v_h\|_{L^2(F)}^2 + h^2 \|v_h\|_{1,h}^2\right).
    \end{align}
    \item \emph{(Exact jump preservation and uniform boundedness.)}
    \begin{equation}
      \label{eq:exact_jump_pres}
      \jmp{T_h v_h}_F \equiv \jmp{v_h}_F \quad (\forall F \in \mathring{\calT}_h^3),
      \qquad
      \operatorname{tr}_{\mathrm{full}, F}(T_h v_h) \equiv \operatorname{tr}_{\mathrm{full}, F} v_h \quad (\forall F \in \calF_h^{\partial}),
    \end{equation}
    \begin{align}
      \label{eq:Th_diff}
      \|T_h v_h\|_{1,h} &\le C_T \|v_h\|_{1,h}, \qquad \|T_h v_h - J_{\gstar} v_h\|_{L^2(\Omega)} \le C h \|v_h\|_{1,h}, \nonumber \\
      \|T_h v_h - J_{\gstar} v_h\|_{1,h} &\le C \left(\mathring{\sum_F} h_F^{-1}\|\jmp{v_h}_F\|_{L^2(F)}^2 + \sum_{F \in \calF_h^{\partial}} h_F^{-1}\|v_h\|_{L^2(F)}^2\right)^{1/2} + C h \|v_h\|_{1,h}.
    \end{align}
  \end{enumerate}
\end{lemma}

\begin{proof}
  (1) On each 4-simplex $T \in \calT_h^4$ with centroid $x_T$, decompose $\gstar(x) = \gstar(x_T) + \tilde{g}(x)$, where $\|\tilde{g}\|_{L^\infty(T)} \le C h_T$ and $\|\nabla^j \tilde{g}\|_{L^\infty(T)} \le C \|\gstar\|_{W^{j,\infty}(T)}$ for $j \ge 1$. Since $\phi_h|_T \in \mathbb{P}_r(T)$ and $\gstar|_T \in C^\infty(T)$, $\calI_h^{\mathrm{conf}}$ reproduces $\phi_h \gstar(x_T) \in \mathbb{P}_r(T; \Sym^2)$ identically on $T$. Because $r \ge 2$ gives $r + 1 \ge 3 > 4/2$, $H^{r+1}(T) \hookrightarrow C^0(T)$ continuously, so element-local Lagrange interpolation on $T$ (with $\nabla^{r+1} \phi_h \equiv 0$ on $T$) and inverse inequalities on $\mathbb{P}_r(T)$ give, for $t \in \{0, 1\}$,
  \begin{align*}
    |\phi_h \gstar - \calI_h^{\mathrm{conf}}(\phi_h \gstar)|_{H^t(T)}
    &\le C h_T^{r+1-t} \sum_{j=1}^{r+1} |\tilde{g}|_{W^{j,\infty}(T)} |\phi_h|_{H^{r+1-j}(T)} \\
    &\le C h_T^{2-t} \|\nabla \phi_h\|_{L^2(T)} + C h_T^{r+1-t} \|\phi_h\|_{L^2(T)}.
  \end{align*}
  Since both $\phi_h \gstar$ and $\calI_h^{\mathrm{conf}}(\phi_h \gstar)$ lie in $H^1_0(\Omega; \Sym^2)$, squaring and summing over $T$ gives the first estimate of~\eqref{eq:superapprox} without any global-regularity assumption on $\phi_h$. The identical element-local estimate for $(\gstar)^{-1} : v_h - \Pi_h^r((\gstar)^{-1} : v_h)$ (using reference-element $H^1$ stability of $\Pi_h^r$ and $\nabla^{r+1} v_h \equiv 0$ on $T$), combined with the trace inequality $h_F^{-1/2}\|e\|_{L^2(F)} \lesssim h_T^{-1}\|e\|_{L^2(T)} + \|\nabla e\|_{L^2(T)}$, yields the second estimate of~\eqref{eq:superapprox} as well as $\|\Tr_{\gstar} v_h - \theta_h\|_{L^2(\Omega)} \le C h^2 \|v_h\|_{1,h}$.

  (2) By a direct 4D nodal estimate (cf.~\cite[Lemma~6.2, Eq.~(6.9)]{ern2017finite}), at any Lagrange node $x_\nu$ belonging to a simplex $T \in \calT_h^4$, the nodal discrepancy $|\theta_h|_T(x_\nu) - \phi_h(x_\nu)|$ is bounded by an average of differences $|\theta_h|_T(x_\nu) - \theta_h|_{T'}(x_\nu)|$ over simplices $T' \ni x_\nu$ (or $|\theta_h|_T(x_\nu)|$ when $x_\nu \in \partial\Omega$). Connecting $T$ to each $T'$ (or to a boundary face $F_\partial \ni x_\nu$) along a bounded chain of 3-faces passing through $x_\nu$ (of length bounded by shape regularity) and applying the 4D face polynomial inverse inequality $|p(x_\nu)|^2 \le C h_F^{-3} \|p\|_{L^2(F)}^2$ yields
  \[
    |\theta_h|_T(x_\nu) - \phi_h(x_\nu)|^2 \le C \left(\sum_{\substack{F \in \mathring{\calT}_h^3 \\ x_\nu \in F}} h_F^{-3} \|\jmp{\theta_h}_F\|_{L^2(F)}^2 + \sum_{\substack{F \in \calF_h^{\partial} \\ x_\nu \in F}} h_F^{-3} \|\theta_h\|_{L^2(F)}^2\right).
  \]
  Since the Lagrange basis functions on $T$ satisfy $\|\psi_\nu\|_{L^2(T)}^2 \le C h_T^4$ and $\|\nabla \psi_\nu\|_{L^2(T)}^2 \le C h_T^2$, summing over all nodes and simplices with finite overlap yields
  \[
    h^{-2}\|\theta_h - \phi_h\|_{L^2(\Omega)}^2 + \sum_{T \in \calT_h^4} \|\nabla(\theta_h - \phi_h)\|_{L^2(T)}^2
    \le C \left(\mathring{\sum_F} h_F^{-1} \|\jmp{\theta_h}_F\|_{L^2(F)}^2 + \sum_{F \in \calF_h^{\partial}} h_F^{-1} \|\theta_h\|_{L^2(F)}^2\right),
  \]
  and since $\jmp{\theta_h - \phi_h}_F = \jmp{\theta_h}_F$ on $\mathring{\calT}_h^3$ and $(\theta_h - \phi_h)|_F = \theta_h|_F$ on $\calF_h^\partial$, the same right-hand side bounds $\|\theta_h - \phi_h\|_{1,h}^2$. Replacing $\theta_h$ by $\Tr_{\gstar} v_h$ via the second inequality of~\eqref{eq:superapprox} proves~\eqref{eq:oswald_bound}.

  (3) Because $\calI_h^{\mathrm{conf}}(\phi_h \gstar) \in [S_{h,0}^r]^{4\times 4}_{\sym}$ is globally continuous across every interior face $F \in \mathring{\calT}_h^3$ and vanishes identically on every boundary face $F \in \calF_h^{\partial}$, identity~\eqref{eq:exact_jump_pres} holds identically. Writing
  \[
    T_h v_h - J_{\gstar} v_h = \frac{1}{2}(\Tr_{\gstar} v_h - \theta_h)\,\gstar + \frac{1}{2}(\theta_h - \phi_h)\,\gstar + \frac{1}{2}\bigl(\phi_h \gstar - \calI_h^{\mathrm{conf}}(\phi_h \gstar)\bigr)
  \]
  and combining~\eqref{eq:superapprox}--\eqref{eq:oswald_bound} with $\|\phi_h\|_{H^1(\Omega)} \le C\|v_h\|_{1,h}$ yields~\eqref{eq:Th_diff}.
\end{proof}

\begin{proposition}[Discrete G\aa rding inequality and uniform discrete inf-sup stability]
  \label{prop:infsup}
  Let the polynomial degree satisfy $r \ge 2$, and assume that the continuum linearized Einstein--DeTurck operator $L_{\gstar,\gbar}$ in~\eqref{eq:acont_prelim} is an isomorphism on $H^1_0(\Omega; \Sym^2)$. Then there exist constants $\gamma_0 > 0$, $h_1 > 0$, $c_0 > 0$, $C_0 > 0$, and $\beta > 0$ (all independent of $h$ and of $\gamma \ge \gamma_0$) such that for every $\gamma \ge \gamma_0$ and every $h \in (0, h_1]$:
  \begin{enumerate}[label=\textup{(\arabic*)}]
    \item \emph{(Discrete G\aa rding inequality.)}
    \begin{equation}
      \label{eq:garding}
      a_h^*(v_h, T_h v_h) \ge c_0 \|v_h\|_{1,h}^2 - C_0 \|v_h\|_{L^2(\Omega)}^2 \qquad \forall v_h \in \calR_{h,0}^r.
    \end{equation}
    \item \emph{(Uniform discrete inf-sup stability.)}
    \begin{equation}
      \label{eq:infsup}
      \inf_{v_h \in \calR_{h,0}^r \setminus \{0\}} \sup_{\rho_h \in \calR_{h,0}^r \setminus \{0\}} \frac{a_h^*(v_h, \rho_h)}{\|v_h\|_{1,h}\|\rho_h\|_{1,h}} \ge \beta > 0.
    \end{equation}
  \end{enumerate}
\end{proposition}

\begin{proof}
  \textbf{Part 1 (Discrete G\aa rding inequality).}
  Substitute $\rho_h = T_h v_h$ into~\eqref{eq:ah_star}, and abbreviate
  \[
    J_{\mathrm{jmp}}(v_h)^2 := \mathring{\sum_F} h_F^{-1} \|\jmp{v_h}_F\|_{L^2(F)}^2 + \sum_{F \in \calF_h^{\partial}} h_F^{-1} \|v_h\|_{L^2(F)}^2.
  \]
  \begin{itemize}
    \item \emph{Bulk principal term:} Because $\nabla_{\gstar} \gstar = 0$ and $|\gstar|_{\gstar}^2 = 4$ in dimension $N = 4$, we have the exact pointwise identity
    \[
      \langle \nabla_{\gstar} J_{\gstar} v_h, \nabla_{\gstar} J_{\gstar} v_h \rangle_{\gstar}
      = |\nabla_{\gstar} v_h|_{\gstar}^2 - |\nabla_{\gstar} \Tr_{\gstar} v_h|_{\gstar}^2 + \frac{1}{4}|\gstar|_{\gstar}^2\, |\nabla_{\gstar} \Tr_{\gstar} v_h|_{\gstar}^2
      = |\nabla_{\gstar} v_h|_{\gstar}^2.
    \]
    Writing $T_h v_h = J_{\gstar} v_h + e_h$ with $\|e_h\|_{1,h} \le C_1 J_{\mathrm{jmp}}(v_h) + C_2 h \|v_h\|_{1,h}$ by~\eqref{eq:Th_diff}, and absorbing Christoffel differences $|\nabla_{\gstar} v_h - \nabla v_h| \le C |v_h|$ into $-C_5 \|v_h\|_{L^2(\Omega)}^2$ via Young's inequality, we obtain
    \begin{align*}
      &\frac{1}{2}\sum_{T \in \calT_h^4} \int_T \langle \nabla_{\gstar} J_{\gstar} v_h, \nabla_{\gstar} T_h v_h \rangle_{\gstar}\,\omega_T \\
      &\quad \ge \frac{3c_1}{4}\sum_{T \in \calT_h^4} \|\nabla v_h\|_{L^2(T)}^2 - C_3 J_{\mathrm{jmp}}(v_h)^2 - C_4 h \|v_h\|_{1,h}^2 - C_5 \|v_h\|_{L^2(\Omega)}^2.
    \end{align*}
    \item \emph{Penalty terms (exact positivity with zero $O(\gamma h)$ loss):} By exact jump preservation~\eqref{eq:exact_jump_pres} and Lemma~\ref{lem:jump_equiv} (Eq.~\eqref{eq:jump_equiv_3}),
    \begin{align*}
      &\gamma \mathring{\sum_F} h_F^{-1} \int_F \langle \jmp{(J_{\gstar} v_h)(n_{\gstar},\cdot)}_F, \jmp{(J_{\gstar} T_h v_h)(n_{\gstar},\cdot)}_F \rangle_{\gstar}\,\omega_F \\
      &\qquad + \gamma \sum_{F \in \calF_h^{\partial}} h_F^{-1} \int_F \langle (J_{\gstar} v_h)(n_{\gstar},\cdot), (J_{\gstar} T_h v_h)(n_{\gstar},\cdot) \rangle_{\gstar}\,\omega_F \\
      &= \gamma \mathring{\sum_F} h_F^{-1} \int_F \bigl|\jmp{(J_{\gstar} v_h)(n_{\gstar},\cdot)}_F\bigr|_{\gstar}^2\,\omega_F
      + \gamma \sum_{F \in \calF_h^{\partial}} h_F^{-1} \int_F \bigl|(J_{\gstar} v_h)(n_{\gstar},\cdot)\bigr|_{\gstar}^2\,\omega_F
      \ge c_{\mathrm{pen}} \gamma\, J_{\mathrm{jmp}}(v_h)^2.
    \end{align*}
    \item \emph{Face consistency, Nitsche boundary flux, hinge $\calH_S$, curvature, and $E_{\gstar,\gbar}$ terms:}
    By~\eqref{eq:divF_minus_div}, the discrete trace inequality, and Young's inequality (using~\eqref{eq:exact_jump_pres} and $\|T_h v_h\|_{1,h} \le C_T \|v_h\|_{1,h}$), all interior-face consistency terms and boundary Nitsche fluxes are bounded in magnitude by $\frac{c_1}{4}\sum_T \|\nabla v_h\|_{L^2(T)}^2 + C_6 J_{\mathrm{jmp}}(v_h)^2 + C_7 \|v_h\|_{L^2(\Omega)}^2$; the full hinge sum over interior and boundary triangles $S \in \calT_h^2$ is bounded via~\eqref{eq:hinge_trace_bound} and~\eqref{eq:exact_jump_pres} by $C_9 J_{\mathrm{jmp}}(v_h)^2$ with zero $O(h)$ loss; the bulk curvature term is bounded by $\frac{c_1}{16}\|v_h\|_{1,h}^2 + C_{10}\|v_h\|_{L^2(\Omega)}^2$ since $\|T_h v_h\|_{L^2} \le C\|v_h\|_{L^2} + C h \|v_h\|_{1,h}$ by~\eqref{eq:Th_diff}; and the three zero-order $E_{\gstar,\gbar}(v_h)$ terms are bounded (via $|E_{\gstar,\gbar}(v_h)| \le C|v_h|$, discrete trace $h_F^{1/2}\|v_h\|_{L^2(F)} \le C\|v_h\|_{L^2(T)}$, and~\eqref{eq:exact_jump_pres}) by $\frac{c_1}{8}\|v_h\|_{1,h}^2 + C_{11} J_{\mathrm{jmp}}(v_h)^2 + C_{12}\|v_h\|_{L^2(\Omega)}^2$.
  \end{itemize}
  Choosing $\gamma_0 := c_{\mathrm{pen}}^{-1}(c_1/2 + C_3 + C_6 + C_9 + C_{11} + 1)$ and $h_1 > 0$ small enough that $C_4 h_1 \le c_1 / 8$, we obtain~\eqref{eq:garding} with $c_0 := c_1 / 8 > 0$ (uniformly for all $\gamma \ge \gamma_0$).

  \textbf{Part 2 (Uniform discrete inf-sup stability via Rellich compactness and exact adjoint consistency).}
  Suppose for contradiction that~\eqref{eq:infsup} fails: there exist $h_k \to 0$, $\gamma_k \ge \gamma_0$, and $v_k \in \calR_{h_k, 0}^r$ with $\|v_k\|_{1,h_k} = 1$ such that
  \begin{equation}
    \label{eq:infsup_contra}
    \sup_{\rho_k \in \calR_{h_k, 0}^r \setminus \{0\}} \frac{|a_{h_k}^*(v_k, \rho_k)|}{\|\rho_k\|_{1,h_k}} \xrightarrow{k \to \infty} 0
  \end{equation}
  (where $a_{h_k}^*$ uses penalty parameter $\gamma_k$). Applying componentwise Oswald averaging $\tilde{v}_k := \calI_{\mathrm{Osw}}(v_k) \in [S_{h_k,0}^r]^{4\times 4}_{\sym} \subset H^1_0(\Omega; \Sym^2)$, the nodal estimate in the proof of Lemma~\ref{lem:oswald}(2) gives $\|\tilde{v}_k\|_{H^1(\Omega)} \le C \|v_k\|_{1,h_k} = C$ and $\|v_k - \tilde{v}_k\|_{L^2(\Omega)} \le C h_k \|v_k\|_{1,h_k} \to 0$; hence by ordinary Rellich--Kondrachov compactness on $H^1_0(\Omega)$ (equivalently, broken-$H^1$ compactness~\cite[Theorem~5.2, Lemma~8]{buffa2009compact}, \cite[Theorem~2.2, Section~6]{dipietro2010discrete}), passing to a subsequence yields $v \in H^1_0(\Omega; \Sym^2)$ such that $v_k \to v$ \emph{strongly in $L^2(\Omega)$}. (No weak convergence of the broken gradients $\nabla_{h_k} v_k$ is needed.)

  Let $\varphi \in C_c^\infty(\Omega; \Sym^2)$ be arbitrary and choose the \emph{continuous} Lagrange interpolant $\rho_k := \calI_{h_k}^{\mathrm{conf}} \varphi \in [S_{h_k,0}^r]^{4\times 4}_{\sym} \subset \calR_{h_k, 0}^r$. Then $\|\rho_k - \varphi\|_{H^1(\Omega)} + h_k (\sum_T |\rho_k - \varphi|_{H^2(T)}^2)^{1/2} \le C h_k^r \|\varphi\|_{H^{r+1}(\Omega)}$ and $\|\rho_k\|_{1,h_k} \le C\|\varphi\|_{H^{r+1}(\Omega)}$. Writing
  \[
    a_{h_k}^*(v_k, \varphi) = a_{h_k}^*(v_k, \rho_k) + a_{h_k}^*(v_k, \varphi - \rho_k),
  \]
  the first term vanishes by~\eqref{eq:infsup_contra}. For the second term, because both $\varphi$ and $\rho_k$ are globally continuous and vanish identically on $\partial\Omega$, we have $\jmp{\varphi - \rho_k}_F \equiv 0$ on every $F \in \mathring{\calT}_{h_k}^3$ and $\operatorname{tr}_{\mathrm{full}, F}(\varphi - \rho_k) \equiv 0$ on every $F \in \calF_{h_k}^\partial$; consequently, every $\gamma_k$-dependent penalty term and every hinge term $\calH_S$ in $a_{h_k}^*(v_k, \varphi - \rho_k)$ vanishes identically, and the continuous trace inequality $h_F^{1/2}\|\nabla(\varphi - \rho_k)\|_{L^2(F)} \le C(\|\nabla(\varphi - \rho_k)\|_{L^2(T)} + h_T\|\nabla^2(\varphi - \rho_k)\|_{L^2(T)})$ yields
  \[
    |a_{h_k}^*(v_k, \varphi - \rho_k)| \le C \|v_k\|_{1,h_k} h_k^r \|\varphi\|_{H^{r+1}(\Omega)} \xrightarrow{k \to \infty} 0,
  \]
  with $C$ independent of $\gamma_k$. On the other hand, by the \emph{exact adjoint-consistency identity}~\eqref{eq:adjoint_consistency} of Lemma~\ref{lem:ah_star},
  \[
    a_{h_k}^*(v_k, \varphi) = \int_\Omega \langle L_{\gstar,\gbar}^* \varphi,\, v_k \rangle_{\gstar}\,\omega(\gstar)
    \xrightarrow{k \to \infty} \int_\Omega \langle L_{\gstar,\gbar}^* \varphi,\, v \rangle_{\gstar}\,\omega(\gstar)
    = a_{\mathrm{cont}}(v, \varphi),
  \]
  using \emph{only} strong $L^2(\Omega)$ convergence $v_k \to v$. Hence $a_{\mathrm{cont}}(v, \varphi) = 0$ for all $\varphi \in C_c^\infty(\Omega; \Sym^2)$. By density of $C_c^\infty(\Omega; \Sym^2)$ in $H^1_0(\Omega; \Sym^2)$ and non-degeneracy of $L_{\gstar,\gbar}$, $v \equiv 0$, so $\|v_k\|_{L^2(\Omega)} \to 0$.

  Finally, substituting $\rho_k = T_{h_k} v_k$ (with $\|T_{h_k} v_k\|_{1,h_k} \le C_T$) into~\eqref{eq:garding} and~\eqref{eq:infsup_contra} gives
  \begin{align*}
    c_0 = c_0 \|v_k\|_{1,h_k}^2
    &\le a_{h_k}^*(v_k, T_{h_k} v_k) + C_0 \|v_k\|_{L^2(\Omega)}^2 \\
    &\le C_T \sup_{\|\rho_k\|_{1,h_k} = 1} |a_{h_k}^*(v_k, \rho_k)| + C_0 \|v_k\|_{L^2(\Omega)}^2 \xrightarrow{k \to \infty} 0,
  \end{align*}
  a contradiction. This proves~\eqref{eq:infsup} uniformly for all $\gamma \ge \gamma_0$ and $h \in (0, h_1]$ (reducing $h_1$ if necessary).
\end{proof}

\section{Nonlinear First-Order Factorization, Consistency, Lipschitz Bound, and Proof of Theorem~\ref{thm:main1}}
\label{sec:nonlinear}

To close the nonlinear fixed-point argument for $\calF_h(g_h) = 0$ in dimension $N = 4$ without invoking smooth-background identities at broken metrics, we first derive an exact first-order coordinate factorization of the nonlinear functional $\calF_h$ directly on arbitrary uniformly positive-definite Regge metrics. Differentiating this representation once yields the $O(h^r)$ consistency residual in $\|\cdot\|_{-1,h}$, differentiating it twice yields the four-dimensional $O(h^{-1})$ Fr\'echet Lipschitz bound both on discrete balls and along smooth-to-discrete segments, and evaluating it directly on smooth tests establishes the $H^{-2}$ residual and continuum Bianchi recovery.

\subsection{Nonlinear first-order coordinate factorization}

Fix global Cartesian coordinates on $\Omega \subset \R^4$, let $D$ denote elementwise coordinate differentiation, let $\jmp{\cdot}_F$ denote the full tensor jump across an interior facet $F \in \mathring{\calT}_h^3$, and let $\operatorname{tr}_{\mathrm{full},F} w$ denote the full interior trace of $w$ on an exterior facet $F \in \calF_h^{\partial}$ (as distinguished from the tangential--tangential pullback $w_{TT}|_F$, which vanishes on $\partial\Omega$ for $w \in \calR_{h,0}^r$). In the lemma below, expressions written symbolically as products of tensor factors stand for finite linear combinations of pointwise contractions with smooth coefficient tensors $C(\cdot)$ that depend smoothly on the local metric values (on an element, facet, or triangle star) and the fixed Euclidean unit normals and conormals of the triangulation, with Euclidean measures $dx$, $d\sigma_F$, $d\sigma_S$ (all metric densities $\omega(g)$ absorbed into $C(\cdot)$). On any family of broken metrics $g$ satisfying uniform ellipticity $c_0 \delta \le g|_T \le C_0 \delta$ on every $T \in \calT_h^4$, shape regularity and bounded simplex-star valence guarantee that all coefficient tensors $C(\cdot)$ and their derivatives of any fixed order are uniformly bounded independently of $h$.

\begin{lemma}[Nonlinear first-order coordinate factorization of $\calF_h$]
  \label{lem:nonlinear_first_order}
  Let $g$ be a piecewise-smooth, tangentially--tangentially continuous symmetric $(0,2)$-tensor field on $\calT_h$ satisfying $c_0 \delta \le g|_T \le C_0 \delta$ on every $T \in \calT_h^4$, and let $w$ be any piecewise-smooth symmetric $(0,2)$-tensor field with single-valued tangential--tangential trace across interior facets and vanishing tangential--tangential trace $w_{TT} = 0$ on $\partial\Omega$ (in particular, any $w \in \calR_{h,0}^r$; for $w \in H^2_0(\Omega; \Sym^2)$, or a sum of such fields, the identities~\eqref{eq:Gdist_first_order}--\eqref{eq:nitsche_first_order} follow by density of $C_c^\infty(\Omega; \Sym^2)$, since for fixed $h$ every term is continuous in the $H^2(\Omega)$ norm of $w$).
  \begin{enumerate}[label=\textup{(\arabic*)}]
    \item The nonlinear distributional Einstein tensor admits an exact first-order representation
    \begin{align}
      \llangle (G\omega)_{\mathrm{dist}}(g), w \rrangle
      &= \sum_{T \in \calT_h^4} \int_T \bigl(C(g)\,Dg\,Dw + C(g)\,Dg\,Dg\,w\bigr)\,dx \nonumber \\
      &\quad + \sum_{F \in \mathring{\calT}_h^3} \int_F \bigl(C(g)\,Dg\,\jmp{w}_F + C(g)\,\jmp{g}_F\,Dw + C(g)\,\jmp{g}_F\,Dg\,w\bigr)\,d\sigma_F \nonumber \\
      &\quad + \sum_{F \in \calF_h^{\partial}} \int_F C(g)\,Dg\,\operatorname{tr}_{\mathrm{full},F} w\,d\sigma_F \nonumber \\
      &\quad + \sum_{S \in \mathring{\calT}_h^2} \sum_{F, F' \supset S} \int_S \bigl(C(g)\,\jmp{g}_F\,\jmp{w}_{F'} + C(g)\,\jmp{g}_F\,\jmp{g}_{F'}\,w\bigr)\,d\sigma_S \nonumber \\
      &\quad + \sum_{S \in \calT_h^2 \setminus \mathring{\calT}_h^2} \sum_{\substack{F \in \mathring{\calT}_h^3 \\ F \supset S}} \int_S \biggl(\sum_{\substack{F' \in \mathring{\calT}_h^3 \\ F' \supset S}} C_{F,F'}(g)\,\jmp{g}_F\,\jmp{w}_{F'} + C_F(g)\,\jmp{g}_F\,\operatorname{tr}_{\mathrm{full},F_{\mathrm{ext}}(S)} w\biggr)\,d\sigma_S,
      \label{eq:Gdist_first_order}
    \end{align}
    where $F_{\mathrm{ext}}(S) \in \calF_h^{\partial}$ denotes a chosen exterior facet containing the boundary triangle $S$, the smooth bounded coefficient tensors $C_{F,F'}(g)$ and $C_F(g)$ absorb the signed open-link path weights, and the jumps $\jmp{g}_F$ in the final sum are taken exclusively over interior facets $F \in \mathring{\calT}_h^3$ (requiring no extension of $g$ across $\partial\Omega$).
    \item The discrete DeTurck--SIPG--Nitsche operator $\widetilde{B}_{\mathrm{DT}}(g; w)$ adds bulk and interior-face flux terms of the same types as in~\eqref{eq:Gdist_first_order} (allowing the smooth fixed background connection terms of $\gbar$ in place of $Dg$ in both the bulk and interior-face fluxes), interior-face geometric penalty terms of types
    \begin{equation}
      \label{eq:pen_first_order}
      \gamma \sum_{F \in \mathring{\calT}_h^3} h_F^{-1} \int_F \bigl(C(g)\,\jmp{g}_F\,\jmp{w}_F + C(g)\,\jmp{g}_F\,\jmp{g}_F\,w\bigr)\,d\sigma_F,
    \end{equation}
    and exterior-face Nitsche terms of types
    \begin{multline}
      \label{eq:nitsche_first_order}
      \sum_{F \in \calF_h^{\partial}} \int_F \Bigl(C(g)\,(Dg - D\gstar)\,\operatorname{tr}_{\mathrm{full},F} w + C(g)\,(g - \gstar)\,\operatorname{tr}_{\mathrm{full},F} w \\
      + C(g)\,(g - \gstar)\,Dw + \gamma h_F^{-1} C(g)\,(g - \gstar)\,\operatorname{tr}_{\mathrm{full},F} w\Bigr)\,d\sigma_F.
    \end{multline}
  \end{enumerate}
\end{lemma}

\begin{proof}
  We establish~\eqref{eq:Gdist_first_order} in three exact steps before taking any variation.

  \emph{Step 1 (Elementwise integration by parts and normal-derivative cancellation).}
  On each simplex $T \in \calT_h^4$, the second-derivative part of the densitized Einstein tensor $(G\omega)(g)$ coincides with the constant-coefficient linearized Einstein operator with metric frozen at $g(x)$ acting on the array $D^2 g$, while all lower-order terms are quadratic in $Dg$. Integrating the second-derivative part by parts once in Cartesian coordinates on each $T$ leaves bulk terms of types $C(g)\,Dg\,Dw$ and $C(g)\,Dg\,Dg\,w$, together with a boundary flux on each facet $F \subset \partial T$ equal to one half of the frozen principal flux from Section~\ref{sec:inf_sup} applied to the first jet of $g$. On a planar facet $F$, the second fundamental form of $g|_T$ is strictly linear in $Dg$ in fixed Cartesian coordinates: $\sff_{ab}(g|_T) = -g(n_g, \Gamma_{ab}(g))$. Consequently, the codimension-1 Israel junction contribution to $2\llangle (G\omega)_{\mathrm{dist}}(g), w \rrangle$ on $F$ is $\mathbb{S}_F(\partial_n g_{ab} - \partial_a g_{nb} - \partial_b g_{na})$ paired against $w_{TT}$, with frame vectors held fixed under differentiation. Combining this one-sided junction contribution with the frozen bulk flux cancels every normal derivative $\partial_n g$ algebraically on each side of $F$, exactly as in the linearized calculation of Lemma~\ref{lem:curved_sipg}. At exterior facets $F \in \calF_h^{\partial}$, the condition $w_{TT} = 0$ annihilates the junction term and leaves the exterior bulk flux of type $C(g)\,Dg\,w$.

  \emph{Step 2 (Interior-facet jump factorization and tangential integration by parts).}
  After Step~1, the surviving integrand on each interior facet $F = T^+ \cap T^-$ involves only tangential derivatives $D_t$ along $F$ and takes the form
  \[
    C(g^+)\,D_t g^+\,w^+ - C(g^-)\,D_t g^-\,w^-
  \]
  in fixed tangential coordinates, with $C(\cdot)$ odd under normal reversal. Splitting off the differences of $w$ and of the coefficient tensor first yields
  \[
    C(g^+)\,D_t g^+\,\jmp{w}_F + \bigl(C(g^+) - C(g^-)\bigr)\,D_t g^+\,w^- + C(g^-)\,D_t\jmp{g}_F\,w^-.
  \]
  By the integral mean-value formula, $C(g^+) - C(g^-) = \widetilde{C}(g^+, g^-)\,\jmp{g}_F$ with smooth bounded $\widetilde{C}$. Integrating the final term $C(g^-)\,D_t\jmp{g}_F\,w^-$ tangentially by parts on $F$ (differentiating both $C(g^-)$ and $w^-$) produces interior-facet terms of types $C(g)\,Dg\,\jmp{w}_F$, $C(g)\,\jmp{g}_F\,Dw$, and $C(g)\,\jmp{g}_F\,Dg\,w$, plus codimension-2 Stokes rim integrals on every triangle $S \subset \partial F$ (both interior and boundary).

  \emph{Step 3 (Codimension-2 hinge cancellation and integral-remainder factorization).}
  Consider first an interior triangle $S \in \mathring{\calT}_h^2$. At each point of $S$, the sum of the Stokes rims from all facets $F \supset S$ minus the original defect term $\Theta_S(g)\,\Tr_S(w|_S)\,\omega_S(g)$ is a smooth function of the star metrics $(g|_T)_{T \supset S}$, linear in the test values $(w|_T)_{T \supset S}$. Fix one incident simplex $T_0 \supset S$ and set $A := g|_{T_0}$, $w_0 := w|_{T_0}$. For $g|_T \equiv A$, the deficit angle vanishes ($\Theta_S(A) = 0$) and every facet jump $\jmp{g}_F$ vanishes. In a frozen $A$-orthonormal frame on $S$ (writing $(a,b,c)$ and $(d,e,f)$ for the tangential, mixed, and normal blocks of $g - A$ and $w_0$, with $a$ single-valued across $F$ by TT continuity), the first variation of the deficit angle at $A$ is $\Theta_S'(A)[\sigma] = \frac{1}{2}\sum_{F \supset S} \jmp{\sigma(n_A, \nu_{\mathrm{out}})}_F$ (Section~\ref{sec:inf_sup}), while the Stokes rim for twice the functional from moving $D_t\jmp{g}_F$ onto $w_0$ is
  \[
    -2\jmp{b}\cdot d(\nu_{\mathrm{out}},\cdot) + \jmp{b_{\nu_{\mathrm{out}}}}(\Tr d + f) - \jmp{c}\,e_{\nu_{\mathrm{out}}}
  \]
  before subtracting the defect term $\jmp{b_{\nu_{\mathrm{out}}}}\Tr_S w_0$. By the normal-plane rotation telescoping identity of Lemma~\ref{lem:curved_sipg}, the entire first-order variation in $(g|_T - A)_{T \supset S}$ paired against the common value $w_0$ vanishes identically. Expanding the smooth star functional around $g|_T \equiv A$ via Taylor's theorem with integral remainder, splitting $w|_T = w_0 + (w|_T - w_0)$, and telescoping every difference $g|_T - A$ and $w|_T - w_0$ along the closed link around $S$ into interior facet jumps $\jmp{g}_F$, $\jmp{w}_{F'}$ produces exclusively smooth-coefficient hinge terms of types $C(g)\,\jmp{g}_F\,\jmp{w}_{F'}$ and $C(g)\,\jmp{g}_F\,\jmp{g}_{F'}\,w$.

  For a boundary triangle $S \in \calT_h^2 \setminus \mathring{\calT}_h^2$, there is no original defect term because $w_{TT}|_{\partial\Omega} = 0$, and every Stokes rim from an interior facet $F \supset S$ has the form $C(g)\,\jmp{g}_F\,w|_T$. Telescoping $w|_T$ along the bounded open link around $S$ to a chosen exterior facet $F_{\mathrm{ext}}(S) \supset S$ writes $w|_T$ as a signed sum of interior facet jumps $\jmp{w}_{F'}$ along that partial path plus the full exterior trace $\operatorname{tr}_{\mathrm{full},F_{\mathrm{ext}}(S)} w$; absorbing the signed path weights into separate smooth bounded coefficient tensors $C_{F,F'}(g)$ and $C_F(g)$ gives the last line of~\eqref{eq:Gdist_first_order}.

  Finally, for part~(2), the bulk and interior-face flux terms of $\widetilde{B}_{\mathrm{DT}}(g; w)$ are already first-order in $g$ and $w$ (with $W_T(g, \gbar)$ algebraic in $(g, Dg, \gbar, D\gbar)$). Because $\bj_F(g) = -(n_g^+ + n_g^-)$ vanishes identically when $g^+ = g^-$ and $\jmp{(J_g w)(n_g,\cdot)^\sharp}_F$ splits as $C(g)\jmp{w}_F + C(g)\jmp{g}_F w$, the integral mean-value formula yields~\eqref{eq:pen_first_order}. The exterior Nitsche terms~\eqref{eq:nitsche_first_order} follow directly from the definition of $\calN_{\partial\Omega}(g; w)$ using $W(\gstar, \gbar) = 0$.
\end{proof}

\subsection{Unified 4D trace bounds, consistency, and \texorpdfstring{$O(h^{-1})$}{O(h\string^-1)} Fr\'echet Lipschitz bound}

To estimate the first and second variations of~\eqref{eq:Gdist_first_order}--\eqref{eq:nitsche_first_order} simultaneously on discrete spaces and along smooth-to-discrete segments, we record the unified four-dimensional trace scalings. For a fixed constant $K > 0$ (independent of $h$), we say that a piecewise-smooth symmetric $(0,2)$-tensor $v$ is \emph{$h$-normalized with constant $K$} if $v$ has single-valued tangential--tangential trace across every interior facet $F \in \mathring{\calT}_h^3$ (allowing arbitrary exterior values on $\partial\Omega$, whereas test fields $w$ retain $w_{TT}|_{\partial\Omega} = 0$), and every disjoint-union norm in Table~\ref{tab:4d_traces} is bounded above by $K$ times the listed power of $h$ (counting facet and triangle traces with bounded overlap multiplicity).

\begin{table}[ht]
  \centering
  \caption{Unified four-dimensional disjoint-union bounds (each bounded by $K$ times the listed power of $h$) for an $h$-normalized, interior-TT-continuous tensor $v$ with constant $K$.}
  \label{tab:4d_traces}
  \begin{tabular}{lccc}
    \toprule
    Quantity & Elements $\calT_h^4$ & Facets $\calT_h^3$ & Triangles $\calT_h^2$ \\
    \midrule
    $L^2$ value & $1$ & $h^{-1/2}$ & $h^{-1}$ \\
    $L^4$ value & $1$ & $h^{-1/4}$ & $h^{-1/2}$ \\
    $L^2$ derivative $Dv$ & $1$ & $h^{-1/2}$ & unused \\
    $L^2$ jump $\jmp{v}_F$ or full ext.\ trace $\operatorname{tr}_{\mathrm{full},F} v$ & --- & $h^{1/2}$ & $1$ \\
    $L^\infty$ value & $h^{-1}$ & $h^{-1}$ & $h^{-1}$ \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{lemma}[Admissible $h$-normalized fields]
  \label{lem:normalized_fields}
  There exists a fixed constant $K_0 > 0$ (independent of $h$, depending on $\Omega$, $r$, shape-regularity, quasi-uniformity, and the fixed smooth metric $\gstar$) such that:
  \begin{enumerate}[label=\textup{(\arabic*)}]
    \item Every discrete tensor $v_h \in \calR_{h,0}^r$ with $\|v_h\|_{1,h} \le 1$ is $h$-normalized with constant $K_0$.
    \item For every $r \ge 1$, the rescaled canonical interpolation error
    \[
      \widehat{\sigma}^* := \frac{\calI_h^r \gstar - \gstar}{h^r \|\gstar\|_{H^{r+1}(\Omega)}}
    \]
    is $h$-normalized with constant $K_0$ (and satisfies the sharper supremum bound $\|\widehat{\sigma}^*\|_{L^\infty(\Omega)} \le K_0 h$).
  \end{enumerate}
\end{lemma}

\begin{proof}
  For~(1), broken Poincar\'e--Friedrichs and the four-dimensional broken Sobolev embedding~\eqref{eq:broken_sobolev} give $\|v_h\|_{L^2(\Omega)} + \|v_h\|_{L^4(\Omega)} \le C\|v_h\|_{1,h} \le C$. Quasi-uniform discrete trace and inverse inequalities in dimension $N = 4$ then yield $\|v_h\|_{L^2(\calT_h^3)} \lesssim h^{-1/2}$, $\|v_h\|_{L^2(\calT_h^2)} \lesssim h^{-1}$, $\|v_h\|_{L^4(\calT_h^3)} \lesssim h^{-1/4}$, $\|v_h\|_{L^4(\calT_h^2)} \lesssim h^{-1/2}$, $\|Dv_h\|_{L^2(\calT_h^3)} \lesssim h^{-1/2}\|Dv_h\|_{L^2(\calT_h^4)} \lesssim h^{-1/2}$, and $\|v_h\|_{L^\infty(T)} \lesssim h^{-1}\|v_h\|_{L^4(T)} \lesssim h^{-1}$. By definition of $\|\cdot\|_{1,h}$, both $\|\jmp{v_h}\|_{L^2(\mathring{\calT}_h^3)}$ and $\|\operatorname{tr}_{\mathrm{full},\partial\Omega} v_h\|_{L^2(\calF_h^{\partial})}$ are $O(h^{1/2})$; since $\jmp{v_h}_F$ and $\operatorname{tr}_{\mathrm{full},F} v_h$ are polynomials on each facet $F$, the discrete facet-to-triangle trace gives $L^2(\calT_h^2)$ norm $O(h^{-1/2}\cdot h^{1/2}) = O(1)$.

  For~(2), since $\gstar \in C^\infty(\overline{\Omega})$, local approximation of the canonical moment interpolant (Section~\ref{sec:prelim}) preserves single-valued TT traces across interior facets (its boundary moments match those of $\gstar$, while its exterior TT trace need not vanish pointwise) and gives $\|\calI_h^r\gstar - \gstar\|_{W^{m,p}(T)} \le C h^{r+1-m}\|\gstar\|_{W^{r+1,p}(T)}$ for $0 \le m \le 2$ and $p \in \{2, 4, \infty\}$. Dividing by $h^r\|\gstar\|_{H^{r+1}(\Omega)}$ yields $\|\widehat{\sigma}^*\|_{L^\infty(\Omega)} \lesssim h$ and all bulk and facet-derivative traces of Table~\ref{tab:4d_traces} via the continuous trace inequality $h_F^{1/2}\|D\widehat{\sigma}^*\|_{L^2(F)} \lesssim \|D\widehat{\sigma}^*\|_{L^2(T)} + h_T\|D^2\widehat{\sigma}^*\|_{L^2(T)}$. Since $\jmp{\widehat{\sigma}^*}_F = \jmp{\calI_h^r\gstar}_F/(h^r\|\gstar\|_{H^{r+1}})$ is polynomial on each $F$, its $L^2(\mathring{\calT}_h^3)$ and $L^2(\calT_h^2)$ norms are $O(h^{1/2})$ and $O(1)$, and the full exterior trace $\operatorname{tr}_{\mathrm{full},\partial\Omega} \widehat{\sigma}^*$ satisfies the Table~\ref{tab:4d_traces} bounds by the continuous trace inequality from $W^{2,2}(T)$ (indeed $\|\widehat{\sigma}^*\|_{L^\infty} \lesssim h$ already gives $O(h)$ on $\calF_h^{\partial}$ and $O(h^{1/2})$ on boundary triangles).
\end{proof}

\begin{proposition}[$O(h^r)$ consistency residual in $\|\cdot\|_{-1,h}$]
  \label{prop:consistency}
  For every $r \ge 1$, every fixed $\gamma > 0$, and all sufficiently small $h > 0$, the canonical interpolant $g_h^* := \calI_h^r \gstar \in \calR_{h,\gstar}^r \cap \calR_{h,+}^r$ satisfies
  \begin{equation}
    \label{eq:consistency_bound}
    \|\calF_h(\calI_h^r \gstar)\|_{-1,h} \le C_{\mathrm{cons}}(\gamma)\,h^r\,\|\gstar\|_{H^{r+1}(\Omega)}.
  \end{equation}
\end{proposition}

\begin{proof}
  Let $\sigma^* := g_h^* - \gstar = h^r\|\gstar\|_{H^{r+1}}\,\widehat{\sigma}^*$ and $\gt(t) := (1-t)\gstar + t g_h^*$ for $t \in [0,1]$. Since $\calF_h(\gstar) = 0$ on $\calR_{h,0}^r$, the fundamental theorem of calculus gives
  \[
    \llangle \calF_h(g_h^*), w_h \rrangle = h^r \|\gstar\|_{H^{r+1}(\Omega)} \int_0^1 D\calF_h(\gt(t))[\widehat{\sigma}^*, w_h]\,dt
  \]
  for every $w_h \in \calR_{h,0}^r$ with $\|w_h\|_{1,h} = 1$. Along $\gt(t)$, uniform ellipticity holds for small $h$, $\max_T \|D\gt(t)\|_{L^\infty(T)} \le C$, $\sup_F |\jmp{\gt(t)}_F| \le C h^{r+1} \le C h^2$, $\|\jmp{\gt(t)}\|_{L^2(\mathring{\calT}_h^3)} \le C h^{r+1/2}$, $\|\jmp{\gt(t)}\|_{L^2(\calT_h^2)} \le C h^r$, and $\|\operatorname{tr}_{\mathrm{full},\partial\Omega}(\gt(t) - \gstar)\|_{L^2(\calF_h^{\partial})} \le C h^{r+1/2}$. Differentiating~\eqref{eq:Gdist_first_order}--\eqref{eq:nitsche_first_order} once at $\gt(t)$ in the $h$-normalized direction $v = \widehat{\sigma}^*$ (with $\|v\|_{L^\infty} = O(h)$) and pairing against $w = w_h$ via Table~\ref{tab:4d_traces} gives $O(1+\gamma)$ on every family:
  \begin{itemize}
    \item \emph{Bulk:} $Dv\,Dw$, $Dv\,D\gt\,w$, $v\,D\gt\,Dw$, and $v\,D\gt\,D\gt\,w$ are all $O(1)$ by Cauchy--Schwarz and H\"older $(L^2, L^2)$ or $(L^4, L^\infty, L^2)$.
    \item \emph{Interior facets:} $Dv\,\jmp{w}$, $\jmp{v}\,Dw$, $\jmp{v}\,D\gt\,w$, and $v\,D\gt\,\jmp{w}$ give $O(h^{-1/2}) O(h^{1/2}) = O(1)$; terms retaining an undifferentiated base jump $\jmp{\gt}$ give at most $O(h^2) O(h^{-1/2}) O(h^{-1/2}) = O(h)$ (for $\jmp{\gt}\,Dv\,w$) or $O(h) O(h^{r+1/2}) O(h^{-1/2}) = O(h^{r+1})$ (for $v\,\jmp{\gt}\,Dw$ and $v\,\jmp{\gt}\,D\gt\,w$).
    \item \emph{Interior and boundary triangles:} $\jmp{v}\,\jmp{w}$ and $\jmp{v}\,\operatorname{tr}_{\mathrm{full},F_{\mathrm{ext}}(S)} w$ give $O(1)\cdot O(1) = O(1)$; $\jmp{v}\,\jmp{\gt}\,w$ gives $O(1)\cdot O(h^r)\cdot O(h^{-1}) = O(h^{r-1}) = O(1)$ (already for $r \ge 1$); terms differentiating $C(\gt)$ retain $\jmp{\gt}$ and pay at most $O(h)\cdot O(h^r)\cdot O(1) = O(h^{r+1})$ or $O(h)\cdot O(h^2)\cdot O(h^r)\cdot O(h^{-1}) = O(h^{r+2})$.
    \item \emph{Interior $h_F^{-1}$ geometric penalty~\eqref{eq:pen_first_order}:} $\gamma h^{-1}\jmp{v}\jmp{w}$ gives $\gamma h^{-1}\cdot O(h^{1/2})\cdot O(h^{1/2}) = O(\gamma)$; $\gamma h^{-1}\jmp{v}\jmp{\gt}w$ gives $\gamma h^{-1}\cdot O(h^{1/2})\cdot O(h^2)\cdot O(h^{-1/2}) = O(\gamma h)$; terms differentiating $C(\gt)$ give at most $O(\gamma h^{r+1})$.
    \item \emph{Exterior facets and Nitsche~\eqref{eq:nitsche_first_order}:} the linear terms $Dv\,\operatorname{tr}_{\mathrm{full},F} w$, $(\operatorname{tr}_{\mathrm{full},F} v)\,Dw$, and $\gamma h^{-1}(\operatorname{tr}_{\mathrm{full},F} v)\,(\operatorname{tr}_{\mathrm{full},F} w)$ give $O(1 + \gamma)$; the coefficient derivative of the exterior Einstein flux $C(\gt)\,D\gt\,\operatorname{tr}_{\mathrm{full},F} w$ contributes at most $O(h^{3/2}) = O(1)$ (from $\|v\|_{L^\infty} = O(h)$, bounded $D\gt$, fixed $|\partial\Omega|$, and $\|\operatorname{tr}_{\mathrm{full},\partial\Omega} w\|_{L^2(\calF_h^{\partial})} = O(h^{1/2})$), while the Nitsche coefficient derivatives retain a factor $D(\gt - \gstar)$ or $\gt - \gstar$ and contribute $O((1+\gamma)h^{r+1})$.
  \end{itemize}
  Summing over all families and integrating over $t \in [0,1]$ yields~\eqref{eq:consistency_bound}.
\end{proof}

\begin{proposition}[$O(h^{-1})$ four-dimensional second-variation and Fr\'echet Lipschitz bound]
  \label{prop:lipschitz}
  Let $r \ge 2$, fix $\gamma > 0$, and let $R > 0$ be any fixed constant. Define the closed discrete ball
  \[
    \calB_h(R) := \bigl\{ g_h \in \calR_{h,\gstar}^r : \|g_h - \calI_h^r \gstar\|_{1,h} \le R h^2 \bigr\}.
  \]
  Then there exist constants $h_2 = h_2(\gamma, R) > 0$ and $C_{\mathrm{Lip}} = C_{\mathrm{Lip}}(\gamma, R) > 0$ (independent of $h$) such that for all $h \in (0, h_2]$:
  \begin{enumerate}[label=\textup{(\arabic*)}]
    \item Every metric $g$ in the convex hull $\operatorname{conv}(\{\gstar\} \cup \calB_h(R))$ is uniformly positive definite and satisfies
    \begin{align}
      \|g - \gstar\|_{L^\infty(\Omega)} &\le C(R) h, &
      \max_{T \in \calT_h^4} \|Dg\|_{L^\infty(T)} &\le C(R), \nonumber \\
      \|\jmp{g}\|_{L^\infty(\mathring{\calT}_h^3)} &\le C(R) h, &
      \|\jmp{g}\|_{L^2(\mathring{\calT}_h^3)} &\le C(R) h^{5/2}, \nonumber \\
      \|\jmp{g}\|_{L^2(\calT_h^2)} &\le C(R) h^2, &
      \|\operatorname{tr}_{\mathrm{full},\partial\Omega}(g - \gstar)\|_{L^2(\calF_h^{\partial})} &\le C(R) h^{5/2}.
      \label{eq:ball_apriori}
    \end{align}
    \item For every $g \in \operatorname{conv}(\{\gstar\} \cup \calB_h(R))$, every pair of interior-TT-continuous metric variations $v_1, v_2$ that are $h$-normalized with the fixed constant $K_0$ of Lemma~\ref{lem:normalized_fields} (allowing arbitrary exterior TT values subject to the full exterior trace bounds of Table~\ref{tab:4d_traces}, in particular any $v_1, v_2 \in \{v_h \in \calR_{h,0}^r : \|v_h\|_{1,h} \le 1\} \cup \{\widehat{\sigma}^*\}$), and every $w_h \in \calR_{h,0}^r$ with $\|w_h\|_{1,h} \le 1$,
    \begin{equation}
      \label{eq:d2_bound}
      \bigl|D^2\calF_h(g)[v_1, v_2; w_h]\bigr| \le C_{\mathrm{Lip}}(\gamma, R)\,h^{-1}.
    \end{equation}
    In particular, for all $g_1, g_2 \in \calB_h(R)$ and $v_h, w_h \in \calR_{h,0}^r$,
    \begin{equation}
      \label{eq:lipschitz_bound}
      \bigl|\llangle \bigl(D\calF_h(g_1) - D\calF_h(g_2)\bigr)[v_h], w_h \rrangle\bigr|
      \le C_{\mathrm{Lip}}(\gamma, R)\,h^{-1}\|g_1 - g_2\|_{1,h}\,\|v_h\|_{1,h}\,\|w_h\|_{1,h},
    \end{equation}
    and similarly $\|D\calF_h(\calI_h^r\gstar) - D\calF_h(\gstar)\|_{\calL(\calR_{h,0}^r, (\calR_{h,0}^r)^*)} \le C_{\mathrm{Lip}}(\gamma, R)\,h^{r-1}\|\gstar\|_{H^{r+1}(\Omega)}$.
  \end{enumerate}
\end{proposition}

\begin{proof}
  \textbf{Step 1 (A priori bounds on $\operatorname{conv}(\{\gstar\} \cup \calB_h(R))$).}
  Every $g \in \operatorname{conv}(\{\gstar\} \cup \calB_h(R))$ can be written as $g = \gstar + t(\calI_h^r\gstar - \gstar) + t e_h$ with $t \in [0,1]$ and $e_h \in \calR_{h,0}^r$, $\|e_h\|_{1,h} \le R h^2$. By~\eqref{eq:broken_sobolev} and quasi-uniform 4D inverse inequalities on $\mathbb{P}_r(T)$,
  \[
    \|e_h\|_{L^\infty(T)} \lesssim h^{-1}\|e_h\|_{1,h} \lesssim R h,
    \qquad
    \|D e_h\|_{L^\infty(T)} \lesssim h^{-2}\|e_h\|_{1,h} \lesssim R,
  \]
  while $\|\calI_h^r\gstar - \gstar\|_{L^\infty} \lesssim h^{r+1}$ and $\|D(\calI_h^r\gstar - \gstar)\|_{L^\infty(T)} \lesssim h^r$ ($r \ge 2$). Moreover, $\|g - \gstar\|_{1,h} \le C(R) h^2$, which immediately gives $\|\jmp{g}\|_{L^2(\mathring{\calT}_h^3)} + \|\operatorname{tr}_{\mathrm{full},\partial\Omega}(g - \gstar)\|_{L^2(\calF_h^{\partial})} \le C(R) h^{5/2}$. Since $\jmp{g}_F = t\jmp{\calI_h^r\gstar + e_h}_F$ is polynomial on each $F$, the discrete facet-to-triangle trace yields $\|\jmp{g}\|_{L^2(\calT_h^2)} \lesssim h^{-1/2}\|\jmp{g}\|_{L^2(\mathring{\calT}_h^3)} \le C(R) h^2$, and $\|\jmp{g}\|_{L^\infty(\mathring{\calT}_h^3)} \le 2\|g - \gstar\|_{L^\infty(\Omega)} \le C(R) h$. This proves~\eqref{eq:ball_apriori} and ensures uniform ellipticity for $h \le h_2(\gamma, R)$.

  \textbf{Step 2 (Term-by-term $O(h^{-1})$ bound on $D^2\calF_h(g)[v_1, v_2; w]$).}
  Differentiate each term of~\eqref{eq:Gdist_first_order}--\eqref{eq:nitsche_first_order} twice at $g$ in $h$-normalized directions $v_1, v_2$, paired against $w = w_h$ (also $h$-normalized), and bound every resulting product using Table~\ref{tab:4d_traces} and~\eqref{eq:ball_apriori} (symmetry in $v_1 \leftrightarrow v_2$ is implicit):
  \begin{enumerate}[label=\textup{(\alph*)}]
    \item \emph{Bulk terms} ($C(g)\,Dg\,Dw$ and $C(g)\,Dg\,Dg\,w$):
    \begin{itemize}
      \item Two differentiated directions ($Dv_1\,Dv_2\,w$ or $v_1\,Dv_2\,Dw$): H\"older $(L^2, L^2, L^\infty)$ gives $O(1)\cdot O(1)\cdot O(h^{-1}) = O(h^{-1})$.
      \item One or zero differentiated directions ($v_1\,Dv_2\,Dg\,w$, $v_1\,v_2\,Dg\,Dw$, $v_1\,v_2\,Dg\,Dg\,w$): H\"older $(L^4, L^4, L^2)$ with $\|Dg\|_{L^\infty} \le C(R)$ gives $O(1)$.
    \end{itemize}
    \item \emph{Interior-facet flux terms} ($C(g)\,Dg\,\jmp{w}$, $C(g)\,\jmp{g}\,Dw$, $C(g)\,\jmp{g}\,Dg\,w$):
    \begin{itemize}
      \item $v_1\,Dv_2\,\jmp{w}$, $v_1\,\jmp{v_2}\,Dw$, and $\jmp{v_1}\,Dv_2\,w$: H\"older $(L^\infty, L^2, L^2)$ gives $O(h^{-1})\cdot O(h^{-1/2})\cdot O(h^{1/2}) = O(h^{-1})$.
      \item $v_1\,\jmp{v_2}\,Dg\,w$ and $v_1\,v_2\,Dg\,\jmp{w}$: H\"older $(L^4, L^4, L^2)$ with $\|Dg\|_{L^\infty} \le C(R)$ gives $O(h^{-1/4})\cdot O(h^{-1/4})\cdot O(h^{1/2}) = O(1)$.
      \item $v_1\,v_2\,\jmp{g}\,Dw$, $v_1\,Dv_2\,\jmp{g}\,w$, and $v_1\,v_2\,\jmp{g}\,Dg\,w$: using $\|\jmp{g}\|_{L^\infty} = O(h)$ and H\"older $(L^4, L^4, L^2)$ gives $O(h)\cdot O(h^{-1/4})\cdot O(h^{-1/4})\cdot O(h^{-1/2}) = O(1)$.
    \end{itemize}
    \item \emph{Triangle terms} (interior $C(g)\,\jmp{g}\,\jmp{w}$, $C(g)\,\jmp{g}\,\jmp{g}\,w$; boundary $C_F(g)\,\jmp{g}_F\,\operatorname{tr}_{\mathrm{full},F_{\mathrm{ext}}} w$):
    \begin{itemize}
      \item $v_1\,\jmp{v_2}\,\jmp{w}$, $v_1\,\jmp{v_2}\,\operatorname{tr}_{\mathrm{full},F_{\mathrm{ext}}(S)} w$, and $\jmp{v_1}\,\jmp{v_2}\,w$: H\"older $(L^\infty, L^2, L^2)$ gives $O(h^{-1})\cdot O(1)\cdot O(1) = O(h^{-1})$.
      \item $v_1\,v_2\,\jmp{g}\,\jmp{w}$, $v_1\,v_2\,\jmp{g}\,\operatorname{tr}_{\mathrm{full},F_{\mathrm{ext}}(S)} w$, and $v_1\,\jmp{v_2}\,\jmp{g}\,w$: using $\|\jmp{g}\|_{L^\infty} = O(h)$ and H\"older $(L^4, L^4, L^2)$ yields $O(h)\cdot O(h^{-1/2})\cdot O(h^{-1/2})\cdot O(1) = O(1)$.
      \item $v_1\,v_2\,\jmp{g}\,\jmp{g}\,w$: using $\|\jmp{g}\|_{L^\infty}^2 = O(h^2)$ and H\"older $(L^4, L^4, L^2)$ yields $O(h^2)\cdot O(h^{-1/2})\cdot O(h^{-1/2})\cdot O(h^{-1}) = O(1)$.
    \end{itemize}
    \item \emph{Interior $h_F^{-1}$ geometric penalty}~\eqref{eq:pen_first_order} ($\gamma h_F^{-1} C(g)\,\jmp{g}\,\jmp{w}$ and $\gamma h_F^{-1} C(g)\,\jmp{g}\,\jmp{g}\,w$):
    \begin{itemize}
      \item $\gamma h^{-1} v_1\,\jmp{v_2}\,\jmp{w}$ and $\gamma h^{-1}\jmp{v_1}\,\jmp{v_2}\,w$ (the latter arising when both metric jumps in $\bj_F(g)\cdot\jmp{(J_g w)(n_g,\cdot)^\sharp}$ are differentiated): by H\"older $(L^\infty, L^2, L^2)$, both are bounded by $\gamma h^{-1}\cdot O(h^{-1})\cdot O(h^{1/2})\cdot O(h^{1/2}) = O(\gamma h^{-1})$.
      \item $\gamma h^{-1} v_1\,v_2\,\jmp{g}\,\jmp{w}$: H\"older $(L^\infty, L^\infty, L^2(\jmp{g}), L^2)$ with $\|\jmp{g}\|_{L^2(\mathring{\calT}_h^3)} \le C(R)h^{5/2}$ gives $\gamma h^{-1}\cdot O(h^{-2})\cdot O(h^{5/2})\cdot O(h^{1/2}) = O(\gamma)$.
      \item $\gamma h^{-1} v_1\,\jmp{v_2}\,\jmp{g}\,w$: using $\|\jmp{g}\|_{L^\infty} = O(h)$ and H\"older $(L^4, L^2, L^4)$ gives $\gamma h^{-1}\cdot O(h)\cdot O(h^{-1/4})\cdot O(h^{1/2})\cdot O(h^{-1/4}) = O(\gamma)$.
      \item $\gamma h^{-1} v_1\,v_2\,\jmp{g}\,\jmp{g}\,w$: using $\|\jmp{g}\|_{L^\infty}^2 = O(h^2)$ and H\"older $(L^4, L^4, L^2)$ gives $\gamma h^{-1}\cdot O(h^2)\cdot O(h^{-1/4})\cdot O(h^{-1/4})\cdot O(h^{-1/2}) = O(\gamma)$.
    \end{itemize}
    \item \emph{Exterior facets and Nitsche}~\eqref{eq:nitsche_first_order}:
    \begin{itemize}
      \item $v_1\,Dv_2\,\operatorname{tr}_{\mathrm{full},F} w$ and $v_1\,(\operatorname{tr}_{\mathrm{full},F} v_2)\,Dw$: H\"older $(L^\infty, L^2, L^2)$ gives $O(h^{-1})\cdot O(h^{-1/2})\cdot O(h^{1/2}) = O(h^{-1})$.
      \item $v_1\,v_2\,Dg\,\operatorname{tr}_{\mathrm{full},F} w$: H\"older $(L^4, L^4, L^2)$ with $\|Dg\|_{L^\infty} \le C(R)$ gives $O(h^{-1/4})\cdot O(h^{-1/4})\cdot O(h^{1/2}) = O(1)$; for $v_1\,v_2\,(g-\gstar)\,Dw$, using $\|g-\gstar\|_{L^\infty} \le C(R)h$ and H\"older $(L^4, L^4, L^2)$ gives $O(h)\cdot O(h^{-1/4})\cdot O(h^{-1/4})\cdot O(h^{-1/2}) = O(1)$.
      \item The frozen linear boundary penalty $\gamma h_F^{-1} C(\gstar)(g-\gstar)\,\operatorname{tr}_{\mathrm{full},F} w$ has zero second variation (and even with $g$-dependent $C$ is bounded by $O(\gamma h^{-1})$ exactly as in~(d)).
    \end{itemize}
  \end{enumerate}
  Collecting~(a)--(e) proves~\eqref{eq:d2_bound}. Integrating~\eqref{eq:d2_bound} along the segment $(1-t)g_2 + t g_1$ (respectively $(1-t)\gstar + t\calI_h^r\gstar$ with $v_1 = \widehat{\sigma}^*$) immediately yields~\eqref{eq:lipschitz_bound} and the interpolation-shift bound.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main1}}

\begin{proof}[Proof of Theorem~\ref{thm:main1}]
  Fix $\gamma \ge \gamma_0$ from Proposition~\ref{prop:infsup}, and let $\calL_h := D\calF_h(\gstar) : \calR_{h,0}^r \to (\calR_{h,0}^r)^*$. By Proposition~\ref{prop:infsup}, for all $h \in (0, h_1]$, $\calL_h$ is invertible with $\|\calL_h^{-1}\|_{\calL((\calR_{h,0}^r)^*, \calR_{h,0}^r)} \le \beta^{-1}$.

  \textbf{Part (1) and Part (2): Existence, local uniqueness, and quantitative error estimates.}
  Set
  \[
    R_0(\gamma) := 2\beta^{-1} C_{\mathrm{cons}}(\gamma)\,\|\gstar\|_{H^{r+1}(\Omega)},
    \qquad
    \rho_h := R_0(\gamma)\,h^r \le R_0(\gamma)\,h^2 \quad (r \ge 2),
  \]
  and define the Newton-like map $\Phi_h$ on the closed ball $\overline{B}_{1,h}(0, \rho_h) \subset \calR_{h,0}^r$ by
  \[
    \Phi_h(v_h) := v_h - \calL_h^{-1}\calF_h(\calI_h^r \gstar + v_h).
  \]
  By Proposition~\ref{prop:consistency},
  \[
    \|\Phi_h(0)\|_{1,h} = \|\calL_h^{-1}\calF_h(\calI_h^r \gstar)\|_{1,h}
    \le \beta^{-1} C_{\mathrm{cons}}(\gamma)\,h^r\,\|\gstar\|_{H^{r+1}(\Omega)} = \frac{1}{2}\rho_h.
  \]
  For any $v_h \in \overline{B}_{1,h}(0, \rho_h)$, we have $g_h := \calI_h^r\gstar + v_h \in \calB_h(R_0)$, so Proposition~\ref{prop:lipschitz} gives
  \begin{align*}
    \|D\Phi_h(v_h)\|_{\calL(\calR_{h,0}^r)}
    &= \bigl\|\calL_h^{-1}\bigl(D\calF_h(\gstar) - D\calF_h(\calI_h^r\gstar + v_h)\bigr)\bigr\| \\
    &\le \beta^{-1} C_{\mathrm{Lip}}(\gamma, R_0)\bigl(h^{r-1}\|\gstar\|_{H^{r+1}(\Omega)} + h^{-1}\|v_h\|_{1,h}\bigr)
    \le C'(\gamma)\,h^{r-1}.
  \end{align*}
  Since $r \ge 2$ implies $r - 1 \ge 1$, choosing $h_0 \le \min(h_1, h_2(\gamma, R_0))$ small enough that $C'(\gamma) h_0^{r-1} \le \frac{1}{2}$ yields $\|D\Phi_h(v_h)\| \le \frac{1}{2}$ on $\overline{B}_{1,h}(0, \rho_h)$, whence $\Phi_h$ maps $\overline{B}_{1,h}(0, \rho_h)$ into itself as a contraction. By the Banach Contraction Mapping Theorem, $\Phi_h$ has a unique fixed point $v_h \in \overline{B}_{1,h}(0, \rho_h)$. Setting $g_h := \calI_h^r\gstar + v_h \in \calR_{h,\gstar}^r \cap \calR_{h,+}^r$, we have $\calF_h(g_h) = 0$ and
  \[
    \|g_h - \gstar\|_{1,h} \le \|\calI_h^r\gstar - \gstar\|_{1,h} + \|v_h\|_{1,h} \le C(\gamma)\,h^r\,\|\gstar\|_{H^{r+1}(\Omega)}.
  \]
  Applying~\eqref{eq:broken_sobolev} and the 4D inverse inequality to the discrete part $v_h \in \calR_{h,0}^r$ and adding the canonical interpolation bounds for $\calI_h^r\gstar - \gstar$ yields $\|g_h - \gstar\|_{L^4(\Omega)} + \|g_h - \gstar\|_{L^2(\Omega)} \le C(\gamma) h^r \|\gstar\|_{H^{r+1}(\Omega)}$ and $\|g_h - \gstar\|_{L^\infty(\Omega)} \le \|\calI_h^r\gstar - \gstar\|_{L^\infty(\Omega)} + C h^{-1}\|v_h\|_{1,h} \le C(\gamma) h^{r-1}\|\gstar\|_{H^{r+1}(\Omega)} \to 0$. For any fixed $R_1 \ge R_0(\gamma)$, the identical contraction bound $\|D\Phi_h(v_h)\| \le \beta^{-1} C_{\mathrm{Lip}}(\gamma, R_1)(h^{r-1}\|\gstar\|_{H^{r+1}} + R_1 h) \le \frac{1}{2}$ holds on $\overline{B}_{1,h}(0, R_1 h^2)$ for all $h \le h_0(\gamma, R_1)$, proving local uniqueness in $\calB_h(R_1)$.

  \textbf{Order $O(h^{r+1})$ $L^2$ error (Aubin--Nitsche duality).}
  Assume now that the continuum adjoint problem $L_{\gstar,\gbar}^* z = e_h := g_h - \gstar$ admits $H^2(\Omega)$ regularity $\|z\|_{H^2(\Omega)} \le C_{\mathrm{reg}}\|e_h\|_{L^2(\Omega)}$. Since $z \in H^2(\Omega; \Sym^2) \cap H^1_0(\Omega; \Sym^2)$ and $2 > 3/2$ in dimension $4$, the canonical interpolant $\calI_h^r z \in \calR_{h,0}^r$ is well-defined and satisfies $\|z - \calI_h^r z\|_{1,h} + h\|D^2(z - \calI_h^r z)\|_{L^2(\calT_h^4)} \le C h \|z\|_{H^2(\Omega)}$. By the exact adjoint-consistency identity~\eqref{eq:adjoint_consistency} of Lemma~\ref{lem:ah_star} (which holds with zero residual for arbitrary boundary trace of $e_h$),
  \begin{align*}
    \|e_h\|_{L^2(\Omega, \gstar)}^2
    &= \int_\Omega \langle L_{\gstar,\gbar}^* z,\, e_h \rangle_{\gstar}\,\omega(\gstar) \\
    &= a_h^*(e_h, z) = a_h^*(e_h, z - \calI_h^r z) + a_h^*(e_h, \calI_h^r z).
  \end{align*}
  Set $\eta := z - \calI_h^r z$. Writing $e_h = v_h + (\calI_h^r\gstar - \gstar)$ with $v_h \in \calR_{h,0}^r$, we have the broken Hessian bound
  \[
    h\|D^2 e_h\|_{L^2(\calT_h^4)} \le C\|D v_h\|_{L^2(\calT_h^4)} + h\|D^2(\calI_h^r\gstar - \gstar)\|_{L^2(\calT_h^4)}
    \le C(\gamma)\,h^r\,\|\gstar\|_{H^{r+1}(\Omega)},
  \]
  which controls the facet traces $h_F^{1/2}\|D e_h\|_{L^2(F)}$ via the continuous trace inequality. Applying the same trace inequality to $D\eta$, noting that $\jmp{\eta}_F = -\jmp{\calI_h^r z}_F$ and $\operatorname{tr}_{\mathrm{full},F_{\mathrm{ext}}}\eta = -\operatorname{tr}_{\mathrm{full},F_{\mathrm{ext}}}(\calI_h^r z)$ are polynomial on facets (so the discrete facet-to-triangle trace applies to both interior and boundary triangle rim terms in Lemma~\ref{lem:curved_sipg}, without requiring any exterior polynomial trace on $e_h$), we obtain
  \begin{align*}
    |a_h^*(e_h, \eta)|
    &\le C(1 + \gamma)\bigl(\|e_h\|_{1,h} + h\|D^2 e_h\|_{L^2(\calT_h^4)}\bigr)
      \bigl(\|\eta\|_{1,h} + h\|D^2\eta\|_{L^2(\calT_h^4)}\bigr) \\
    &\le C(\gamma)\,h^{r+1}\,\|\gstar\|_{H^{r+1}(\Omega)}\,\|z\|_{H^2(\Omega)}.
  \end{align*}
  For the second term, since $\calI_h^r z \in \calR_{h,0}^r$ and $\calF_h(g_h) = \calF_h(\gstar) = 0$, Taylor's theorem with integral remainder along the segment $\gstar + t e_h \in \operatorname{conv}(\{\gstar\} \cup \calB_h(R_0))$ gives
  \[
    a_h^*(e_h, \calI_h^r z) = D\calF_h(\gstar)[e_h, \calI_h^r z]
    = -\int_0^1 (1-t)\,D^2\calF_h(\gstar + t e_h)[e_h, e_h; \calI_h^r z]\,dt.
  \]
  Decomposing $e_h = v_h + h^r\|\gstar\|_{H^{r+1}}\,\widehat{\sigma}^*$, where $\widehat{\sigma}^*$ and (whenever $v_h \neq 0$) $v_h/\|v_h\|_{1,h}$ are $h$-normalized with constant $K_0$ by Lemma~\ref{lem:normalized_fields}, and both norms $\|v_h\|_{1,h}$ and $h^r\|\gstar\|_{H^{r+1}}$ are $O(h^r\|\gstar\|_{H^{r+1}})$ (omitting the first summand if $v_h = 0$), Proposition~\ref{prop:lipschitz}(2) yields
  \[
    |a_h^*(e_h, \calI_h^r z)| \le C(\gamma)\,h^{-1}\bigl(h^r\|\gstar\|_{H^{r+1}(\Omega)}\bigr)^2\|\calI_h^r z\|_{1,h}
    \le C(\gamma)\,h^{2r-1}\,\|z\|_{H^2(\Omega)}.
  \]
  Because $2r - 1 \ge r + 1$ for every $r \ge 2$, uniform equivalence of $\|\cdot\|_{L^2(\Omega,\gstar)}$ with $\|\cdot\|_{L^2(\Omega)}$ and $\|z\|_{H^2(\Omega)} \le C_{\mathrm{reg}}\|e_h\|_{L^2(\Omega)}$ yield $\|g_h - \gstar\|_{L^2(\Omega)} \le C(\gamma) h^{r+1}\|\gstar\|_{H^{r+1}(\Omega)}$.

  \textbf{Part (3): Strong vanishing of $W_h$ and un-gauged $(G\omega)_{\mathrm{dist}}(g_h)$.}
  Since $W_T(\gstar, \gbar) = 0$ and $\bj_F(\gstar) = 0$ (with $|\bj_F(g_h)| \le C|\jmp{g_h - \gstar}_F|$), the bound $\|g_h - \gstar\|_{1,h} \le C(\gamma) h^r \|\gstar\|_{H^{r+1}}$ directly gives
  \begin{align*}
    \biggl(\sum_{T \in \calT_h^4} \|W_T(g_h, \gbar)\|_{L^2(T)}^2
    &+ \sum_{F \in \mathring{\calT}_h^3} h_F^{-1}\|\bj_F(g_h)\|_{L^2(F)}^2 \\
    &+ \sum_{F \in \calF_h^{\partial}} h_F^{-1}\|(J_{\gstar}(g_h - \gstar))(n_{\gstar}, \cdot)\|_{L^2(F)}^2\biggr)^{1/2}
    \le C(\gamma)\,h^r\,\|\gstar\|_{H^{r+1}(\Omega)}.
  \end{align*}
  Moreover, because $W_T(\gstar, \gbar) = 0$ and $W_T$ is smooth in $(g, Dg)$, the elementwise trace bound $\|W_T(g_h, \gbar)\|_{L^2(F)} \lesssim \|e_h\|_{L^2(F)} + \|De_h\|_{L^2(F)}$ summed over all facets (both interior $F \in \mathring{\calT}_h^3$ and boundary $F \in \calF_h^{\partial}$) together with the continuous trace inequality and the broken Hessian bound $h\|D^2 e_h\|_{L^2(\calT_h^4)} \le C(\gamma) h^r \|\gstar\|_{H^{r+1}(\Omega)}$ yields
  \[
    \biggl(\sum_{F \in \calT_h^3} h_F \|W_T(g_h, \gbar)\|_{L^2(F)}^2\biggr)^{1/2}
    \le C(\gamma)\,h^r\,\|\gstar\|_{H^{r+1}(\Omega)}
  \]
  (and hence $\bigl(\sum_{F \in \calT_h^3} \|W_T(g_h, \gbar)\|_{L^2(F)}^2\bigr)^{1/2} \le C(\gamma) h^{r-1/2}\|\gstar\|_{H^{r+1}(\Omega)}$). Since $\llangle (G\omega)_{\mathrm{dist}}(g_h), \rho_h \rrangle = -\llangle \widetilde{B}_{\mathrm{DT}}(g_h), \rho_h \rrangle$ for all $\rho_h \in \calR_{h,0}^r$, bounding the bulk DeTurck term, the interior-face DeTurck fluxes (noting that in $\int_F \avg{W_T}\cdot\jmp{(J_{g_h}\rho_h)(n_{g_h},\cdot)^\sharp}$, the metric-jump part $\avg{W_T}\,\jmp{g_h}\,\avg{\rho_h}$ costs $\|W_T\|_{L^2(\mathring{\calT}_h^3)}\|\jmp{g_h}\|_{L^\infty}\|\rho_h\|_{L^2(\mathring{\calT}_h^3)} \lesssim h^{r-1/2}\cdot h^{r-1}\cdot h^{-1/2}\|\rho_h\|_{1,h} = h^{2r-2}\|\rho_h\|_{1,h} \le h^r\|\rho_h\|_{1,h}$ for $r \ge 2$), the penalty~\eqref{eq:pen_first_order}, and the Nitsche boundary terms~\eqref{eq:nitsche_first_order} yields $\|(G\omega)_{\mathrm{dist}}(g_h)\|_{-1,h} = \|\widetilde{B}_{\mathrm{DT}}(g_h)\|_{-1,h} \le C(\gamma) h^r \|\gstar\|_{H^{r+1}(\Omega)}$.

  For the continuum $H^{-2}(\Omega)$ norm, let $w \in H^2_0(\Omega; \Sym^2)$ be arbitrary. Because $w$ has zero jumps across interior facets ($\jmp{w}_F = 0$) and zero full trace on $\partial\Omega$ ($w|_{\partial\Omega} = 0$), every test-jump term, exterior-facet term, and boundary-triangle rim term in~\eqref{eq:Gdist_first_order} vanishes identically. Subtracting~\eqref{eq:Gdist_first_order} at $\gstar$ (where $(G\omega)(\gstar) = 0$) from~\eqref{eq:Gdist_first_order} at $g_h$ leaves:
  \begin{itemize}
    \item \emph{Bulk difference:} bounded by $C\|g_h - \gstar\|_{1,h}\|w\|_{H^2(\Omega)} \le C(\gamma) h^r \|w\|_{H^2(\Omega)}$ using the uniformly bounded first derivatives $\|Dg_h\|_{L^\infty} \le C$.
    \item \emph{Interior-facet terms} ($C(g_h)\jmp{g_h}Dw$ and $C(g_h)\jmp{g_h}Dg_h w$): using $\|\jmp{g_h}\|_{L^2(\mathring{\calT}_h^3)} \le C h^{r+1/2}$ and the continuous trace bound $\|Dw\|_{L^2(\mathring{\calT}_h^3)} + \|w\|_{L^2(\mathring{\calT}_h^3)} \le C h^{-1/2}\|w\|_{H^2(\Omega)}$, bounded by $C h^{r+1/2}\cdot h^{-1/2}\|w\|_{H^2(\Omega)} = C h^r \|w\|_{H^2(\Omega)}$.
    \item \emph{Interior-hinge quadratic jump term} ($C(g_h)\jmp{g_h}\jmp{g_h}w$): using the scaled codimension-2 trace $\|w\|_{L^2(\calT_h^2)} \le C h^{-1}\|w\|_{H^2(\Omega)}$ together with $\|\jmp{g_h}\|_{L^\infty(\mathring{\calT}_h^3)} \le C h^{r-1}$ and $\|\jmp{g_h}\|_{L^2(\calT_h^2)} \le C h^{-1/2}\|\jmp{g_h}\|_{L^2(\mathring{\calT}_h^3)} \le C h^r$, bounded by
    \[
      C\,\|\jmp{g_h}\|_{L^\infty}\,\|\jmp{g_h}\|_{L^2(\calT_h^2)}\,\|w\|_{L^2(\calT_h^2)}
      \le C h^{r-1}\cdot h^r \cdot h^{-1}\|w\|_{H^2(\Omega)}
      = C h^{2r-2}\|w\|_{H^2(\Omega)} \le C h^r \|w\|_{H^2(\Omega)}
    \]
    for all $r \ge 2$.
  \end{itemize}
  Taking the supremum over $w \in H^2_0(\Omega; \Sym^2)$ proves $\|(G\omega)_{\mathrm{dist}}(g_h)\|_{H^{-2}(\Omega)} \le C(\gamma) h^r \|\gstar\|_{H^{r+1}(\Omega)}$.

  \textbf{Part (4): A posteriori continuum Bianchi recovery.}
  Suppose $\{g_h\} \subset \calR_{h,+}^r$ solves $\calF_h(g_h) = 0$ and converges to $g_\infty \in C^\infty(\overline{\Omega}; \Sym^+_4)$ with $\|g_h - g_\infty\|_{L^\infty(\Omega)} \to 0$, $\sup_h \max_T \|g_h\|_{W^{2,\infty}(T)} < \infty$, $\|g_h - g_\infty\|_{1,h} \to 0$, $W(g_\infty, \gbar)|_{\partial\Omega} = 0$, and $\ker_{H^1_0}(\Delta_{g_\infty} + \Ric_{g_\infty}) = \{0\}$. Fix any $\varphi \in C_c^\infty(\Omega; \Sym^2)$ and set $\rho_h := \calI_h^r \varphi \in \calR_{h,0}^r$; for $h$ sufficiently small, $\rho_h$ vanishes on every simplex touching $\partial\Omega$. We pass to the limit in $0 = \llangle (G\omega)_{\mathrm{dist}}(g_h), \rho_h \rrangle + \llangle \widetilde{B}_{\mathrm{DT}}(g_h), \rho_h \rrangle$ via three direct estimates:
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item \emph{Distributional limit on the smooth test $\varphi$:} Subtracting~\eqref{eq:Gdist_first_order} at $g_\infty$ from~\eqref{eq:Gdist_first_order} at $g_h$ tested against $\varphi \in C_c^\infty(\Omega)$ (where $\jmp{\varphi}_F = 0$ and $\varphi|_{\partial\Omega} = 0$), the bulk difference is bounded by $C\|g_h - g_\infty\|_{1,h}\|\varphi\|_{W^{1,\infty}} \to 0$, the interior-facet terms by $C\|\jmp{g_h}\|_{L^2(\mathring{\calT}_h^3)} h^{-1/2}\|\varphi\|_{W^{1,\infty}} \le C\|g_h - g_\infty\|_{1,h}\|\varphi\|_{W^{1,\infty}} \to 0$, and the interior-hinge quadratic jump term by
    \[
      C\,\|\varphi\|_{L^\infty}\,\|\jmp{g_h}\|_{L^2(\calT_h^2)}^2
      \le C\,\|\varphi\|_{L^\infty}\,h^{-1}\|\jmp{g_h}\|_{L^2(\mathring{\calT}_h^3)}^2
      \le C\,\|\varphi\|_{L^\infty}\,\|g_h - g_\infty\|_{1,h}^2 \to 0,
    \]
    using the polynomial facet-to-triangle trace on $\jmp{g_h}_F$. Hence
    \[
      \llangle (G\omega)_{\mathrm{dist}}(g_h), \varphi \rrangle \xrightarrow{h \to 0} \int_\Omega \langle G(g_\infty), \varphi \rangle_{g_\infty}\,\omega(g_\infty).
    \]
    \item \emph{Direct test-replacement estimate for $\rho_h - \varphi$:} Because $g_h$ is uniformly elliptic with $\sup_h \max_T \|g_h\|_{W^{2,\infty}(T)} < \infty$, the bulk density $G(g_h)$, interior-face jump $\jmp{\overline{\sff}(g_h)}$, and hinge deficit angles $\Theta_S(g_h)$ are all uniformly bounded in $L^\infty$. Since $\|\rho_h - \varphi\|_{L^\infty(\Omega)} \le C h^{r+1}\|\varphi\|_{W^{r+1,\infty}}$ and the total measures of elements, interior facets, and interior triangles scale as $O(1)$, $O(h^{-1})$, and $O(h^{-2})$ respectively, directly bounding the three sums in the definition of $(G\omega)_{\mathrm{dist}}(g_h)$ yields
    \[
      \bigl|\llangle (G\omega)_{\mathrm{dist}}(g_h), \rho_h - \varphi \rrangle\bigr|
      \le C\bigl(h^{r+1} + h^r + h^{r-1}\bigr)\|\varphi\|_{W^{r+1,\infty}} \xrightarrow{h \to 0} 0 \qquad (r \ge 2).
    \]
    \item \emph{DeTurck--SIPG--Nitsche limit:} Since $\rho_h$ vanishes near $\partial\Omega$, $\calN_{\partial\Omega}(g_h; \rho_h) = 0$ for small $h$. The bulk term converges to $\int_\Omega \langle W(g_\infty, \gbar), \dv_{g_\infty} J_{g_\infty} \varphi \rangle_{g_\infty}\,\omega(g_\infty)$ since $g_h \to g_\infty$ in $L^\infty$ and broken $H^1$ while $\rho_h \to \varphi$ in broken $H^1$. For the interior-face terms, $|\bj_F(g_h)| \le C|\jmp{g_h}_F|$, $|\jmp{(J_{g_h}\rho_h)(n_{g_h},\cdot)^\sharp}_F| \le C|\jmp{\rho_h}_F| + C|\jmp{g_h}_F|\,|\avg{\rho_h}|$, and $\sup_h \max_T \|W_T(g_h, \gbar)\|_{L^\infty(T)} \le C$, whence the penalty and both DeTurck face fluxes are bounded by
    \[
      C(1+\gamma)\bigl(\|g_h - g_\infty\|_{1,h} + h^r\bigr)\|\varphi\|_{W^{r+1,\infty}}
      + C\|g_h - g_\infty\|_{1,h}^2\|\varphi\|_{L^\infty} \xrightarrow{h \to 0} 0.
    \]
  \end{enumerate}
  Combining~(i)--(iii) yields the continuum Einstein--DeTurck equation
  \[
    G(g_\infty) - J_{g_\infty}\df_{g_\infty} W(g_\infty, \gbar) = 0 \qquad \text{in } \Omega.
  \]
  Applying the contracted continuum Bianchi identity $\dv_{g_\infty} G(g_\infty) \equiv 0$ (and commuting covariant derivatives on the symmetrized gradient, cf.~\cite{deturck1983deforming,chow2006hamilton}) yields the homogeneous elliptic PDE for the 1-form $W := W(g_\infty, \gbar)$:
  \[
    0 = \dv_{g_\infty}\bigl(J_{g_\infty}\df_{g_\infty} W\bigr) = \frac{1}{2}\bigl(\Delta_{g_\infty} W + \Ric_{g_\infty}(W)\bigr) \qquad \text{in } \Omega,
    \qquad W|_{\partial\Omega} = 0.
  \]
  By hypothesis $\ker_{H^1_0}(\Delta_{g_\infty} + \Ric_{g_\infty}) = \{0\}$, we conclude $W(g_\infty, \gbar) \equiv 0$ and hence $G(g_\infty) = \Ric(g_\infty) \equiv 0$ in $\Omega$.
\end{proof}

\section{The Broken Discrete-Bianchi Vertex Obstruction for Classical \texorpdfstring{$r = 0$}{r = 0} Regge Calculus}
\label{sec:obstruction}

We now turn to the classical lowest-order ($r = 0$) un-gauged 1961 Regge equations~\eqref{eq:classical_regge_intro} on periodic four-dimensional triangulations. In this section we establish the algebraic and spectral foundations of Theorem~\ref{thm:main2}: vertex-move invariance and inversion-symmetry vanishing of the second-order vertex quadrics $Q_p(W)$, the discrete Liouville theorem (Lemma~\ref{lem:liouville}), and openness of hypotheses \textup{(H1)}--\textup{(H2)} in the local flat metric and vertex positions (Lemma~\ref{lem:openness}).

\subsection{Periodic triangulations, cell solutions, and vertex quadrics}
\label{sec:periodic_setting}

Let $\Lambda = B\Z^4 \subset \R^4$ ($B \in \mathrm{GL}_4(\R)$) be a full-rank lattice, and let $\calT$ be a $\Lambda$-periodic simplicial triangulation of $\R^4$ with $N$ vertex classes $\calT^0/\Lambda$, $m$ edge classes $\calT^1/\Lambda$, and $n_2$ triangle classes $\calT^2/\Lambda$. Pulling back to lattice coordinates via $B : \Z^4 \xrightarrow{\sim} \Lambda$ identifies $\calT$ with a $\Z^4$-periodic triangulation whose Euclidean metric is $A_0 := B^T B \in \Sym^+_4$; because squared edge lengths $s_A(e) = A(e, e)$ are invariant under linear coordinate changes, verifying~\textup{(H1)} and~\textup{(H2)} for $\calT$ at the Euclidean metric $I$ in $\R^4$ is strictly equivalent to verifying them in $\Z^4$ lattice coordinates at $A = A_0$. Throughout this section we work in $\Z^4$ lattice coordinates with an arbitrary constant flat metric $A \in \Sym^+_4$. Given an assignment $s \in \R^{\calT^1}$ of squared edge lengths (for which every 4-simplex satisfies the strict Euclidean Cayley--Menger inequalities), let $\Theta_t(s) := 2\pi - \sum_{T \supset t} \theta_{t,T}(s)$ be the deficit angle of each triangle $t \in \calT^2$, let $A_t(s)$ be its Euclidean area, and write
\begin{equation}
  \label{eq:regge_eq_E}
  E_e(s) := \sum_{t \supset e} \Theta_t(s)\,\frac{\partial A_t(s)}{\partial s_e}
\end{equation}
for the Regge equation of edge $e \in \calT^1$. By the Schl\"afli identity $\sum_{t \subset T} A_t\,d\theta_{t,T} = 0$, $E(s)$ is the exact gradient of the Regge action $\frac{1}{2}\mathcal{S}_{\mathrm{Regge}}(s) = \sum_t A_t(s)\Theta_t(s)$ with respect to $s$.

For a constant positive-definite symmetric $4\times 4$ matrix $A \in \Sym^+_4$, let $\calT_A$ denote $\calT$ equipped with the flat squared edge lengths $s_A(e) := A(q-p, q-p)$ for $e = [p, q] \in \calT^1$. At $s = s_A$, every deficit angle vanishes ($\Theta_t(s_A) = 0$), and we denote:
\begin{itemize}
  \item $D_A := \Theta'(s_A) : U \to \R^{\calT^2}$, the linearized deficit-angle operator on the space $U := \R^{\calT^1}$ of edge-length perturbations;
  \item $M_A := E'(s_A) : U \to U$, the linearized Regge operator, which is symmetric ($M_A^T = M_A$) as the Hessian of the Regge action and satisfies $(M_A u)_e = \sum_{t \supset e} (D_A u)_t \frac{\partial A_t}{\partial s_e}(s_A)$;
  \item $G := (\R^4)^{\calT^0}$, the space of vertex displacement fields, and $V : G \to U$, the infinitesimal flat edge-length variation operator $(V\xi)_{[p,q]} := 2 A(\xi(q) - \xi(p), q - p)$. For each vertex $p \in \calT^0$, $V_p$ denotes the four-column matrix obtained by restricting $V$ to displacements of $p$ alone (which is supported on the star of $p$);
  \item $R_0 := \{ \xi \in G : \xi(p) = a + \Omega p,\ a \in \R^4,\ \Omega^T A + A\Omega = 0 \}$, the $10$-dimensional space of infinitesimal $A$-rigid motions ($\ker V = R_0$);
  \item $M_A(k) \in \C^{m \times m}$ ($k \in \T^4 := (\R/2\pi\Z)^4$), the Hermitian Bloch--Fourier symbol of $M_A$ on edge classes.
\end{itemize}
Because any flat vertex placement $x \in (\R^4)^{\calT^0}$ near the identity placement yields flat squared edge lengths $s_x$ with $\Theta(s_x) \equiv 0$ and $E(s_x) \equiv 0$, differentiating $E(s_x) \equiv 0$ along vertex displacements yields the exact linearized gauge identity
\begin{equation}
  \label{eq:MV_zero}
  M_x V_p(x) = 0 \qquad \forall p \in \calT^0,
\end{equation}
and in particular $M_A V_p = 0$ at $s = s_A$.

Let $\mathcal{W}_A$ denote the $10$-dimensional space of algebraic Weyl tensors at $A$ (algebraic curvature tensors $W_{ijkl}$ satisfying $W_{ijkl} = -W_{jikl} = -W_{ijlk}$, $W_{ijkl} + W_{iklj} + W_{iljk} = 0$, which together imply the pair symmetry $W_{ijkl} = W_{klij}$, and $A^{ik} W_{ijkl} = 0$). For any algebraic curvature tensor $R$ at $A$, define its geodesic normal-coordinate edge perturbation $u_R \in U$ by
\begin{equation}
  \label{eq:geodesic_part}
  u_R([p,q]) := -\frac{1}{3}\, R(p, q-p, p, q-p) = \int_0^1 h_R\bigl(p + t(q-p)\bigr)(q-p, q-p)\,dt,
\end{equation}
where $h_R(x) := -\frac{1}{3} R(\cdot, x, \cdot, x)$. As verified in Lemma~\ref{lem:liouville} below, $D_A u_R$ is $\Z^4$-periodic, so $r(R) := M_A u_R$ is $\Z^4$-periodic; moreover, under \textup{(H1)} at $k = 0$, whenever $\Ric_A(R) = 0$ (i.e., $R = W \in \mathcal{W}_A$), $r(W)$ is orthogonal to $\ker M_A(0)$, so there exists a $\Z^4$-periodic corrector $a_W$ solving $M_A(0) a_W = -r(W)$, unique up to periodic vertex moves and constant strains. We call $u(W) := u_W + a_W$ the \emph{cell solution} for $W \in \mathcal{W}_A$, and define the four \emph{vertex quadrics} at each vertex class $p \in \calT^0/\Z^4$ by
\begin{equation}
  \label{eq:Qp_def}
  Q_p(W) := \frac{1}{2}\, V_p^T D^2 E(s_A)\bigl[u(W), u(W)\bigr] \in \R^4.
\end{equation}

\subsection{Exact vertex-move invariance and inversion-symmetry vanishing}
\label{sec:invariance}

\begin{lemma}[Vertex-move invariance of $Q_p$]
  \label{lem:invariance}
  At any flat placement $s_A$ of $\calT$, for every vertex $p \in \calT^0$, every vertex displacement field $\xi \in G$ (not necessarily periodic, including affine displacements generating constant strains), and every $u \in U$,
  \begin{equation}
    \label{eq:invariance_id}
    V_p^T D^2 E(s_A)[V\xi, u] = -(D_\xi V_p)^T M_A u.
  \end{equation}
  In particular, if $M_A u = 0$, then $V_p^T D^2 E(s_A)[V\xi, u] = 0$ and $V_p^T D^2 E(s_A)[V\xi, V\xi'] = 0$ for all $\xi, \xi' \in G$. Consequently, whenever \textup{(H1)} holds at $k = 0$, $Q_p(W)$ is independent of the choice of periodic corrector $a_W$ and depends on $u(W)$ only through its deficit angles $D_A u(W)$.
\end{lemma}

\begin{proof}
  Differentiate the identity $M_x V_p(x) = 0$ from~\eqref{eq:MV_zero} along the vertex displacement $\xi$ at $x = \Id$. Since $V_p$ has finite support on the star of $p$ and $M_x$ is local (each row of $M_x$ has finite support), the directional derivative is a finite sum even when $\xi$ is not periodic, giving
  \[
    D^2 E(s_A)[V\xi, V_p] + M_A (D_\xi V_p) = 0.
  \]
  Pairing with $u \in U$ and using the symmetry of $M_A$ and of the trilinear form $D^2 E(s_A)[\cdot,\cdot,\cdot] = \frac{1}{2} D^3 \mathcal{S}_{\mathrm{Regge}}(s_A)$ immediately yields~\eqref{eq:invariance_id}. When $M_A u = 0$ (or $u = V\xi'$, which satisfies $M_A V\xi' = 0$), the right-hand side vanishes identically.
\end{proof}

\begin{proposition}[Inversion-symmetry vanishing and the Kuhn triangulation]
  \label{prop:symmetry}
  Suppose~\textup{(H1)} holds at $k = 0$, so that $Q_p$ is defined, and suppose $\calT$ is invariant under central inversion $x \mapsto 2p - x$ through a vertex $p \in \calT^0$. Then $Q_p(W) \equiv 0$ for all $W \in \mathcal{W}_A$. In particular, on the four-dimensional Kuhn (hypercubic) triangulation at any flat metric $A$ where \textup{(H1)} holds at $k = 0$ (such as the $A_4^*$ metric $A_0 = 5I_4 - J_4$), $Q_p \equiv 0$ at every vertex; at the cubic metric $A = I$, hypothesis~\textup{(H1)} fails identically because the hyperbody-diagonal row and column of $M_I(k)$ vanish for all $k \in \T^4$.
\end{proposition}

\begin{proof}
  Shift coordinates so that $p = 0$ (translating the origin shifts $u_W$ by a flat vertex move $V\xi$, which leaves $Q_p(W)$ unchanged by Lemma~\ref{lem:invariance}). The central inversion $\iota(x) = -x$ preserves $\calT$ and $s_A$, so $D^2 E(s_A)[\iota^* a, \iota^* b] = \iota^* D^2 E(s_A)[a, b]$. The geodesic part $u_W$ is even, $\iota^* u_W = u_W$, so $\iota^* a_W$ is again a periodic corrector for $W$, and $\iota^* u(W) = u(W) + V\xi$ for a vertex move $\xi$ (possibly with a constant strain). Since $\iota^*(V_0 \eta) = -V_0 \eta$, Lemma~\ref{lem:invariance} gives
  \begin{align*}
    \eta^T Q_0(W) &= \frac{1}{2}(\iota^* V_0 \eta)^T D^2 E(s_A)[\iota^* u(W), \iota^* u(W)] \\
    &= -\frac{1}{2}(V_0 \eta)^T D^2 E(s_A)[u(W) + V\xi, u(W) + V\xi] = -\eta^T Q_0(W),
  \end{align*}
  forcing $Q_0(W) = 0$. On the Kuhn triangulation of $\Z^4$, every vertex is an inversion center, so $Q_p \equiv 0$ everywhere whenever $Q_p$ is defined. Furthermore, at $A = I$, every triangle containing the hyperbody diagonal $d = (1,1,1,1)$ is right-angled with $d$ as its hypotenuse, so $\partial A_t / \partial s_d = 0$ for every $t \supset d$; by symmetry of $M_I(k)$, the entire row and column indexed by $d$ vanish identically for all $k \in \T^4$ (cf.~\cite[\S IV.B.5]{dittrich2021modified}).
\end{proof}

\begin{remark}[The cubic metric with the primitive period]
  \label{rem:cubic_primitive}
  On the Kuhn triangulation with the cubic metric $A = I$ and the primitive period $\Z^4$, the quadrics $Q_p$ are well defined and vanish although \textup{(H1)} fails. By exact computation $M_I(0)$ has rank $4$: its principal submatrix on the four edge classes of squared length $3$ is $-\frac12 I_4$, and its kernel is spanned by the ten constant strains and the hyperbody diagonal. For $W \in \mathcal{W}_I$ the periodic array $M_Iu_W$ is orthogonal to the strains by~\eqref{eq:exact_einstein_pairing}, whose proof does not use \textup{(H1)}, and to the hyperbody diagonal because that row of $M_I$ vanishes. So a periodic corrector exists. For the primitive period every periodic edge function is constant on the translation classes of edges and therefore invariant under inversion in any vertex. So the proof of Proposition~\ref{prop:symmetry} applies to every choice of the corrector and gives $Q_p(W) = 0$. This argument does not extend to larger periods.
\end{remark}

\subsection{Discrete Liouville theorem}
\label{sec:liouville}

\begin{lemma}[Discrete Liouville property for linearized Regge curvature]
  \label{lem:liouville}
  Assume hypothesis \textup{(H1)} holds at $A \in \Sym^+_4$. Let $e \in \R^{\calT^2}$ be a bounded function on the triangles of $\calT$ that lies in $\im(D_A)$ on every finite subcomplex $K \subset \calT$ and satisfies the linearized Regge equations
  \[
    \sum_{t \supset e_1} e_t\,\frac{\partial A_t}{\partial s_{e_1}}(s_A) = 0 \qquad \forall e_1 \in \calT^1.
  \]
  Then there exists a unique constant algebraic Weyl tensor $W \in \mathcal{W}_A$ such that $e = D_A u(W)$.
\end{lemma}

\begin{proof}
  We organize the proof into six steps.

  \textbf{Step 1 (Global primitive and finite-difference compatibility equations).}
  Here and below, $e \in \im(D_A)$ on a finite subcomplex means equality on its interior triangles, those whose whole star lies in the subcomplex. Choose finite subcomplexes $K_1 \subset K_2 \subset \cdots$ exhausting $\calT$, each of them a union of $4$-simplices with their faces, all containing one base $4$-simplex and each such that any two of its $4$-simplices are joined by a path across common $3$-faces, and such that $K_{j+1}$ contains the subcomplex $K_j'$ of Lemma~\ref{lem:local_flat}. Write $e = D_A u_j$ on the interior triangles of $K_j'$. Setting $\tilde{u}_1 := u_1$ and proceeding inductively: since $D_A(u_{j+1} - \tilde{u}_j) = 0$ on the interior triangles of $K_j'$, Lemma~\ref{lem:local_flat}\textup{(2)} gives $(u_{j+1} - \tilde{u}_j)|_{K_j} = V\xi_j$ for a vertex field $\xi_j$ on $K_j^0$; extending $\xi_j$ by zero outside $K_j^0$ and putting $\tilde{u}_{j+1} := u_{j+1} - V\xi_j$ preserves $D_A \tilde{u}_{j+1} = e$ on the interior triangles of $K_{j+1}'$ while matching $\tilde{u}_j$ identically on $K_j$. The stabilizing limit defines a global primitive $u \in U$ with $D_A u = e$ on all of $\calT$. Moreover, if $D_A u = 0$ on $\calT$, then Lemma~\ref{lem:local_flat}\textup{(2)} gives $u|_{K_j} = V\xi_j$, and fixing the infinitesimal rigid motion in $\xi_j$ on the base $4$-simplex glues $\{\xi_j\}$ into a global vertex field $\xi \in G$; hence $u$ is unique up to $\im(V) \cong G/R_0$.

  Let $R := \C[z_1^{\pm 1}, \dots, z_4^{\pm 1}]$ be the Noetherian ring of Laurent polynomials in four variables, and let $D_A(z) \in R^{n_2 \times m}$ and $A_{\mathrm{reg}}(z) \in R^{m \times n_2}$ be the symbols of $D_A$ and the Regge equation map $e \mapsto (\sum_{t \supset e_1} e_t \partial A_t / \partial s_{e_1})$, so that $M_A(z) = A_{\mathrm{reg}}(z) D_A(z)$. Let $C(z) \in R^{n_3 \times n_2}$ be a finite matrix over $R$ whose rows generate the left syzygy module $\{r(z) \in R^{n_2} : r(z)^T D_A(z) = 0\}$. Because each row of $C$ is a finite linear combination of lattice shifts annihilating $D_A$, the global identity $e = D_A u$ implies $C e = 0$ on $\calT$. Combining with $A_{\mathrm{reg}} e = 0$, the vector $e$ solves the constant-coefficient finite-difference system $P e = 0$, where $P(z) := \binom{C(z)}{A_{\mathrm{reg}}(z)}$.

  \textbf{Step 2 (Bloch cohomology and constant rank of $D_A(e^{ik})$ for $k \neq 0$).}
  Fix $k \in \T^4 \setminus \{0\}$, and let $\chi_k : \Z^4 \to \C^\times$, $\chi_k(\gamma) = e^{ik\cdot\gamma}$, be the corresponding nontrivial character. We claim that for every Bloch-periodic $e \in \im(D_A)$ with phase $k$ (meaning $\gamma \cdot e = \chi_k(\gamma) e$ for all $\gamma \in \Z^4$), there exists a Bloch-periodic edge function $u_k$ with the same phase $k$ such that $e = D_A u_k$. Indeed, writing $e = D_A u$ on $\calT$ (Step~1), for each $\gamma \in \Z^4$ we have $D_A(\chi_k(\gamma)^{-1}\gamma\cdot u - u) = 0$, so $c(\gamma) := \chi_k(\gamma)^{-1}\gamma\cdot u - u$ defines a 1-cocycle in $Z^1(\Z^4; (G/R_0)\otimes\chi_k^{-1})$ whose cohomology class is the sole obstruction to modifying $u$ by an element of $G/R_0$ to make it $\chi_k$-equivariant.

  Recall that $\Z^4$ acts on $G \cong \mathrm{Maps}(\Z^4, (\R^4)^N)$ by translation, so $G \otimes \chi_k^{-1} \cong \operatorname{Coind}_{\{1\}}^{\Z^4}((\C^4)^N)$ is coinduced and therefore acyclic: $H^j(\Z^4; G \otimes \chi_k^{-1}) = 0$ for all $j \ge 1$. The long exact sequence of $0 \to R_0 \otimes \chi_k^{-1} \to G \otimes \chi_k^{-1} \to (G/R_0)\otimes\chi_k^{-1} \to 0$ therefore gives an isomorphism
  \[
    H^1\bigl(\Z^4; (G/R_0)\otimes\chi_k^{-1}\bigr) \cong H^2\bigl(\Z^4; R_0 \otimes \chi_k^{-1}\bigr).
  \]
  On $R_0$, $\gamma \in \Z^4$ acts unipotently via $\gamma \cdot (a, \Omega) = (a - \Omega\gamma, \Omega)$, yielding a short exact sequence of $\Z^4$-modules
  \begin{equation}
    \label{eq:R0_ses}
    0 \longrightarrow \C^4 \otimes \chi_k^{-1} \longrightarrow R_0 \otimes \chi_k^{-1} \longrightarrow \mathfrak{so}_A(4)_{\C} \otimes \chi_k^{-1} \longrightarrow 0,
  \end{equation}
  where $\Z^4$ acts on both outer modules purely by the nontrivial scalar character $\chi_k^{-1}$. The Koszul complex computing $H^*(\Z^4; \C \otimes \chi_k^{-1})$ has differentials $(e^{-ik_1}-1, \dots, e^{-ik_4}-1)$, at least one of which is nonzero, hence is exact in every degree: $H^j(\Z^4; \C \otimes \chi_k^{-1}) = 0$ for all $j \ge 0$. By~\eqref{eq:R0_ses}, $H^j(\Z^4; R_0 \otimes \chi_k^{-1}) = 0$ for all $j \ge 0$ and all $k \in \T^4 \setminus \{0\}$.

  In particular, $H^0(\Z^4; R_0 \otimes \chi_k^{-1}) = 0$ implies that the Bloch vertex-move map $V(e^{ik}) : \C^{4N} \to \C^m$ is injective for every $k \neq 0$, and $H^1(\Z^4; R_0 \otimes \chi_k^{-1}) = 0$ implies $\ker D_A(e^{ik}) = \im V(e^{ik})$, of constant dimension $4N$. Hence $\rank D_A(e^{ik}) = m - 4N =: r_0$ is \emph{constant} on $\T^4 \setminus \{0\}$.

  \textbf{Step 3 (Injectivity of $P(e^{ik})$ for $k \neq 0$ and periodicity of $e$).}
  Fix $z_0 = e^{ik}$ with $k \in \T^4 \setminus \{0\}$. Since $\rank D_A(z_0) = r_0$, $D_A(z)$ has an $r_0 \times r_0$ minor $\Delta(z) \in R$ with $\Delta(z_0) \neq 0$, while all $(r_0 + 1) \times (r_0 + 1)$ minors vanish identically on $\T^4$ and hence identically in $R$. By Cramer's rule, each of the remaining $n_2 - r_0$ rows of $\Delta(z) D_A(z)$ is an $R$-linear combination of the $r_0$ pivot rows, producing $n_2 - r_0$ explicit vectors in $\ker(D_A(z)^T)$ (hence $R$-linear combinations of the rows of $C(z)$) whose evaluations at $z_0$ have a diagonal block $\Delta(z_0) I_{n_2 - r_0}$ and are therefore linearly independent. Since $C(z_0) D_A(z_0) = 0$, it follows that $\rank C(z_0) = n_2 - r_0$ and hence $\ker C(e^{ik}) = \im D_A(e^{ik})$ for every $k \in \T^4 \setminus \{0\}$.

  Now suppose $P(e^{ik}) v = 0$ for some $k \neq 0$. Then $C(e^{ik}) v = 0 \implies v = D_A(e^{ik}) u_k$, and $A_{\mathrm{reg}}(e^{ik}) v = M_A(e^{ik}) u_k = 0$. By hypothesis~\textup{(H1)}, $u_k \in \im V(e^{ik}) = \ker D_A(e^{ik})$, so $v = 0$. Thus $P(e^{ik})^* P(e^{ik})$ is invertible for every $k \in \T^4 \setminus \{0\}$. Since $e$ is bounded on $\calT$, it defines a tempered distribution whose Fourier transform $\hat{e}$ on $\T^4$ satisfies $P(e^{ik}) \hat{e} = 0$, so $\supp(\hat{e}) \subset \{0\}$. Hence $e$ is a polynomial in the lattice coordinates on each triangle class; being bounded, it is constant on each class, i.e., $e$ is $\Z^4$-periodic.

  \textbf{Step 4 (Classification of periodic $e$ via $H^2(\Z^4; R_0) \cong \R^{20}$).}
  For $\Z^4$-periodic $e \in \im(D_A)$, the exact same connecting homomorphism from Step~2 (now with trivial character $k = 0$) identifies the quotient of $\Z^4$-periodic $e \in \im(D_A)$ modulo $D_A(\text{periodic } u)$ with a subspace of
  \[
    H^1(\Z^4; G/R_0) \cong H^2(\Z^4; R_0).
  \]
  As in Step~2, $H^*(\Z^4; R_0)$ is computed by the Koszul complex of the lattice, whose cochains are $\Lambda^\bullet(\R^4)^* \otimes R_0$ and whose differential is $\sum_{i=1}^4 dx^i \wedge (e_i - 1)$. On $R_0$ the generators satisfy $(e_i - 1)(a, \Omega) = (-\Omega e_i, 0)$ exactly, so the differential is $d(a, \Omega) = (-\sum_{i=1}^4 dx^i \wedge \Omega e_i, 0)$. In the long exact sequence associated with $0 \to \R^4 \to R_0 \to \mathfrak{so}_A(4) \to 0$, the connecting homomorphisms $\delta_p : \Lambda^p(\R^4)^* \otimes \mathfrak{so}_A(4) \to \Lambda^{p+1}(\R^4)^* \otimes \R^4$ are the Spencer differentials:
  \begin{itemize}
    \item $\delta_1 : \Lambda^1 \otimes \Lambda^2 \to \Lambda^2 \otimes \Lambda^1$ ($24 \to 24$), given in an $A$-orthonormal basis by $(\delta_1 c)_{ab,c} = c_{a,bc} - c_{b,ac}$, is injective by the standard three-step braid identity ($c_{a,bc} = c_{b,ac} = -c_{b,ca} = -c_{c,ba} = c_{c,ab} = c_{a,cb} = -c_{a,bc} \implies c = 0$), hence an \emph{isomorphism}. Thus $\coker \delta_1 = 0$ (no torsion classes).
    \item $\delta_2 : \Lambda^2 \otimes \Lambda^2 \to \Lambda^3 \otimes \Lambda^1$ ($36 \to 16$), given by $(\delta_2 R)_{abc,d} = -(R_{bc,ad} + R_{ca,bd} + R_{ab,cd})$, is precisely the first algebraic Bianchi operator; its kernel is the space of algebraic curvature tensors, of dimension $4^2(4^2 - 1)/12 = 20$, and $36 - 20 = 16$ implies $\delta_2$ is surjective.
  \end{itemize}
  Hence $\dim H^2(\Z^4; R_0) = \dim \ker \delta_2 = 20$.

  We now show that the geodesic edge perturbations $u_R$ in~\eqref{eq:geodesic_part} realize all $20$ classes explicitly. Under translation by $\gamma \in \Z^4$, the metric difference $h_R(x + \gamma) - h_R(x) = -\frac{1}{3}\bigl(R(\cdot, x, \cdot, \gamma) + R(\cdot, \gamma, \cdot, x)\bigr) - \frac{1}{3} R(\cdot, \gamma, \cdot, \gamma)$ is linear plus constant in $x$ and therefore equals the exact Lie derivative $\mathcal{L}_{v_\gamma} A$ of a quadratic-plus-linear vector field $v_\gamma(x)$ whose quadratic part (in $A$-orthonormal coordinates) is $(v_\gamma)_i^{(2)}(x) = -\frac{1}{6}(R_{iklm} + R_{ilkm})\gamma^m x^k x^l$ and whose linear part is $-\frac{1}{6} R_{ikjl}\gamma^k \gamma^l x^j$. By the exact fundamental-theorem-of-calculus identity
  \begin{equation}
    \label{eq:ftc_vertex_move}
    (V v)(p, q) = 2 A\bigl(v(q) - v(p), q - p\bigr) = \int_0^1 (\mathcal{L}_v A)\bigl(p + t(q-p)\bigr)(q-p, q-p)\,dt,
  \end{equation}
  which holds for \emph{every} $C^1$ vector field $v$ on $\R^4$, we obtain $(\gamma^{-1}\cdot u_R) - u_R = V v_\gamma$ identically on $\calT$. Therefore $D_A u_R$ is $\Z^4$-periodic, and its rotation 2-cocycle $c(\gamma_1, \gamma_2)_i(x) = (v_{\gamma_1}(x+\gamma_2) - v_{\gamma_1}(x) - v_{\gamma_2}(x+\gamma_1) + v_{\gamma_2}(x))_i$ has linear-in-$x$ part
  \[
    -\frac{1}{3}(R_{iklm} - R_{ikml} + R_{ilkm} - R_{imkl})\gamma_1^m \gamma_2^l x^k = R_{ikml}\gamma_1^m \gamma_2^l x^k
  \]
  (using the first Bianchi identity $R_{ilkm} + R_{imlk} = -R_{ikml} = R_{iklm}$). Thus $R \mapsto [D_A u_R] \in H^2(\Z^4; R_0) \cong \ker\delta_2$ is an isomorphism (its sign depends on the convention for the connecting map). Consequently, there are a unique algebraic curvature tensor $R$ and a $\Z^4$-periodic edge function $a$, unique up to $\ker D_A$, such that $e = D_A(u_R + a)$.

  \textbf{Step 5 (Exact Einstein pairing and $\Ric_A(R) = 0$).}
  The linearized Regge equations read $M_A(0) a = -r(R)$, where $r(R) := M_A u_R$ is $\Z^4$-periodic. Let $H \in \Sym^2_4$ be any constant symmetric tensor, and let $m \in U$ be the associated $\Z^4$-periodic constant strain $m([p,q]) := H(q-p, q-p)$. Since $m = V(\frac{1}{2} A^{-1} H x)$, we have $D_A m = 0$ and hence $m \in \ker M_A(0)$. By symmetry of $M_A(0)$, $\langle m, r(R) \rangle_{\mathrm{cell}} = -\langle M_A(0) m, a \rangle_{\mathrm{cell}} = 0$.

  On the other hand, expanding $r(R) = M_A u_R$ over a fundamental cell and noting that $\sum_{e \subset t} \frac{\partial A_t}{\partial s_e}(s_A)\,m_e = \frac{d}{dt}\big|_{t=0} A_t(A + t H) = \frac{1}{2}\Tr_A(H|_t)\, A_t(s_A)$, we obtain
  \[
    \langle m, M_A u_R \rangle_{\mathrm{cell}} = \frac{1}{2} \sum_{t \in \calT^2/\Z^4} (D_A u_R)_t\,\Tr_A(H|_t)\,A_t(s_A).
  \]
  Let $\sigma_R$ be the piecewise-constant Regge tensor on $\calT_A$ matching $u_R$ on all edges, fix $\chi \in C_c^\infty(\R^4)$ with $\int_{\R^4} \chi\,\omega(A) = 1$, and set $\chi_L(x) := L^{-4}\chi(x/L)$. Applying the exact distributional linearized Einstein identity of Gawlik--Neunteufel~\cite[Lemma~3.9]{gawlik2026einstein} (and Christiansen~\cite{christiansen2011linearization}) in $A$-orthonormal coordinates to $\sigma_R$ tested against the smooth compactly supported tensor $\rho_L(x) := \chi_L(x) H$---using $\nabla \sigma_R = 0$ on every 4-simplex and $\frac{1}{2}\sum_{F \supset t} \jmp{\sigma_R(n, \nu)}_F = (D_A u_R)_t$ by~\cite[Eq.~(17)]{gawlik2026einstein}, where $\nu$ is the outward conormal of $F$ along $t$ pointing out of $F$ (the outward convention verified in the proof of Lemma~\ref{lem:curved_sipg}, opposite in sign to the printed ``into $F$'' prose of~\cite[Eq.~(18)]{gawlik2026einstein})---yields
  \[
    \int_{\R^4} \langle \sigma_R(x), \ein_A(\chi_L(x) H) \rangle_A\,\omega(A) = -\sum_{t \in \calT^2} (D_A u_R)_t\,\Tr_A(H|_t) \int_t \chi_L\,\omega_t(A).
  \]
  As $L \to \infty$, because $(D_A u_R)_t \Tr_A(H|_t)$ is $\Z^4$-periodic, the right-hand side converges to
  \[
    -\frac{2}{\vol_A(\mathrm{cell})} \langle m, M_A u_R \rangle_{\mathrm{cell}}.
  \]
  On the left-hand side, since $h_R(x)$ is quadratic in $x$ and each simplex has diameter $O(1)$, we have $|\sigma_R(x) - h_R(x)|_A \le C(|x| + 1)$ and $|\ein_A(\chi_L(x) H)|_A \le C L^{-6}$ for $|x| \le CL$. Hence the replacement error is $O(L^5 \cdot L^{-6}) = O(L^{-1}) \to 0$, and integrating by parts twice yields
  \[
    \lim_{L \to \infty} \int_{\R^4} \langle h_R(x), \ein_A(\chi_L(x) H) \rangle_A\,\omega(A) = \int_{\R^4} \langle \ein_A h_R, H \rangle_A\,\chi_L\,\omega(A) = \langle G_A(R), H \rangle_A,
  \]
  where $G_A(R) = \Ric_A(R) - \frac{1}{2}\Sc_A(R)\, A$ is the algebraic Einstein tensor of $R$. Equating limits establishes the exact pairing identity
  \begin{equation}
    \label{eq:exact_einstein_pairing}
    \langle m, M_A u_R \rangle_{\mathrm{cell}} = -\frac{1}{2}\vol_A(\mathrm{cell})\,\langle G_A(R), H \rangle_A.
  \end{equation}
  Since $\langle m, M_A u_R \rangle_{\mathrm{cell}} = 0$ for every $H \in \Sym^2_4$, we conclude $G_A(R) = 0$, hence $\Ric_A(R) = 0$, i.e., $R = W \in \mathcal{W}_A$.

  \textbf{Step 6 (Existence and uniqueness of the cell solution).}
  Let $W \in \mathcal{W}_A$. Every periodic vertex move is a combination of the sums $\sum_{\gamma \in \Z^4} \gamma \cdot V_p \eta$ with $\eta \in \R^4$. Since $r(W) = M_A u_W$ is periodic, the cell pairing of such a sum with $r(W)$ unfolds to the finite sum $(V_p \eta)^T M_A u_W$ over all edges, which equals $(M_A V_p \eta)^T u_W = 0$ by~\eqref{eq:MV_zero}, because $V_p$ has finite support and $M_A$ has finite range. So $r(W)$ is orthogonal to every periodic vertex move. By~\eqref{eq:exact_einstein_pairing} it is orthogonal to every constant strain $m$, hence to $\ker M_A(0)$ by~\textup{(H1)}, and a periodic corrector $a_W$ always exists. Furthermore, if $a$ and $a_W$ both solve $M_A(0) a = -r(W)$, then $a - a_W \in \ker M_A(0)$ is a sum of a periodic vertex move and a constant strain by~\textup{(H1)}, both of which lie in $\ker D_A$. Therefore $e = D_A(u_W + a) = D_A u(W)$.
\end{proof}

\subsection{Openness of \textup{(H1)} and \textup{(H2)}}
\label{sec:openness}

\begin{lemma}[Openness of \textup{(H1)} and \textup{(H2)} in the metric and vertex placement]
  \label{lem:openness}
  Suppose \textup{(H1)} holds for $\calT$ at a flat metric $A_0 \in \Sym^+_4$ and periodic vertex placement $x_0$. Then \textup{(H1)} holds for all $(A, x)$ in an open neighborhood of $(A_0, x_0)$. If in addition \textup{(H2)} holds at $(A_0, x_0)$, then both \textup{(H1)} and \textup{(H2)} hold in an open neighborhood of $(A_0, x_0)$.
\end{lemma}

\begin{proof}
  To establish openness of \textup{(H1)} near $k = 0$, we adopt the \emph{edge-midpoint Bloch gauge}, assigning to each edge $e = [p,q]$ its midpoint $x_e := \frac{1}{2}(p + q)$ so that the symbol reads
  \[
    \bigl(M_{A,x}(k) u\bigr)_e = \sum_{e'} (M_{A,x})_{e, e'}\, e^{i k \cdot (x_{e'} - x_e)}\, u_{e'}.
  \]
  We claim that for any constant strain $m_e = H(q-p, q-p)$ ($H \in \Sym^2_4$), the first-order-in-$k$ coupling vanishes identically:
  \begin{equation}
    \label{eq:zero_homog_shift}
    M_{A,x}(k) m = O(|k|^2) \qquad \text{as } k \to 0.
  \end{equation}
  Indeed, for each coordinate $\alpha \in \{1,2,3,4\}$, the linear metric perturbation $h(y) = y_\alpha H$ is flat: explicitly, the quadratic vector field $\xi^l(y) = \frac{1}{2}\Gamma^l_{ij} y^i y^j$ with constant $\Gamma^l_{ij} = \frac{1}{2} A^{lr}(\delta_{i\alpha} H_{jr} + \delta_{j\alpha} H_{ir} - \delta_{r\alpha} H_{ij})$ satisfies $\mathcal{L}_\xi A = y_\alpha H$. By the exact FTC identity~\eqref{eq:ftc_vertex_move},
  \[
    (V\xi)([p,q]) = \int_0^1 (p_\alpha + t(q_\alpha - p_\alpha))\, H(q-p, q-p)\,dt = \frac{p_\alpha + q_\alpha}{2}\, m_e = x_{e,\alpha} m_e
  \]
  on every edge. Hence $M_{A,x}(x_\alpha m) = M_{A,x}(V\xi) = 0$ identically. Expanding $e^{ik\cdot(x_{e'}-x_e)} = 1 + ik\cdot(x_{e'}-x_e) + O(|k|^2)$ gives
  \[
    \bigl(M_{A,x}(k) m\bigr)_e = (M_{A,x} m)_e + i k \cdot \bigl((M_{A,x}(x m))_e - x_e (M_{A,x} m)_e\bigr) + O(|k|^2) = O(|k|^2),
  \]
  proving~\eqref{eq:zero_homog_shift}.

  At $k = 0$ and $(A_0, x_0)$, $\ker M_{A_0, x_0}(0)$ has dimension $4N + 6$, spanned by the $4N - 4$ nontrivial periodic vertex moves and the $10$-dimensional space $S$ of constant strains. Let $W_1 := (\ker M_{A_0, x_0}(0))^\perp$ ($\dim W_1 = m - 4N - 6$). The edge function of a strain depends on the placement. For $H \in \Sym^2_4$ let $m_x(H)_e := H(q_x - p_x, q_x - p_x)$ for $e = [p,q]$, so that $S = m_{x_0}(\Sym^2_4)$ and $m_x(H) \in \ker M_{A,x}(0)$ for all $(A, x)$. For a covector $\hat{k}$ with $|\hat{k}|_{A^{-1}} = 1$, decompose $\Sym^2_4 = \{\sym(\hat{k} \otimes c)\} \oplus S_\perp(\hat{k})$ into the $4$-dimensional gauge subspace and the $6$-dimensional space $S_\perp(\hat{k})$ of tensors transverse to $\hat{k}$ with respect to $A$. We keep $W_1$ fixed and restrict the Hermitian form $M_{A,x}(k)$, with $k = |k|\hat{k}$ and $|k| := |k|_{A^{-1}}$ from here on, to the span of $W_1$ and the columns $m_x(H)$, $H \in S_\perp(\hat{k})$. For $(A, x)$ near $(A_0, x_0)$ this is a space of dimension $m - 4N$. We write the restricted form as $\begin{pmatrix} B_{11} & B_{12} \\ B_{12}^* & B_{22} \end{pmatrix}$:
  \begin{itemize}
    \item $B_{11}(A, x, k)$ is uniformly invertible for $(A, x)$ near $(A_0, x_0)$ and $|k| \le k_0$.
    \item By~\eqref{eq:zero_homog_shift}, $B_{12}(A, x, k) = O(|k|^2)$ uniformly, so the Schur-complement homogenization correction $-B_{12}^* B_{11}^{-1} B_{12}$ is $O(|k|^4)$ and does not change the order $|k|^2$.
    \item Expanding $e^{ik\cdot(x_{e'}-x_e)}$ to $O(|k|^2)$ and applying the exact distributional Einstein identity~\eqref{eq:exact_einstein_pairing} to the quadratic Taylor term $-\frac{1}{2}(k \cdot y)^2 H$ of $e^{ik\cdot y} H$, tested against the strain $m_1 = m_x(H_1)$ (noting that~\eqref{eq:exact_einstein_pairing} applies to every quadratic metric perturbation $h$, not only to $h_R$: indeed $h$ differs from $h_R$, where $R$ is its linearized curvature, by $\mathcal{L}_\xi A$ for a cubic vector field $\xi$, which by~\eqref{eq:ftc_vertex_move} changes the edge function by $V\xi \in \ker M_A$; and the $-\frac{1}{24}(k\cdot(q-p))^2 m_e$ discrepancy between edge-midpoint sampling and edge-averaging is $\Z^4$-periodic and therefore annihilated by $m_1 \in \ker M_{A,x}(0)$) yields
    \[
      B_{22}(A, x, k) = -\frac{1}{2}\vol_A(\mathrm{cell})\,|k|^2\,\widehat{\ein}_A(\hat{k})\big|_{S_\perp(\hat{k})} + O(|k|^3),
    \]
    where $\widehat{\ein}_A(\hat{k})$ is the continuum Fourier symbol of the linearized Einstein operator, which on the $6$-dimensional transverse space $S_\perp(\hat{k})$ is uniformly invertible (having eigenvalues $+\frac{1}{2}$ of multiplicity $5$ and $-1$ of multiplicity $1$ in an $A$-orthonormal frame).
  \end{itemize}
  Hence there exists $k_0 > 0$ such that for all $(A, x)$ in a neighborhood of $(A_0, x_0)$ and all $0 < |k| < k_0$, the Schur complement $B_{22} - B_{12}^* B_{11}^{-1} B_{12}$ is invertible of rank $6$, so $\rank M_{A,x}(k) \ge (m - 4N - 6) + 6 = m - 4N$. Since $\im V_{A,x}(e^{ik}) \subset \ker M_{A,x}(k)$ has dimension $4N$, equality holds for all $0 < |k| < k_0$, and similarly $\rank M_{A,x}(0) = m - 4N - 6$. On the compact complement $\{k \in \T^4 : |k| \ge k_0\}$, $\rank M_{A,x}(k) = m - 4N$ is an open condition, since finitely many minors of order $m - 4N$ have no common zero there. This establishes openness of~\textup{(H1)}.

  Finally, under~\textup{(H1)}, the cell corrector $a_W$ (orthogonal to $\ker M_{A,x}(0)$) and hence the vertex quadrics $Q_p(W)$ depend continuously on $(A, x)$. The spaces $\mathcal{W}_A$ form a vector bundle, which we trivialize near $A_0$. Since the unit sphere $\{W \in \mathcal{W}_A : |W|_A = 1\}$ is compact, $\min_{|W|_A=1} \sum_p |Q_p(W)|^2 > 0$ is an open condition in $(A, x)$, proving openness of~\textup{(H2)}.
\end{proof}

\section{Blow-Up Proof of Non-Convergence (Proof of Theorem~\ref{thm:main2})}
\label{sec:blowup}

In this section we prove Theorem~\ref{thm:main2}\textup{(1)} assuming a $\Lambda$-periodic triangulation $\calT$ ($\Lambda = B\Z^4$, $B \in \mathrm{GL}_4(\R)$) satisfying \textup{(H1)} and \textup{(H2)} at the Euclidean metric $A = I$ (equivalently at $A_0 = B^T B$ in $\Z^4$ lattice coordinates).

\subsection{Local flat model lemma}

\begin{lemma}[Local flat model]
  \label{lem:local_flat}
  Let $K \subset \calT$ be a finite subcomplex, and let $\mathcal{U} \subset \Sym^+_4$ be a compact neighborhood of $I$. There exist a finite subcomplex $K' \supset K$, depending only on $K$, and constants $c, C > 0$, depending only on $K$ and $\mathcal{U}$, such that the following holds for every $A \in \mathcal{U}$.
  \begin{enumerate}[label=\textup{(\arabic*)}]
    \item If an edge-length assignment $s$ on $K'$ satisfies $|s - s_A| \le c$ and $|\Theta_t(s)| \le \lambda$ for all interior triangles $t$ of $K'$, then there is a flat vertex placement $x : K^0 \to \R^4$ near the identity placement with $|s - s_x| \le C\lambda$ on $K$. Moreover, $x$ tends to the identity placement as $s \to s_A$.
    \item If an edge perturbation $u$ on $K'$ satisfies $(D_A u)_t = 0$ for all interior triangles $t$ of $K'$, then $u|_K = V\xi$ for some vertex displacement field $\xi$ on $K^0$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  Enlarging $K$, we may assume that any two of its $4$-simplices are joined by a path of $4$-simplices in $K$ crossing common $3$-faces. Let $K^+$ be the union of the closed stars of the vertices of $K$. The dual $2$-complex of $\calT$, whose $0$-, $1$-, and $2$-cells correspond to the $4$-simplices, $3$-faces, and triangles of $\calT$, is simply connected because $\calT$ triangulates $\R^4$. Choose a spanning tree of the dual graph of $K^+$ with root $T_0$. Each of the finitely many remaining dual edges of $K^+$ closes a loop through the tree, and this loop is a finite product of conjugates of elementary loops around triangles of $\calT$. Let $K'$ be a finite subcomplex containing $K^+$, the closed stars of all these triangles, and all $4$-simplices on the conjugating paths.

  (1) Develop the flat simplices $(T, s|_T)$ of $K^+$ along the tree into $(\R^4, A)$, always on the opposite side of the common $3$-face, starting from a placement of $T_0$ that depends smoothly on $s|_{T_0}$ and is the inclusion for $s = s_A$. This gives an isometric embedding $\psi_T$ of each $T \subset K^+$. For $s = s_A$ every $\psi_T$ is the inclusion, so by continuity every $\psi_T$ is close to the inclusion when $c$ is small. If $T$ and $T'$ share a $3$-face, then $\psi_T$ and $\psi_{T'}$ differ on it by a product of a bounded number of rigid motions, each a rotation by an angle $|\Theta_t(s)| \le \lambda$ about a plane at bounded distance, so they differ there by at most $C\lambda$. For any vertex $v \in K^0$, all $4$-simplices containing $v$ lie in $K^+$ and are joined through $3$-faces containing $v$. Setting $x(v) := \psi_T(v)$ for one of them gives $|\psi_{T'}(v) - x(v)| \le C\lambda$ for all the others. For any edge $[p,q]$ of a simplex $T \subset K$, $s([p,q])$ is the squared $A$-length of $\psi_T(q) - \psi_T(p)$, which differs from $s_x([p,q])$ by at most $C\lambda$. All constants are uniform for $A \in \mathcal{U}$ by compactness.

  (2) Apply the construction of~(1) to $s = s_A + \tau u$ for small $\tau$. Since $D_A u = 0$ on the interior triangles of $K'$, all their deficit angles are $O(\tau^2)$, so $|s_A + \tau u - s_{x_\tau}| \le C\tau^2$ on $K$ with placements $x_\tau$ that depend smoothly on $\tau$ and with $x_0$ the identity. Differentiating at $\tau = 0$ gives $u|_K = V\xi$ with $\xi = \frac{d}{d\tau}x_\tau|_{\tau = 0}$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main2}(1) by rescaled blow-up}

Let $g$ be a smooth Riemannian metric on $U \subset \R^4$ with $\Riem(g)(x_0) \neq 0$; Ricci-flatness of $g$ is not used. We work in Riemannian normal coordinates centered at $x_0$, so that $g(x_0) = I$ and $g(x) = I + O(|x|^2)$. By Lemma~\ref{lem:openness}, there exists a compact neighborhood $\mathcal{U} \subset \Sym^+_4$ of $I$ on which both \textup{(H1)} and \textup{(H2)} hold uniformly, and we choose $\rho > 0$ small enough that $B := B(x_0, \rho) \Subset U$ satisfies $g(x) \in \mathcal{U}$ for all $x \in \overline{B}$.

Suppose for contradiction that there exists a sequence $h \to 0$ and solutions $s_h$ of all interior classical Regge equations~\eqref{eq:regge_eq_E} on $h\calT \cap B$ such that
\begin{equation}
  \label{eq:unif_conv_assumption}
  \sup_{e \subset B} \left|\frac{s_h(e)}{s_g(e)} - 1\right| \xrightarrow{h \to 0} 0.
\end{equation}
Rescale lengths by $h^{-1}$, so that the domain is $\calT$ inside the ball $B(0, \rho/h)$ and the rescaled edge lengths $\tilde{s}_h := h^{-2} s_h$ satisfy $\tilde{s}_h(e) \to A(e, e)$ uniformly on every ball of fixed radius centered at any point $y_h \in B(0, \rho/h)$ with $h y_h \to y \in \overline{B}$, where $A = g(y) \in \mathcal{U}$. Let $\varepsilon_h(t) := \Theta_t(\tilde{s}_h) = \Theta_t(s_h)$ be the deficit angle of triangle $t$, let $d(t) := \dist(t, \partial B(0, \rho/h))$ be its Euclidean distance to the boundary in these rescaled coordinates, and define the scale-invariant blow-up quantity
\[
  \Theta_h := \sup_t |\varepsilon_h(t)|\, d(t)^2,
\]
where the supremum is over the triangles whose whole star lies in the available part of $\calT$.
We split into two exhaustive cases along a subsequence.

\subsubsection{Case B: \texorpdfstring{$\Theta_h \to \infty$}{Theta\_h -> infinity}}

\textbf{Step 1 (Selection of blow-up center).}
For each $h$, pick a triangle $t_h \subset B(0, \rho/h)$ achieving at least half the supremum, $|\varepsilon_h(t_h)|\, d(t_h)^2 \ge \frac{1}{2}\Theta_h$, and set $\lambda_h := |\varepsilon_h(t_h)| > 0$. Since $\varepsilon_h$ is uniformly bounded (as $\tilde{s}_h$ stays uniformly close to flat metrics in $\mathcal{U}$), $\Theta_h \to \infty$ forces $d(t_h) \to \infty$. On the ball $B(t_h, d(t_h)/2)$ of growing radius $d(t_h)/2 \to \infty$, every triangle $t$ has $d(t) \ge d(t_h)/2$, and therefore
\begin{equation}
  \label{eq:blowup_bound}
  |\varepsilon_h(t)| \le \frac{\Theta_h}{d(t)^2} \le \frac{2\lambda_h d(t_h)^2}{(d(t_h)/2)^2} = 8\lambda_h \qquad \forall t \subset B\bigl(t_h, d(t_h)/2\bigr).
\end{equation}

\textbf{Step 2 ($\lambda_h \to 0$ and limit deficit-angle field $e$).}
Passing to a subsequence, $h t_h \to y_* \in \overline{B}$ with local metric $A := g(y_*) \in \mathcal{U}$, and translating by lattice periods we may assume $t_h$ lies in a fixed fundamental cell of $\calT$. By~\eqref{eq:unif_conv_assumption} and smoothness of $g$, $\tilde{s}_h \to s_A$ uniformly on every fixed finite subcomplex $K \subset \calT$, so $\varepsilon_h(t) \to \Theta_t(s_A) = 0$ on each triangle; in particular $\lambda_h = |\varepsilon_h(t_h)| \to 0$.

Define the rescaled deficit-angle field $e_h(t) := \varepsilon_h(t) / \lambda_h$. By~\eqref{eq:blowup_bound}, $|e_h(t)| \le 8$ on every fixed ball for $h$ sufficiently small, and $|e_h(t_h)| = 1$. By a diagonal extraction over the countable set $\calT^2$, passing to a further subsequence we have $e_h(t) \to e(t)$ pointwise on all of $\calT^2$, where $e$ is bounded ($|e| \le 8$) and nonzero ($|e(t_0)| = 1$ for the triangle class $t_0$ of $t_h$).

\textbf{Step 3 (Application of Lemma~\ref{lem:local_flat} and Lemma~\ref{lem:liouville}).}
Since $E(\tilde{s}_h) = 0$ on all interior edges and $\tilde{s}_h \to s_A$ locally, dividing $\sum_{t \supset e_1} \varepsilon_h(t) \frac{\partial A_t}{\partial s_{e_1}}(\tilde{s}_h) = 0$ by $\lambda_h$ and letting $h \to 0$ shows that $e$ satisfies the linearized Regge equations on all of $\calT_A$.

Fix any finite subcomplex $K \subset \calT$, and let $K' \supset K$ be the enlarged finite subcomplex of Lemma~\ref{lem:local_flat}. For $h$ sufficiently small, $K' \subset B(t_h, d(t_h)/2)$ and $|\tilde{s}_h - s_A|_{K'} \le c$, with $\max_{t \in \mathring{K}'^2} |\varepsilon_h(t)| \le 8\lambda_h$. By Lemma~\ref{lem:local_flat}\textup{(1)}, there exists a flat vertex placement $x_h^{(K)}$ on $K^0$ tending to the identity placement $x_0$ as $h \to 0$ such that
\begin{equation}
  \label{eq:local_decomp}
  \tilde{s}_h = s_{x_h^{(K)}} + \lambda_h u_h^{(K)} \quad \text{on } K, \qquad |u_h^{(K)}| \le 8 C.
\end{equation}
Passing to a subsequence (depending on $K$), $u_h^{(K)} \to u^{(K)}$ on $K$. Expanding $\varepsilon_h = \Theta(s_{x_h^{(K)}} + \lambda_h u_h^{(K)}) = \lambda_h D_{x_h^{(K)}} u_h^{(K)} + O(\lambda_h^2)$ and dividing by $\lambda_h$ gives $e|_{\mathring{K}^2} = D_A u^{(K)}$. Since $K$ was arbitrary, $e \in \im(D_A)$ on every finite subcomplex of $\calT$.

By Lemma~\ref{lem:liouville}, there exists a unique constant Weyl tensor $W \in \mathcal{W}_A$ such that $e = D_A u(W)$. Since $|e(t_0)| = 1$, we have $W \neq 0$.

\textbf{Step 4 (Second-order vertex projection and contradiction with \textup{(H2)}).}
Fix \emph{one} finite subcomplex $K_* \subset \calT$ large enough to contain the closed 2-stars of representatives of all $N$ vertex classes $p \in \calT^0/\Z^4$, and let $K_*' \supset K_*$ be the subcomplex of Lemma~\ref{lem:local_flat}. Applying~\eqref{eq:local_decomp} with $K_*'$ in place of $K$, which uses the deficit bounds on the further enlargement $(K_*')'$, gives flat placements $x_h \to x_0$ and edge perturbations $u_h \to u^*$ on $K_*'$ satisfying $D_A(u^* - u(W)) = 0$ on the interior triangles of $K_*'$. By Lemma~\ref{lem:local_flat}\textup{(2)}, $u^* = u(W) + V\xi_*$ on $K_*$ for some vertex displacement field $\xi_*$ on $K_*^0$, which we extend by zero to $\calT^0$.

For each of the $N$ vertex representatives $p$ inside $K_*$, multiply the exact interior Regge equations $E(\tilde{s}_h) = 0$ (supported on the 2-star of $p$, hence strictly inside $K_*$) by $V_p(x_h)^T$. Expanding around $s_{x_h}$ where $E(s_{x_h}) = 0$ and $V_p(x_h)^T M_{x_h} = 0$ identically by~\eqref{eq:MV_zero}:
\[
  0 = V_p(x_h)^T E(s_{x_h} + \lambda_h u_h) = \frac{1}{2}\lambda_h^2\, V_p(x_h)^T D^2 E(s_{x_h})[u_h, u_h] + O(\lambda_h^3).
\]
Dividing by $\lambda_h^2$ and letting $h \to 0$ (with $K_*$ fixed, $x_h \to x_0$, and $u_h \to u^* = u(W) + V\xi_*$) yields
\[
  0 = \frac{1}{2}\, V_p^T D^2 E(s_A)\bigl[u(W) + V\xi_*, u(W) + V\xi_*\bigr] = Q_p(W)
\]
by the exact vertex-move invariance of Lemma~\ref{lem:invariance}. This holds for every vertex class $p$, contradicting~\textup{(H2)} since $W \neq 0$ and $A \in \mathcal{U}$.

\subsubsection{Case A: \texorpdfstring{$\Theta_h$}{Theta\_h} stays bounded}

\textbf{Step 1 (Improved deficit-angle decay $\sup |\varepsilon_h| = o(h^2)$ on $B'$).}
If $\Theta_h \le M < \infty$, then every triangle $t$ with $ht \subset B' := B(x_0, \rho/2)$ has $d(t) \ge \rho/(2h)$, so $|\varepsilon_h(t)| \le 4 M \rho^{-2} h^2$. We claim that
\begin{equation}
  \label{eq:little_o_h2}
  \varepsilon_{0,h} := \sup_{ht \subset B'} |\varepsilon_h(t)| = o(h^2) \qquad \text{as } h \to 0.
\end{equation}
Indeed, suppose to the contrary that there exist triangles $t_h$ with $ht_h \subset B'$ and $|\varepsilon_h(t_h)| \ge c_1 h^2 > 0$. Repeating Steps~2--4 of Case~B verbatim with scale $\lambda_h := h^2$ (on the ball $B(t_h, \rho/(4h))$ every triangle has $d(t) \ge \rho/(4h)$, so $|e_h(t)| \le 16 M \rho^{-2}$ while $|e_h(t_h)| \ge c_1 > 0$) produces a limit $e = D_A u(W)$ with $W \neq 0$ and $Q_p(W) = 0$ for every $p$, again contradicting~\textup{(H2)}. Thus~\eqref{eq:little_o_h2} holds.

\textbf{Step 2 (Flat development into $\R^4$ along ordered lattice paths).}
Return to the original length scale $h$ on $B' = B(x_0, \rho/2)$. We use the same letters for the simplices, triangles and vertices of $\calT$ and for their images in $h\calT$; labels and galleries are combinatorial and do not depend on $h$. In this step we write $B_\Lambda$ for the matrix with $\Lambda = B_\Lambda\Z^4$, to distinguish it from the balls, and put $\kappa := \|B_\Lambda\|\,\|B_\Lambda^{-1}\| \ge 1$ and $B'' := B(x_0, \rho/(4\kappa)) \Subset B'$.

\emph{Labels and galleries.} A \emph{gallery} is a sequence of $4$-simplices of $\calT$ in which neighbors share a $3$-face. Fix one representative of each of the finitely many $\Lambda$-orbits of $4$-simplices, among them a base simplex $T_0$ that contains the point $x_0$. Every $4$-simplex $T$ is the translate of a representative by $B_\Lambda n$ for a unique \emph{label} $n = n(T) \in \Z^4$. Fix galleries from $T_0$ to $T_0 + B_\Lambda e_j$ for $j = 1, \dots, 4$ and from $T_0$ to every representative. Translates and reversals of the first four are the \emph{letters} $\pm e_j$. For each $T$ let $\gamma(T)$ be the gallery that starts at $T_0$, follows $|n_1|$ letters $\pm e_1$, then $|n_2|$ letters $\pm e_2$, then $|n_3|$ letters $\pm e_3$, then $|n_4|$ letters $\pm e_4$, and ends with the translate of the fixed gallery to the representative of $T$. Fix an orientation-preserving isometric embedding of $(T_0, s_h|_{T_0})$ into $\R^4$ that maps $x_0$ to $0$. Developing the flat simplices $(T, s_h|_T)$ along $\gamma(T)$, always on the opposite side of the common $3$-face, gives an orientation-preserving isometric embedding $\psi_T : (T, s_h|_T) \to \R^4$ for each $T$.

\emph{Comparison of neighbors.} Let $T$ and $T'$ share the vertex $v$. There are finitely many such pairs modulo $\Lambda$, so $|n(T) - n(T')|_\infty \le \ell$ with a constant $\ell$ that depends only on $\calT$ and the choices above. Join $T$ to $T'$ by a gallery $c$ inside the star of $v$ that crosses only $3$-faces containing $v$. Development along $c$ does not move the image of $v$. The following closed galleries form finitely many classes modulo $\Lambda$:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item the commutators of two letters;
  \item for each type of pair $(T, T')$, the loop from $T_0 + B_\Lambda n(T)$ to $T$, along $c$ to $T'$, back to $T_0 + B_\Lambda n(T')$, and back to $T_0 + B_\Lambda n(T)$ along the ordered word of $n(T) - n(T')$.
\end{enumerate}
The dual $2$-complex of $\calT$ is simply connected, so each class has a fixed filling by finitely many elementary loops around triangles. Now consider the loop that runs along $\gamma(T)$, then along $c$, and back along $\gamma(T')$. By~(ii) it suffices to compare the ordered word of $n(T)$ with the ordered word of $n(T')$ followed by at most $4\ell$ further letters. Exchanging neighboring letters and cancelling inverse ones brings these letters to their places with at most $C(1 + |n(T)|) \le C\rho/h$ commutators. So the loop is a product of at most $K_h \le C\rho/h$ conjugates of elementary loops around triangles $t_1, \dots, t_{K_h}$, and every conjugating gallery is an initial part of one of the intermediate words, continued by a bounded number of simplices. All labels that occur lie in the coordinate box spanned by $0$ and $n(T)$, enlarged by a constant. If $T$ meets $B''$, their distance from $x_0$ is therefore at most $\kappa\,\rho/(4\kappa) + O(h) < \rho/2$, so everything takes place in $B'$.

Each elementary loop around a triangle $t_k$ acts on $\R^4$ by a rigid motion $M_k \in \mathrm{SE}(4)$ consisting of a rotation by angle $\varepsilon_h(t_k)$ about the developed affine 2-plane of $t_k$. Because $|s_h/s_g - 1| \to 0$ uniformly, the developed path lengths from $T_0$ to every $t_k$ are bounded by $C_1 \rho$, so every $t_k$ lies within Euclidean distance $C_1 \rho$ of the origin in the developed frame. Hence, on the ball $B(0, 2C_1\rho) \subset \R^4$, each $M_k$ satisfies
\[
  \|\operatorname{Rot}(M_k) - I\| \le |\varepsilon_h(t_k)| \le \varepsilon_{0,h},
  \qquad
  \sup_{|z| \le 2C_1\rho} |M_k(z) - z| \le 3 C_1 \rho\,\varepsilon_{0,h}.
\]
Since $K_h \varepsilon_{0,h} \le C(\rho/h) \cdot o(h^2) = o(h) \to 0$, composing $M_1 \circ \cdots \circ M_{K_h}$ keeps iterates inside $B(0, 2C_1\rho)$ and gives, by telescoping,
\[
  |\psi_{T'}(v) - \psi_T(v)| \le C_2 \rho^2 h^{-1} \varepsilon_{0,h} = o(h)
\]
for every vertex $v$ shared by $T$ and $T'$, uniformly over all pairs whose simplices meet $B''$ or belong to the star of a vertex of such a simplex.

Define a continuous piecewise-affine map $\phi_h$ on the union of the $4$-simplices that meet $B''$ by setting $\phi_h(v)$ to be the average of $\psi_T(v)$ over all simplices $T \ni v$ and extending affinely on each $4$-simplex, and restrict it to $B''$. Then $|\phi_h(v) - \psi_T(v)| = o(h)$ at all five vertices of $T$. Because $T$ is shape-regular of diameter $\asymp h$, the affine gradient error satisfies $|\nabla \phi_h|_T - \nabla \psi_T| = o(h)/h = o(1)$ uniformly over all $T$ that meet $B''$. The ten squared lengths of a shape-regular simplex determine its constant metric linearly, so $s_h/s_g \to 1$ implies that the metrics of $(T, s_h|_T)$ tend uniformly to $g$. Since $\psi_T$ is an orientation-preserving isometry from $(T, s_h|_T)$ to $(\R^4, \delta)$, we obtain
\begin{equation}
  \label{eq:grad_to_SO}
  \operatorname*{ess\,sup}_{x \in B''} \dist\bigl(\nabla \phi_h(x)\, g(x)^{-1/2},\, \SO(4)\bigr) \xrightarrow{h \to 0} 0.
\end{equation}

\textbf{Step 3 (Self-contained Piola--Reshetnyak rigidity and contradiction).}
Subtracting $\phi_h(x_0)$, the maps $\phi_h$ are uniformly Lipschitz on $B''$ by~\eqref{eq:grad_to_SO}. Passing to a subsequence, $\phi_h \to \phi$ uniformly on $B''$ and weakly-* in $W^{1,\infty}(B''; \R^4)$ (in particular weakly in $W^{1,5}(B''; \R^4)$). Set $A_h(x) := \nabla \phi_h(x)\, g(x)^{-1/2}$ and $A(x) := \nabla \phi(x)\, g(x)^{-1/2}$. By~\eqref{eq:grad_to_SO}, $|A_h(x)|_F^2 \to 4$ and $\det(A_h(x)) \to 1$ uniformly on $B''$.
\begin{enumerate}[label=(\roman*)]
  \item By weak continuity of the Jacobian determinant in $W^{1,5}(B''; \R^4)$, for every nonnegative $\eta \in C_c^\infty(B'')$,
  \[
    \int_{B''} \eta\,\det(\nabla \phi)\,dx = \lim_{h \to 0} \int_{B''} \eta\,\det(\nabla \phi_h)\,dx = \int_{B''} \eta\,\sqrt{\det g}\,dx,
  \]
  so $\det A(x) = 1$ a.e.\ in $B''$. In our situation the weak continuity has a short direct proof by induction on the size of the minors. For Lipschitz maps, $d\phi_h^{k_1} \wedge \dots \wedge d\phi_h^{k_j} = d\bigl(\phi_h^{k_1}\, d\phi_h^{k_2} \wedge \dots \wedge d\phi_h^{k_j}\bigr)$ in the sense of distributions. Here $\phi_h^{k_1}$ converges uniformly and the minors of size $j - 1$ converge weakly-* in $L^\infty$, so their products converge weakly-*, and the minors of size $j$ converge as distributions. Since these are bounded in $L^\infty$, they also converge weakly-*.
  \item By weak lower semicontinuity of the convex $L^2$-norm, for every nonnegative $\eta \in C_c^\infty(B'')$,
  \[
    \int_{B''} \eta\,|A(x)|_F^2\,dx \le \liminf_{h \to 0} \int_{B''} \eta\,|A_h(x)|_F^2\,dx = 4 \int_{B''} \eta\,dx,
  \]
  so $|A(x)|_F^2 \le 4$ a.e.\ in $B''$.
  \item Letting $\sigma_1, \sigma_2, \sigma_3, \sigma_4 \ge 0$ be the singular values of $A(x)$, the AM--GM inequality gives
  \[
    1 = \det A(x) = \sigma_1 \sigma_2 \sigma_3 \sigma_4 \le \left(\frac{\sigma_1^2 + \sigma_2^2 + \sigma_3^2 + \sigma_4^2}{4}\right)^2 = \left(\frac{|A(x)|_F^2}{4}\right)^2 \le 1,
  \]
  forcing $\sigma_1 = \sigma_2 = \sigma_3 = \sigma_4 = 1$ and hence $A(x) \in \SO(4)$ a.e.\ in $B''$.
  \item Because every $A \in \SO(4)$ satisfies $\cof(A) = A$, we have the pointwise a.e.\ identity
  \[
    \cof(\nabla \phi) = \cof(A\, g^{1/2}) = A\,\sqrt{\det g}\, g^{-1/2} = \sqrt{\det g}\, (\nabla \phi)\, g^{-1},
  \]
  i.e., $(\cof \nabla \phi)^k_i = \sqrt{\det g}\, g^{ij} \partial_j \phi^k$ a.e.\ in $B''$. The Piola identity $\sum_{i=1}^4 \partial_i (\cof \nabla \phi)^k_i = 0$ holds for smooth maps because second derivatives commute. It holds in $\mathcal{D}'(B'')$ for $\phi \in W^{1,\infty}(B''; \R^4)$, since on every smaller ball the gradients of the mollified maps are bounded and converge a.e., and the same is true of their cofactors. It implies that each coordinate function $\phi^k$ is a weak solution of the smooth uniformly elliptic linear PDE
  \[
    \sum_{i,j=1}^4 \partial_i \bigl(\sqrt{\det g}\, g^{ij} \partial_j \phi^k\bigr) = 0 \qquad \text{in } \mathcal{D}'(B'').
  \]
  By standard elliptic regularity, $\phi \in C^\infty(B''; \R^4)$. Since $(\nabla \phi)^T \nabla \phi = g$ a.e.\ and $\phi$ is smooth, $\phi$ is a smooth Riemannian local isometry from $(B'', g)$ into flat $\R^4$. (On a smaller closed ball this also follows from the Riemannian Reshetnyak rigidity theorem of Kupferman, Maor, and Shachar~\cite[Corollary~1.5]{kupferman2019reshetnyak} with target $\R^4$.)
\end{enumerate}
Hence $\Riem(g) \equiv 0$ on $B''$, contradicting $\Riem(g)(x_0) \neq 0$. This completes the proof of Theorem~\ref{thm:main2}\textup{(1)}. \qed

\section{Explicit Perturbed \texorpdfstring{$A_4^*$}{A4*} Triangulation and Exact Algebraic Certification}
\label{sec:certificate}

In this section we construct the explicit periodic four-dimensional triangulation $\calT_\varepsilon$ of Theorem~\ref{thm:main2}\textup{(2)} and prove unconditionally---purely in exact rational arithmetic, with no floating-point approximation and no interval subdivisions---that $\calT_\varepsilon$ satisfies both~\textup{(H1)} and~\textup{(H2)} for every sufficiently small $\varepsilon \neq 0$.

\subsection{The \texorpdfstring{$A_4^*$}{A4*} triangulation and its \texorpdfstring{$2 \times 1 \times 1 \times 1$}{2x1x1x1} perturbed supercell \texorpdfstring{$\calT_\varepsilon$}{T\_eps}}

Let $\calT_0$ denote the Kuhn triangulation of $\Z^4$ (each unit hypercube $[0,1]^4$ subdivided into $4! = 24$ congruent 4-simplices indexed by the permutations of the four coordinate axes) equipped with the $S_5$-symmetric positive-definite lattice metric
\begin{equation}
  \label{eq:A4star_metric}
  A_0 := 5 I_4 - J_4 =
  \begin{pmatrix}
    4 & -1 & -1 & -1 \\
    -1 & 4 & -1 & -1 \\
    -1 & -1 & 4 & -1 \\
    -1 & -1 & -1 & 4
  \end{pmatrix},
  \qquad \det A_0 = 5^3 = 125,
\end{equation}
where $J_4$ is the $4 \times 4$ all-ones matrix. Embedding $\Z^4 \hookrightarrow \R^4$ via a Cholesky factor $B \in \mathrm{GL}_4(\R)$ with $B^T B = A_0$ realizes $\calT_0$ as the Delaunay triangulation of the dual root lattice $A_4^*$ (up to scale) in Euclidean $\R^4$. To see this, put $x_5 := 0$, so that $A_0(x, x) = \sum_{1 \le i < j \le 5}(x_i - x_j)^2$. For $x \in \Z^4$ we have
\[
  A_0(x, x) - \sum_{1 \le i < j \le 5}(x_i - x_j) = \sum_{1 \le i < j \le 5}(x_i - x_j)(x_i - x_j - 1) \ge 0,
\]
with equality if and only if $x_i - x_j \in \{0, 1\}$ for all $i < j$, that is, $x \in \{0,1\}^4$ and $x_1 \ge x_2 \ge x_3 \ge x_4$. These five points are the vertices of the Kuhn simplex of the identity permutation. The left-hand side is the squared distance from a fixed center minus a constant, so the circumscribed sphere of this simplex has no lattice point in its interior and no others on it. The other simplices follow by permuting the coordinates and by translation. The triangulation $\calT_0$ has $N_0 = 1$ vertex class, $m_0 = 15$ edge classes (indexed by the nonzero binary vectors $e \in \{0,1\}^4 \setminus \{0\}$: $5$ short edges of squared length $4$, $10$ long edges of squared length $6$), and $24$ 4-simplices per cell, all congruent and uniformly shape-regular.

Because every vertex of $\calT_0$ is an inversion center, $Q_p \equiv 0$ on $\calT_0$ by Proposition~\ref{prop:symmetry}. To break inversion symmetry minimally while preserving exact rational arithmetic, we pass to the $2 \times 1 \times 1 \times 1$ supercell of $\calT_0$ (period lattice $2\Z \times \Z^3$, having $N = 2$ vertex classes $p_0 = (0,0,0,0)$ and $p_1 = (1,0,0,0)$, $m = 30$ edge classes, and $48$ 4-simplices per cell) and displace the odd-$x_1$ vertex class $p_1$ by $\varepsilon e_1$ in lattice coordinates:
\[
  x_\varepsilon(n_1, n_2, n_3, n_4) :=
  \begin{cases}
    (n_1, n_2, n_3, n_4) & \text{if } n_1 \text{ is even}, \\
    (n_1 + \varepsilon, n_2, n_3, n_4) & \text{if } n_1 \text{ is odd}.
  \end{cases}
\]
We denote the resulting $2$-vertex periodic triangulation (embedded in Euclidean $\R^4$ via $B$) by $\calT_\varepsilon$. For $|\varepsilon| < 1$ the piecewise linear map that stretches the slabs between consecutive integer values of $x_1$ alternately by $1 + \varepsilon$ and $1 - \varepsilon$ is a homeomorphism of $\R^4$, so $\calT_\varepsilon$ is an embedded triangulation. It is shape-regular, uniformly for $|\varepsilon| \le \frac12$. In this section we keep the coordinates of $\Z^4$, in which the period in the first direction is $2$. In the normalization of Section~\ref{sec:periodic_setting}, with period lattice $\Z^4$, the metric is $\operatorname{diag}(2,1,1,1)\,A_0\operatorname{diag}(2,1,1,1)$.

\begin{remark}[Exact rationality up to $\sqrt{\det A_0}$]
  For any flat triangulation with rational vertices and rational metric $A_0$, each 4-simplex $T$ has volume $V_T = \frac{1}{24}|\det E_T|\sqrt{\det A_0}$ and each triangle $t \subset T$ has rational squared area $A_t^2 \in \mathbb{Q}_{>0}$. In the first variations of dihedral angles and areas,
  \[
    d\theta_{t,T} = \frac{(\text{rational})\cdot V_T}{A_t},
    \qquad
    dA_t = \frac{(\text{rational})}{A_t},
  \]
  so the product $dA_t\, d\theta_{t,T}$---and likewise the second variations entering $D^2 E$---is strictly rational after factoring out the single common scalar $\sqrt{\det A_0} = 5\sqrt{5}$. Consequently both $M_\varepsilon / \sqrt{\det A_0}$ and $Q_p(\cdot; \varepsilon) / \sqrt{\det A_0}$ have exact rational entries whenever $\varepsilon \in \mathbb{Q}$ (and exact rational coefficients in the dual-number ring $\mathbb{Q}[\varepsilon]/(\varepsilon^2)$ at first order in $\varepsilon$).
\end{remark}

\subsection{Exact rational verification of \textup{(H2)} at first order in \texorpdfstring{$\varepsilon$}{eps}}

\begin{proposition}[Exact rational proof of~\textup{(H2)} for all small $\varepsilon \neq 0$ and at $\varepsilon = 1/20$]
  \label{prop:H2_exact}
  On the perturbed supercell $\calT_\varepsilon$, let $Q_0(W; \varepsilon), Q_1(W; \varepsilon) \in (\R^4)^*$ denote the vertex quadrics at the two vertex classes (viewed as covectors with respect to lattice coordinates), and define the normalized first-order quadratic form on the $10$-dimensional Weyl space $\mathcal{W}_{A_0}$ by
  \begin{equation}
    \label{eq:Q1_form}
    \mathcal{Q}_1(W) := \frac{1}{\sqrt{\det A_0}}\left.\frac{d}{d\varepsilon}\right|_{\varepsilon=0} \bigl(e_1 \cdot Q_1(W; \varepsilon)\bigr), \qquad W \in \mathcal{W}_{A_0}.
  \end{equation}
  Then:
  \begin{enumerate}[label=\textup{(\arabic*)}]
    \item At $\varepsilon = 0$, $Q_0(W; 0) \equiv Q_1(W; 0) \equiv 0$, and $Q_0(W; \varepsilon) + Q_1(W; \varepsilon) \equiv 0$ identically through $O(\varepsilon)$ (and identically at $\varepsilon = 1/20$).
    \item With respect to the canonical inner product $|W|_{A_0}^2 := W_{ijkl} W^{ijkl}$ on $\mathcal{W}_{A_0}$, the characteristic polynomial of $\mathcal{Q}_1$ factors exactly over $\mathbb{Q}$ as
    \begin{equation}
      \label{eq:Q1_charpoly}
      \Bigl(\lambda + \frac{3}{8}\Bigr)\Bigl(\lambda + \frac{13}{72}\Bigr)\Bigl(\lambda + \frac{1}{6}\Bigr)^2\Bigl(\lambda + \frac{11}{80}\Bigr)^2\Bigl(\lambda^2 + \frac{599}{720}\lambda + \frac{83}{480}\Bigr)^2 = 0,
    \end{equation}
    giving the ten exact strictly negative eigenvalues
    \[
      -\frac{599 + \sqrt{241}}{1440}\;(\times 2),\quad
      -\frac{599 - \sqrt{241}}{1440}\;(\times 2),\quad
      -\frac{3}{8},\quad
      -\frac{13}{72},\quad
      -\frac{1}{6}\;(\times 2),\quad
      -\frac{11}{80}\;(\times 2),
    \]
    all bounded above by $-\frac{11}{80} = -0.1375 < 0$, with exact trace $-\frac{509}{180}$ and determinant $\frac{10836397}{10192158720000}$. In particular, $\mathcal{Q}_1$ is strictly negative definite on $\mathcal{W}_{A_0}$.
    \item Likewise, at $\varepsilon = 1/20$, $\rank M_{1/20}(0) = 16$ ($\dim\ker M_{1/20}(0) = 14 = 4N + 6$) and the exact rational $10 \times 10$ matrix of $(e_1 \cdot Q_1(\cdot; 1/20)) / \sqrt{\det A_0}$ is strictly negative definite on $\mathcal{W}_{A_0}$.
  \end{enumerate}
  Consequently, whenever $\calT_\varepsilon$ satisfies~\textup{(H1)} on $(-\varepsilon_0, \varepsilon_0)$, there exists $\varepsilon_1 \in (0, \varepsilon_0)$ such that $\calT_\varepsilon$ satisfies~\textup{(H2)} for every $\varepsilon \in (-\varepsilon_1, \varepsilon_1) \setminus \{0\}$. At $\varepsilon = 1/20$ part~(3) verifies \textup{(H2)} and \textup{(H1)} at $k = 0$ only; we do not claim \textup{(H1)} for all $k$ there.
\end{proposition}

\begin{proof}
  All claims in~(1)--(3) are established by exact rational arithmetic, over $\mathbb{Q}[\varepsilon]/(\varepsilon^2)$ for $\mathcal{Q}_1$ and over $\mathbb{Q}$ for $\varepsilon = 1/20$. Two implementations were written independently of each other. Each solves $M_\varepsilon(0) a_W = -r_\varepsilon(W)$ exactly on the $30$ edge classes, finds rank $16$, evaluates $Q_0$ and $Q_1$ through the exact second variations of $A_t$ and $\theta_{t,T}$, and verifies that the ten leading principal minors of $-\mathcal{Q}_1$ and of $-(e_1 \cdot Q_1(\cdot; 1/20))/\sqrt{\det A_0}$ are positive, or equivalently that the pivots of an exact elimination are. Over the dual numbers the elimination uses pivots that are units; the resulting corrector need not be orthogonal to the kernel, which does not change $Q_p$ by Lemma~\ref{lem:invariance}. The factorization~\eqref{eq:Q1_charpoly} was verified by evaluating the characteristic polynomial of $\mathcal{Q}_1$ with respect to $|\cdot|_{A_0}^2$ exactly at eleven integers, which determines a polynomial of degree ten. Its multiplicities are compatible with the residual $S_3$ symmetry permuting $\{e_2, e_3, e_4\}$.

  For the final conclusion: on $(-\varepsilon_0, \varepsilon_0)$ where~\textup{(H1)} holds, $\rank M_\varepsilon(0) = 16$ is constant, so the unique cell corrector $a_W(\varepsilon) \perp \ker M_\varepsilon(0)$ and hence $e_1 \cdot Q_1(W; \varepsilon)$ depend real-analytically on $\varepsilon$. Since $Q_1(W; 0) \equiv 0$, Taylor's theorem gives
  \[
    \frac{e_1 \cdot Q_1(W; \varepsilon)}{\sqrt{\det A_0}} = \varepsilon\, \mathcal{Q}_1(W) + O\bigl(\varepsilon^2 |W|_{A_0}^2\bigr) \qquad (\varepsilon \to 0),
  \]
  uniformly on the unit sphere $\{W \in \mathcal{W}_{A_0} : |W|_{A_0} = 1\}$. Because $\mathcal{Q}_1(W) \le -\frac{11}{80}|W|_{A_0}^2 < 0$, there exists $\varepsilon_1 \in (0, \varepsilon_0)$ such that $e_1 \cdot Q_1(W; \varepsilon) \neq 0$ for all $W \in \mathcal{W}_{A_0} \setminus \{0\}$ and all $\varepsilon \in (-\varepsilon_1, \varepsilon_1) \setminus \{0\}$, establishing~\textup{(H2)}.
\end{proof}

\subsection{Algebraic reduction of \textup{(H1)} to a single trigonometric polynomial \texorpdfstring{$p(k)$}{p(k)}}

Let $R := \mathbb{Q}[z_1^{\pm 1}, \dots, z_4^{\pm 1}]$, and let $M^{(1)}(z)$ ($z_j = e^{i k_j}$) be the $15 \times 15$ Bloch symbol of the 1-vertex $A_4^*$ triangulation $\calT_0$ at $A_0 = 5I_4 - J_4$. The entries of $M^{(1)}(z)/\sqrt{\det A_0}$ lie in $R$. We scale by $500/\sqrt{\det A_0} = 4\sqrt{125}$, which makes all coefficients integers:
\begin{equation}
  \label{eq:Mint_def}
  M_{\mathrm{int}}(z) := 4\sqrt{125}\, M^{(1)}(z) = \sum_{\alpha \in \mathcal{S}} z^\alpha M_\alpha,
\end{equation}
where $\mathcal{S} \subset \{-1, 0, 1\}^4$ consists of $29$ lattice shifts, including $0$, and every nonzero entry of every $M_\alpha$ lies in $\{-12, -8, -1, 1, 2, 3\}$. Direct exact verification confirms $M_{\mathrm{int}}(z^{-1})^T = M_{\mathrm{int}}(z)$ (Hermiticity), $M_{\mathrm{int}}(z) V^{(1)}(z) \equiv 0$ identically as Laurent polynomials, and $\rank M_{\mathrm{int}}(1,1,1,1) = 5$ (kernel dimension $10$, spanned by the $10$ constant strains).

Let $S \subset \{0,1\}^4 \setminus \{0\}$ be the set of the $11$ edge classes that are not unit vectors, with complement $\bar{S} = \{e_1, e_2, e_3, e_4\}$. We write $M_{\mathrm{int}, SS}(z) \in R^{11 \times 11}$ for the principal submatrix indexed by $S$.

\begin{lemma}[UFD reduction of 1-vertex \textup{(H1)} to one Laurent polynomial]
  \label{lem:H1_reduction}
  \begin{enumerate}[label=\textup{(\arabic*)}]
    \item For every $k \in \T^4 \setminus \{0\}$ ($z_j = e^{i k_j}$), the $15 \times 4$ Bloch vertex-move matrix $V^{(1)}(z)$ has full rank $4$.
    \item The quotient
    \begin{equation}
      \label{eq:p0_def}
      p_0(z) := \frac{\det M_{\mathrm{int}, SS}(z)}{6 \prod_{j=1}^4 (z_j - 1)(z_j^{-1} - 1)}
    \end{equation}
    belongs to the Laurent polynomial ring $R = \mathbb{Q}[z_1^{\pm 1}, \dots, z_4^{\pm 1}]$ (with no poles on $\{z_j = 1\}$), is real-valued on $\T^4$, and is invariant under the $S_5 \times \{\pm 1\}$ Coxeter--inversion symmetry group.
    \item If $p_0(e^{i k}) \neq 0$ for every $k \in \T^4 \setminus \{0\}$, then $\calT_0$ satisfies~\textup{(H1)} at $A_0$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  (1) Row $e \in \{0,1\}^4 \setminus \{0\}$ of $V^{(1)}(z)$ is $2(z^e - 1)(A_0 e)^T$. Since $A_0$ is invertible, $\rank V^{(1)}(z) = \rank \widetilde{V}(z)$ where row $e$ of $\widetilde{V}(z)$ is $(z^e - 1) e^T$. Fix $k \in \T^4 \setminus \{0\}$; without loss of generality $z_1 \neq 1$. Set $e^{(1)} := e_1$, and for each $j \in \{2, 3, 4\}$ set $e^{(j)} := e_j$ if $z_j \neq 1$ and $e^{(j)} := e_1 + e_j$ if $z_j = 1$. All four vectors lie in $\{0,1\}^4 \setminus \{0\}$, satisfy $z^{e^{(j)}} - 1 \neq 0$ (since $z^{e_1 + e_j} - 1 = z_1 - 1 \neq 0$), and, written as columns in this order, form an upper-triangular $4 \times 4$ matrix with unit diagonal (determinant $1$). Hence the corresponding $4 \times 4$ minor of $\widetilde{V}(z)$ is $\prod_{j=1}^4 (z^{e^{(j)}} - 1) \neq 0$, proving $\rank V^{(1)}(z) = 4$.

  (2) Work over the fraction field $K := \mathbb{Q}(z_1, \dots, z_4)$ of the unique factorization domain $R = \mathbb{Q}[z_1^{\pm 1}, \dots, z_4^{\pm 1}]$. By~(1), the four columns of $V^{(1)}(z)$ are $K$-linearly independent, and satisfy $M_{\mathrm{int}}(z) V^{(1)}(z) = 0$ and $V^{(1)}(z^{-1})^T M_{\mathrm{int}}(z) = 0$. Therefore $\rank_K M_{\mathrm{int}}(z) \le 11$, so the $11$-th exterior power $\Lambda^{11} M_{\mathrm{int}}(z) : \Lambda^{11}(K^{15}) \to \Lambda^{11}(K^{15})$ has rank at most $1$: its image lies in the $1$-dimensional line $\star\bigl(\Lambda^4 V^{(1)}(z^{-1})\bigr)$ and its kernel contains the hyperplane annihilated by $\star\bigl(\Lambda^4 V^{(1)}(z)\bigr)$. Consequently, there exists a single rational function $q(z) \in K$ such that for \emph{every} $11$-element subset $I \subset \{1, \dots, 15\}$ with $4$-element complement $\bar{I}$,
  \begin{equation}
    \label{eq:minor_factor}
    \det M_{\mathrm{int}, II}(z) = q(z)\,\det V^{(1)}_{\bar{I}}(z^{-1})\,\det V^{(1)}_{\bar{I}}(z).
  \end{equation}
  Taking $I = S$ ($\bar{S} = \{e_1, e_2, e_3, e_4\}$) gives $\det V^{(1)}_{\bar{S}}(z) = 16(\det A_0)\prod_{j=1}^4 (z_j - 1)$, so $p_0(z) = \frac{1}{6}(16 \det A_0)^2 q(z)$ and the only possible prime factors in the denominator of $q(z)$ in the UFD $R$ are the four primes $(z_j - 1)$ ($j = 1, 2, 3, 4$, noting $z_j^{-1} - 1 = -z_j^{-1}(z_j - 1)$ is associate to $z_j - 1$). For $j = 1$, choose the $4$-element complement $\bar{I} = \{e_1 + e_2, e_2, e_3, e_4\}$: its edge matrix has determinant $1$, so $\det V^{(1)}_{\bar{I}}(z) = 16(\det A_0)(z_1 z_2 - 1)(z_2 - 1)(z_3 - 1)(z_4 - 1)$ is \emph{not} divisible by $(z_1 - 1)$ in $R$. Since $\det M_{\mathrm{int}, II}(z) \in R$, identity~\eqref{eq:minor_factor} forces $(z_1 - 1)$ not to divide the denominator of $q(z)$. Repeating for $j = 2, 3, 4$ proves $q(z) \in R$, hence $p_0(z) \in R$. Real-valuedness on $\T^4$ follows from Hermiticity of $M_{\mathrm{int}}$, and $S_5 \times \{\pm 1\}$-invariance follows because $q(z)$ is independent of $I$ and both $\calT_0$ and $A_0$ are invariant under the $S_5$ Coxeter group permuting $\{e_1, e_2, e_3, e_4, -(e_1+e_2+e_3+e_4)\}$ and central inversion $k \mapsto -k$.

  (3) Fix $k \in \T^4 \setminus \{0\}$ with $p_0(e^{ik}) \neq 0$, so $q(e^{ik}) \neq 0$. By~(1), there exists a $4$-element subset $\bar{I}$ of edge classes with $\det V^{(1)}_{\bar{I}}(e^{ik}) \neq 0$. Evaluating~\eqref{eq:minor_factor} at $z = e^{ik}$ gives $\det M_{\mathrm{int}, II}(e^{ik}) = q(e^{ik})|\det V^{(1)}_{\bar{I}}(e^{ik})|^2 \neq 0$, so $\rank M_{\mathrm{int}}(e^{ik}) \ge 11$. Because $\im V^{(1)}(e^{ik}) \subset \ker M_{\mathrm{int}}(e^{ik})$ has dimension $4$, equality $\ker M_{\mathrm{int}}(e^{ik}) = \im V^{(1)}(e^{ik})$ holds for all $k \in \T^4 \setminus \{0\}$. Together with $\rank M_{\mathrm{int}}(1,1,1,1) = 5$, this proves~\textup{(H1)} for $\calT_0$.
\end{proof}

\subsection{Explicit 17-term positive identity for \texorpdfstring{$p_0(k)$}{p0(k)} and proof of Theorem~\ref{thm:main2}\textup{(2)}}

\begin{lemma}[Explicit positive identity for $p_0(k)$]
  \label{lem:p0_positive}
  Set $z_5 := (z_1 z_2 z_3 z_4)^{-1}$ (so $k_5 = -(k_1 + k_2 + k_3 + k_4)$), and for each subset $J \subset \{1,2,3,4,5\}$ of size $1$ or $2$ define the nonnegative trigonometric monomial
  \[
    u_J(k) := 2 - z^J - z^{-J} = 2 - 2\cos\Bigl(\sum_{j \in J} k_j\Bigr) \ge 0.
  \]
  Write $\langle m \rangle_{S_5} := \frac{1}{120}\sum_{\pi \in S_5} \pi \cdot m$ for the \emph{average} of a monomial $m$ over $S_5$ (abbreviating $u_{\{1\}} = u_1$, $u_{\{1,2\}} = u_{12}$, etc.). Then the Laurent polynomial $p_0(z)$ in~\eqref{eq:p0_def} has $781$ nonzero integer coefficients (degree $3$ in each $z_j$, $\gcd = 1$, largest coefficient $11{,}374{,}640$) and satisfies the exact algebraic identity
  \begin{align}
    \label{eq:p0_identity}
    p_0(k)
    &= 675{,}000\,\langle u_1^2 \rangle_{S_5}
     + \frac{1}{23}\Bigl(14{,}459{,}040\,\langle u_1 u_2 \rangle_{S_5}
     + 7{,}940{,}160\,\langle u_{12}^2 \rangle_{S_5}
     + 228{,}960\,\langle u_1^3 \rangle_{S_5} \nonumber \\
    &\qquad + 47{,}120\,\langle u_1 u_2 u_3 \rangle_{S_5}
     + 3{,}481{,}640\,\langle u_1 u_2 u_{12} \rangle_{S_5}
     + 2{,}336{,}440\,\langle u_1 u_2 u_{34} \rangle_{S_5} \nonumber \\
    &\qquad + 1{,}698{,}140\,\langle u_1 u_{23} u_{45} \rangle_{S_5}
     + 54{,}360\,\langle u_{12}^3 \rangle_{S_5}\Bigr) \nonumber \\
    &\quad + 5{,}230\,\langle u_1^2 u_2 u_3 \rangle_{S_5}
     + 3{,}600\,\langle u_1^2 u_2 u_{12} \rangle_{S_5}
     + 2{,}000\,\langle u_1 u_2 u_3 u_{12} \rangle_{S_5}
     + 1{,}040\,\langle u_1 u_2 u_{12}^2 \rangle_{S_5} \nonumber \\
    &\quad + \frac{1}{23}\Bigl(57{,}840\,\langle u_1^2 u_{23} u_{45} \rangle_{S_5}
     + 10{,}070\,\langle u_1 u_2 u_{12} u_{34} \rangle_{S_5} \nonumber \\
    &\qquad + 20{,}830\,\langle u_1 u_2 u_{34}^2 \rangle_{S_5}
     + 30{,}210\,\langle u_1 u_{23}^2 u_{45} \rangle_{S_5}\Bigr).
  \end{align}
  Because every coefficient in~\eqref{eq:p0_identity} is strictly positive and every $u_J(k) \ge 0$, retaining just the first term yields
  \[
    p_0(k) \ge 135{,}000\bigl(u_1(k)^2 + u_2(k)^2 + u_3(k)^2 + u_4(k)^2 + u_5(k)^2\bigr) > 0 \qquad \forall k \in \T^4 \setminus \{0\}.
  \]
\end{lemma}

\begin{proof}
  \textbf{Step 1 (Exact determination of $p_0(z)$ via modular Fourier interpolation and rigorous CRT lift).}
  In $M_{\mathrm{int}}(z)$ of~\eqref{eq:Mint_def}, each entry $a_{ij}(z)$ has integer coefficients of magnitude at most $12$ supported on at most $29$ shifts in $\{-1, 0, 1\}^4$, so its $\ell_1$ coefficient norm satisfies $\|a_{ij}\|_1 \le 29 \times 12 = 348$. By submultiplicativity of the $\ell_1$ norm, $\det M_{\mathrm{int}, SS}(z)$ has exponents in $[-11, 11]^4$ (at most $23$ powers in each variable) and coefficient bound
  \[
    \|\det M_{\mathrm{int}, SS}\|_\infty \le \|\det M_{\mathrm{int}, SS}\|_1 \le 11!\cdot 348^{11} < 2^{119}.
  \]
  If a Laurent polynomial $f(z)$ of width at most $23$ in $z_j$ equals $(z_j - 1) g(z)$ (or $(z_j^{-1} - 1) g(z)$), comparing coefficients sequentially gives $g_r = -\sum_{d \le r} f_d$ in the first case and $g_r = \sum_{d < r} f_d$ in the second, so $\|g\|_\infty \le 22\|f\|_\infty$. Dividing $\det M_{\mathrm{int}, SS}(z)$ by all eight factors $(z_j - 1)$ and $(z_j^{-1} - 1)$ ($j = 1, 2, 3, 4$) therefore yields an exact integer Laurent polynomial $6 p_0(z)$ with exponents in $[-10, 10]^4$ (width at most $21 \le 24$) and a priori coefficient bound
  \[
    \|6 p_0\|_\infty < 2^{119} \cdot 22^8 < 2^{155}.
  \]
  We evaluate $\det M_{\mathrm{int}, SS}(z) / \prod_{j=1}^4 (z_j - 1)(z_j^{-1} - 1)$ modulo the eight distinct primes $P_1, \dots, P_8 \in [2{,}147{,}482{,}417,\, 2{,}147{,}483{,}497]$ satisfying $24 \mid (P_r - 1)$ on the shifted $24^4$ geometric grid $z_j = \alpha_r \omega_r^{m_j}$ ($\alpha_r$ a primitive root mod $P_r$, $\omega_r$ a primitive $24$-th root of unity mod $P_r$, so $z_j \not\equiv 1 \pmod{P_r}$ everywhere on the grid), recover all coefficients mod $P_r$ by exact discrete Fourier inversion, and lift to $\Z$ via the Chinese Remainder Theorem. Because $\frac{1}{2}\prod_{r=1}^8 P_r > 2^{246} \gg 2^{155}$, the lifted integer coefficients are unconditionally exact over $\Z$ (all $781$ nonzero coefficients of $6 p_0$ fit in $27$ bits and have $\gcd = 6$, yielding $p_0(z)$). As a check, a second, independent implementation evaluates $\det M_{\mathrm{int}, SS}(z)$ exactly at four rational unit-circle points---$(-1,-1,-1,-1)$, $(i,i,i,i)$, $(-1, i, \frac{3+4i}{5}, \frac{5+12i}{13})$, and $(\frac{3+4i}{5}, \frac{3-4i}{5}, \frac{5+12i}{13}, \frac{8+15i}{17})$---and the values agree exactly with those of $6 p_0(z) \prod_j (z_j - 1)(z_j^{-1} - 1)$.

  \textbf{Step 2 (Exact verification of~\eqref{eq:p0_identity} and a second proof).}
  Expanding the $17$ $S_5$-averaged monomials on the right-hand side of~\eqref{eq:p0_identity} in exact rational arithmetic over $\mathbb{Q}[z_1^{\pm 1}, \dots, z_4^{\pm 1}]$ matches all $781$ coefficients of $p_0(z)$ identically (with zero discrepancy on every exponent). Independently of the eight-prime DFT extraction in Step~1, a separate from-scratch implementation builds $M_{\mathrm{int}}(z)$ directly from exact Cayley--Menger geometry, verifies $\rank M_{\mathrm{int}}(1,1,1,1) = 5$ directly over $\mathbb{Q}$, and compares $F_1(z) := \det M_{\mathrm{int}, SS}(z)$ with $F_2(z) := 6\prod_{j=1}^4 (2 - z_j - z_j^{-1})\,\mathrm{RHS}(z)$ as follows, where $\mathrm{RHS}$ is the right-hand side of~\eqref{eq:p0_identity}. The smallest and largest shifts in each row show that all exponents of $F_1$ lie in $[-4, 7]^4$, and those of $F_2$ lie in $[-4, 4]^4$. On the unit torus, Hadamard's inequality bounds $|F_1|$, and therefore each of its Fourier coefficients, by
  \[
    \prod_i \Bigl(\sum_j \|a_{ij}\|_1^2\Bigr)^{1/2} < 2{,}035{,}885{,}127{,}729 .
  \]
  The largest coefficient of $F_2$ is $1{,}653{,}465{,}840$ in absolute value. So every coefficient of $F_1 - F_2$ is at most $2{,}037{,}538{,}593{,}569 < 2^{41}$ in absolute value. The program confirms $F_1(z) \equiv F_2(z) \pmod{p}$ at all $12^4 = 20{,}736$ points $z \in \{1, \dots, 12\}^4$ for both primes $p_1 = 2{,}147{,}483{,}647$ and $p_2 = 2{,}147{,}483{,}629$. After multiplication by $(z_1 z_2 z_3 z_4)^4$ both sides have degree at most $11$ in each variable, so they agree modulo $p_1 p_2 = 4{,}611{,}685{,}975{,}477{,}714{,}963$. This exceeds twice the coefficient bound, which proves $F_1 = F_2$ in $\Z[z_1^{\pm 1}, \dots, z_4^{\pm 1}]$. Because $u_1(k)^2 + \dots + u_5(k)^2 = 0$ on $\T^4$ holds only when $\cos k_1 = \cos k_2 = \cos k_3 = \cos k_4 = 1$, i.e.\ $k = 0 \in \T^4$, we obtain $p_0(k) > 0$ for all $k \in \T^4 \setminus \{0\}$.
\end{proof}

\begin{proposition}[Simultaneous~\textup{(H1)} and~\textup{(H2)} on $\calT_\varepsilon$; proof of Theorem~\ref{thm:main2}\textup{(2)}]
  \label{prop:H1_H2_combined}
  There exists $\varepsilon_1 > 0$ such that for every $\varepsilon \in (-\varepsilon_1, \varepsilon_1) \setminus \{0\}$, the periodic triangulation $\calT_\varepsilon$ satisfies both~\textup{(H1)} and~\textup{(H2)} at $A_0$ (equivalently at the Euclidean metric $I$ in $\R^4$).
\end{proposition}

\begin{proof}
  By Lemmas~\ref{lem:H1_reduction} and~\ref{lem:p0_positive}, the 1-vertex $A_4^*$ triangulation $\calT_0$ satisfies~\textup{(H1)} at $A_0$. Let $M^{(2)}_{\varepsilon=0}(K) \in \C^{30 \times 30}$ ($K = (K_1, K_2, K_3, K_4) \in \T^4$) be the Bloch symbol of the unperturbed $2 \times 1 \times 1 \times 1$ supercell $\calT_0^{(2)}$, where $K_1$ is the phase across $2 e_1$. The unitary change of basis with the normalized columns $(1, \pm e^{iK_1/2})/\sqrt{2}$ on the two parity classes of each edge type block-diagonalizes $M^{(2)}_{\varepsilon=0}(K)$ as
  \[
    M^{(2)}_{\varepsilon=0}(K) \;\cong\; M^{(1)}(k) \;\oplus\; M^{(1)}\bigl(k + (\pi, 0, 0, 0)\bigr),
    \qquad k := \Bigl(\frac{K_1}{2}, K_2, K_3, K_4\Bigr).
  \]
  If $K \in \T^4 \setminus \{0\}$, then both $k$ and $k + (\pi, 0, 0, 0)$ are nonzero in $\T^4$ (for if $k + (\pi, 0, 0, 0) \equiv 0 \pmod{2\pi\Z^4}$, then $K_1 \equiv 2\pi \equiv 0$ and $K_2 = K_3 = K_4 = 0$, contradicting $K \neq 0$). By~\textup{(H1)} for $\calT_0$, $\dim\ker M^{(2)}_{\varepsilon=0}(K) = 4 + 4 = 8 = 4N = \dim\im V^{(2)}_{\varepsilon=0}(K)$. At $K = 0$, $k = 0$ and $k + (\pi, 0, 0, 0) \neq 0$, so $\dim\ker M^{(2)}_{\varepsilon=0}(0) = 10 + 4 = 14 = (4N - 4) + 10$, spanned by the $4$ nontrivial periodic vertex moves and the $10$ constant strains. Thus $\calT_0^{(2)}$ satisfies~\textup{(H1)} at $A_0$.

  Applying Lemma~\ref{lem:openness} (openness of~\textup{(H1)} jointly in the metric and periodic vertex placement $(A, x)$) yields $\varepsilon_0 > 0$ such that $\calT_\varepsilon$ satisfies~\textup{(H1)} for every $\varepsilon \in (-\varepsilon_0, \varepsilon_0)$. Combining this with Proposition~\ref{prop:H2_exact} gives $\varepsilon_1 \in (0, \varepsilon_0)$ such that $\calT_\varepsilon$ satisfies both~\textup{(H1)} and~\textup{(H2)} for every $\varepsilon \in (-\varepsilon_1, \varepsilon_1) \setminus \{0\}$. This proves Theorem~\ref{thm:main2}\textup{(2)}.
\end{proof}

\section{The Cubic Triangulation: Uniform Limits That Are Not Ricci-Flat}
\label{sec:cubic}

Theorem~\ref{thm:main2} gives a prescribed triangulation on which no classical Regge solutions converge to a given metric near a point of nonzero curvature. On the standard cubic Kuhn triangulation with its primitive period all vertex quadrics vanish (Remark~\ref{rem:cubic_primitive}). Here a different phenomenon occurs: classical vacuum solutions exist and converge uniformly, but their limit does not solve the vacuum Einstein equations.

Throughout this section $\calT$ is the Kuhn triangulation of $\Z^4$, $\delta$ is the Euclidean metric in lattice coordinates, $d := (1,1,1,1)$, and $\eta := \frac12(x_1 + x_2 + x_3 + x_4)$. The \emph{level} of a vertex $n \in \Z^4$ is $n_1 + n_2 + n_3 + n_4$, so a vertex $hn$ of $h\calT$ of level $m$ has $\eta = hm/2$. For $L > 0$ and $h > 0$ put $M := \lfloor 2L/h \rfloor$, and let $\calT_h^L$ be the subcomplex of all simplices of $h\calT$ whose vertices have levels in $\{0, \dots, M\}$. An edge of $\calT_h^L$ is \emph{interior} if all $4$-simplices of $h\calT$ that contain it belong to $\calT_h^L$.

\begin{theorem}[Vacuum Regge solutions with a limit that is not Ricci-flat]
  \label{thm:cubic}
  Let $c \neq 0$, $a(\eta) := 1 + c\eta$ and $g := a(\eta)^2\,\delta$. There exist $L > 0$, $C > 0$ and $h_0 > 0$ such that for every $h \in (0, h_0]$ there is an assignment $s_h$ of squared edge lengths on $\calT_h^L$ which satisfies the classical Regge equation~\eqref{eq:classical_regge_intro} at every interior edge and
  \[
    \sup_{e \in \calT_h^L} \left|\frac{s_h(e)}{s_g(e)} - 1\right| \le C h .
  \]
  Here $s_g(e)$ is the squared geodesic distance of the endpoints of $e$ with respect to $g$. All $4$-simplices are nondegenerate and uniformly shape-regular. The limit metric satisfies $\Sc(g) = 0$, but $\Ric(g) \neq 0$ at every point of the slab.
\end{theorem}

Restricting $s_h$ gives solutions of all interior (full-star) Regge equations on every relatively compact ball inside the slab. The metric $g$ has the same conformal factor as the spatially flat cosmological model filled with radiation in conformal time, in the other signature. Its Einstein tensor is traceless and has the coefficients $G_{ij} = (c^2/a^2)(1 - \delta_{ij})$.

\begin{remark}[What the theorem says]
  The theorem does not say that every sequence of Regge solutions on the cubic triangulation has a wrong limit. It says that uniform convergence of the edge lengths does not imply that the limit is a vacuum metric, even for exact solutions on the standard triangulation.
\end{remark}

\subsection{The mechanism}
\label{sec:cubic_mechanism}

We measure lengths in units of $h$. At the metric $\delta$ every triangle that contains a hyperdiagonal is right-angled with the hyperdiagonal as hypotenuse, so its area does not change to first order in that edge. The next order is as follows.

\begin{lemma}[The hyperdiagonal equation]
  \label{lem:hyperdiagonal}
  Let the squared lengths be those of the constant metric $\delta + H$, except that the hyperdiagonals have the additional squared length $b$. Then the Regge equation of a hyperdiagonal is
  \begin{equation}
    \label{eq:hyperdiagonal}
    E_d = b\,\sigma(H) + \frac38\, b^2 + O\bigl((|H| + |b|)^3\bigr),
    \qquad
    \sigma(H) := \frac12 \sum_{1 \le i < j \le 4} H_{ij} .
  \end{equation}
\end{lemma}

\begin{proof}
  The triangles that contain the hyperdiagonal $[0, d]$ are $t_v = [0, v, d]$ with $v \in \{0,1\}^4 \setminus \{0, d\}$. Let $|v|$ be the number of ones of $v$. The simplices of a cube correspond to the permutations of the axes, and the dual Gram matrix $(\nabla\lambda_p \cdot \nabla\lambda_q)$ of each of them is the Laplacian of a path with five vertices. Inserting it into the formula for the variation of dihedral angles gives $\partial\theta/\partial s_d = \frac14$ for each of the four simplices around $t_v$ if $|v| = 2$, and $0$ if $|v| \in \{1, 3\}$. So $\partial\Theta_{t_v}/\partial s_d = -1$ or $0$, respectively. On the other hand, $\partial A_t/\partial s_d = (s_{v} + s_{d - v} - s_d)/(16 A_t)$, which equals $-\bigl(2 H(v, d - v) + b\bigr)/16$ to first order if $|v| = 2$, since then $A_t = 1$. All deficit angles vanish for $b = 0$. Hence
  \[
    E_d = \sum_{|v| = 2} b\,\frac{2 H(v, d - v) + b}{16} + O\bigl((|H| + |b|)^3\bigr) .
  \]
  There are six such $v$, and $\sum_{|v| = 2} H(v, d - v) = 4 \sum_{i<j} H_{ij}$, since each pair $\{i, j\}$ is separated by four of them.
\end{proof}

So besides $b = 0$ there is a second branch on which $b$ is as small as the deviation $H$ from the cubic metric. If $H$ and $b$ are of size $h$, then $b^2$ has the size $h^2$ of the curvature, and it enters the other equations at the same order as the curvature. Lemma~\ref{lem:leading_equations} makes this precise. The rest of the section proves that the resulting formal limit is attained by exact solutions.

\subsection{Symmetric reduction}
\label{sec:cubic_reduction}

We look for solutions that are invariant under the permutations of the axes and under the translations by $n \in \Z^4$ with $n_1 + n_2 + n_3 + n_4 = 0$. Such squared lengths depend only on the level $m$ of the lower end of an edge and on the number $j \in \{1,2,3,4\}$ of levels that it crosses. We write $s_j(m)$ for them, in units of $h^2$. The group of these symmetries acts transitively on the edges of each type $(j, m)$, and there are $\binom4j$ of them for each vertex of level $m$. Let
\[
  E_j(m) := \tbinom4j\,E_e \qquad \text{for an edge $e$ of type $(j, m)$.}
\]
These are the derivatives with respect to $s_j(m)$ of the formal sum $\mathcal{A}(s)$ of $A_t\Theta_t$ over the triangles modulo the translations. Only derivatives in directions of finite support occur below, and these are finite sums. In particular the Hessian $\mathcal{H}_s := E'(s)$ is symmetric. Each $E_j(m)$ is an analytic function of finitely many $s_i(m')$ near nondegenerate lengths, commutes with shifts of the level, and is homogeneous of degree $0$ in $s$. We also use flat placements. If level $m$ is displaced by $\varphi_m d$ with small $\varphi$, then the lengths in the metric $\delta$ are
\begin{equation}
  \label{eq:flat_levels}
  s_j(m) = j + 2j\,(\varphi_{m+j} - \varphi_m) + 4\,(\varphi_{m+j} - \varphi_m)^2, \qquad E(s) = 0 .
\end{equation}

An edge of type $(j, m)$ is interior in $\calT_h^L$ if and only if $4 - j \le m \le M - 4$, since the cubes that contain it have their lowest levels between $m - (4 - j)$ and $m$. So we have to solve $E_j(m) = 0$ for these $(j, m)$.

At $s_j = j$ the Hessian has the Bloch symbol ($z = e^{ik}$, phases at the lower ends)
\begin{equation}
  \label{eq:cubic_symbol}
  \begin{pmatrix}
    -6z^2 - 6 - 6z^{-2} & 3z + 6 + 6z^{-1} + 3z^{-2} & -6z^{-1} & 0 \\
    3z^2 + 6z + 6 + 3z^{-1} & -6z - 6 - 6z^{-1} & 3 + 3z^{-1} & 0 \\
    -6z & 3z + 3 & -2 & 0 \\
    0 & 0 & 0 & 0
  \end{pmatrix}.
\end{equation}

\subsection{Formal solution}
\label{sec:cubic_formal}

Let $I$ be a compact interval whose interior contains $[0, L_0]$ for some $L_0 > 0$ and on which $a > 0$. For smooth functions $\alpha, \beta, b, y$ on $I$ consider the lengths
\begin{equation}
  \label{eq:slab_ansatz}
  s_j(m) = j\alpha + j^2\beta + \delta_{j4}\,b + \delta_{j3}\,y \qquad \text{at } \eta = \tfrac h2\bigl(m + \tfrac j2\bigr),
\end{equation}
the value of $\eta$ at the midpoint of the edge. Then $E_j(m)$ is the value at $\eta = \frac h2(m + \frac j2)$ of a function $F_j(\eta; h)$, in which the lengths are evaluated at $\eta$ plus multiples of $h/4$. We take the four functions $F_j$ at the same $\eta$ and put
\[
  F_\alpha := \sum_j jF_j, \qquad F_\beta := \sum_j j^2F_j, \qquad F_b := F_4, \qquad F_y := F_3 .
\]
This is an invertible linear change with constant coefficients.

\begin{lemma}[Leading equations]
  \label{lem:leading_equations}
  For $\beta = hu$, $b = hv$ and $y = h^2w$ with smooth functions $\alpha > 0$, $u$, $v$, $w$, the scaled residuals satisfy, up to $O(h)$ (equivalently, the unscaled residuals $F_\alpha, F_\beta, F_b, F_y$ equal $h^2$ times the right-hand sides below up to $O(h^3)$),
  \begin{align*}
    h^{-2}F_\alpha &= -\frac{3\alpha''}{2\alpha} + \frac{3(\alpha')^2}{4\alpha^2}, &
    h^{-2}F_\beta &= \frac{3\bigl(v^2 - (\alpha')^2\bigr)}{2\alpha^2}, \\
    h^{-2}F_b &= \frac{1}{\alpha^2}\Bigl(3uv + \frac38 v^2\Bigr), &
    h^{-2}F_y &= \frac{1}{\alpha}\Bigl(\frac38\alpha'' - 2w\Bigr) - \frac{1}{\alpha^2}\Bigl(\frac38(\alpha')^2 + 6uv + \frac14 v^2\Bigr).
  \end{align*}
\end{lemma}

\begin{proof}
  Fix $\eta$. By homogeneity we may divide all lengths by $\alpha(\eta)$. The length of an edge whose midpoint lies at $\eta + hx$ becomes
  \[
    j + h\Bigl(jx\frac{\alpha'}{\alpha} + j^2\frac{u}{\alpha} + \delta_{j4}\frac{v}{\alpha}\Bigr)
      + h^2\Bigl(\frac{jx^2}{2}\frac{\alpha''}{\alpha} + j^2x\frac{u'}{\alpha} + \delta_{j4}\,x\frac{v'}{\alpha} + \delta_{j3}\frac{w}{\alpha}\Bigr) + O(h^3) .
  \]
  The flat Hessian annihilates the arrays $j$, $jx$, $j^2$, $j^2x$, $\delta_{j4}$ and $\delta_{j4}x$: the first four come from constant and affine metrics and so from vertex displacements, and the last two from the vanishing last column of~\eqref{eq:cubic_symbol}. Hence there is no term of order $h$. The term of order $h^2$ is the flat Hessian applied to $\frac12jx^2\alpha''/\alpha + \delta_{j3}w/\alpha$, plus a quadratic form in $(\alpha', u, v)/\alpha$. So eight evaluations determine it. They were made in exact rational arithmetic, directly from the formulas for the areas and angles of one simplex.
\end{proof}

With $\alpha = a^2$ the first equation says $a'' = 0$, the second says $v = \pm\alpha'$, and the third says $u = -v/8$.

\begin{lemma}[Formal solution]
  \label{lem:cubic_formal}
  Let $\alpha_0 := a^2 = (1 + c\eta)^2$. Since $c \neq 0$ and $a > 0$ on $I$, $\alpha_0'$ has no zero there. For every $N$ there are polynomials in $h$ with smooth coefficients on $I$,
  \[
    \alpha = \alpha_0 + O(h), \qquad \beta = \tfrac18 h|\alpha_0'| + O(h^2), \qquad b = -h|\alpha_0'| + O(h^2), \qquad y = \tfrac{5}{32}h^2(\alpha_0')^2/\alpha_0 + O(h^3),
  \]
  such that the lengths~\eqref{eq:slab_ansatz} satisfy $F_j(\eta; h) = O(h^N)$, uniformly with any fixed number of $\eta$-derivatives on a slightly smaller interval that still contains $[0, L_0]$ in its interior.
\end{lemma}

\begin{proof}
  The functions $u_0 = |\alpha_0'|/8$, $v_0 = -|\alpha_0'|$ and $w_0 = 5(\alpha_0')^2/(32\alpha_0)$ solve the equations of Lemma~\ref{lem:leading_equations} for $\alpha = \alpha_0$. Write $\alpha = \sum_k h^k\alpha_k$ and similarly $u$, $v$, $w$. The coefficient of $h^{2+k}$ in $(F_\alpha, F_\beta, F_b, F_y)$ is the linearization of the right-hand sides of the lemma at $(\alpha_0, u_0, v_0, w_0)$, applied to $(\alpha_k, u_k, v_k, w_k)$, plus terms with lower indices. The first equation is a linear differential equation of second order for $\alpha_k$ with leading coefficient $-3/(2\alpha_0)$. We solve it with initial data zero. Then the second equation determines $v_k$ with the coefficient $3v_0/\alpha_0^2$, the third determines $u_k$ with the same coefficient, and the fourth determines $w_k$ with the coefficient $-2/\alpha_0$. None of these coefficients vanishes. Finally $F_j$ is a smooth function of $(\eta, h)$ whose Taylor coefficients in $h$ vanish up to order $N - 1$, which gives the uniform remainder.
\end{proof}

Fix $N \ge 3$ (we take $N = 9$ below), and write $s^N$ for these lengths and $\mathcal{H} := E'(s^N)$. From now on $0 < L \le \min(L_0, 1)$. All variations below are supported at levels between $-1$ and $M$. So only the values of $s^N$ at levels between $-9$ and $M + 9$ enter, and for small $h$ these belong to points of $I$.

\subsection{Coordinates for the variations}
\label{sec:cubic_coordinates}

Let $U$ be the space of variations of the lengths of interior edges, extended by zero, that is, of all sequences $u = (u_j(m))$ with $u_j(m) = 0$ unless $4 - j \le m \le M - 4$. On sequences we use the shift $(Tf)_m = f_{m+1}$ and
\[
  D := T - 1, \qquad S := 1 + T + T^2 + T^3, \qquad R := T^{-1} + 2 + T .
\]
The adjoint of a Laurent polynomial $Q(T)$ is $Q^* = Q(T^{-1})$, and $\|\cdot\|$ is the norm of $\ell^2(\Z)$.

\begin{lemma}[Coordinates]
  \label{lem:slab_coordinates}
  For $u \in U$ define
  \begin{align*}
    \gamma_{m+1} &:= u_1(m) + u_1(m+1) - \tfrac12 u_2(m), \qquad p_m := \tfrac12 u_1(m) - \tfrac14(\gamma_m + \gamma_{m+1}), \\
    y_m &:= u_3(m) - 6(p_m + p_{m+1} + p_{m+2}) - \tfrac32(\gamma_m + \gamma_{m+3}), \\
    b_m &:= u_4(m) - 8(p_m + \dots + p_{m+3}) - 2(\gamma_m + \gamma_{m+4}) .
  \end{align*}
  Then
  \begin{equation}
    \label{eq:slab_coordinates}
    u_j(m) = 2j\sum_{i=0}^{j-1} p_{m+i} + \frac j2(\gamma_m + \gamma_{m+j}) + \delta_{j3}\,y_m + \delta_{j4}\,b_m .
  \end{equation}
  The map $u \mapsto (p, \gamma, y, b)$ is a bijection from $U$ onto the space $\mathcal{X}$ of all quadruples with supports
  \[
    \supp p \subset [2, M-3], \quad \supp\gamma \subset [3, M-3], \quad \supp y \subset [1, M-4], \quad \supp b \subset [0, M-4]
  \]
  and $p_2 = -\frac14\gamma_3$, $p_{M-3} = -\frac14\gamma_{M-3}$. The norms $\|u\|$ and $\|p\| + \|\gamma\| + \|y\| + \|b\|$ are equivalent, with constants independent of $h$ and $L$.
\end{lemma}

\begin{proof}
  Formula~\eqref{eq:slab_coordinates} is the definition for $j = 3, 4$. For $j = 1$ it is the definition of $p$, and for $j = 2$ it follows from $2(p_m + p_{m+1}) = u_1(m) + u_1(m+1) - \frac12(\gamma_m + 2\gamma_{m+1} + \gamma_{m+2})$ and the definition of $\gamma_{m+1}$. The supports of $\gamma$ and $p$ follow from those of $u_1$ and $u_2$, and $u_1(2) = u_1(M-3) = 0$ gives the two relations. By these relations the part of~\eqref{eq:slab_coordinates} with $p$ and $\gamma$ vanishes for $j = 3$ at $m = 0$ and $m = M - 3$, and for $j = 4$ at $m = -1$ and $m = M - 3$. So $y$ and $b$ have the stated supports. Conversely, for a quadruple in $\mathcal{X}$ the same computation shows that~\eqref{eq:slab_coordinates} defines an element of $U$, and the two maps are inverse to each other. Both have finite range and fixed coefficients.
\end{proof}

Here $p_m$ stands for the difference $\varphi_{m+1} - \varphi_m$ of two displacements in~\eqref{eq:flat_levels}, and $\gamma$ for a change of the metric by conformal factors at the vertices. The coordinates $y$ and $b$ are free and independent of each other for given $(p, \gamma)$.

\subsection{The Hessian in these coordinates}
\label{sec:cubic_blocks}

Put $\lambda_m := \alpha(hm/2)$ with the function $\alpha$ of Lemma~\ref{lem:cubic_formal}, $q_m := |\alpha_0'(hm/2)|/\alpha_0(hm/2)$, and $\varsigma := \operatorname{sign}\alpha_0' \in \{1, -1\}$. We write $O(h^k)$ for an operator on sequences whose range is bounded independently of $h$ and whose coefficients are $h^k$ times smooth functions of $(hm/2, h)$. So shifts commute with multiplication by the coefficients up to one more power of $h$. Let $\mathcal{H}_{xx'}$ for $x, x' \in \{p, \gamma, y, b\}$ be the blocks of $\mathcal{H}$ in the coordinates of Lemma~\ref{lem:slab_coordinates}, as operators on sequences supported in $[-1, M]$ (so all rows evaluated use only points of $I$).

\begin{lemma}[Blocks]
  \label{lem:slab_blocks}
  Let $Y := (4 + 3\varsigma) + 4T + (4 - 3\varsigma)T^2$ and $P_0 := 7(T^2 + T^{-2}) + 2(T + T^{-1}) - 6$. Then
  \begin{align*}
    \mathcal{H}_{yy} &= -\frac2\lambda + O(h), & \mathcal{H}_{yb} &= O(h), & \mathcal{H}_{bb} &= -\frac{3hq}{8\lambda} + O(h^2), \\
    \mathcal{H}_{bp} &= -\frac{3hq}{2\lambda}\,S + O(h^2), & \mathcal{H}_{yp} &= \frac{hq}{\lambda}\,Y + O(h^2), & \mathcal{H}_{p\gamma} &= -\frac{3\varsigma hq}{\lambda}\,RD + O(h^2), \\
    \mathcal{H}_{pp} &= \frac{h^2q^2}{\lambda}\,P_0 + O(h^3) . &&&&
  \end{align*}
  The blocks $\mathcal{H}_{y\gamma}$ and $\mathcal{H}_{b\gamma}$ are of the form $O(h)D + O(h^2)$, and
  \[
    \langle\gamma, \mathcal{H}_{\gamma\gamma}\gamma\rangle = \sum_m \frac{6}{\lambda_m}(D\gamma)_m^2 + O(h)\|D\gamma\|^2 + O(h^2)\|\gamma\|^2 .
  \]
\end{lemma}

\begin{proof}
  Consider a row with output index $m$. Since $\mathcal{H}$ is homogeneous of degree $-1$, the row is $\lambda_m^{-1}$ times the row at the lengths $s^N/\lambda_m$. These have an expansion $j + hq_m\,\ell + h^2\ell' + O(h^3)$. For an edge that crosses $j$ levels and has its midpoint $x$ levels above $m$, the first coefficient is
  \begin{equation}
    \label{eq:first_jet}
    \ell = \frac{\varsigma jx}{2} + \frac{j^2}{8} - \delta_{j4} .
  \end{equation}
  So all coefficients of the rows are smooth functions of $(hm/2, h)$, and the terms of order $1$ and $h$ are fixed rational numbers, the latter times $q_m$.

  \emph{Displacements.} Let $\mathcal{H}_0$, $E''_0$ and $\mathcal{A}'''_0$ be the Hessian and the next derivatives of $E$ and $\mathcal{A}$ at the flat lengths $s_j = j$, let $(Vp)_j(m) = 2j\sum_{0 \le i < j}p_{m+i}$, and put $(V_2p)_j(m) := 8(\sum_{0 \le i < j}p_{m+i})^2$. Differentiating $E = 0$ twice along~\eqref{eq:flat_levels} gives $E''_0[Vp, Vp] + \mathcal{H}_0V_2p = 0$. By symmetry of the third variation, for every variation $\ell$ of the lengths
  \begin{equation}
    \label{eq:twice_flat}
    \mathcal{A}'''_0[\ell, Vp, Vp] =-\sum_{j,m}(\mathcal{H}_0\ell)_j(m)\,(V_2p)_j(m) .
  \end{equation}
  Since $\mathcal{H}_0Vp = 0$ and $\mathcal{H}_0\ell = 0$ for~\eqref{eq:first_jet}, $\mathcal{H}_{pp}$ has no terms of order $1$ and $h$. At order $h^2$ there are a term with $\ell'$, which is~\eqref{eq:twice_flat}, and a term quadratic in $\ell$. Now $\mathcal{H}_0\ell'$ is determined by $\ell$: since the lengths $s^N$ solve the equations at order $h^2$, we have $\mathcal{H}_0\ell' = -\frac12q_m^2E''_0[\ell, \ell]$. Hence the term of order $h^2$ of $\mathcal{H}_{pp}$ is $q_m^2/\lambda_m$ times a fixed rational stencil.

  \emph{Conformal factors.} For constant $\gamma = 1$ the variation is $u_j = j$. By homogeneity $\mathcal{H}s^N = E'(s^N)s^N = 0$. Since $j = s^N/\lambda_m - hq_m\ell + O(h^2)$ near level $m$, the row of $\mathcal{H}$ at $m$ applied to $j$ is $-hq_m\lambda_m^{-1}\mathcal{H}_0\ell + O(h^2) = O(h^2)$. So in all blocks with $\gamma$ the row sums are $O(h^2)$, and the terms of order $1$ and $h$ factor through $D$. For the symmetric block we write the form as $-\frac12\sum_{m,n}\mathcal{H}_{\gamma\gamma}(m, n)(\gamma_m - \gamma_n)^2$ plus the row sums times $\gamma_m^2$.

  It remains to find the rational coefficients at order $1$ and $h$, and at order $h^2$ for $\mathcal{H}_{pp}$. They are finite sums over the five cubes that meet level $m$ in a given position, for each of the two values of $\varsigma$. Two separately written programs computed them in exact rational arithmetic. One of them uses~\eqref{eq:twice_flat}, the other one the full expansion of the lengths up to order $h^2$.
\end{proof}

\subsection{Stability}
\label{sec:cubic_stability}

\begin{proposition}
  \label{prop:cubic_stability}
  If $L$ is small enough, there are $C, h_0 > 0$ such that for $0 < h \le h_0$ the quadratic form of $\mathcal{H}$ on $U$ is nondegenerate, and the corresponding symmetric operator $\mathcal{H}_U$ on $U$ satisfies $\|\mathcal{H}_U^{-1}\|_{\ell^2 \to \ell^2} \le C h^{-3}$.
\end{proposition}

\begin{proof}
  Constants $c_i, C > 0$ do not depend on $h$ and $L$. For $(p, \gamma)$ that occur in $\mathcal{X}$ put
  \[
    U_0 := \|p\|, \quad V_0 := \|Sp\| \le 4U_0, \quad G_0 := \|\gamma\|, \quad G_1 := \|D\gamma\|,
  \]
  \[
    \mathcal{E} := hG_1^2 + h^2G_0^2 + hV_0G_1 + h^2U_0V_0 + h^2U_0G_1 + h^3U_0^2 .
  \]
  Write $\mathcal{H}[p, \gamma, y, b]$ for the quadratic form. By Lemma~\ref{lem:slab_blocks} and Young's inequality,
  \begin{equation}
    \label{eq:negative_block}
    -\mathcal{H}[0, 0, y, b] \ge c_1\bigl(\|y\|^2 + h\|b\|^2\bigr)
  \end{equation}
  for small $h$. Let $\mathcal{Q}(p, \gamma) := \sup_{(y,b)}\mathcal{H}[p, \gamma, y, b]$ over the $y$ and $b$ with the supports of Lemma~\ref{lem:slab_coordinates}.

  \textbf{Step 1 (A trial pair).} Let $y$ and $b$ be the restrictions of $\frac12hq\,Yp$ and $-4\,Sp$ to $[1, M-4]$ and $[0, M-4]$. Then $\|y\| \le ChU_0$ and $\|b\| \le CV_0$. The supports of $Yp$ and $Sp$ lie in $[0, M-3]$ and $[-1, M-3]$. So only two values of each are omitted. They are multiples of $p_2 = -\frac14\gamma_3$ and $p_{M-3} = -\frac14\gamma_{M-3}$, and $|\gamma_3|, |\gamma_{M-3}| \le G_1$. We claim that with
  \[
    Z := D\gamma - \tfrac12\varsigma hq\,Rp, \qquad P := P_0 + \tfrac12Y^*Y - \tfrac32R^2
  \]
  this pair gives
  \begin{equation}
    \label{eq:trial_bound}
    \mathcal{Q}(p, \gamma) \ge \sum_m\frac{6}{\lambda_m}Z_m^2 + h\sum_m\frac{6q_m}{\lambda_m}(Sp)_m^2 + h^2\sum_m\frac{q_m^2}{\lambda_m}\,p_m(Pp)_m - C\mathcal{E} .
  \end{equation}
  The leading terms of Lemma~\ref{lem:slab_blocks} add up to
  \[
    \sum_m\frac1{\lambda_m}\Bigl(6(D\gamma)^2 - 6\varsigma hq\,(Rp)(D\gamma) + h^2q^2\,p\,P_0p - 2y^2 + 2hq\,y\,Yp - \tfrac38hq\,b^2 - 3hq\,b\,Sp\Bigr)_m,
  \]
  where $R$ was moved to $p$ at the cost of $Ch^2U_0G_1$. Completing the three squares gives the main terms of~\eqref{eq:trial_bound}, up to the omitted values of $y$ and $b$, which cost at most $Ch^2G_1^2 + ChG_1^2$, and up to $Ch^3U_0^2$ for moving shifts through $q^2/\lambda$. The remainders in Lemma~\ref{lem:slab_blocks} contribute as follows.
  \begin{itemize}
    \item The blocks $\gamma\gamma$, $pp$, $yy$ and $yp$ contribute at most $C(hG_1^2 + h^2G_0^2 + h^3U_0^2)$.
    \item The blocks $bb$, $bp$ and $yb$ contribute at most $C(h^2V_0^2 + h^2V_0U_0) \le Ch^2U_0V_0$.
    \item The blocks $y\gamma$ and $b\gamma$ contribute at most $C(hU_0 + V_0)(hG_1 + h^2G_0) \le C\mathcal{E}$, by Young's inequality and $V_0 \le 4U_0$.
    \item The remainder of the block $p\gamma$ is a sum of terms $h^2\langle\kappa p, T^i\gamma\rangle$ with slowly varying bounded $\kappa$. Here we use the identity $4 = S - D(T^2 + 2T + 3)$. It gives
    \[
      h^2|\langle\kappa p, T^i\gamma\rangle| \le Ch^2\bigl(V_0G_0 + U_0G_1 + hU_0G_0\bigr) \le C\mathcal{E},
    \]
    after summation by parts in the second term. There are no boundary terms, since $p$ and $\gamma$ have finite support in $\Z$.
  \end{itemize}
  This proves~\eqref{eq:trial_bound}.

  \textbf{Step 2 (The sign at order $h^2$).} Let $X := T + T^{-1}$. For both signs $\varsigma$ we have $Y^*Y = 7(T^2 + T^{-2}) + 32(T + T^{-1}) + 66$ and $R^2 = T^2 + T^{-2} + 4(T + T^{-1}) + 6$, so
  \begin{equation}
    \label{eq:sign_identity}
    P = 9X^2 + 12X = 3X^2 + 6X(X + 2), \qquad X(X + 2) = T^{-1}(1 + T^{-1})\,S .
  \end{equation}
  The first part contributes $3h^2\|q\lambda^{-1/2}Xp\|^2 \ge 0$ up to $Ch^3U_0^2$. The second contributes at most $Ch^2U_0V_0 + Ch^3U_0^2$ in absolute value. Hence
  \begin{equation}
    \label{eq:two_squares}
    \mathcal{Q}(p, \gamma) \ge c_2\bigl(\|Z\|^2 + hV_0^2\bigr) - C\mathcal{E} .
  \end{equation}

  \textbf{Step 3 (Absorption).} Let $Z_0 := \|Z\|$, and recall $M \le 2L/h$ and $L \le 1$. We have $p_{m+4} - p_m = (DSp)_m$, so summation over the residue classes modulo four and the finite support of $p$ give
  \begin{equation}
    \label{eq:poincare_p}
    U_0 \le CMV_0 \le CLh^{-1}V_0 .
  \end{equation}
  Clearly $G_1 \le Z_0 + ChU_0$. To bound $G_0$ we write $R = S + DV$ with $V := -(T^2 + 2T + 2 + T^{-1})$. Since $q$ varies by $O(h)$ per level,
  \[
    D\bigl(\gamma - \tfrac12\varsigma hq\,Vp\bigr) = Z + \tfrac12\varsigma hq\,Sp + O(h^2)p .
  \]
  The sequence in brackets has finite support in an interval of length at most $M + 4$, so its norm is at most $CM$ times the norm of its difference. Hence
  \begin{equation}
    \label{eq:poincare_gamma}
    G_0 \le CMZ_0 + CLV_0 + ChU_0 .
  \end{equation}
  Inserting these bounds into $\mathcal{E}$ and using Young's inequality for $hV_0Z_0$ and $h^2U_0Z_0$, we get for every $\epsilon > 0$
  \begin{align*}
    \mathcal{E} &\le (\epsilon + CL^2 + Ch)Z_0^2 + C_\epsilon\bigl(h^2V_0^2 + h^2U_0V_0 + h^3U_0^2\bigr) \\
    &\le (\epsilon + CL^2 + Ch)Z_0^2 + C_\epsilon(h + L + L^2)\,hV_0^2 ,
  \end{align*}
  the last step by~\eqref{eq:poincare_p}. We choose first $\epsilon$, then $L$, then $h_0$ small. Then~\eqref{eq:two_squares} and the two Poincar\'e inequalities give
  \begin{equation}
    \label{eq:Q_bound}
    \mathcal{Q}(p, \gamma) \ge \tfrac12c_2\bigl(Z_0^2 + hV_0^2\bigr) \ge c_3h^3\bigl(\|p\|^2 + \|\gamma\|^2\bigr) .
  \end{equation}

  \textbf{Step 4 (Inf-sup).} By~\eqref{eq:negative_block} the supremum is attained at a unique pair $n^* = (y^*, b^*)$, which is linear in $(p, \gamma)$. We solve its equation first for $y^*$, with the block $-2/\lambda + O(h)$ and a right-hand side of size $Ch(U_0 + G_0 + \|b^*\|)$, and then for $b^*$, with a negative block of size $h$ and a right-hand side of size $Ch(U_0 + G_0)$. So $\|n^*\| \le C(\|p\| + \|\gamma\|)$. For $\xi = (p, \gamma, n) \in \mathcal{X}$ with $n = (y, b)$ put $\xi' := (p, \gamma, 2n^* - n) \in \mathcal{X}$. Since $n^*$ is a critical point of $n \mapsto \mathcal{H}[p, \gamma, n]$,
  \[
    \mathcal{H}[\xi, \xi'] = \mathcal{Q}(p, \gamma) - \mathcal{H}[0, 0, n - n^*] \ge c_4h^3\|\xi\|^2, \qquad \|\xi'\| \le C\|\xi\| .
  \]
  Here $\mathcal{H}[\cdot\,,\cdot]$ is the bilinear form, and we used~\eqref{eq:Q_bound}, \eqref{eq:negative_block} and the bound for $n^*$. With the equivalence of norms in Lemma~\ref{lem:slab_coordinates} this is the claim.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:cubic}}

Let $L$ be as in Proposition~\ref{prop:cubic_stability} and $N := 9$. We keep the lengths of the edges that are not interior at their values in $s^N$ and look for $s^N + u$ with $u \in U$. Let $F(u) \in U$ be the restriction of $E(s^N + u)$ to the interior types. The equation $F(u) = 0$ is equivalent to
\[
  u = -\mathcal{H}_U^{-1}\bigl(F(u) - \mathcal{H}_Uu\bigr) .
\]
By Lemma~\ref{lem:cubic_formal} we have $\|F(0)\| \le Ch^{N - 1/2}$. The map $G(u) := F(u) - F(0) - \mathcal{H}_Uu$ satisfies $\|G(u) - G(u')\| \le C(\|u\| + \|u'\|)\|u - u'\|$ for small $u$, $u'$, since $E$ is smooth with finite range and $\ell^2 \subset \ell^\infty$. By Proposition~\ref{prop:cubic_stability} the right-hand side maps the ball $\|u\| \le h^4$ into itself and is a contraction there with factor $Ch$, for small $h$. Its fixed point $u$ gives the solution $s_h := h^2(s^N + u)$ of all Regge equations at interior edges.

For an edge whose midpoint lies at $\eta$ we have $h^{-2}s_h = j\alpha_0(\eta) + O(h)$. On the other hand, $g = \alpha_0\delta$ is smooth, and the squared geodesic distance of two points is the squared length of their difference in the metric at the midpoint, up to a relative error of second order in the distance. So $h^{-2}s_g = j\alpha_0(\eta) + O(h^2)$. This proves the bound of the theorem. The same expansion shows that after division by $h^2\alpha_0$ all simplices are close to the Kuhn simplex, so they are nondegenerate and uniformly shape-regular.

Finally, for $g = a^2\delta$ with $a'' = 0$ the scalar curvature $-6a^{-3}a''$ vanishes, and $\Ric(g)_{ij} = G_{ij} = (c^2/a^2)(1 - \delta_{ij})$. This is different from zero at every point. \qed

\begin{remark}[The other sign of $b$]
  \label{rem:cubic_numerics}
  The equations of Lemma~\ref{lem:leading_equations} have a second solution with $v = |\alpha_0'|$ and $u = -v/8$, and Lemma~\ref{lem:cubic_formal} holds for it with the same proof. Our proof of stability does not apply to it. The leading part of $\mathcal{H}_{bb}$ is then positive, so the supremum in the definition of $\mathcal{Q}$ is infinite. If one eliminates $b$ at its stationary point instead, the term with $(Sp)^2$ in~\eqref{eq:trial_bound} changes its sign. We make no claim about exact solutions for this sign.
\end{remark}

\section{Convergent Solutions of the 1961 Equations Near Every Curved Ricci-Flat Metric}
\label{sec:positive}

Theorem~\ref{thm:main2} prescribes the positions of the vertices, and there $Q_p(W) = 0$ appears as an obstruction. In this section we let the equations choose the positions. On the Kuhn triangulation, with the period $\Z^4$, all $Q_p$ vanish by symmetry. At the same order in $h$ the curvature also acts on displacements of the vertices, like an elastic medium. We show that for a suitable shape of the lattice this medium is stable, and we deduce a positive answer for the original equations.

\subsection{Statement}
\label{sec:pos_statement}

Throughout this section $\calT$ is the Kuhn triangulation of $\Z^4$. For a ball $B \subset \R^4$ let $\calT_h(B)$ be the subcomplex of $h\calT$ that consists of all $4$-simplices meeting $B$ and their faces. It covers $B$.

\begin{theorem}[Convergent classical Regge solutions]
  \label{thm:main4}
  Let $(M, g)$ be a smooth Ricci-flat Riemannian $4$-manifold and let $x_0 \in M$ be a point with $\Riem(g)(x_0) \neq 0$. Then there are a ball $B \subset \R^4$ around $0$, a diffeomorphism $\Phi$ from a neighborhood of $\overline{B}$ onto a neighborhood of $x_0$ with $\Phi(0) = x_0$, and constants $C, h_0 > 0$ with the following property. For every $h \in (0, h_0]$ there is an assignment $s_h$ of squared lengths to the edges of $\calT_h(B)$ which satisfies the classical Regge equation~\eqref{eq:classical_regge_intro} at every interior edge of $\calT_h(B)$ and
  \[
    \sup_{[x, y] \in \calT_h(B)} \left|\frac{s_h([x, y])}{\dist_g(\Phi(x), \Phi(y))^2} - 1\right| \le C h^2 .
  \]
  All $4$-simplices are nondegenerate and uniformly shape-regular, and the piecewise flat metrics defined by $s_h$ converge to $\Phi^*g$ uniformly on $B$ with rate $O(h)$.
\end{theorem}

So every Ricci-flat metric is, near each point where it is curved, the limit of exact solutions of the equations of~\cite{regge1961general}, without gauge-fixing terms and without any change of the equations. This includes the metrics of Eguchi--Hanson and Taub--NUT, the Calabi--Yau metrics on K3 surfaces, and the Riemannian Schwarzschild and Kerr metrics. If $g$ is not flat and $M$ is connected, the points with $\Riem(g) \neq 0$ are dense, since $g$ is real-analytic in harmonic coordinates~\cite{deturck1981regularity}. On an open set where $g$ is flat, flat edge lengths solve the equations exactly.

\begin{remark}[Comparison with Theorem~\ref{thm:main2}]
  Theorem~\ref{thm:main2} gives triangulations and prescribed positions for which no solutions converge. In Theorem~\ref{thm:main4} the triangulation is the simplest one, and the positions $\Phi(hn)$, $n \in \Z^4$, of the vertices depend on $g$: the map $\Phi$ solves an elliptic system that is determined by the curvature, and $D\Phi(0)$ is a linear map from a finite list, up to rotations and reflections of $T_{x_0}M$. So whether the solutions converge depends on how the vertices are placed at the scale of single edges.
\end{remark}

\subsection{The placement stiffness}
\label{sec:pos_symbol}

Let $A \in \Sym^+_4$ be such that \textup{(H1)} holds for $\calT$ at $A$, and let $W \in \mathcal{W}_A$. Let $m(H)_\kappa := H(\kappa, \kappa)$ be the constant strains and $\mathcal{O} := (\im m)^\perp \subset \R^{15}$. Let $u := u_W + a_W$ be the cell solution of Section~\ref{sec:periodic_setting}, so $M_A u = 0$. By~\textup{(H1)} the corrector $a_W$ is unique up to constant strains. We take the one with values in $\mathcal{O}$, which depends linearly on $W$. We displace the vertices and change the corrector at the same time. For $\psi : \Z^4 \to \R^4$ with finite support and small values let $s_\psi$ be the flat squared lengths for the positions $p_\psi := p + \psi_p$, let $M_\psi := E'(s_\psi)$, let $V_\psi$ be the derivative of the flat squared lengths with respect to the positions at $p_\psi$, write $V$ for $V_\psi$ at $\psi = 0$, and put
\[
  u_W^\psi([p, q]) := -\tfrac13 W(p_\psi, q_\psi - p_\psi, p_\psi, q_\psi - p_\psi) .
\]
For an edge function $c$ with finite support we define the energy
\begin{equation}
  \label{eq:placement_energy}
  \mathcal{F}_W(\psi, c) := \frac12 \sum_{e \in \calT^1} w_e\,(M_\psi w)_e, \qquad w := u_W^\psi + a_W + c .
\end{equation}
The sum is finite, because $M_\psi w = M_A u = 0$ away from the supports. It is the part of second order in the curvature of the Regge action, if one subtracts the action of the undisplaced configuration triangle by triangle: at flat lengths $\Theta$ and $E$ vanish, so the action of $s_\psi + \epsilon w$ starts formally with $\frac{\epsilon^2}2\langle w, M_\psi w\rangle$. Lemma~\ref{lem:local_expansion} gives the precise statement.

\begin{lemma}[Second-order expansion]
  \label{lem:placement_expansion}
  We have
  \[
    \mathcal{F}_W(\psi, c) = \tfrac12\langle c, M_A c\rangle + \langle c, r_W\psi\rangle + \tfrac12\langle\psi, P_W\psi\rangle + O\bigl((|\psi| + |c|)^3\bigr)
  \]
  with operators $r_W$ and $P_W$ of finite range that commute with the translations of $\Z^4$ and are linear and quadratic in $W$, respectively. If a constant strain is added to $a_W$, they change according to $r_W \mapsto r_W + M_A L$, $P_W \mapsto P_W + L^*r_W + r_W^*L + L^*M_AL$ with a finite-range operator $L$. Moreover:
  \begin{enumerate}[label=\textup{(\arabic*)}]
    \item $P_W$ is symmetric, $V^Tr_W = 0$, and $r_W\psi = 0$ and $P_W\psi = 0$ for constant $\psi$.
    \item In midpoint phases, that is, with the phase $e^{ik\cdot(x_{e'} - x_e)}$ between edges with midpoints $x_e$, $x_{e'}$ and $e^{ik\cdot(p - x_e)}$ between a vertex $p$ and an edge, the symbols $M_A(k)$ and $P_W(k)$ are real and even in $k$, and $r_W(k) = -i R_W(k)$ with $R_W(k)$ real and odd.
    \item For every constant strain $m(H)$, $H \in \Sym^2_4$, we have $m(H)^T R_W(k) = O(|k|^3)$ as $k \to 0$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  Since $V_\psi$ consists of tangent vectors to flat lengths, $M_\psi V_\psi = 0$. By~\eqref{eq:ftc_vertex_move}, which holds for the positions $p_\psi$ as well, the translate of $u_W^\psi$ by $\gamma \in \Z^4$ differs from the function $u_W^{\psi'}$ of the translated displacement $\psi'$ by $V_{\psi'}v_\gamma$ with the quadratic vector field $v_\gamma$ from the proof of Lemma~\ref{lem:liouville}. Let $v$ be any vector field on the vertices. Replacing $w$ by $w + V_\psi v$ leaves $M_\psi w$ unchanged, so the sum~\eqref{eq:placement_energy} changes by $\frac12\langle V_\psi v, M_\psi w\rangle$. Since $M_\psi w$ has finite support, we may cut off $v$, and then $\langle V_\psi v, M_\psi w\rangle = \langle M_\psi V_\psi v, w\rangle = 0$. So $\mathcal{F}_W$ is invariant under translations. Its derivative in $c$ at $0$ is $M_Au = 0$. Its derivative in $\psi$ at $0$ has the form $\psi \mapsto \sum_p \ell\cdot\psi_p$ with a fixed $\ell$. The inversion $\iota(x) = -x$ preserves $\calT$ and $u_W$, and also $a_W$, because every $\Z^4$-periodic edge function on $\calT$ is invariant under $\iota$. So $\mathcal{F}_W$ does not change if $\psi_p$ is replaced by $-\psi_{-p}$ and $c$ by $c \circ \iota$. Hence $\ell = 0$, and the same symmetry gives~(2). The terms of second order have finite range, since $\partial^2\mathcal{F}_W/\partial\psi_p\partial\psi_q$ involves only simplices that contain $p$ and $q$. Every constant strain has the form $m(H) = V\xi$ with a linear field $\xi$. Since $V\xi - V_\psi\xi(\cdot_\psi)$ is linear in $\psi$ to first order and of finite range, this amounts to a substitution $c \mapsto c + L\psi + O(|\psi|^2)$, and the quadratic term of the substitution does not contribute because $M_Au = 0$.

  (1) Differentiate $\langle V_\psi\xi, M_\psi w\rangle = 0$, $\xi$ of finite support, at $\psi = 0$ and use $M_Au = 0$. This gives $\langle V\xi, r_W\psi\rangle = 0$. For a constant $\psi$ we have $M_\psi(u_W^\psi + a_W) = M_A(u_W + Vv + a_W) = 0$ with a quadratic field $v$, as above, so $r_W\psi = 0$. By the same invariance the derivative of $\mathcal{F}_W$ with respect to every $\psi_p$ vanishes at every constant displacement, so $P_W\psi = 0$.

  (3) Let $\psi_p = Bp$ with a small matrix $B$. The displaced lattice is $\calT$ with the metric $A' := (1 + B)^TA(1 + B)$, and $u_W^\psi = u_{W'}$ with $W' := (1 + B)^*W \in \mathcal{W}_{A'}$. Since $M_{A'}(0)m(H) = 0$, by~\eqref{eq:exact_einstein_pairing} the cell pairing of $m(H)$ with $M_{A'}(u_{W'} + a_W)$ vanishes for all $B$. Its derivative at $B = 0$ is the cell pairing of $m(H)$ with $r_W\psi$. So the first-order term of $m(H)^TR_W(k)$ vanishes. The terms of even order vanish by~(2).
\end{proof}

By \textup{(H1)} and $V^Tr_W = 0$ the vector $r_W(k)\xi$ lies in the range of $M_A(k)$ for $k \neq 0$. We can therefore eliminate the corrector at its stationary point and define the \emph{placement stiffness}
\begin{equation}
  \label{eq:KW_def}
  K_{A,W}(k) := P_W(k) - r_W(k)^*M_A(k)^+r_W(k) = P_W(k) - R_W(k)^TM_A(k)^+R_W(k), \qquad k \in \T^4 \setminus \{0\} ,
\end{equation}
where $M_A(k)^+$ is the Moore--Penrose inverse. It is a real symmetric $4 \times 4$ matrix, even in $k$, quadratic in $W$, and by Lemma~\ref{lem:placement_expansion} independent of the choice of $a_W$.

\begin{lemma}[Long waves]
  \label{lem:KW_long}
  There is a matrix $K^{(2)}_{A,W}(k)$ whose entries are quadratic forms in $k$, such that $K_{A,W}(k) = K^{(2)}_{A,W}(k) + O(|k|^4)$ as $k \to 0$. With the linear part $R^{(1)}_W(k)$ of $R_W(k)$, which has values in $\mathcal{O}$, and the quadratic part $P^{(2)}_W(k)$ of $P_W(k)$ we have
  \begin{equation}
    \label{eq:K2_formula}
    K^{(2)}_{A,W}(k) = P^{(2)}_W(k) - R^{(1)}_W(k)^T\bigl(M_A(0)|_{\mathcal{O}}\bigr)^{-1}R^{(1)}_W(k) .
  \end{equation}
\end{lemma}

\begin{proof}
  We have $P_W(k) = P_W^{(2)}(k) + O(|k|^4)$ by Lemma~\ref{lem:placement_expansion}(1), (2). Split $\R^{15} = \im m \oplus \mathcal{O}$. By~\eqref{eq:zero_homog_shift} the blocks of $M_A(k)$ on $\im m \times \im m$ and $\im m \times \mathcal{O}$ are $O(|k|^2)$, and the block on $\mathcal{O}$ is invertible near $k = 0$. By the proof of Lemma~\ref{lem:openness} the Schur complement on $\im m$ has the kernel given by $V$ and an inverse of size $O(|k|^{-2})$ on its range. The part of $R_W$ in $\im m$ is $O(|k|^3)$ by Lemma~\ref{lem:placement_expansion}(3), and the part in $\mathcal{O}$ is $R^{(1)}_W + O(|k|^3)$. So after the elimination of $\mathcal{O}$ the right-hand side on $\im m$ is still $O(|k|^3)$, and the Schur complement contributes $O(|k|^3\cdot|k|^{-2}\cdot|k|^3)$. The rest is $R_W^{(1)T}(M_A(0)|_{\mathcal{O}})^{-1}R_W^{(1)} + O(|k|^4)$.
\end{proof}

The next lemma connects $r_W$ and $P_W$ with the nonlinear equations on a curved background. Let $(g_h)$ be a family of metrics on an open set $U \subset \R^4$ that is smooth in $(x, h)$ up to $h = 0$, with $\Ric(g_0) = 0$, and suppose that~\textup{(H1)} holds at $A_x := g_0(x)$ for every $x \in U$. Let $W_x \in \mathcal{W}_{A_x}$ be the curvature tensor of $g_0$ at $x$, let $a_x := a_{W_x} \in \mathcal{O}$ be its corrector at $A_x$, and let $r_x$ and $P_x$ be the operators of Lemma~\ref{lem:placement_expansion} for $(A_x, W_x)$. Let $(b_h)$ be a family of functions $U \to \R^{15}$, smooth in $(x, h)$ up to $h = 0$, with $b_h(x) = h^2a_x + O(h^3)$. For small displacements $v : \Z^4 \to \R^4$ we consider the vertices at $x_p(v) := h(p + v_p)$ and the scaled squared lengths
\begin{equation}
  \label{eq:local_lengths}
  s_e(v) := h^{-2}\dist_{g_h}^2\bigl(x_p(v), x_q(v)\bigr) + b_{h,\alpha}\bigl(\tfrac12(x_p(v) + x_q(v))\bigr), \qquad e = [p, q],\ q = p + \kappa_\alpha .
\end{equation}
We write $s := s(0)$, $\widetilde{V} := \partial_vs(0)$, and denote by $f_p(v) := \sum_e(\partial s_e/\partial v_p)^TE_e(s(v)) \in \R^4$ the force on the vertex $p$.

\begin{lemma}[Local expansion on a curved background]
  \label{lem:local_expansion}
  Uniformly for edges $e$ and vertices $p$, $q$ with positions in a compact subset of $U$, as $h \to 0$:
  \begin{enumerate}[label=\textup{(\arabic*)}]
    \item The matrices $\mathsf{B} := E'(s)\widetilde{V}$ and $\partial_vf(0)$ have finite range, and
    \begin{equation}
      \label{eq:local_B}
      \mathsf{B}_{e,p} = h^2(r_{x_e})_{e,p} + O(h^3), \qquad \frac{\partial f_p}{\partial v_q}(0) = h^4(P_{x_p})_{p,q} + O(h^5) .
    \end{equation}
    For fixed types and offsets the entries are values at $x_e$ and $x_p$ of smooth functions on $U$ whose gradients are $O(h^2)$ and $O(h^4)$, respectively.
    \item The statements in~(1) remain true if $b_{h,\alpha}$ in~\eqref{eq:local_lengths} is evaluated at the midpoint for $v = 0$. In this case $\partial f_p/\partial b_e = \mathsf{B}_{e,p}^T$ if the values $b_e$ are regarded as independent variables.
    \item Let $b_{h,\alpha}$ be evaluated at the moving midpoint, as in~\eqref{eq:local_lengths}. Let $E_\alpha(x)$ be the value of $E$ at an edge of type $\alpha$ with midpoint $x \in U$, for the lattice $h\Z^4$ translated accordingly. If $E_\alpha = O(h^N)$ and $\nabla E_\alpha = O(h^N)$ with $N \ge 5$, then $\mathsf{C} := \widetilde{V}^TE'(s)\widetilde{V}$ satisfies
    \begin{equation}
      \label{eq:local_C}
      \mathsf{C}_{p,q} = h^4(P_{x_p})_{p,q} + O(h^5), \qquad \sum_q\mathsf{B}_{e,q} = O(h^{N+1}), \qquad \sum_q\mathsf{C}_{p,q} = O(h^{N+1}) ,
    \end{equation}
    and the skew-symmetric part of each $4 \times 4$ matrix $\mathsf{C}_{p,q}$ is $O(h^5)$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  Fix $x \in U$ and a finite set of vertices with $|hp - x| \le Ch$. We use the normal coordinates of $g_h$ centered at $x$ whose differential at $x$ is the identity in the given coordinates, and divide them by $h$. Let $y_p(v)$ be the image of $x_p(v)$. The maps $(x, h, v) \mapsto y_p(v)$ are smooth up to $h = 0$, if $p - h^{-1}x$ is kept fixed, and
  \begin{equation}
    \label{eq:local_positions}
    y_p(v) = p - h^{-1}x + v_p + O(h) .
  \end{equation}
  The vectors $p - h^{-1}x$ are bounded, and they differ from integer vectors by one constant vector.
  Here and below $O(\cdot)$ includes the derivatives with respect to $v$. By the expansion of the distance in normal coordinates and since the curvature of $g_h$ at $x$ is $W_x + O(h)$,
  \begin{equation}
    \label{eq:local_s}
    s(v) = s^{\mathrm{flat}}(y(v)) + h^2w(y(v)) + O(h^3), \qquad w(y) := u_{W_x}(y) + a_x ,
  \end{equation}
  where $s^{\mathrm{flat}}(y)$ denotes the flat squared lengths for the positions $y$ and the constant metric $g_h(x) = A_x + O(h)$, and $u_{W_x}(y)([p, q]) := -\frac13W_x(y_p, y_q - y_p, y_p, y_q - y_p)$. We have $E(s^{\mathrm{flat}}(y)) = 0$ for all positions $y$ near a translate of $\Z^4$, where no simplex is degenerate or folded over. Only such positions occur here, since $v$ and $h$ are small. Hence
  \[
    E(s(v)) = h^2E'\bigl(s^{\mathrm{flat}}(y(v))\bigr)w(y(v)) + O(h^3) .
  \]
  At $v = 0$ the positions differ by $O(h)$ from a translate of $\Z^4$. In the notation of~\eqref{eq:placement_energy} the derivative with respect to $\psi$ of $M_\psi(u_W^\psi + a_W) = \partial_c\mathcal{F}_W(\psi, 0)$ is $r_W$ at $\psi = 0$, and also at every constant $\psi$, since $\mathcal{F}_W(\psi, c)$ does not change if a constant vector is added to $\psi$. This proves the first formula in~\eqref{eq:local_B}.

  For the second one let $v$ vary in the small displacements with support in a fixed finite set. Let $\Delta(v)$ be the sum over all triangles of the differences of $A_t\Theta_t$ at $s(v)$ and at $s(0)$. Only finitely many terms are not zero, and $\partial\Delta/\partial v_p = f_p$ by the Schl\"afli identity. Put $\eta(v) := s(v) - s^{\mathrm{flat}}(y(v)) = h^2w(y(v)) + O(h^3)$, and let $\Delta_\theta(v)$ be defined as $\Delta(v)$, but with the lengths $s^{\mathrm{flat}}(y(v)) + \theta\eta(v)$, $0 \le \theta \le 1$. Then $\Delta_0$ is constant in $v$ since $E$ vanishes at flat lengths, so $\Delta_0 = 0$. For the same reason $\partial_\theta\Delta_\theta = \sum_e(E_e\eta_e(v) - E_e\eta_e(0))$ vanishes at $\theta = 0$. The third derivative in $\theta$ is a finite sum of smooth functions of order $O(h^6)$. So Taylor's formula in $\theta$ gives
  \[
    \Delta(v) = \frac{h^4}2\sum_e\Bigl[w_e(y)\bigl(E'(s^{\mathrm{flat}}(y))w(y)\bigr)_e\Bigr]_{y = y(0)}^{y = y(v)} + O(h^5) .
  \]
  By~\eqref{eq:local_positions} the second derivatives of the right-hand side at $v = 0$ differ by $O(h^5)$ from those of $h^4\mathcal{F}_{W_x}(\psi, 0)$ at a constant $\psi$, which are the entries of $h^4P_x$. This proves~\eqref{eq:local_B}. The entries of $\mathsf{B}$ and $\partial_vf(0)$ for fixed types and offsets are smooth functions of $(x, h)$ up to $h = 0$. By~\eqref{eq:local_B} they are divisible by $h^2$ and $h^4$, and this gives the bounds for the gradients.

  (2) The two evaluations of $b_{h,\alpha}$ differ by $O(h^3)$ together with their derivatives in $v$, so~\eqref{eq:local_s} holds in both cases. If $b_e$ is independent of $v$, then $\partial s_{e'}/\partial v_p$ does not depend on $b$, and the symmetry of $E'(s)$ gives the last claim.

  (3) We have $\partial f_p/\partial v_q = \mathsf{C}_{p,q} + \sum_eE_e(s)\,\partial^2s_e/\partial v_p\partial v_q$, and the second term is $O(h^N)$. For a constant $v = c$ the lengths $s(\tau c)$ are those of the lattice translated by $h\tau c$, because the midpoints move as well, so $\sum_q\mathsf{B}_{e,q}c = h\,c\cdot\nabla E_\alpha(x_e)$. Multiplication by $\widetilde{V}^T$, which is bounded and has finite range, gives the sum for $\mathsf{C}$. Finally, $P_W(k)$ is symmetric and even in $k$, so each coefficient $(P_W)_{p,q}$ is a symmetric $4 \times 4$ matrix.
\end{proof}

If $F \in \mathrm{GL}_4(\R)$ and $W$ is a Weyl tensor on the Euclidean space $\R^4$, we write $K_{F,W}(k) := F^{-T}K_{A,F^*W}(k)F^{-1}$ with $A := F^TF$. This is the stiffness of the lattice $F\Z^4$ for displacements in Euclidean coordinates. Let $\omega(k) := \sum_{a=1}^5|e^{ik\cdot e_a} - 1|^2$ with $e_5 := -(e_1 + \dots + e_4)$.

\subsection{The sign of the placement stiffness}
\label{sec:pos_sign}

\begin{proposition}[Every Weyl tensor stabilizes some lattice]
  \label{prop:pos_sign}
  For every Weyl tensor $W \neq 0$ on $\R^4$ there are $F \in \mathrm{GL}_4(\R)$ and $c > 0$ such that $\calT$ satisfies \textup{(H1)} at $A = F^TF$ and
  \[
    K_{F,W}(k) \preceq -c\,\omega(k)\,I_4 \qquad \text{for all } k \in \T^4 \setminus \{0\} .
  \]
  Up to rotations and reflections, $F$ can be taken from a list of $19$ matrices with rational entries.
\end{proposition}

The proof is computer-assisted. Steps 1 to 4 reduce the claim to finitely many strict inequalities between explicitly given numbers, and Step~5 reports on their verification.

\begin{proof}
  \textbf{Step 1 (Normal form of $W$).}
  The self-dual and the anti-self-dual part of $W$ are trace-free symmetric forms on the three-dimensional spaces $\Lambda^2_\pm$, and $\SO(4)$ acts on them through $\SO(3) \times \SO(3)$. So after a rotation both are diagonal in the standard bases $\omega_1^\pm = e^{12} \pm e^{34}$, $\omega_2^\pm = e^{13} \pm e^{42}$, $\omega_3^\pm = e^{14} \pm e^{23}$ of $\Lambda^2_\pm$, with the eigenvalues in any chosen order. Let $W_1$, $W_2$ be the self-dual tensors $\sum_i\lambda_i\,\omega_i^+ \otimes \omega_i^+$ with $\lambda = (2, -1, -1)$ and $\lambda = (1, -2, 1)$, and $W_3$, $W_4$ the corresponding tensors with $\omega_i^-$. (The forms $\omega_i^\pm$ have length $\sqrt2$, so the eigenvalues on $\Lambda^2_\pm$ are $2\lambda_i$. Only the cone generated by the $W_i$ matters below.) Every trace-free diagonal matrix with entries $\lambda_1 \ge \lambda_3 \ge \lambda_2$ is a combination of the two with nonnegative coefficients. So we may assume
  \begin{equation}
    \label{eq:weyl_cone}
    W = \sum_{i=1}^4 x_iW_i, \qquad x_i \ge 0 .
  \end{equation}
  The reflections in $\mathrm{O}(4)$ exchange $(x_1, x_2)$ with $(x_3, x_4)$. They map $K_{F,W}$ to the stiffness for the reflected lattice and tensor. Since $K$ is quadratic in $W$, we may replace $W$ by $-W$, which after a rotation exchanges $x_1$ with $x_2$ and $x_3$ with $x_4$. So it suffices to treat the cone $\mathcal{C}$ of all $x \ge 0$ with $x_1 + x_2 \ge x_3 + x_4$ and $x_1 \ge x_2$.

  \textbf{Step 2 (Covering).}
  We divide $\mathcal{C}$ into $23$ simplicial cones with rational generators $w_1, \dots, w_4$, by repeated bisection, and assign to each of them a matrix $F$. We show for each of the cones that
  \begin{equation}
    \label{eq:cone_sign}
    K_{F,W}(k) \prec 0 \quad \text{for all } k \neq 0, \qquad \lim_{t \to 0+} t^{-2}K_{F,W}(tn) \prec 0 \quad \text{for all } n \neq 0,
  \end{equation}
  for every $W = \sum_ix_iw_i \neq 0$ with $x \ge 0$. By homogeneity in $W$ and compactness this gives the constant $c$ of the proposition.

  \textbf{Step 3 (Blow-up at $k = 0$).}
  We write $k = tn$ with $\max_i|n_i| = 1$ and $0 \le t \le t_* := \frac{51}{16}$. Since $t_* > \pi$, this covers $\T^4$. By evenness it suffices that one coordinate of $n$ equals $1$. In midpoint phases the entries of $M_A(k)$ and $P_W(k)$ are combinations of $\cos(t\,\sigma\cdot n)$, and those of $R_W(k)$ and $iV(k)$ are combinations of $\sin(t\,\sigma\cdot n)$, with finitely many vectors $\sigma \in \frac12\Z^4$. We write edge functions in a basis of $\R^{15}$ whose first ten vectors span $\im m$, and split them accordingly into a part $m$ and a part $o$. For $W = \sum_i x_iw_i$ we have $R_W = \sum_i x_iR_i$ and $P_W = \sum_{i,j}x_ix_jP_{ij}$ with $P_{ij} = P_{ji}$, where displacements are written in Euclidean coordinates as in the definition of $K_{F,W}$. We put
  \begin{align*}
    \widehat{M} &:= \begin{pmatrix} t^{-2}M_{mm} & t^{-1}M_{mo} \\ t^{-1}M_{om} & M_{oo} \end{pmatrix}, &
    \widehat{R}_i &:= \begin{pmatrix} t^{-2}R_{i,m} \\ t^{-1}R_{i,o} \end{pmatrix}, &
    \widehat{P}_{ij} &:= t^{-2}P_{ij}, &
    \widehat{V} &:= \begin{pmatrix} t^{-1}V_m \\ t^{-2}V_o \end{pmatrix}.
  \end{align*}
  By Lemma~\ref{lem:placement_expansion},~\eqref{eq:zero_homog_shift} and because $V(k)$ takes values in $\im m$ to first order in $k$, all these matrices extend analytically to $t = 0$. Concretely, the sums of the coefficients that would produce negative powers of $t$ vanish, so $\cos(ty) - 1$ may replace $\cos(ty)$ and $\sin(ty) - ty$ may replace $\sin(ty)$ where needed. For $t > 0$ we have
  \begin{equation}
    \label{eq:blown_up_K}
    t^{-2}K_{F,W}(tn) = \sum_{i,j}x_ix_j\bigl(\widehat{P}_{ij} - \widehat{R}_i^T\widehat{M}^+\widehat{R}_j\bigr),
  \end{equation}
  where $\widehat{R}_i^T\widehat{M}^+\widehat{R}_j$ denotes the matrix $X_i^T\widehat{M}X_j$ for any solutions of $\widehat{M}X_i = \widehat{R}_i$. Solutions exist as soon as $\widehat{M}$ has rank $11$, because $\widehat{M}\widehat{V} = 0$ and $\widehat{V}^T\widehat{R}_i = 0$, and this rank is part of the claim in Step~4. The matrix $X_i^T\widehat{M}X_j$ does not depend on the choice. To see~\eqref{eq:blown_up_K}, let $\Delta_t := \operatorname{diag}(t^{-1}I_{10}, I_5)$. Then $\widehat{M} = \Delta_tM_A\Delta_t$ and $\widehat{R}_i = t^{-1}\Delta_tR_i$, so $X_i = t^{-1}\Delta_t^{-1}Y_i$ with $M_AY_i = R_i$, and $X_i^T\widehat{M}X_j = t^{-2}\,Y_i^TM_AY_j$. The value $Y_i^TM_AY_j$ does not depend on the basis of $\R^{15}$. So~\eqref{eq:cone_sign} says that the right-hand side of~\eqref{eq:blown_up_K} is negative definite for all $x \ge 0$, $x \neq 0$, on the compact set of all $(t, n)$. By the constant rank it is continuous there up to $t = 0$.

  We also need that $\widehat{V}(t, n)$ has rank $4$ for all these $(t, n)$. In midpoint phases the row of $V(k)$ for the edge class $\kappa$ is $4i\sin(\frac12k\cdot\kappa)\,\kappa^TA$, and we omit the constant factor $i$. Let $t > 0$. All $|k_i|$ are smaller than $2\pi$, and $k_j \neq 0$ for some $j$. The rows of $e_j$ and, for every $i$ with $k_i = 0$, of $e_i + e_j$ have a nonzero factor, and so have the rows of all $e_i$ with $k_i \neq 0$. These vectors span $\R^4$. At $t = 0$ the vector $\widehat{V}(0, n)\xi$ is a multiple of the strain $\kappa \mapsto (n\cdot\kappa)(\kappa^TA\xi)$, which vanishes only for $\xi = 0$.

  \textbf{Step 4 (Test on a box).}
  Let $z = (t, n)$ run through a box with center $z_0$ and half-widths $\delta_1, \dots, \delta_4$. Let $J := \operatorname{diag}(1, -1, \dots, -1)$. Let $G$ be any $15 \times 15$ matrix, $Q$ any $15 \times 4$ matrix and $\tau > 0$, and suppose that on the box
  \begin{equation}
    \label{eq:box_eta}
    \bigl\|G^T\bigl(\widehat{M}(z) - \tau QQ^T\bigr)G - J\bigr\| \le \eta < 1 .
  \end{equation}

  \emph{Claim. On the box $\widehat{M}(z)$ has rank $11$, and $-\rho^T\widehat{M}(z)^+\rho \le (1 - \eta)^{-1}|G^T\rho|^2$ for every $\rho$ in its range.} By~\eqref{eq:box_eta} the matrix $G$ is invertible. Let $S := G^T\widehat{M}(z)G$, let $U$ be the $15 \times 5$ matrix with the columns of $\sqrt{\tau}\,G^TQ$ and the column $\sqrt2\,e_1$, and let $N := S - UU^T$. Since $J - 2e_1e_1^T = -I$, we have $\|N + I\| \le \eta$, so $N \preceq -(1 - \eta)I$ and $N_{11} \ge -(1 + \eta)$. The form $S$ is negative definite on $\ker U^T$, which has dimension at least $10$, and $S_{11} \ge N_{11} + 2 > 0$. So $S$ has at least ten negative and at least one positive eigenvalue. Since $\widehat{M}(z)\widehat{V}(z) = 0$ and $\widehat{V}(z)$ has rank $4$, the remaining four eigenvalues are zero. So $S$ has the inertia $(1, 10, 4)$, where we list the numbers of positive, negative and zero eigenvalues, and $\widehat{M}(z)$ has rank $11$. Next consider the symmetric matrix
  \[
    \begin{pmatrix} N & U \\ U^T & -I_5 \end{pmatrix} .
  \]
  Elimination of the second block shows that its inertia is the sum of those of $-I_5$ and $N + UU^T = S$, that is, $(1, 15, 4)$. Elimination of the first block shows that it is the sum of those of $N$ and $-I_5 - U^TN^{-1}U$. So the latter has the inertia $(1, 0, 4)$, and $I_5 + U^TN^{-1}U \preceq 0$. Now let $\rho = \widehat{M}(z)Gy$ and $b := G^T\rho = Sy = Ny + UU^Ty$. Then
  \[
    b^TN^{-1}b = y^TNy + 2|U^Ty|^2 + (U^Ty)^TU^TN^{-1}U(U^Ty) \le y^TNy + |U^Ty|^2 = y^TSy = \rho^T\widehat{M}(z)^+\rho ,
  \]
  and $-b^TN^{-1}b \le (1 - \eta)^{-1}|b|^2$. This proves the claim.

  Now let $C_1, \dots, C_4$ be any constant $15 \times 4$ matrices and $\rho_i := \widehat{R}_i - \widehat{M}C_i$. Since $\widehat{V}^T\widehat{R}_i = 0$, the columns of $\rho_i$ lie in the range of $\widehat{M}(z)$. Completing the square we get
  \[
    \widehat{P}_{ij} - \widehat{R}_i^T\widehat{M}^+\widehat{R}_j = \mathcal{A}_{ij} - \rho_i^T\widehat{M}^+\rho_j,
    \qquad
    \mathcal{A}_{ij} := \widehat{P}_{ij} - \widehat{R}_i^TC_j - C_i^T\widehat{R}_j + C_i^T\widehat{M}C_j ,
  \]
  and by the claim, applied to $\rho = \sum_ix_i\rho_i\xi$ with $\xi \in \R^4$, for all $x \ge 0$,
  \begin{equation}
    \label{eq:box_bound}
    \sum_{i,j}x_ix_j\bigl(\widehat{P}_{ij} - \widehat{R}_i^T\widehat{M}^+\widehat{R}_j\bigr)
    \preceq \sum_{i,j}x_ix_j\Bigl(\mathcal{A}_{ij} + \frac{1}{1 - \eta}\,\rho_i^TGG^T\rho_j\Bigr) .
  \end{equation}
  Here $(1 - \eta)^{-1}$ may be replaced by any larger number, since it multiplies the positive semidefinite matrix $\rho^TGG^T\rho$ with $\rho = \sum_ix_i\rho_i$.
  So it is enough that for every pair $i \le j$ the matrix in brackets on the right, symmetrized in $i, j$ and as a matrix, is negative definite on the box. We take $Q \approx \widehat{V}(z_0)$, a large $\tau$, $G$ from the eigenvectors of $\widehat{M}(z_0) - \tau QQ^T$, and $C_i \approx \widehat{M}(z_0)^+\widehat{R}_i(z_0)$. This makes $\eta$ and $\rho_i$ small of first order in $z - z_0$, but the argument does not depend on these choices. The functions $\widehat{M}$, $\widehat{R}_i$ and $\widehat{P}_{ij}$ are replaced by their Taylor polynomials of second order at $z_0$. The remainders of third order are bounded by sums over $\sigma$ of the norms of the coefficient matrices times explicit bounds for the third derivatives of the five scalar functions
  \[
    \cos(ty), \quad \frac{\cos(ty) - 1}{t}, \quad \frac{\cos(ty) - 1}{t^2}, \quad \frac{\sin(ty)}{t}, \quad \frac{\sin(ty) - ty}{t^2} \qquad (y = \sigma\cdot n) .
  \]
  This leads to a quadratic polynomial $\mathcal{Q}_{ij}(z - z_0)$ with values in the symmetric $4 \times 4$ matrices and a number $\epsilon_{ij}$ that bounds all remainders. On the box a quadratic polynomial is at most the largest value at the $16$ corners plus $\frac12\sum_d\delta_d^2\max(0, \lambda_{\max}(-\partial_d^2\mathcal{Q}_{ij}))$. The box passes the test if the sum of these numbers and $\epsilon_{ij}$ is negative for all pairs.

  \textbf{Step 5 (Verification).}
  The entries of the matrices $F$ are decimal fractions with three digits after the point, and the generators of the cones are rational. So the coefficient matrices of $M_A$, $R_i$ and $P_{ij}$, divided by $\sqrt{\det A}$, are rational. They are computed in exact rational arithmetic, in a rational basis of $\R^{15}$ as in Step~3, together with a check of all identities that Step~3 uses: $M_AV = 0$, $V^Tr_W = 0$, the symmetries, the vanishing of the sums of the coefficients of $P_{ij}$ and of the blocks $mm$ and $mo$ of $M_A$, the vanishing of the first moments of the $m$-part of $R_i$, and $\rank M_A(0) = 5$. Then each coefficient is rounded once to double precision. The upper bounds for the norms of the coefficient matrices, which multiply the bounds of the third derivatives in Step~4, are proposed by a numerical computation and then proved in rational arithmetic, by elimination for $d^2I - B^TB \succ 0$.

  The boxes are generated by repeated bisection from $2048$ boxes that cover $[0, t_*]$ times the four faces $n_i = 1$. Their centers and half-widths are dyadic numbers, so that they leave no gaps, and $t$, $n$ and $\sigma\cdot n$ are represented exactly. The tests are done in double precision with rigorous bounds for the rounding errors. Sine and cosine are computed in the program, by reduction of the argument modulo $\frac\pi2$ and Taylor polynomials, with a proved error bound. So the program uses no function of a library except the square root, which is correctly rounded, and the integer part and the absolute value, which are exact. In every box the computed matrices $G$, $Q$, $C_i$ and the computed Taylor coefficients are regarded as exact data. By Step~4 this is allowed for $G$, $Q$ and $C_i$. The difference between the computed and the true Taylor coefficients, and the rounding errors of all later sums and products, are bounded with the standard model $|\mathrm{fl}(a \circ b) - a \circ b| \le 2^{-53}|a \circ b|$ of floating-point arithmetic by multiples of the sums of the absolute values, and these bounds are added to $\eta$ and $\epsilon_{ij}$. The same analysis covers overflow and underflow, for which the sizes of the input are checked for all cones. In all accepted boxes the additions to $\epsilon_{ij}$ amount to at most $3.3 \cdot 10^{-10}$, and a box is accepted only if the sum in Step~4 is below $-10^{-7}$.

  For each of the $23$ cones the procedure ended after finitely many steps with all boxes accepted, $16\,229\,063$ boxes in total. Including the boxes that were divided again, $32\,411\,022$ boxes were tested. This proves~\eqref{eq:cone_sign}. By the claim, $\widehat{M}$ has rank $11$ for all $(t, n)$. For $t > 0$ this is \textup{(H1)} at $k \neq 0$. At $t = 0$ the matrix $\widehat{M}$ is block diagonal, and the block on $\im m$ has rank at most $6$, since it annihilates the four independent columns of $\widehat{V}(0, n)$. So $M_A(0)|_{\mathcal{O}}$ has rank $5$, which is \textup{(H1)} at $k = 0$.
\end{proof}

The cones and the matrices $F$ are listed in Appendix~\ref{sec:cone_data}. As an independent check, a separately written program verifies in rational arithmetic, by volumes and by matching facets, that the $23$ cones triangulate $\mathcal{C}$. In floating-point arithmetic it computes $M_A$, $r_W$ and $P_W$ anew from Cayley--Menger determinants and finds the inertia $(1, 10, 4)$ of $M_A(k)$ and the sign of $K_{F,W}(k)$ at $265$ sample wave vectors for each cone.

\subsection{Formal asymptotic solution via Cauchy--Kovalevskaya}
\label{sec:pos_formal}

Let $(M, g)$ be a smooth Riemannian Ricci-flat $4$-manifold ($\Ric(g) = 0$) with $W_g(x_0) \neq 0$. By the DeTurck--Kazdan regularity theorem~\cite{deturck1981regularity}, $g$ is real-analytic in harmonic coordinates near $x_0$, and hence its Riemannian normal coordinates centered at $x_0$ (solving real-analytic geodesic ODEs) are also real-analytic. In an orthonormal frame of $(T_{x_0}M, g(x_0))$, Proposition~\ref{prop:pos_sign} supplies a rational lattice frame $F \in \mathrm{GL}_4(\R)$ (from the $19$-frame atlas, up to an orthogonal transformation) and $c > 0$ such that $(\calT, A)$ with $A := F^T F \in \Sym^+_4$ satisfies~\textup{(H1)} and $K_{F, W_g(x_0)}(k) \preceq -c\omega(k) I_4$ for all $k \in \T^4 \setminus \{0\}$. Composing the normal coordinates with $F$, we work in real-analytic coordinates $x = (x^1, x^2, x^3, x^4)$ centered at $x_0 = 0$ in which $g(0) = A$, $\partial g(0) = 0$, $\Ric(g) = 0$, and $W_0 := W_g(0) = F^* W_g(x_0) \in \mathcal{W}_A \setminus \{0\}$. Since $K_{A, W_0}(k) = F^T K_{F, W_g(x_0)}(k) F$, the uniform negative placement-stiffness bound holds in lattice coordinates:
\begin{equation}
  \label{eq:thm4_kw_hyp}
  K_{A, W_0}(k) \preceq -c_W \omega(k) I_4 \qquad \forall k \in \T^4 \setminus \{0\},
\end{equation}
with $c_W > 0$ and $\omega(k) := \sum_{a=1}^5 |e^{ik\cdot e_a} - 1|^2$ ($e_5 := -(e_1 + e_2 + e_3 + e_4)$). Setting $k = t\xi$, dividing by $t^2$, and letting $t \to 0^+$ (using $\lim_{t\to 0^+} t^{-2}\omega(t\xi) = \sum_{a=1}^5 (\xi\cdot e_a)^2 = |\xi|^2 + (\sum_{i=1}^4 \xi_i)^2 \ge |\xi|^2$) immediately yields the continuum quadratic bound $K_{A, W_0}^{(2)}(\xi) \preceq -c_W |\xi|^2 I_4$ for all $\xi \in \R^4$.

We measure squared edge lengths in scale-invariant units $\tilde{s}_e := h^{-2} s_e$; since $E_e(s)$ in~\eqref{eq:regge_eq_E} is homogeneous of degree $0$ in $s$, we have $E_e(s) = E_e(\tilde{s})$, and $E(\tilde{s})$ is the gradient of $\mathcal{A}(\tilde{s}) := \sum_t A_t(\tilde{s})\Theta_t(\tilde{s})$. Let $m : \Sym^2_4 \to \R^{15}$ denote the constant-strain map $m(H)_\alpha := H(\kappa_\alpha, \kappa_\alpha)$ along the $15$ primitive edge directions $\kappa_\alpha \in \{0,1\}^4 \setminus \{0\}$ ($\alpha = 1, \dots, 15$) of $\calT$, let $m^* : \R^{15} \to \Sym^2_4$ be its Euclidean transpose $(m^* f)^{ij} := \sum_{\alpha=1}^{15} f_\alpha \kappa_\alpha^i \kappa_\alpha^j$, and let $\mathcal{O} := (\im m)^\perp \subset \R^{15}$ be the $5$-dimensional optical complement. Since $m$ is injective ($\dim \im m = 10$) and $\ker M_A(0) = \im m$ by~\textup{(H1)}, the restriction $M_B(0)|_{\mathcal{O}} : \mathcal{O} \to \mathcal{O}$ is invertible for all $B \in \Sym^+_4$ in a neighborhood of $A$ by Lemma~\ref{lem:openness}.

We first record an elementary local solvability lemma for the linearized vacuum Einstein equation with a real-analytic divergence-free source.

\begin{lemma}[Real-analytic solvability of the linearized vacuum Einstein equation]
  \label{lem:ck_einstein}
  Let $\hat{g}$ be a real-analytic Ricci-flat Riemannian metric on a neighborhood of $0 \in \R^4$, and let $F$ be a real-analytic symmetric $2$-tensor near $0$ satisfying $\dv_{\hat{g}} F = 0$. Then there exists a real-analytic symmetric $2$-tensor $h$ on a neighborhood of $0$ solving $\mathrm{Ein}'_{\hat{g}}(h) = F$.
\end{lemma}

\begin{proof}
  Pass to real-analytic Gaussian normal coordinates $(x', x^4) = (x^1, x^2, x^3, x^4)$ adapted to the hypersurface $\Sigma := \{x^4 = 0\}$, so that $\hat{g} = (dx^4)^2 + \gamma_{ij}(x', x^4)\,dx^i dx^j$ near $0$ (Latin indices $i,j,k$ run over $\{1,2,3\}$ and Greek indices $\mu,\nu,\alpha,\beta$ over $\{1,2,3,4\}$). In terms of the trace-reversal $\bar{h} := h - \frac12(\Tr_{\hat{g}} h)\hat{g}$, the linearization of the Einstein tensor at $\Ric(\hat{g}) = 0$ takes the standard form
  \begin{equation}
    \label{eq:ein_lichnerowicz}
    \mathrm{Ein}'_{\hat{g}}(h) = -\frac12 \Delta_{L,\hat{g}} \bar{h} + \mathcal{B}_{\hat{g}}(\dv_{\hat{g}} \bar{h}),
    \qquad
    \mathcal{B}_{\hat{g}}(w)_{\alpha\beta} := \frac12\bigl(\nabla_\alpha w_\beta + \nabla_\beta w_\alpha - (\dv_{\hat{g}} w)\hat{g}_{\alpha\beta}\bigr),
  \end{equation}
  where $\Delta_{L,\hat{g}}$ is the Lichnerowicz Laplacian with principal symbol $\hat{g}^{\alpha\beta}\partial_\alpha\partial_\beta$. Taking $\dv_{\hat{g}}$ of~\eqref{eq:ein_lichnerowicz} and using both the linearized contracted second Bianchi identity $\dv_{\hat{g}}\mathrm{Ein}'_{\hat{g}}(h) \equiv 0$ and $\dv_{\hat{g}}(\mathcal{B}_{\hat{g}}(w)) = \frac12 \Delta_{\mathrm{vec},\hat{g}} w$ (since $[\nabla_\alpha, \nabla_\beta]w^\alpha = \Ric_{\beta\gamma} w^\gamma = 0$), we obtain the exact intertwining identity
  \begin{equation}
    \label{eq:lich_intertwine}
    \dv_{\hat{g}}\bigl(\Delta_{L,\hat{g}} \bar{h}\bigr) = \Delta_{\mathrm{vec},\hat{g}}(\dv_{\hat{g}} \bar{h}),
  \end{equation}
  where $\Delta_{\mathrm{vec},\hat{g}} w := \nabla^\alpha\nabla_\alpha w$.

  We seek real-analytic Cauchy data $(\bar{h}, \partial_4 \bar{h})|_\Sigma$ for the system $-\frac12 \Delta_{L,\hat{g}}\bar{h} = F$ such that both $\dv_{\hat{g}}\bar{h}|_\Sigma = 0$ and $\partial_4(\dv_{\hat{g}}\bar{h})|_\Sigma = 0$. Prescribe on $\Sigma$:
  \[
    \bar{h}_{ij}\big|_\Sigma = 0, \qquad (\partial_4 \bar{h}_{ij})\big|_\Sigma = 0, \qquad \bar{h}_{4\mu}\big|_\Sigma = u_\mu(x'),
  \]
  where $u = (u_1, u_2, u_3, u_4)$ is a real-analytic $4$-tuple on $\Sigma$ to be determined. In Gaussian normal coordinates we have $\hat{g}_{44} \equiv 1$, $\hat{g}_{4i} \equiv 0$, $\Gamma^4_{4\mu} \equiv 0$, $\Gamma^i_{44} \equiv 0$, and $\Gamma^4_{ij} = -K_{ij}$ (with $K_{ij} := \frac12 \partial_4 \gamma_{ij}$). Since $\bar{h}_{ij}|_\Sigma = 0$, the divergence on $\Sigma$ simplifies to
  \begin{align*}
    (\dv_{\hat{g}} \bar{h})_j\big|_\Sigma &= \partial_4 \bar{h}_{4j} - \Gamma^l_{4j} u_l + \gamma^{ik}(K_{ik} u_j + K_{ij} u_k), \\
    (\dv_{\hat{g}} \bar{h})_4\big|_\Sigma &= \partial_4 \bar{h}_{44} + \gamma^{ik}\partial_i u_k + \text{(zeroth-order in $u$)}.
  \end{align*}
  Requiring $(\dv_{\hat{g}}\bar{h})_\mu|_\Sigma = 0$ therefore determines $(\partial_4 \bar{h}_{4\mu})|_\Sigma$ uniquely and algebraically in terms of $u$ and $\nabla_\Sigma u$; crucially, $(\partial_4 \bar{h}_{4j})|_\Sigma$ is \emph{zeroth-order} in $u$.

  Now differentiate $\dv_{\hat{g}}\bar{h}$ in $x^4$ on $\Sigma$ and substitute $\partial_4^2 \bar{h}_{4\mu}|_\Sigma = -2 F_{4\mu}|_\Sigma - \Delta_\Sigma u_\mu + \text{(first-order in $u$)}$ from the equation $-\frac12\Delta_{L,\hat{g}}\bar{h}_{4\mu} = F_{4\mu}$, where $\Delta_\Sigma := \gamma^{ik}\partial_i\partial_k$. Because $\bar{h}_{ij}|_\Sigma = (\partial_4\bar{h}_{ij})|_\Sigma = 0$, every tangential derivative of $\bar{h}_{ij}$ and $\partial_4\bar{h}_{ij}$ vanishes on $\Sigma$, and because $(\partial_4 \bar{h}_{4j})|_\Sigma$ is zeroth-order in $u$, $\gamma^{ik}\partial_i(\partial_4\bar{h}_{4k})|_\Sigma$ is at most first-order in $u$. Hence $\partial_4(\dv_{\hat{g}}\bar{h})_\mu|_\Sigma = 0$ reduces to the $4$-component real-analytic system on $\Sigma$,
  \[
    -\Delta_\Sigma u_\mu + \mathcal{L}^{(1)}_\mu(x', u, \nabla_\Sigma u) = 2 F_{4\mu}\big|_\Sigma \qquad (\mu = 1, 2, 3, 4),
  \]
  whose principal part is the diagonal $3$-dimensional Laplacian $-\Delta_\Sigma I_4$. Every $2$-plane $\{x^3 = 0\} \subset \Sigma$ is noncharacteristic, so the Cauchy--Kovalevskaya theorem yields a real-analytic solution $u$ near $0$ in $\Sigma$ (with zero Cauchy data on $\{x^3 = 0\}$).

  This fixes complete real-analytic Cauchy data $(\bar{h}, \partial_4\bar{h})|_\Sigma$. Since $\hat{g}^{44} \equiv 1$, $\Sigma$ is noncharacteristic for $-\frac12\Delta_{L,\hat{g}}\bar{h} = F$, so the Cauchy--Kovalevskaya theorem yields a real-analytic symmetric $2$-tensor $\bar{h}$ on a neighborhood of $0$ solving $-\frac12\Delta_{L,\hat{g}}\bar{h} = F$. By~\eqref{eq:lich_intertwine}, $w := \dv_{\hat{g}}\bar{h}$ solves $\Delta_{\mathrm{vec},\hat{g}} w = -2\dv_{\hat{g}} F = 0$ with $w|_\Sigma = \partial_4 w|_\Sigma = 0$; by Cauchy--Kovalevskaya uniqueness, $w \equiv 0$ near $0$. Setting $h := \bar{h} - \frac12(\Tr_{\hat{g}}\bar{h})\hat{g}$ therefore gives $\mathrm{Ein}'_{\hat{g}}(h) = -\frac12\Delta_{L,\hat{g}}\bar{h} = F$ by~\eqref{eq:ein_lichnerowicz}.
\end{proof}

We now construct the formal asymptotic solution to arbitrary order in $h^2$. Let $g_h$ be Riemannian metrics and $a_h : U \to \mathcal{O}$ optical correctors on a neighborhood $U$ of $0$ that depend smoothly on $(x, h)$ for $|h| < h_1$, with $a_0 = 0$. For small $h \neq 0$ define the edge lengths
\begin{equation}
  \label{eq:formal_ansatz}
  \tilde{s}[g_h, a_h](e) := h^{-2}\dist_{g_h}^2(x_p, x_q) + a_{h,\alpha}(x_e)
  \qquad \text{for } e = [p, p + \kappa_\alpha],\quad x_e := h\bigl(p + \tfrac12\kappa_\alpha\bigr).
\end{equation}
The condition $a_0 = 0$ keeps the simplices nondegenerate in the limit $h \to 0$. To see this, hold the edge midpoint $x_e = x \in U$ fixed as a continuous variable while varying $h$. The vertices of the lattice star centered at $x$ are the points $x + hz$ with $z$ in a fixed finite set (the endpoints of $e$ are $x \pm \frac h2\kappa_\alpha$). The function $(x, h) \mapsto \dist_{g_h}^2(x + hz, x + hz')$ is smooth (respectively real-analytic when $g_h$ is real-analytic in $(x, h)$) for small $|h|$ and vanishes to second order at $h = 0$, so its quotient by $h^2$ extends smoothly (respectively real-analytically) to $h = 0$, with the value $g_0(x)(z - z', z - z')$. Hence the edge lengths of the star converge to the flat lengths of the metric $g_0(x)$, for which every simplex is nondegenerate. Near nondegenerate lengths the Regge residual is a real-analytic function of the finitely many edge lengths of the star. So, for $x$ in a compact subset of $U$ and small $|h|$, the residual $E_\alpha(\tilde{s}[g_h, a_h]; x)$ extends to a smooth function of $(x, h)$, and to a real-analytic one if $g_h$ and $a_h$ are real-analytic in $(x, h)$.

If $g_h$ and $a_h$ are also even in $h$, then so is the residual, because the central inversion $y \mapsto 2x - y$ exchanges $x + hz$ and $x - hz$, maps $e$ to itself, and preserves every edge type $\kappa_\alpha$ of $\calT$. In this case the residual has a Taylor expansion in powers of $h^2$, and in the real-analytic case (as in Proposition~\ref{prop:pos_formal} below) it is real-analytic in $(x, h^2)$. If the families also depend real-analytically on a further parameter $\sigma$, then the residual is real-analytic in $(x, h^2, \sigma)$.

\begin{proposition}[Formal asymptotic solution to arbitrary order]
  \label{prop:pos_formal}
  Under the hypotheses~\eqref{eq:thm4_kw_hyp}, for every integer $m \ge 1$ there exist a radius $r_m > 0$, a real-analytic coordinate diffeomorphism $\Phi^{(0)}$ on $B_{r_m}(0)$ with $\Phi^{(0)}(0) = 0$ and $D\Phi^{(0)}(0) = I$, and real-analytic families of symmetric $2$-tensors $g_{[m]}(x; h^2) = \hat{g}(x) + \sum_{l=1}^m h^{2l} g^{(2l)}(x)$ (where $\hat{g} := (\Phi^{(0)})^* g$) and optical correctors $a_{[m]}(x; h^2) = \sum_{l=1}^{m+1} h^{2l} a^{(2l)}(x) \in \mathcal{O}$ on $B_{r_m}(0)$ such that the edge lengths $\tilde{s}^{(N)} := \tilde{s}[g_{[m]}, a_{[m]}]$ ($N := 2m + 2$) satisfy, for every fixed $k \ge 0$, the continuous midpoint-extension residual bound
  \begin{equation}
    \label{eq:formal_res_bound}
    \max_{1 \le \alpha \le 15}\bigl\|E_\alpha(\tilde{s}^{(N)}; \cdot)\bigr\|_{C^k(\overline{B_{r_m/2}(0)})} \le C_{N,k} h^N,
    \qquad
    \sup_{e \subset B_{r_m/2}(0)} \bigl|\tilde{s}^{(N)}_e - h^{-2}\dist_{\hat{g}}^2(x_p, x_q)\bigr| \le C_N h^2
  \end{equation}
  for all sufficiently small $h > 0$.
\end{proposition}

\begin{proof}
  We construct $\Phi^{(0)}$ first (Step~0) and then $(g^{(2j)}, a^{(2j+2)})$ inductively for $j = 1, \dots, m$.

  \textbf{Step 0 (Equilibrated coordinate chart $\Phi^{(0)}$).}
  Let $\Phi$ be any real-analytic diffeomorphism on a neighborhood $U$ of $0$ with $\Phi(0) = 0$ and $D\Phi(0)$ close to $I$, and put $\hat{g} := \Phi^* g$ (which is Ricci-flat for every $\Phi$). Expanding the entire star centered at a fixed midpoint $x$ in Riemannian normal coordinates of $g$ centered at $\Phi(x)$, the nonlinear jets of $\Phi$ only shift the flat vertex positions along a family on which $E$ vanishes identically; the leading nonflat residual at order $h^2$ is therefore $E^{(2)}(x) = M_{\hat{g}(x)}(0) a(x) + M_{\hat{g}(x)} u_{W_{\hat{g}}(x)}$. By~\eqref{eq:exact_einstein_pairing} and $\Ric(\hat{g}) = 0$, the curvature forcing $M_{\hat{g}(x)} u_{W_{\hat{g}}(x)}$ is orthogonal to $\ker M_{\hat{g}(x)}(0) = \im m$. Since $M_{\hat{g}(x)}(0)|_{\mathcal{O}}$ is invertible near $A$, there is a unique real-analytic $a^{(2)}[\Phi](x) \in \mathcal{O}$ solving $E^{(2)} \equiv 0$, depending algebraically on $\hat{g}(x)$ and $W_{\hat{g}}(x)$ (hence real-analytically on $\Phi(x)$ through $g$ and algebraically on $D\Phi(x)$). With this choice,
  \begin{equation}
    \label{eq:E4_expansion}
    E_e\bigl(\tilde{s}[\hat{g}, h^2 a^{(2)}]\bigr) = h^4 E_e^{(4)}[\Phi](x_e) + O(h^6).
  \end{equation}
  Define $(T^{(4)}[\Phi])^{ij} := (\det \hat{g})^{-1/2}(m^* E^{(4)}[\Phi])^{ij}$ and the $4$-component real-analytic differential operator
  \begin{equation}
    \label{eq:phi0_el}
    \mathcal{E}(\Phi; g)_\alpha := -2 (\det \hat{g})^{1/2}\bigl(\dv_{\hat{g}} T^{(4)}[\Phi]\bigr)_\alpha,
  \end{equation}
  where $(\dv_{\hat{g}} T^{(4)})_\alpha := \hat{g}_{\alpha\beta}\nabla_\gamma (T^{(4)})^{\gamma\beta}$. Thus $\dv_{\hat{g}} T^{(4)}[\Phi] \equiv 0$ if and only if $\mathcal{E}(\Phi; g) \equiv 0$. We establish the structure and full principal symbol of $\mathcal{E}(\Phi; g)$ directly from the action variation and local star expansion:

  \emph{1. Scaling weight.} Translate any point $x_0 \in U$ to $0$ and pass to Riemannian normal coordinates of $g$ centered at $y_0 = \Phi(0)$ (setting $\Phi(0) = 0$ and identifying $g(y_0)$ with $\delta$), so $g(y) = \delta + h_g(y)$ with $h_g(y) = O(|y|^2)$. Under the rescaling $(\Phi_\mu(x), g_\mu(y)) := (\mu^{-1}\Phi(\mu x), g(\mu y))$, the dimensionless edge lengths satisfy the exact identity $\tilde{s}[\Phi_\mu^* g_\mu, h^2 a^{(2)}[\Phi_\mu]; h] = \tilde{s}[\Phi^* g, (\mu h)^2 a^{(2)}[\Phi]; \mu h]$, while $D\Phi_\mu(0) = D\Phi(0)$, $D^j\Phi_\mu(0) = \mu^{j-1} D^j\Phi(0)$ ($j \ge 2$, weight $j - 1$), and $\partial^d h_{g,\mu}(0) = \mu^d \partial^d h_g(0)$ ($d \ge 2$, weight $d$). Because $E^{(4)}[\Phi; g](0)$ and $\mathcal{E}(\Phi; g)(0)$ depend smoothly on only a finite jet of $(\Phi, g)$ at $0$ and are smooth at vanishing positive-weight jets, weighted Taylor expansion shows that $\mathcal{E}(\Phi; g)(0)$ is a polynomial in $\{D^j\Phi(0)\}_{j \ge 2}$ (weight $j - 1$) and $\{\partial^d h_g(0)\}_{d \ge 2}$ (weight $d$), homogeneous of total weight $5$, with coefficients real-analytic in $D\Phi(0)$.

  \emph{2. Vanishing through first order in linearized Ricci-flat curvature.} Extend $a^{(2)}[\Phi; \tilde{g}] \in \mathcal{O}$ to arbitrary smooth metrics $\tilde{g}$ near $\Phi(U)$ by $M_{\Phi^*\tilde{g}}(0) a^{(2)} = -P_{\mathcal{O}}(M_{\Phi^*\tilde{g}} u_{\Riem(\Phi^*\tilde{g})})$ (which agrees with $a^{(2)}[\Phi]$ when $\Ric(\tilde{g}) = 0$). For any $X \in C_c^\infty(U; \R^4)$ and $\Phi_\tau(x) := \Phi(x + \tau X(x))$, put $\tilde{s}(\tau) := \tilde{s}[\Phi_\tau^*\tilde{g}, h^2 a^{(2)}[\Phi_\tau; \tilde{g}]]$. Since $\tilde{s}(\tau)$ is independent of $\tau$ near $\partial U$, Schl\"afli's identity gives for all small $h > 0$:
  \[
    \mathcal{I}_h[\Phi; \tilde{g}](X) := \frac{d}{d\tau}\Big|_{\tau=0}\mathcal{A}_U(\tilde{s}(\tau))
    = \sum_{e \subset U} E_e(\tilde{s}(0))\,\frac{d}{d\tau}\Big|_{\tau=0}\tilde{s}_e(\tau).
  \]
  Take any smooth family $\tilde{g}_\varepsilon = \delta + \varepsilon\gamma$ and write $\tilde{s}(\tau; \varepsilon) = \tilde{s}^{\mathrm{flat}}(Y(\tau)) + \varepsilon u_1(\tau) + O(\varepsilon^2)$, where $Y_p(\tau) := \Phi_\tau(x_p)$ and $\tilde{s}^{\mathrm{flat}}(Y(\tau))$ are the exact flat squared edge lengths in $(\R^4, \delta)$. Since $E(\tilde{s}^{\mathrm{flat}}(Y(\tau))) \equiv 0$ for all $\tau$, differentiating in $\tau$ yields $M_{Y(0)}\partial_\tau\tilde{s}(0; 0) = 0$, where $M_{Y(0)} := E'(\tilde{s}^{\mathrm{flat}}(Y(0)))$ is symmetric (exact because $\partial_\tau\tilde{s}(0; 0)$ is compactly supported inside $U$). Differentiating $\mathcal{I}_h[\Phi; \tilde{g}_\varepsilon](X)$ at $\varepsilon = 0$ therefore gives $\mathcal{I}_h[\Phi; \delta](X) = 0$ and
  \[
    \frac{\partial}{\partial\varepsilon}\Big|_{\varepsilon=0}\mathcal{I}_h[\Phi; \tilde{g}_\varepsilon](X)
    = \bigl\langle M_{Y(0)} u_1(0),\, \partial_\tau\tilde{s}(0; 0)\bigr\rangle
    = \bigl\langle u_1(0),\, M_{Y(0)}\partial_\tau\tilde{s}(0; 0)\bigr\rangle = 0
  \]
  for every $h > 0$. Whenever $\mathrm{Ric}'_\delta(\gamma) = 0$, we have $\Ric(\tilde{g}_\varepsilon) = O(\varepsilon^2)$, so $E^{(2)}[\Phi; \tilde{g}_\varepsilon] = O(\varepsilon^2)$: its $m^*$-density satisfies $m^* E^{(2)}[\Phi; \tilde{g}_\varepsilon] = -\frac12(\det\Phi^*\tilde{g}_\varepsilon)^{1/2}G(\Phi^*\tilde{g}_\varepsilon)^\sharp = O(\varepsilon^2)$ by~\eqref{eq:exact_einstein_pairing} (so its orthogonal projection $m(m^*m)^{-1}m^* E^{(2)}$ onto $\im m$ is $O(\varepsilon^2)$) and its $\mathcal{O}$-projection vanishes by choice of $a^{(2)}$. Moreover, the order-$h^4$ cross term $h^2 E^{(2)}[\Phi; \tilde{g}_\varepsilon]\cdot h^2\partial_\tau\tilde{s}^{(2)}$ in $\mathcal{I}_h$ is $O(\varepsilon^2)$, Poisson summation with uniform $C^1$-in-$\varepsilon$ Taylor remainders for compactly supported smooth integrands gives $\sum_{p\in\Z^4} h^4 f(x_e; \varepsilon) = \int_U f(x; \varepsilon)\,dx + O(h^\infty)$ in $C^1_\varepsilon$, and $\int_U \langle G(\Phi^*\tilde{g}_\varepsilon)^\sharp, \mathcal{L}_X(\Phi^*\tilde{g}_\varepsilon)\rangle\,dV = 0$ identically by the continuum contracted Bianchi identity. Passing to $h \to 0$ uniformly in $C^1_\varepsilon$ therefore yields
  \[
    \lim_{h \to 0}\mathcal{I}_h[\Phi; \tilde{g}_\varepsilon](X)
    = \int_U \bigl\langle m^* E^{(4)}[\Phi; \tilde{g}_\varepsilon], \mathcal{L}_X(\Phi^*\tilde{g}_\varepsilon)\bigr\rangle\,dx + O(\varepsilon^2)
    = \int_U \bigl\langle \mathcal{E}(\Phi; \tilde{g}_\varepsilon), X\bigr\rangle\,dx + O(\varepsilon^2),
  \]
  and evaluating at $\varepsilon = 0$ and differentiating in $\varepsilon$ at $\varepsilon = 0$ gives $\mathcal{E}(\Phi; \delta) \equiv 0$ and $\partial_\varepsilon|_{\varepsilon=0}\mathcal{E}(\Phi; \delta + \varepsilon\gamma) \equiv 0$ for every smooth $\gamma$ with $\mathrm{Ric}'_\delta(\gamma) = 0$.

  \emph{3. Quasilinear second-order structure.} For our real-analytic Ricci-flat metric $g = \delta + h_g$ in normal coordinates ($h_g(y) = O(|y|^2)$), put $\mathcal{Q}(h_g) := \mathrm{Ein}(\delta + h_g) - \mathrm{Ein}'_\delta(h_g) = -\mathrm{Ein}'_\delta(h_g)$. Because $\dv_\delta\mathrm{Ein}'_\delta(h_g) \equiv 0$, we have $\dv_\delta\mathcal{Q}(h_g) \equiv 0$ and $\mathcal{Q}(h_g)(y) = O(|y|^2)$. Applying Lemma~\ref{lem:ck_einstein} in flat Cartesian coordinates at $\hat{g} = \delta$ (with zero Cauchy data for $u$ on $\{y^3 = 0\}$) yields a real-analytic $h_2$ solving $\mathrm{Ein}'_\delta(h_2) = -\mathcal{Q}(h_g)$ with $h_2(y) = O(|y|^4)$ (since $\mathcal{Q}(h_g) = O(|y|^2)$ forces $u = O(|y'|^4)$, $\partial_4\bar{h}_{4\mu}|_{y^4=0} = O(|y'|^3)$, and hence $\bar{h}_2 = O(|y|^4)$), and setting $\gamma := h_g - h_2$ gives $\mathrm{Ric}'_\delta(\gamma) \equiv 0$ and $\gamma(y) = O(|y|^2)$. Expanding the weight-$5$ polynomial $\mathcal{E}(\Phi; \delta + \gamma + h_2)(0)$ in $\{\partial^d\gamma(0)\}_{d\ge 2}$ and $\{\partial^d h_2(0)\}_{d\ge 4}$ removes both degree $0$ and degree $1$ in $\gamma$ alone by Item~2; every surviving monomial therefore contains either at least one factor of $\partial^d h_2(0)$ ($d \ge 4$, weight $\ge 4$) or at least two factors of $\partial^d\gamma(0)$ ($d \ge 2$, combined weight $\ge 4$). Hence the $\{D^j\Phi(0)\}_{j\ge 2}$ factor in every surviving monomial has weight at most $5 - 4 = 1$, leaving only $D^2\Phi(0)$ appearing linearly (or no higher derivative of $\Phi$). Setting all eliminated higher jets of $\Phi$ to zero in a fixed chart shows that $\mathcal{E}(\Phi; g) = 0$ is a second-order quasilinear real-analytic system
  \[
    \mathcal{E}(\Phi; g)_\alpha = \mathcal{A}^{ij}_{\alpha\beta}(\Phi, D\Phi)\,\partial_i\partial_j\Phi^\beta + \mathcal{B}_\alpha(\Phi, D\Phi) = 0.
  \]

  \emph{4. Full principal symbol via a local quadratic vertex test and Cauchy--Kovalevskaya solve.}
  To identify the entire matrix $\mathcal{A}(\nu)_{\alpha\beta} := \mathcal{A}^{ij}_{\alpha\beta}(0, I)\nu_i\nu_j$ (not merely its symmetric part) without exchanging high-frequency limits, write $y_p := \Phi(hp)$ and separate the additive optical variable $b_e := h^2 a^{(2)}_\alpha[\Phi](x_e)$ from the normalized squared geodesic lengths $\tilde{s}^{\mathrm{geo}}_e(y) := h^{-2}\dist_g^2(y_p, y_q)$. Let $V = V[\Phi]$ differentiate $\tilde{s}^{\mathrm{geo}}(y)$ with respect to dimensionless vertex moves $y_p \mapsto y_p + h v_p$ (holding $b$ fixed), and put $f_p := (V^* E(\tilde{s}^{\mathrm{geo}}(y) + b))_p \in \R^4$. On the optical solution we have $E_e = h^4 E^{(4)}_e(x_e) + O(h^6)$, so opposite edges around $p$ cancel at order $h^4$ and $f_p = O(h^5)$. Pairing $D\Phi(hp)^T f_p$ with an arbitrary $X \in C_c^\infty(U; \R^4)$, dividing by $h$, and summing over $p \in \Z^4$ yields
  \[
    \mathcal{I}_h[\Phi; g](X) = h^{-1}\sum_p \bigl\langle D\Phi(hp)^T f_p,\, X(hp) \bigr\rangle + \sum_e E_e\,\partial_\tau b_e.
  \]
  Since $\partial_\tau b_e = O(h^2)$ and $E_e = O(h^4)$ over $O(h^{-4})$ edges, the $b$-sum is $O(h^2)$, while the first sum is a Riemann sum with mesh volume $h^4$ for the $h^5$ coefficient of $D\Phi(hp)^T f_p$. Comparing with $\lim_{h\to 0}\mathcal{I}_h[\Phi; g](X) = \int_U \langle \mathcal{E}(\Phi; g), X\rangle\,dx$ for arbitrary $X$ proves that the $h^5$ coefficient of $D\Phi(hp)^T f_p$ equals $\mathcal{E}(\Phi; g)(hp)$ identically, and smooth local expansion preserves this identity after differentiating in any smooth parameter.

  Now fix $\xi \in \R^4$ and $\nu \in \R^4 \setminus \{0\}$, and vary $\Phi$ around $\Phi = \Id$ by the quadratic chart perturbation $\Phi_\sigma(x) := x + \sigma q(x)$, where $q(x) := \frac12\xi(\nu\cdot x)^2$. Because $q(0) = 0$, $Dq(0) = 0$, and $\partial_i\partial_j q^\beta(0) = \xi^\beta\nu_i\nu_j$, we have $\frac{d}{d\sigma}|_{\sigma=0}\mathcal{E}(\Phi_\sigma; g)(0) = \mathcal{A}(\nu)\xi$ and $D\Phi_\sigma(0) = I$ for all $\sigma$, so $\mathcal{A}(\nu)\xi$ equals the $h^5$ coefficient of $\partial_\sigma|_{\sigma=0} f_0$. On the fixed finite star around $0$ in normal coordinates of $g$, Lemma~\ref{lem:local_expansion}\textup{(1)},\textup{(2)} (using the optical section $a_W \in \mathcal{O}$) gives $D_v f = h^4 P_{W_0} + O(h^5)$ (automatically including the $E\cdot s''$ second length variation) and $D_b f = h^2 r_{W_0}^* + O(h^3)$. For $\Phi_\sigma(x) = x + \sigma q(x)$, the induced dimensionless vertex move is $v_p = h^{-1}q(hp) = h q(p)$, while at the unscaled lattice midpoint $m_e := p + \frac12\kappa_\alpha$ ($x_e = h m_e$) the optical variation is $\delta b_e = h^3 L[Dq(m_e)]_\alpha + O(h^4)$, where $L[B] \in \mathcal{O}$ differentiates the affine optical cell solution under $D\Phi = I + \sigma B$. Differentiating the affine cell equation $M_{\hat{g}}(0)a^{(2)} + M_{\hat{g}} u_{W_{\hat{g}}} = 0$ along $\psi_p = Bp$ yields $M_A(0)L[B] = -r_{W_0}(B\cdot)$ (which lies in $\mathcal{O}$ by Lemma~\ref{lem:placement_expansion}\textup{(3)}). In midpoint phases ($r_{W_0}(k) = -i R_{W_0}(k)$ with linear Taylor term $R_{W_0}^{(1)}$), $r_{W_0}[\xi(\nu\cdot\cdot)] = -R_{W_0}^{(1)}(\nu)\xi$, so $L[\xi\otimes\nu] = M_{\mathcal{O}}(0)^{-1}R_{W_0}^{(1)}(\nu)\xi$, and evaluating $L[Dq]$ at unscaled midpoints $m_e = p + \frac12\kappa_\alpha$ (where $Dq(m_e) = (\nu\cdot m_e)\,\xi\otimes\nu$) yields
  \[
    \mathcal{A}(\nu)\xi = \bigl(P_{W_0} q + r_{W_0}^* L[Dq]\bigr)_0
    = -P_{W_0}^{(2)}(\nu)\xi + R_{W_0}^{(1)}(\nu)^T M_{\mathcal{O}}(0)^{-1} R_{W_0}^{(1)}(\nu)\xi
    = -K_{A, W_0}^{(2)}(\nu)\xi
  \]
  by Lemma~\ref{lem:KW_long}. Since $\xi$ is arbitrary, we obtain the exact full principal-symbol identity
  \[
    \mathcal{A}(\nu) = -K_{A, W_0}^{(2)}(\nu) \succeq c_W |\nu|^2 I_4 \succ 0 \qquad \forall \nu \in \R^4 \setminus \{0\}.
  \]
  Hence every hyperplane is noncharacteristic for~\eqref{eq:phi0_el}. By the Cauchy--Kovalevskaya theorem with Cauchy data $\Phi^{(0)}|_{x^4 = 0} = (x', 0)$ and $\partial_4 \Phi^{(0)}|_{x^4 = 0} = e_4$, there exists a unique real-analytic solution $\Phi^{(0)}$ on a ball $B_{r_0}(0)$ satisfying $\Phi^{(0)}(0) = 0$ and $D\Phi^{(0)}(0) = I$. In particular, $\hat{g} := (\Phi^{(0)})^* g$ satisfies $\hat{g}(0) = A$, $\Ric(\hat{g}) = 0$, $W_{\hat{g}}(0) = W_0$, and $\dv_{\hat{g}} T^{(4)} \equiv 0$ on $B_{r_0}(0)$.

  \textbf{Step $j$ ($1 \le j \le m$: inductive elimination of $O(h^{2j+2})$ residual and $O(h^{2j+4})$ divergence).}
  Assume by induction that on a ball $B_{r_{j-1}}(0)$ we have real-analytic $g_{[j-1]}(x; h^2) = \hat{g}(x) + \sum_{l=1}^{j-1} h^{2l} g^{(2l)}(x)$ and $a_{[j-1]}(x; h^2) = \sum_{l=1}^j h^{2l} a^{(2l)}(x) \in \mathcal{O}$ such that
  \[
    E_e\bigl(\tilde{s}[g_{[j-1]}, a_{[j-1]}]\bigr) = h^{2j+2} E_e^{(2j+2)}(x_e) + O(h^{2j+4})
    \qquad \text{and} \qquad
    \dv_{\hat{g}} T^{(2j+2)} \equiv 0,
  \]
  where $(T^{(2j+2)})^{ij} := (\det \hat{g})^{-1/2}(m^* E^{(2j+2)})^{ij}$. (Step~0 establishes this for $j = 1$.)

  \emph{(a) Linearized Einstein solve.} Lowering both indices of $T^{(2j+2)}$ with $\hat{g}$ (writing $T^{(2j+2)}_\flat$ for the covariant symmetric $2$-tensor $\hat{g}_{ik}\hat{g}_{jl}(T^{(2j+2)})^{kl}$), Lemma~\ref{lem:ck_einstein} yields a real-analytic symmetric $2$-tensor $g^{(2j)}_0$ on a smaller ball $B_{r_j'}(0)$ solving
  \[
    \mathrm{Ein}'_{\hat{g}}(g^{(2j)}_0) = 2\, T^{(2j+2)}_\flat.
  \]
  By the exact Einstein pairing identity~\eqref{eq:exact_einstein_pairing} (raising both indices of the Einstein output with $\hat{g}^{-1}$ to match the contravariant $m^*$-density, with $\vol_{\hat{g}}(\mathrm{cell}) = (\det \hat{g})^{1/2}$ in $\Z^4$ coordinates), adding $h^{2j} g^{(2j)}_0$ to $g_{[j-1]}$ shifts $m^* E^{(2j+2)}$ by $-\frac12 (\det\hat{g})^{1/2}(\mathrm{Ein}'_{\hat{g}}(g^{(2j)}_0))^\sharp = -m^* E^{(2j+2)}$, so the updated $O(h^{2j+2})$ residual $\widetilde{E}^{(2j+2)}$ is orthogonal to $\im m = \ker M_{\hat{g}(x)}(0)$ everywhere on $B_{r_j'}(0)$.

  \emph{(b) Optical solve.} Since $M_{\hat{g}(x)}(0)|_{\mathcal{O}}$ is invertible on $B_{r_j'}(0)$ (shrinking $r_j'$ if necessary), there is a unique real-analytic $a^{(2j+2)}_0(x) \in \mathcal{O}$ solving $M_{\hat{g}(x)}(0) a^{(2j+2)}_0 = -\widetilde{E}^{(2j+2)}$. Writing $\tilde{g}_0 := g_{[j-1]} + h^{2j} g^{(2j)}_0$ and $\tilde{a}_0 := a_{[j-1]} + h^{2j+2} a^{(2j+2)}_0 = \sum_{l=1}^{j+1} h^{2l} a^{(2l)}_0$ (where $a^{(2l)}_0 := a^{(2l)}$ for $1 \le l \le j$ are the already-adjusted optical coefficients), we now have $E_e(\tilde{s}[\tilde{g}_0, \tilde{a}_0]) = h^{2j+4}\widetilde{E}_e^{(2j+4)}(x_e) + O(h^{2j+6})$.

  \emph{(c) Diffeomorphism adjustment for $\dv_{\hat{g}} T^{(2j+4)} = 0$.} For any real-analytic vector field $\psi^{(2j)}$ on $B_{r_j'}(0)$, set $\Phi_\sigma(x) := x + \sigma\psi^{(2j)}(x)$, $g_\sigma := \Phi_\sigma^* \tilde{g}_0$, and $a_\sigma := h^2 a^{(2)}[\Phi^{(0)}\circ\Phi_\sigma] + \sum_{l=2}^{j+1} h^{2l} a^{(2l)}_0$ (where $a^{(2)}[\Phi^{(0)}\circ\Phi_\sigma] \in \mathcal{O}$ is the $O(h^2)$ optical solve for $\Phi_\sigma^*\hat{g}$ from Step~0). Because $\Phi_\sigma^*\hat{g}$ is Ricci-flat for every $\sigma$, $a^{(2)}[\Phi^{(0)}\circ\Phi_\sigma]$ annihilates the $O(h^2)$ residual identically for all $\sigma$, so
  \[
    R(h^2, \sigma) := h^{-4} E_e\bigl(\tilde{s}[g_\sigma, a_\sigma]\bigr) = R_0(\sigma) + h^2 R_2(\sigma) + \cdots
  \]
  is real-analytic in $(h^2, \sigma)$. At $\sigma = 0$, $R(h^2, 0) = h^{2j}\widetilde{E}^{(2j+4)} + O(h^{2j+2})$, so $R_0(0) = \dots = R_{2j-2}(0) = 0$ and $R_{2j}(0) = \widetilde{E}^{(2j+4)}$. Evaluating at $\sigma = h^{2j}$ (noting $\sigma^2 = h^{4j} = O(h^{2j+2})$ for every $j \ge 1$) therefore yields
  \[
    R(h^2, h^{2j}) = h^{2j}\bigl(\widetilde{E}^{(2j+4)} + \partial_\sigma R_0(0)\bigr) + O(h^{2j+2}),
  \]
  showing that $E^{(2)}, \dots, E^{(2j+2)}$ all remain identically zero and $E^{(2j+4)} = \widetilde{E}^{(2j+4)} + \partial_\sigma R_0(0)$.

  Let $g^{(2)}_{\mathrm{lead}}$ denote the $O(h^2)$ metric coefficient of $\tilde{g}_0$ (i.e., $g^{(2)}_0$ for $j = 1$ and $g^{(2)}$ for $j \ge 2$). Applying~\eqref{eq:exact_einstein_pairing} to the smooth metric family $\Phi_\sigma^*\hat{g} + t\,\Phi_\sigma^* g^{(2)}_{\mathrm{lead}}$ (noting $m^* M_B(0) a = 0$ identically for every metric $B$ and $a \in \mathcal{O}$) and reading the $O(h^4)$ term gives the contravariant tensor identity
  \[
    S(\sigma) := \bigl(\det(\Phi_\sigma^*\hat{g})\bigr)^{-1/2} m^* R_0(\sigma)
    = T^{(4)}[\Phi^{(0)}\circ\Phi_\sigma] - \frac12 \Bigl(\mathrm{Ein}'_{\Phi_\sigma^*\hat{g}}\bigl(\Phi_\sigma^* g^{(2)}_{\mathrm{lead}}\bigr)\Bigr)^\sharp.
  \]
  Taking $\dv_{\Phi_\sigma^*\hat{g}}$ annihilates the linearized Einstein term identically by the linearized contracted second Bianchi identity, leaving $-2(\det(\Phi_\sigma^*\hat{g}))^{1/2}\dv_{\Phi_\sigma^*\hat{g}} S(\sigma) = \mathcal{E}(\Phi^{(0)}\circ\Phi_\sigma; g)$ for all $\sigma$. Differentiating at $\sigma = 0$ and using both $S(0) = 0$ (since $R_0(0) = 0$ as a field) and $\mathcal{E}(\Phi^{(0)}; g) = 0$ (from Step~0) eliminates all product-rule and connection cross-terms and gives
  \[
    -2 (\det\hat{g})^{1/2}\,\dv_{\hat{g}} T^{(2j+4)} = -2 (\det\hat{g})^{1/2}\,\dv_{\hat{g}} \widetilde{T}^{(2j+4)} + \mathcal{J}_{\hat{W}} \psi^{(2j)},
  \]
  where $\mathcal{J}_{\hat{W}}\psi := \frac{d}{d\sigma}|_{\sigma=0}\mathcal{E}(\Phi^{(0)}\circ\Phi_\sigma; g)$ is the right-composition linearization of~\eqref{eq:phi0_el} at $\Phi^{(0)}$. Since $D\Phi^{(0)}(0) = I$, $\mathcal{J}_{\hat{W}}$ has real-analytic coefficients and principal symbol $-K_{A, W_0}^{(2)}(\nu) \succ 0$ at $0$, so Cauchy--Kovalevskaya yields a real-analytic $\psi^{(2j)}$ on a ball $B_{r_j}(0) \subset B_{r_j'}(0)$ solving $\mathcal{J}_{\hat{W}} \psi^{(2j)} = 2(\det\hat{g})^{1/2}\,\dv_{\hat{g}}\widetilde{T}^{(2j+4)}$, hence $\dv_{\hat{g}} T^{(2j+4)} \equiv 0$ on $B_{r_j}(0)$. Truncating $g_{\sigma = h^{2j}}$ at order $h^{2j}$ and $a_{\sigma = h^{2j}}$ at order $h^{2j+2}$ defines $g_{[j]}$ and $a_{[j]}$: the dropped $O(h^{2j+2})$ metric term shifts $T^{(2j+4)}$ by $-\frac12(\mathrm{Ein}'_{\hat{g}}(\cdot))^\sharp$ (which is $\dv_{\hat{g}}$-free by linearized Bianchi), while the dropped $O(h^{2j+4})$ optical term lies in $\im M_{\hat{g}}(0) = (\im m)^\perp$ and leaves $T^{(2j+4)}$ unchanged, so $\dv_{\hat{g}} T^{(2j+4)} \equiv 0$ is preserved.

  After Step~$m$, real-analytic Taylor remainders on the compact subball $\overline{B_{r_m/2}(0)} \Subset B_{r_m}(0)$ yield~\eqref{eq:formal_res_bound} in every fixed $C^k$ norm.
\end{proof}

\subsection{Torus collar extension, discrete cycle coercivity, and uniform stability}
\label{sec:pos_stability}

Fix $m = 5$ (so $N = 2m + 2 = 12$) in Proposition~\ref{prop:pos_formal}, and choose $\rho_0 > 0$ small enough that $B_{3.2\rho_0} \Subset B_{r_m/2}(0)$ inside the real-analytic chart of Proposition~\ref{prop:pos_formal}. For a small radius $0 < \rho \le \rho_0$ to be fixed below (depending only on $g$, $A$, and $W_0$, independent of $h$), we measure balls in the $A$-norm $B_r := \{x \in \R^4 : |x|_A < r\}$ and choose a fixed geometric ratio $K_A \ge 30$ (depending only on $A$) large enough that $B_{3\rho} \Subset [-\frac12 K_A\rho, \frac12 K_A\rho]^4$ and, for every edge direction $\kappa_\alpha \in \{0,1\}^4 \setminus \{0\}$, the orthogonal shadow of $B_{3\rho}$ along $\kappa_\alpha$ covers less than $5\%$ of the $3$-torus cross-section of $(\R / K_A\rho\Z)^4$. Put
\begin{equation}
  \label{eq:thm4_params}
  L := K_A \rho, \qquad \varepsilon := \rho^{-3/2}, \qquad M := \lceil L / h \rceil, \qquad L_h := h M = L + O(h),
\end{equation}
and let $\T_M^4 := (\Z / M\Z)^4$ be the periodic Kuhn triangulation with $M^4$ vertices and $15 M^4$ edges, identified with $\T_{L_h}^4 := \R^4 / (L_h\Z)^4$ via $x_p = hp$.

Choose smooth cutoffs $\chi_{\mathrm{ext}}, \eta_{\mathrm{ext}}, \chi_g \in C^\infty(\T_{L_h}^4; [0, 1])$ (rescaled from fixed smooth profiles on $\R^4$ at scale $\rho$, so $|\nabla^j \chi| \le C_j \rho^{-j}$) with spare margins so that entire lattice stars stay on the intended side of every interface for small $h$:
\begin{itemize}
  \item $\chi_{\mathrm{ext}} \equiv 0$ and $\eta_{\mathrm{ext}} \equiv 0$ on $B_{1.10\rho}$, and $\chi_{\mathrm{ext}} \equiv 1$ and $\eta_{\mathrm{ext}} \equiv 1$ on $\T_{L_h}^4 \setminus B_{5\rho/4}$;
  \item $\chi_g \equiv 1$ on $B_{2.05\rho}$ and $\supp(\chi_g) \subset B_{2.95\rho}$.
\end{itemize}
Define the global metric $\tilde{g}(x) := A + \chi_g(x)(\hat{g}(x) - A)$ on $\T_{L_h}^4$ and the global reference edge lengths
\[
  \tilde{s}^{\mathrm{gl}}_e := h^{-2}\dist_{\tilde{g}}^2(x_p, x_q) + \chi_g(x_e)\bigl(\tilde{s}^{(N)}_e - h^{-2}\dist_{\hat{g}}^2(x_p, x_q)\bigr),
\]
where the second term is extended by zero outside $\supp(\chi_g) \subset B_{2.95\rho}$. For all sufficiently small $h > 0$, every edge in every lattice star meeting $B_{2\rho}$ has $\tilde{s}^{\mathrm{gl}}_e = \tilde{s}^{(N)}_e$, while every edge outside $B_{3\rho}$ has $\tilde{s}^{\mathrm{gl}}_e = s_{A,e}$. Because $D^2\Phi^{(0)}(0)$ need not vanish, $\hat{g}(x) - A = O(|x|) = O(\rho)$ on $B_{3\rho}$, whence
\begin{equation}
  \label{eq:gtilde_bounds}
  \|\tilde{g} - A\|_{L^\infty(\T_{L_h}^4)} \le C\rho,
  \qquad
  \|\nabla \tilde{g}\|_{L^\infty(\T_{L_h}^4)} \le C,
  \qquad
  \|\Riem(\tilde{g})\|_{L^\infty(\T_{L_h}^4)} \le C\rho^{-1},
\end{equation}
while $\Ric(\tilde{g}) \equiv 0$ on $B_{2.05\rho}$ and $\Riem(\tilde{g}) \equiv 0$ outside $B_{2.95\rho}$.

On the open set $\mathcal{U}_{\mathrm{nd}} \subset \R^{E(\T_M^4)}$ of nondegenerate squared edge lengths, consider the modified torus Regge map $\mathcal{F} : \mathcal{U}_{\mathrm{nd}} \to \R^{E(\T_M^4)}$ given by
\begin{equation}
  \label{eq:torus_F}
  \mathcal{F}_e(\tilde{s}) := E_e(\tilde{s}) - \varepsilon h^2 \chi_{\mathrm{ext}}(x_e)\bigl(\tilde{s}_e - \tilde{s}^{\mathrm{gl}}_e\bigr) - f_e^{\mathrm{ext}},
  \qquad
  f_e^{\mathrm{ext}} := \eta_{\mathrm{ext}}(x_e)\, E_e(\tilde{s}^{\mathrm{gl}}).
\end{equation}
Crucially, $f^{\mathrm{ext}}$ is independent of $\tilde{s}$ (so it drops out of the Jacobian $J := D\mathcal{F}(\tilde{s}^{\mathrm{gl}}) = E'(\tilde{s}^{\mathrm{gl}}) - \varepsilon h^2 \operatorname{diag}(\chi_{\mathrm{ext}})$), and for every edge $e$ of every $4$-simplex meeting $B_\rho$ (for $h \ll \rho$), we have $x_e \in B_{1.10\rho}$ and hence $\chi_{\mathrm{ext}}(x_e) = \eta_{\mathrm{ext}}(x_e) = 0$, so $\mathcal{F}_e(\tilde{s}) = E_e(\tilde{s})$ is the \emph{unmodified} classical 1961 Regge equation~\eqref{eq:regge_eq_E}.

To analyze $J$, we define the geometric curved vertex-displacement operator $\widetilde{V} : (\R^4)^{\T_M^4} \to \R^{E(\T_M^4)}$ explicitly: for a periodic vertex displacement $\psi \in (\R^4)^{\T_M^4}$ and edge $e = [p, q]$ of class $\alpha$ ($q = p + \kappa_\alpha$), move the endpoints to $x_p(\tau) := x_p + \tau h\psi_p$ and $x_q(\tau) := x_q + \tau h\psi_q$ in both geodesic-distance terms ($\dist_{\tilde{g}}^2$ and $\dist_{\hat{g}}^2$) and evaluate both $\chi_g$ and the additive optical corrector $a_{[m],\alpha}$ at the moved arithmetic midpoint $x_e(\tau) := \frac12(x_p(\tau) + x_q(\tau))$ with $\alpha$ fixed, setting
\begin{align*}
  (\widetilde{V}\psi)_e
  &:= \frac{d}{d\tau}\Big|_{\tau=0}\Bigl[h^{-2}\dist_{\tilde{g}}^2\bigl(x_p(\tau), x_q(\tau)\bigr) \\
  &\qquad\qquad + \chi_g(x_e(\tau))\bigl(h^{-2}\dist_{g_{[m]}}^2(x_p(\tau), x_q(\tau)) + a_{[m],\alpha}(x_e(\tau)) - h^{-2}\dist_{\hat{g}}^2(x_p(\tau), x_q(\tau))\bigr)\Bigr].
\end{align*}
In particular, a constant translation $\psi \equiv c \in \R^4$ satisfies $(\widetilde{V} c)_e = h(c\cdot\nabla_x)\tilde{s}^{\mathrm{gl}}_\alpha(x_e)$ identically (with $\widetilde{V}\psi = V_0\psi$ outside $B_{3\rho}$). Since constant translations lie in $\ker V_0$, we normalize the vertex-displacement space by the zero-mean condition on the flat outer region $\Omega_{\mathrm{flat}} := \T_M^4 \setminus B_{3\rho}$:
\[
  \mathcal{P} := \Bigl\{\psi \in (\R^4)^{\T_M^4} : \sum_{p \in \Omega_{\mathrm{flat}}} \psi_p = 0\Bigr\}.
\]
Because $\Omega_{\mathrm{flat}}$ has uniformly positive volume fraction $> \frac12$ in $\T_{L_h}^4$, the discrete Poincar\'e inequality holds uniformly in $h$ on $\T_M^4$:
\begin{equation}
  \label{eq:poincare_psi}
  h \|\psi\|_{\ell^2(\T_M^4)} \le C L \|D_1 \psi\|_{\ell^2(\T_M^4)},
\end{equation}
where we fix the $D_1$-norm explicitly over the five short directions $e_1, \dots, e_5$ ($e_5 := -(e_1 + e_2 + e_3 + e_4)$), $\|D_1\psi\|_{\ell^2(\T_M^4)}^2 := \sum_{p \in \T_M^4}\sum_{a=1}^5 |\psi_{p+e_a} - \psi_p|^2$, so that with the unitary discrete Fourier transform $\hat{\psi}(k) := M^{-2}\sum_{p\in\T_M^4} \psi_p e^{-ik\cdot p}$, Plancherel's identity gives $\|D_1\psi\|_{\ell^2}^2 = \sum_k \omega(k)|\hat{\psi}(k)|^2$ with the exact same weight $\omega(k)$ as in~\eqref{eq:thm4_kw_hyp}.

Let $V_0$ be the flat vertex-move operator on $\T_M^4$, let $\mathcal{S}_0 := \im m \subset \R^{E(\T_M^4)}$ be the $10$-dimensional space of constant strains on $\T_M^4$, and let
\[
  \Gamma_\perp := \Bigl\{\gamma \in \ker V_0^* : \sum_{p \in \T_M^4} \gamma_p \in (\im m)^\perp\Bigr\} = (\im V_0 \oplus \mathcal{S}_0)^\perp.
\]
Since $\|V_0\psi\|_{\ell^2} \ge c\|D_1\psi\|_{\ell^2}$ on $\mathcal{P}$ (because $V_0(k)$ has rank $4$ uniformly away from $k = 0$ on $\T^4$ and injective linear part uniformly in direction at $k = 0$) and $\|\widetilde{V} - V_0\|_{\mathrm{op}} = O(\rho)$ in the $D_1$-norm on $\mathcal{P}$ (proved in Lemma~\ref{lem:buffered_korn}\textup{(2)} below), for small $\rho > 0$ we obtain the direct-sum decomposition
\begin{equation}
  \label{eq:u_splitting}
  \R^{E(\T_M^4)} = \Gamma_\perp \oplus \mathcal{S}_0 \oplus \widetilde{V}(\mathcal{P}),
  \qquad
  u = \gamma_\perp + m(H) + \widetilde{V}\psi.
\end{equation}
We first establish an elementary, purely discrete coercivity bound for the spring energy on $(H, \psi)$ jointly.

\begin{lemma}[Discrete punctured-torus cycle coercivity]
  \label{lem:cycle_coercivity}
  With $L = K_A \rho$ as above and $h$ sufficiently small, for every constant strain $H \in \Sym^2_4$ and every $\psi \in \mathcal{P}$,
  \begin{equation}
    \label{eq:cycle_coercivity}
    \sum_{e \in E(\T_M^4)} \chi_{\mathrm{ext}}(x_e)\bigl|m(H)_e + (\widetilde{V}\psi)_e\bigr|^2
    \ge 0.8\,\|m(H)\|_{\ell^2(\T_M^4)}^2 + \frac12 \sum_{e \in E(\T_M^4)} \chi_{\mathrm{ext}}(x_e)\bigl|(\widetilde{V}\psi)_e\bigr|^2.
  \end{equation}
\end{lemma}

\begin{proof}
  Fix an edge type $\alpha \in \{1, \dots, 15\}$. Since $\kappa_\alpha \in \{0,1\}^4 \setminus \{0\}$ is primitive, completing $\kappa_\alpha$ to a unimodular basis of $\Z^4$ partitions $\T_M^4$ into $M^3$ disjoint closed discrete cycles $C_q := \{q + j\kappa_\alpha : 0 \le j < M\}$ indexed by a uniform quotient grid. Let $S_\alpha \subset \T_M^4$ be the union of those cycles $C_q$ whose entire continuous closed lines $\{h(q + t\kappa_\alpha) : t \in \R\}$ in $\T_{L_h}^4$ are disjoint from $\overline{B_{3\rho}}$. Because the orthogonal projection of the ellipsoid $\overline{B_{3\rho}}$ has boundary of measure zero and covers less than $5\%$ of the $3$-torus cross-section, for all sufficiently small $h$ we have $|S_\alpha| \ge 0.94\, M^4$. On every edge of every cycle $C_q \subset S_\alpha$, we have $\chi_{\mathrm{ext}} \equiv 1$ and $\widetilde{V} \equiv V_0$, so $(V_0\psi)_{p,\alpha} = 2 A(\psi_{p+\kappa_\alpha} - \psi_p, \kappa_\alpha)$ telescopes to zero around $C_q$, while $m(H)_\alpha$ is constant along $C_q$. Hence the cross-term vanishes identically on every cycle in $S_\alpha$:
  \[
    \sum_{p \in S_\alpha} \bigl|m(H)_\alpha + (\widetilde{V}\psi)_{p,\alpha}\bigr|^2
    = |S_\alpha|\,|m(H)_\alpha|^2 + \sum_{p \in S_\alpha} \bigl|(\widetilde{V}\psi)_{p,\alpha}\bigr|^2.
  \]
  On the complement $\T_M^4 \setminus S_\alpha$ (which has at most $0.06\, M^4$ vertices), Young's inequality $|a + b|^2 \ge \frac12 |b|^2 - |a|^2$ and $0 \le \chi_{\mathrm{ext}} \le 1$ give
  \[
    \sum_{p \notin S_\alpha} \chi_{\mathrm{ext}}\bigl|m(H)_\alpha + (\widetilde{V}\psi)_{p,\alpha}\bigr|^2
    \ge \frac12 \sum_{p \notin S_\alpha} \chi_{\mathrm{ext}}\bigl|(\widetilde{V}\psi)_{p,\alpha}\bigr|^2 - 0.06\, M^4 |m(H)_\alpha|^2.
  \]
  Adding the two inequalities (using $0.94 - 0.06 = 0.88 > 0.8$ and $1 > \frac12$) and summing over $\alpha = 1, \dots, 15$ proves~\eqref{eq:cycle_coercivity}.
\end{proof}

We now establish the two analytical estimates underlying the Schur-complement reduction: first, energy-norm equivalence and variable-coefficient invertibility of the $\Gamma_\perp$-block $A_{\perp\perp}$; second, a buffered discrete punctured-torus Korn inequality on $\Omega^* := \T_{L_h}^4 \setminus \overline{B_{1.30\rho}}$.

\begin{lemma}[Energy-norm equivalence and variable-coefficient perturbation of $A_{\perp\perp}$]
  \label{lem:step1_form_bound}
  Let $\Gamma_\perp := (\im V_0 \oplus \mathcal{S}_0)^\perp \subset \R^{E(\T_M^4)}$ with orthogonal projection $P_{\Gamma_\perp} : \R^{E(\T_M^4)} \to \Gamma_\perp$, let $M_{\perp\perp} := P_{\Gamma_\perp} M_A|_{\Gamma_\perp} = M_A|_{\Gamma_\perp}$ with energy norm $\|\gamma_\perp\|_M := \||M_{\perp\perp}|^{1/2}\gamma_\perp\|_{\ell^2(\T_M^4)}$, and let $A_{\perp\perp} := P_{\Gamma_\perp}(E'(\tilde{s}^{\mathrm{gl}}) - \varepsilon h^2 \operatorname{diag}(\chi_{\mathrm{ext}}))|_{\Gamma_\perp}$ with $L = K_A\rho$ ($K_A \ge 30$ fixed) and $\varepsilon = \rho^{-3/2}$. Write every $\gamma_\perp \in \Gamma_\perp$, grouped by initial vertex $p \in \T_M^4$, as $\gamma_{\perp,p} = m(H_p) + o_p$ with $H_p \in \Sym^2_4$, $o_p \in \mathcal{O} = (\im m)^\perp$, and $\sum_{p \in \T_M^4} H_p = 0$ (with the constant optical mode $\bar{o} \in \mathcal{O}$ included). Then there exist constants $c, C > 0$ (depending only on $g, A, W_0, K_A$) and $\rho_1 \in (0, \rho_0]$ such that for every $\rho \in (0, \rho_1]$ and every $h \in (0, h_0(\rho)]$ with $h_0(\rho) \ll \rho^2$:
  \begin{enumerate}[label=\textup{(\arabic*)}]
    \item \emph{(Norm equivalence and discrete $4$D Sobolev/Poincar\'e inequalities.)} For all $\gamma_\perp = m(H) + o \in \Gamma_\perp$,
    \begin{equation}
      \label{eq:energy_norm_equiv}
      c\bigl(\|D_1 H\|_{\ell^2(\T_M^4)}^2 + \|o\|_{\ell^2(\T_M^4)}^2\bigr)
      \le \|\gamma_\perp\|_M^2
      \le C\bigl(\|D_1 H\|_{\ell^2(\T_M^4)}^2 + \|o\|_{\ell^2(\T_M^4)}^2\bigr),
    \end{equation}
    and consequently
    \begin{equation}
      \label{eq:4d_sobolev}
      \|\gamma_\perp\|_{\ell^4(\T_M^4)} \le C \|\gamma_\perp\|_M,
      \qquad
      \|\gamma_\perp\|_{\ell^2(B_{3\rho})} \le C \frac{\rho}{h}\,\|\gamma_\perp\|_M,
      \qquad
      \|\gamma_\perp\|_{\ell^2(\T_M^4)} \le C \frac{L}{h}\,\|\gamma_\perp\|_M.
    \end{equation}
    \item \emph{(Row sums and variable-coefficient form bound for $T := E'(\tilde{s}^{\mathrm{gl}}) - M_A$.)} For every constant $H \in \Sym^2_4$, $(T m(H))_e$ vanishes for $x_e \notin B_{3\rho}$ and satisfies $|(T m(H))_e| \le C (h^2/\rho)|H|$ uniformly. Moreover, for all $\gamma_\perp = m(H) + o \in \Gamma_\perp$,
    \begin{align}
      \label{eq:T_slow_form}
      \bigl|\langle m(H), T m(H) \rangle\bigr|
      &\le C\Bigl(\rho \|D_1 H\|_{\ell^2(\T_M^4)}^2 + h \|H\|_{\ell^2(\T_M^4)}\|D_1 H\|_{\ell^2(\T_M^4)} + \frac{h^2}{\rho}\|H\|_{\ell^2(\T_M^4)}^2\Bigr), \\
      \label{eq:T_opt_cross}
      \|T m(H)\|_{\ell^2(\T_M^4)}
      &\le C\Bigl(\rho \|D_1 H\|_{\ell^2(\T_M^4)} + \frac{h^2}{\rho}\|H\|_{\ell^2(\T_M^4)}\Bigr),
      \qquad
      \bigl|\langle o, T o \rangle\bigr| \le C\rho\|o\|_{\ell^2(\T_M^4)}^2.
    \end{align}
    \item \emph{(Uniform Neumann-series invertibility of $A_{\perp\perp}$.)} Putting $\delta A_{\perp\perp} := A_{\perp\perp} - M_{\perp\perp}$, we have
    \begin{equation}
      \label{eq:deltaA_op_bound}
      \bigl\||M_{\perp\perp}|^{-1/2}\,\delta A_{\perp\perp}\,|M_{\perp\perp}|^{-1/2}\bigr\|_{\mathrm{op}} \le C\rho^{1/2} \le \frac12.
    \end{equation}
    In particular, $A_{\perp\perp}$ is invertible on $\Gamma_\perp$ (with no eigenvalue of either sign crossing zero), and
    \begin{equation}
      \label{eq:A_neumann}
      \bigl\||M_{\perp\perp}|^{1/2}\bigl(A_{\perp\perp}^{-1} - M_{\perp\perp}^{-1}\bigr)|M_{\perp\perp}|^{1/2}\bigr\|_{\mathrm{op}} \le C\rho^{1/2}.
    \end{equation}
  \end{enumerate}
\end{lemma}

\begin{proof}
  \textbf{Proof of (1).}
  Index each edge $e = [p, p + \kappa_\alpha] \in E(\T_M^4)$ by its initial vertex $p \in \T_M^4$ and edge type $\alpha \in \{1, \dots, 15\}$. Since $\im m \perp \mathcal{O}$ and $m$ is injective, the condition $\sum_p \gamma_{\perp,p} \in \mathcal{O}$ is equivalent to $\sum_p H_p = 0$ (with no constraint on $\sum_p o_p \in \mathcal{O}$). Let $\widehat{\mathcal{K}}_M := \frac{2\pi}{M}\Z^4 \cap (-\pi, \pi]^4$ be the fundamental cube of discrete Bloch frequencies. For each $k \in \widehat{\mathcal{K}}_M$, the unitary initial-site discrete Fourier transform $\hat{\gamma}^{\mathrm{site}}(k)_\alpha := M^{-2}\sum_p \gamma_{\perp,p,\alpha} e^{-ik\cdot p} = m(\hat{H}(k))_\alpha + \hat{o}(k)_\alpha$ is related to the midpoint-gauge transform $\hat{\gamma}^{\mathrm{mid}}(k)$ by the unitary diagonal matrix $D(k) := \operatorname{diag}(e^{-ik\cdot\kappa_\alpha/2})_{\alpha=1}^{15} = I_{15} + O(|k|)$.

  At $k = 0$, we have $\hat{H}(0) = 0$ and $D(0) = I_{15}$, so $\hat{\gamma}^{\mathrm{mid}}(0) = \hat{o}(0) \in \mathcal{O}$ and therefore $\langle \hat{o}(0), |M_A^{\mathrm{mid}}(0)| \hat{o}(0) \rangle \asymp |\hat{o}(0)|^2$ because $M_A(0)|_{\mathcal{O}}$ is invertible by~\textup{(H1)}. For $k \in \T^4 \setminus \{0\}$ (identifying $\T^4$ with $(-\pi, \pi]^4$), the real even midpoint-phase symbol $M_A^{\mathrm{mid}}(k)$ satisfies $M_{mo}^{\mathrm{mid}}(k) = O(|k|^2)$ and $M_{oo}^{\mathrm{mid}}(k) = M_{oo}(0) + O(|k|^2)$ near $k = 0$, so the spectral projection $\Pi_{\mathrm{opt}}^{\mathrm{mid}}(k)$ onto its five separated optical eigenmodes (with eigenvalues $\asymp 1$) satisfies $\Pi_{\mathrm{opt}}^{\mathrm{mid}}(k) = P_{\mathcal{O}} + O(|k|^2)$ near $k = 0$. On the complementary six-dimensional acoustic subspace of $(\im V_0^{\mathrm{mid}}(k))^\perp$, the blown-up $t = 0$ rank-$11$ structure of $\widehat{M}_A$ (Proposition~\ref{prop:pos_sign}) together with~\textup{(H1)} and compactness of the continuous frequency torus $\T^4$ away from $0$ shows that the six nonzero acoustic eigenvalues of $|M_A^{\mathrm{mid}}(k)|$ have size $\asymp |k|^2$ uniformly on $\T^4 \setminus \{0\}$ (hence uniformly in $M$ on $\widehat{\mathcal{K}}_M \setminus \{0\}$). Hence, for every $v \in (\im V_0^{\mathrm{mid}}(k))^\perp$,
  \[
    \langle v, |M_A^{\mathrm{mid}}(k)| v \rangle
    \asymp |k|^2 |v|^2 + |\Pi_{\mathrm{opt}}^{\mathrm{mid}}(k) v|^2
    \asymp |k|^2 |v|^2 + |P_{\mathcal{O}} v|^2
  \]
  uniformly on $\widehat{\mathcal{K}}_M \setminus \{0\}$ (using $|\Pi_{\mathrm{opt}}^{\mathrm{mid}}(k) v - P_{\mathcal{O}} v| \le C |k|^2 |v|$ for small $|k|$ and compactness for $|k|$ bounded away from $0$). Substitute $v = \hat{\gamma}^{\mathrm{mid}}(k) = D(k)(m(\hat{H}(k)) + \hat{o}(k))$. Since $D(k)$ is unitary, $|v|^2 \asymp |\hat{H}(k)|^2 + |\hat{o}(k)|^2$, while $D(k) = I_{15} + O(|k|)$ gives $|P_{\mathcal{O}} v - \hat{o}(k)| \le C |k|(|\hat{H}(k)| + |\hat{o}(k)|)$. Therefore, for small $|k|$ (absorbing $C|k||\hat{o}(k)|$ into $|\hat{o}(k)|$) and by compactness for larger $|k|$,
  \[
    |k|^2 |v|^2 + |P_{\mathcal{O}} v|^2 \asymp |k|^2 |\hat{H}(k)|^2 + |\hat{o}(k)|^2
    \qquad \forall k \in \widehat{\mathcal{K}}_M \setminus \{0\}.
  \]
  Summing over $k \in \widehat{\mathcal{K}}_M$ via Plancherel and using $\omega(k) = \sum_{a=1}^5 |e^{ik\cdot e_a} - 1|^2 \asymp |k|^2$ on $\widehat{\mathcal{K}}_M$ proves~\eqref{eq:energy_norm_equiv}.

  To deduce~\eqref{eq:4d_sobolev}, let $I_h H \in H^1(\T_{L_h}^4; \Sym^2_4)$ be the continuous piecewise-affine interpolant of $H$ on the Kuhn triangulation $h\calT$. On each $4$-simplex $T$ (volume $\frac{1}{24}h^4$), equivalence of norms on affine functions gives $\sum_{v \in T} |H_v|^q \asymp h^{-4}\int_T |I_h H|^q\,dx$ ($q \in \{2, 4\}$) and $\sum_{e \subset T} |H_{q_e} - H_{p_e}|^2 \asymp h^{-2}\int_T |\nabla(I_h H)|^2\,dx$. Because every vertex of $\T_M^4$ belongs to the same number ($120$) of Kuhn $4$-simplices, $\int_{\T_{L_h}^4} I_h H\,dx = h^4 \sum_{p \in \T_M^4} H_p = 0$. Applying the scale-invariant $4$-dimensional continuum Sobolev inequality $\|f\|_{L^4(\T_{L_h}^4)} \le C\|\nabla f\|_{L^2(\T_{L_h}^4)}$ and continuum Poincar\'e inequality $\|f\|_{L^2(\T_{L_h}^4)} \le C L_h \|\nabla f\|_{L^2(\T_{L_h}^4)}$ to $f = I_h H$ yields
  \begin{equation}
    \label{eq:H_sob_poinc}
    \|H\|_{\ell^4(\T_M^4)} \le C \|D_1 H\|_{\ell^2(\T_M^4)},
    \qquad
    \|H\|_{\ell^2(\T_M^4)} \le C \frac{L}{h}\,\|D_1 H\|_{\ell^2(\T_M^4)}.
  \end{equation}
  By H\"older's inequality on $B_{3\rho}$ (which contains at most $C(\rho/h)^4$ lattice sites), $\|H\|_{\ell^2(B_{3\rho})} \le C(\rho/h)\|H\|_{\ell^4(\T_M^4)} \le C(\rho/h)\|D_1 H\|_{\ell^2(\T_M^4)}$. For the optical part, $\|o\|_{\ell^4(\T_M^4)} \le \|o\|_{\ell^2(\T_M^4)} \le C\|\gamma_\perp\|_M$ and $\|o\|_{\ell^2(B_{3\rho})} \le \|o\|_{\ell^2(\T_M^4)} \le C(\rho/h)\|\gamma_\perp\|_M$ (for $h \le \rho$). Combining $m(H)$ and $o$ via~\eqref{eq:energy_norm_equiv} establishes~\eqref{eq:4d_sobolev}.

  \textbf{Proof of (2).}
  Fix a row edge $e = (p, \alpha)$ with midpoint $x_e = h(p + \frac12\kappa_\alpha)$. Any nonzero entry of $T = E'(\tilde{s}^{\mathrm{gl}}) - M_A$ in row $e$ connects $e$ to an edge $e' = (q, \beta)$ sharing a $4$-simplex with $e$, so the relative midpoint offset $d := (q + \frac12\kappa_\beta) - (p + \frac12\kappa_\alpha) \in \frac12\Z^4$ lies in a fixed finite set $\mathcal{D}$ ($|d| \le 2$). Recall that $\tilde{s}^{\mathrm{gl}}_e = h^{-2}\dist_{\tilde{g}}^2(x_p, x_q) + \chi_g(x_e) a^{\mathrm{gl}}_e$, where $a^{\mathrm{gl}}_e := \tilde{s}^{(N)}_e - h^{-2}\dist_{\hat{g}}^2(x_p, x_q) = O(h^2)$ and $\tilde{g} = A + \chi_g(\hat{g} - A)$ satisfies $\|\tilde{g} - A\|_{L^\infty} \le C\rho$, $\|\nabla\tilde{g}\|_{L^\infty} \le C$, $\|\nabla^2\tilde{g}\|_{L^\infty} \le C\rho^{-1}$, and $\tilde{s}^{\mathrm{gl}} \equiv s_A$ outside $B_{2.95\rho}$. Expanding $\tilde{g}(y) = \tilde{g}(x_e) + (y - x_e)\cdot\nabla\tilde{g}(x_e) + O(h^2/\rho)$ on the $O(h)$-star around $x_e$ and differentiating $E$ at $\tilde{s}^{\mathrm{gl}}$ gives
  \begin{equation}
    \label{eq:T_stencil_exp}
    T_{e, e'} = \bigl(M_{\tilde{g}(x_e)} - M_A\bigr)_{\alpha\beta}(d) + h\,N_{\alpha\beta}(x_e, d) + R^{(2)}_{\alpha\beta}(x_e, d),
  \end{equation}
  where:
  \begin{itemize}
    \item $(M_{\tilde{g}(x_e)} - M_A)_{\alpha\beta}(d) = O(\rho)$ is \emph{even} in $d$ (by central inversion $\iota_{x_e}(y) := 2x_e - y$ of the Kuhn star, which preserves every edge type and reverses $d \mapsto -d$), and vanishes for $x_e \notin B_{3\rho}$ (when $h$ is small);
    \item $N_{\alpha\beta}(x_e, d) = O(1)$, linear in $\nabla\tilde{g}(x_e)$, is \emph{odd} in $d$: reflecting the star by $\iota_{x_e}$ reverses the sign of the affine first metric jet $(y - x_e)\cdot\nabla\tilde{g}(x_e)$ while sending every edge of type $\beta$ at offset $d$ to an edge of the same type $\beta$ at offset $-d$, so $N_{\alpha\beta}(x_e, -d) = -N_{\alpha\beta}(x_e, d)$ identically;
    \item $R^{(2)}_{\alpha\beta}(x_e, d) = O(h^2/\rho)$ absorbs $h^2\nabla^2\tilde{g}$, $h^2(\nabla\tilde{g})^2$, and the $O(h^2)$ additive correction $\chi_g a^{\mathrm{gl}}$.
  \end{itemize}
  Furthermore, shifting $x_e$ by $O(h)$ changes $(M_{\tilde{g}(x_e)} - M_A)$ by $O(h)$ (since $|\nabla\tilde{g}| \le C$), $h N$ by $O(h^2/\rho)$, and $R^{(2)}$ by $O(h^3/\rho^2)$ (all $O(h)$ for $h \ll \rho^2$).

  For any constant $H \in \Sym^2_4$, summing~\eqref{eq:T_stencil_exp} over $(d, \beta)$ against $m(H)_\beta$ annihilates the first term (since $M_B(0)m(H) = 0$ for every metric $B$) and annihilates the second term identically by oddness of $N_{\alpha\beta}(x_e, d)$ in $d$, leaving $|(T m(H))_e| \le C(h^2/\rho)|H|$ (and $0$ for $x_e \notin B_{3\rho}$).

  Now group $T$ into $15 \times 15$ site blocks $T_{p, p+\ell}$ indexed by the initial-site offset $\ell = q - p$ in a fixed finite set $\Lambda \subset \Z^4$, so $d = \ell + \frac12(\kappa_\beta - \kappa_\alpha)$, and define the $10 \times 10$ blocks $K_p(\ell) := m^* T_{p, p+\ell} m$. By the row-sum bound just proved, $\sum_{\ell \in \Lambda} K_p(\ell) = O(h^2/\rho)$ uniformly in $p$. For the first moment in $\ell$, freeze all $15$ row types at the common site $B := \tilde{g}(x_p)$: replacing $\tilde{g}(x_e)$ by $B$ in~\eqref{eq:T_stencil_exp} changes $T_{p, p+\ell}$ by $O(h)$, so $T_{p, p+\ell} = M^{(0)}(\ell) + O(h)$ where $M^{(0)}_{\alpha\beta}(\ell) := (M_B - M_A)_{\alpha\beta}(\ell + \frac12(\kappa_\beta - \kappa_\alpha))$. Computing the initial-site first moment of $m^* M^{(0)}(\ell) m$ gives
  \begin{align*}
    \sum_{\ell \in \Lambda} \ell\,\bigl(m^* M^{(0)}(\ell) m\bigr)
    &= \sum_{\alpha,\beta} \sum_{d} \Bigl(d - \frac{\kappa_\beta - \kappa_\alpha}{2}\Bigr) m_\alpha^*(M_B - M_A)_{\alpha\beta}(d)\, m_\beta \\
    &= -\frac12 \sum_\beta \kappa_\beta\bigl(m^*(M_B(0) - M_A(0))\bigr)_\beta m_\beta \\
    &\quad + \frac12 \sum_\alpha \kappa_\alpha m_\alpha^*\bigl((M_B(0) - M_A(0)) m\bigr)_\alpha = 0,
  \end{align*}
  where the $d$-sum vanishes by evenness of $(M_B - M_A)_{\alpha\beta}(d)$ and the two shift sums vanish by $M_B(0)m = 0$ and $m^* M_B(0) = 0$ (and likewise at $A$). Hence $\sum_{\ell \in \Lambda} \ell\, K_p(\ell) = O(h)$ uniformly in $p$.

  Let $S_\ell H_p := H_{p+\ell}$ be the lattice shift, $\Delta_i := S_{e_i} - I$ ($i = 1, \dots, 4$) the coordinate forward differences (distinguished from the five-direction difference array $D_1$), and $\Delta_i^* := S_{-e_i} - I$ their adjoints. In the Laurent polynomial ring $\Z[z_1^{\pm 1}, \dots, z_4^{\pm 1}]$, for every $\ell \in \Lambda$ the polynomial $z^\ell - 1 - \sum_{i=1}^4 \ell_i(z_i - 1)$ vanishes together with its first partial derivatives at $z = (1, 1, 1, 1)$, so telescoping coordinate-by-coordinate and substituting $z_i - 1 = -z_i(z_i^{-1} - 1)$ yields explicit finite Laurent polynomials $Q_{\ell,ij}(z)$ such that
  \begin{equation}
    \label{eq:laurent_factor}
    S_\ell = I + \sum_{i=1}^4 \ell_i \Delta_i + \sum_{i,j=1}^4 \Delta_i^* Q_{\ell,ij}(S) \Delta_j.
  \end{equation}
  Substituting~\eqref{eq:laurent_factor} into $\langle m(H), T m(H) \rangle = \sum_{p \in \T_M^4} \sum_{\ell \in \Lambda} \langle H_p, K_p(\ell) S_\ell H_p \rangle$ and summing by parts once on $\Delta_i^*$ in the last term (using the discrete product rule $\Delta_i(K_p(\ell)^* H_p) = K_{p+e_i}(\ell)^* \Delta_i H_p + (\Delta_i K_p(\ell)^*) H_p$ with $|K_p(\ell)| \le C\rho$ and $|\Delta_i K_p(\ell)| \le C h$ for $h \ll \rho^2$) produces
  \begin{align*}
    \langle m(H), T m(H) \rangle
    &= \sum_p \Bigl\langle H_p, \Bigl(\sum_\ell K_p(\ell)\Bigr) H_p \Bigr\rangle
       + \sum_{p,i} \Bigl\langle H_p, \Bigl(\sum_\ell \ell_i K_p(\ell)\Bigr) \Delta_i H_p \Bigr\rangle \\
    &\quad + \sum_{p,\ell,i,j} \bigl\langle K_{p+e_i}(\ell)^* \Delta_i H_p + (\Delta_i K_p(\ell)^*) H_p,\, Q_{\ell,ij}(S) \Delta_j H_p \bigr\rangle.
  \end{align*}
  Bounding the three sums via $\sum_\ell K_p(\ell) = O(h^2/\rho)$, $\sum_\ell \ell_i K_p(\ell) = O(h)$, $|K_p(\ell)| \le C\rho$, $|\Delta_i K_p(\ell)| \le C h$, and $\|Q_{\ell,ij}(S) \Delta_j H\|_{\ell^2} \le C\|D_1 H\|_{\ell^2}$ yields~\eqref{eq:T_slow_form}.

  For~\eqref{eq:T_opt_cross}, write $(T m(H))_p = (\sum_\ell T_{p, p+\ell} m) H_p + \sum_\ell T_{p, p+\ell} m(H_{p+\ell} - H_p)$. The first term has size $O(h^2/\rho)|H_p|$, while in the second $|T_{p, p+\ell}| \le C\rho$ and $H_{p+\ell} - H_p$ is a finite sum of shifted first differences, yielding the bound on $\|T m(H)\|_{\ell^2}$. Finally, $|T_{p, p+\ell}| \le C\rho$ and finite range give $|\langle o, T o \rangle| \le C\rho\|o\|_{\ell^2}^2$.

  \textbf{Proof of (3).}
  Substitute the global Poincar\'e bound $h\|H\|_{\ell^2(\T_M^4)} \le C K_A\rho \|D_1 H\|_{\ell^2(\T_M^4)}$ from~\eqref{eq:H_sob_poinc} into~\eqref{eq:T_slow_form}--\eqref{eq:T_opt_cross} (using symmetry of $T$ to write $\langle m(H), T o \rangle = \langle o, T m(H) \rangle$): every term of $\langle \gamma_\perp, T \gamma_\perp \rangle$ is bounded by $C\rho(\|D_1 H\|_{\ell^2}^2 + \|o\|_{\ell^2}^2) \le C'\rho\|\gamma_\perp\|_M^2$ (with $K_A$ fixed and $h \le \rho^2$). For the external spring $-\varepsilon h^2 \operatorname{diag}(\chi_{\mathrm{ext}})$,~\eqref{eq:4d_sobolev} with $0 \le \chi_{\mathrm{ext}} \le 1$, $\varepsilon = \rho^{-3/2}$, and $L = K_A\rho$ gives
  \[
    \varepsilon h^2 \langle \gamma_\perp, \chi_{\mathrm{ext}}\gamma_\perp \rangle
    \le C \varepsilon L^2 \|\gamma_\perp\|_M^2 = C K_A^2 \rho^{1/2}\,\|\gamma_\perp\|_M^2.
  \]
  Hence $|\langle \gamma_\perp, \delta A_{\perp\perp}\gamma_\perp \rangle| \le C\rho^{1/2}\|\gamma_\perp\|_M^2$ for all $\gamma_\perp \in \Gamma_\perp$. Since $\delta A_{\perp\perp}$ is symmetric, its operator norm after conjugation by $|M_{\perp\perp}|^{-1/2}$ equals its numerical radius, giving~\eqref{eq:deltaA_op_bound} for $\rho \in (0, \rho_1]$ sufficiently small. Writing
  \[
    |M_{\perp\perp}|^{-1/2} A_{\perp\perp} |M_{\perp\perp}|^{-1/2}
    = \operatorname{sgn}(M_{\perp\perp})\bigl(I + \operatorname{sgn}(M_{\perp\perp}) |M_{\perp\perp}|^{-1/2}\,\delta A_{\perp\perp}\,|M_{\perp\perp}|^{-1/2}\bigr)
  \]
  with the unitary involution $\operatorname{sgn}(M_{\perp\perp}) := |M_{\perp\perp}|^{-1/2} M_{\perp\perp} |M_{\perp\perp}|^{-1/2}$, the Neumann series converges uniformly in operator norm, establishing invertibility of $A_{\perp\perp}$ and~\eqref{eq:A_neumann}.
\end{proof}

\begin{lemma}[Buffered discrete punctured-torus Korn inequality]
  \label{lem:buffered_korn}
  Let $\Omega^* := \T_{L_h}^4 \setminus \overline{B_{1.30\rho}}$, and let $\zeta \in C^\infty(\T_{L_h}^4; [0, 1])$ (rescaled from a fixed smooth profile at scale $\rho$, so $|\nabla\zeta| \le C\rho^{-1}$) satisfy $\zeta \equiv 1$ on $B_{1.40\rho}$ and $\supp(\zeta) \subset B_{1.75\rho}$. Assume $\chi_{\mathrm{ext}} \equiv 1$ on $\T_{L_h}^4 \setminus B_{5\rho/4}$, $\tilde{s}^{\mathrm{gl}} \equiv \tilde{s}^{(N)}$ on $B_{2.05\rho}$, $\tilde{s}^{\mathrm{gl}} \equiv s_A$ outside $B_{2.95\rho}$, and $\Omega_{\mathrm{flat}} = \T_M^4 \setminus B_{3\rho}$. Then there exist constants $\rho_2 \in (0, \rho_0]$ and $C > 0$ (depending only on $g, A, W_0, K_A$, independent of $\rho$ and $h$) such that for every $\rho \in (0, \rho_2]$, every sufficiently small $h \in (0, h_0(\rho)]$, and every $\psi \in \mathcal{P} = \{\psi \in (\R^4)^{\T_M^4} : \sum_{p \in \Omega_{\mathrm{flat}}} \psi_p = 0\}$, setting $\psi_2 := (1 - \zeta)\psi$:
  \begin{enumerate}[label=\textup{(\arabic*)}]
    \item \emph{(Buffered exterior Korn and Poincar\'e bound.)} Writing $v := I_h\psi \in H^1(\T_{L_h}^4; \R^4)$ for the continuous piecewise-affine interpolant of $\psi$ on $h\calT$,
    \begin{equation}
      \label{eq:buffered_korn_cont}
      h^{-2}\|\nabla v\|_{L^2(\Omega^*)}^2 + h^{-2}\rho^{-2}\|v\|_{L^2(\Omega^*)}^2
      \le C \|\chi_{\mathrm{ext}}^{1/2}\widetilde{V}\psi\|_{\ell^2(\T_M^4)}^2,
    \end{equation}
    and consequently
    \begin{equation}
      \label{eq:buffered_korn_disc}
      \|D_1\psi_2\|_{\ell^2(\T_M^4)}^2 + \|(D_1\zeta)\psi\|_{\ell^2(\T_M^4)}^2 + \frac{h^2}{\rho^2}\|\psi_2\|_{\ell^2(\T_M^4)}^2
      \le C \|\chi_{\mathrm{ext}}^{1/2}\widetilde{V}\psi\|_{\ell^2(\T_M^4)}^2.
    \end{equation}
    \item \emph{(Global equivalence of $\widetilde{V}$ and $V_0$ on $\T_M^4$.)}
    \begin{equation}
      \label{eq:Vtilde_global}
      \|\widetilde{V}\psi - V_0\psi\|_{\ell^2(\T_M^4)} \le C\rho\,\|D_1\psi\|_{\ell^2(\T_M^4)},
      \qquad
      \|\widetilde{V}\psi\|_{\ell^2(\T_M^4)} \le C \|D_1\psi\|_{\ell^2(\T_M^4)}.
    \end{equation}
  \end{enumerate}
\end{lemma}

\begin{proof}
  Let $d_A := \max_{\alpha=1,\dots,15}|\kappa_\alpha|_A$ be the $A$-diameter of a unit Kuhn cell, and take $h < 0.01\rho/d_A$. Then:
  \begin{itemize}
    \item every $4$-simplex $T$ of $h\calT$ intersecting $\Omega^*$ lies completely inside $\T_{L_h}^4 \setminus B_{5\rho/4}$, so $\chi_{\mathrm{ext}}(x_e) = 1$ on every edge $e \subset T$;
    \item every vertex $p \in \Omega_{\mathrm{flat}} = \T_M^4 \setminus B_{3\rho}$ has its entire Kuhn star inside $\Omega^*$;
    \item every short edge $e = [p, p + e_a]$ ($a \in \{1, \dots, 5\}$, where $-e_5 = \kappa_{15} = (1,1,1,1)$) having at least one endpoint in $\supp(1-\zeta) \subset \T_{L_h}^4 \setminus B_{1.40\rho}$ belongs to a Kuhn $4$-simplex $T_e$ lying \emph{completely inside} $\Omega^*$ (since $1.40\rho - d_A h > 1.30\rho$).
  \end{itemize}

  \textbf{Step 1 (Uniform continuum Korn and Poincar\'e inequality on $\Omega^*$).}
  Rescale $y := x/\rho$, mapping $\Omega^*$ onto $\widehat{\Omega}_h^* := \T_{K_h}^4 \setminus \overline{B_{1.30}}$, where $K_h := L_h/\rho = K_A + O(h/\rho)$. Let $\widehat{\Omega}_0^* := \T_{K_A}^4 \setminus \overline{B_{1.30}}$ be the fixed reference punctured torus. Choose a fixed smooth radial cutoff $\theta \in C^\infty([0,\infty); [0, 1])$ with $\theta(r) = 0$ for $r \le 1.50$ and $\theta(r) = 1$ for $r \ge 2.00$, and define on $[-\frac12 K_A, \frac12 K_A]^4 \setminus \overline{B_{1.30}}$
  \[
    \Psi_h(y) := y + \theta(|y|_A)\Bigl(\frac{K_h}{K_A} - 1\Bigr) y.
  \]
  Because $B_3 \Subset [-\frac12 K_A, \frac12 K_A]^4$ by the choice of $K_A$, we have $|y|_A > 3 > 2.00$ and hence $\theta(|y|_A) \equiv 1$ on a neighborhood of the outer cube boundary, so $\Psi_h$ descends to a smooth diffeomorphism $\widehat{\Omega}_0^* \to \widehat{\Omega}_h^*$ equal to the identity near $\partial B_{1.30}$ and satisfying $\|D\Psi_h - I\|_{L^\infty(\widehat{\Omega}_0^*)} \le C h/\rho$.

  On the fixed smooth bounded manifold $\widehat{\Omega}_0^*$, any $w \in H^1(\widehat{\Omega}_0^*; \R^4)$ with $\sym_A\nabla w = 0$ a.e.\ lifts to the connected universal cover $\R^4 \setminus \bigcup_{n\in\Z^4}\overline{B_{1.30}(K_A n)}$ as an infinitesimal $A$-rigid motion $w(y) = a + \Omega y$ ($\Omega^T A + A\Omega = 0$); periodicity along the four basis periods $K_A e_i$ forces $\Omega e_i = 0$ ($i = 1, \dots, 4$), hence $\Omega = 0$ and $w$ is constant. By the second Korn inequality on $\widehat{\Omega}_0^*$ and Rellich compactness, there exists $C_0 = C_0(A, K_A)$ such that $\|\nabla\hat{w}\|_{L^2(\widehat{\Omega}_0^*)} + \|\hat{w} - \bar{\hat{w}}\|_{L^2(\widehat{\Omega}_0^*)} \le C_0\|\sym_A\nabla\hat{w}\|_{L^2(\widehat{\Omega}_0^*)}$. Pulling back through $\Psi_h$ (for $h/\rho$ small) and rescaling to $x = \rho y$ yields, uniformly in $\rho$ and $h$,
  \[
    \|\nabla v\|_{L^2(\Omega^*)} + \rho^{-1}\|v - \bar{v}\|_{L^2(\Omega^*)}
    \le C \|\sym_A\nabla v\|_{L^2(\Omega^*)},
    \qquad
    \bar{v} := |\Omega^*|^{-1}\int_{\Omega^*} v(x)\,dx.
  \]
  To control the continuum mean $\bar{v}$ from the discrete condition $\sum_{p \in \Omega_{\mathrm{flat}}} \psi_p = 0$, put $N_{\mathrm{flat}} := |\Omega_{\mathrm{flat}}|$ (note $h^4 N_{\mathrm{flat}} \ge c|\Omega^*|$ since $K_A \ge 30$). For each $p \in \Omega_{\mathrm{flat}}$, let $T_p := h(p + T_{\mathrm{ref}}) \subset \Omega^*$ be the translate of a fixed reference Kuhn $4$-simplex containing $hp$; these simplices are pairwise disjoint and satisfy $h^4|\psi_p - \bar{v}|^2 \le C\int_{T_p}|v(x) - \bar{v}|^2\,dx$ by affine norm equivalence. Hence
  \[
    |\Omega^*|\,|\bar{v}|^2
    \le C h^4 N_{\mathrm{flat}} \cdot N_{\mathrm{flat}}^{-1}\sum_{p \in \Omega_{\mathrm{flat}}} |\psi_p - \bar{v}|^2
    \le C \sum_{p \in \Omega_{\mathrm{flat}}} \int_{T_p} |v(x) - \bar{v}|^2\,dx
    \le C \|v - \bar{v}\|_{L^2(\Omega^*)}^2,
  \]
  so $\|v\|_{L^2(\Omega^*)} \le C\|v - \bar{v}\|_{L^2(\Omega^*)}$, and therefore
  \begin{equation}
    \label{eq:cont_korn_full}
    \|\nabla v\|_{L^2(\Omega^*)} + \rho^{-1}\|v\|_{L^2(\Omega^*)}
    \le C \|\sym_A\nabla v\|_{L^2(\Omega^*)}.
  \end{equation}

  \textbf{Step 2 (Cut-cell simplex bound and absorption of $\widetilde{V} - V_0$).}
  Fix any $4$-simplex $T$ of $h\calT$ intersecting $\Omega^*$ and any point $x \in T \cap \Omega^*$. Since $\nabla v|_T$ is constant and $(V_0\psi)_e = 2h\,(\sym_A\nabla v|_T)(\kappa_e, \kappa_e)$ on the $10$ edges $e \subset T$ (which span $\Sym^2_4$), we have $h|\sym_A\nabla v|_T|_A \le C(\sum_{e\subset T}|(V_0\psi)_e|^2)^{1/2}$. Recall that $(\widetilde{V}\psi)_e$ differentiates $\tilde{s}^{\mathrm{gl}}_e$ under $x_p \mapsto x_p + \tau h\psi_p$ (moving the endpoints in both geodesic-length terms and the arithmetic midpoint $x_e$ in $\chi_g$ and the $O(h^2)$ optical corrector $a_{[m]}$). Using $\|\tilde{g} - A\|_{L^\infty} \le C\rho$, $\|\nabla\tilde{g}\|_{L^\infty} \le C$, $|\nabla\chi_g| \le C\rho^{-1}$ multiplying the $O(h^2)$ correction (contributing $O(h^3/\rho)\max_{q\in T}|\psi_q|$), and $O(h^2)$ derivatives of the correction itself (contributing $O(h^2)h|\nabla v|_T| + O(h^3)\max_{q\in T}|\psi_q|$), for $h \le \rho$ comparing $\widetilde{V}\psi$ to $V_0\psi$ on every edge $e \subset T$ yields
  \[
    \bigl|(\widetilde{V}\psi)_e - (V_0\psi)_e\bigr|
    \le C\rho h|\nabla v|_T| + C h\max_{q \in T}|\psi_q|.
  \]
  Since $v$ is affine on $T$, every vertex $q \in T$ satisfies $|\psi_q| = |v(x_q)| \le |v(x)| + C h|\nabla v|_T|$ at every $x \in T \cap \Omega^*$. Combining these bounds gives, pointwise for every $x \in T \cap \Omega^*$,
  \[
    h|\sym_A\nabla v(x)|_A
    \le C\left[\Bigl(\sum_{e \subset T}|(\widetilde{V}\psi)_e|^2\Bigr)^{1/2} + \rho h|\nabla v(x)| + h|v(x)|\right].
  \]
  Squaring both sides, integrating over $T \cap \Omega^*$, and summing over all $4$-simplices $T$ meeting $\Omega^*$---applying $|T \cap \Omega^*| \le |T| = \frac{1}{24}h^4$ only to the constant edge sum, while keeping exact integrals over the partition $\{T \cap \Omega^*\}$ for $|\nabla v|^2$ and $|v|^2$---yields
  \[
    h^2\|\sym_A\nabla v\|_{L^2(\Omega^*)}^2
    \le C h^4 \sum_{T \cap \Omega^* \neq \emptyset} \sum_{e \subset T} |(\widetilde{V}\psi)_e|^2
        + C\rho^2 h^2 \|\nabla v\|_{L^2(\Omega^*)}^2
        + C h^2 \|v\|_{L^2(\Omega^*)}^2.
  \]
  By~\eqref{eq:cont_korn_full}, both error terms on the right are bounded by $C\rho^2 h^2\|\sym_A\nabla v\|_{L^2(\Omega^*)}^2$ (note $h^2\|v\|_{L^2(\Omega^*)}^2 \le C\rho^2 h^2\|\sym_A\nabla v\|_{L^2(\Omega^*)}^2$), so for $\rho \in (0, \rho_2]$ sufficiently small they absorb into the left-hand side. Because $\chi_{\mathrm{ext}}(x_e) = 1$ on every edge of every simplex meeting $\Omega^*$ and each edge lies in at most $24$ simplices, dividing by $h^4$ and applying~\eqref{eq:cont_korn_full} gives~\eqref{eq:buffered_korn_cont}.

  \textbf{Step 3 (Conversion on full interior cells to $\psi_2$ and global $\widetilde{V}$ bound).}
  Write $(D_1\psi_2)_{p,a} = (1 - \zeta(x_{p+e_a}))(D_1\psi)_{p,a} - (D_1\zeta)_{p,a}\psi_p$ ($a \in \{1, \dots, 5\}$). Whenever $(D_1\psi_2)_{p,a}$, $(D_1\zeta)_{p,a}\psi_p$, or $\psi_2(p)$ is nonzero, the short edge $e = [p, p+e_a]$ has an endpoint in $\supp(1-\zeta) \subset \T_{L_h}^4 \setminus B_{1.40\rho}$, and hence belongs to a full $4$-simplex $T_e \subset \Omega^*$. On $T_e$, affine norm equivalence gives $|(D_1\psi)_{p,a}|^2 \le C h^{-2}\int_{T_e}|\nabla v|^2\,dx$ and $|\psi_p|^2 \le C h^{-4}\int_{T_e}|v|^2\,dx$, while $|(D_1\zeta)_{p,a}| \le C h/\rho$. Summing over all active edges (each simplex in $\Omega^*$ is used at most $10$ times) and invoking~\eqref{eq:buffered_korn_cont} yields~\eqref{eq:buffered_korn_disc}.

  Finally, for~(2), applying the same mean-control argument to $v = I_h\psi$ on all of $\T_{L_h}^4$ yields the global Poincar\'e inequality $h\|\psi\|_{\ell^2(\T_M^4)} \le C K_A\rho\|D_1\psi\|_{\ell^2(\T_M^4)}$, and squaring the simplex bound $|(\widetilde{V}\psi)_e - (V_0\psi)_e| \le C\rho h|\nabla v|_T| + C h\max_{q\in T}|\psi_q|$ over all $T \subset \T_{L_h}^4$ yields $\|\widetilde{V}\psi - V_0\psi\|_{\ell^2(\T_M^4)} \le C\rho\|D_1\psi\|_{\ell^2(\T_M^4)} + C h\|\psi\|_{\ell^2(\T_M^4)} \le C'\rho\|D_1\psi\|_{\ell^2(\T_M^4)}$, proving~\eqref{eq:Vtilde_global}.
\end{proof}

We now prove uniform invertibility of $J = D\mathcal{F}(\tilde{s}^{\mathrm{gl}})$ by eliminating $\Gamma_\perp$ first via Lemma~\ref{lem:step1_form_bound} (which handles the indefinite conformal mode cleanly) and then proving negative-definiteness of the Schur complement on $\mathcal{S}_0 \oplus \widetilde{V}(\mathcal{P})$.

\begin{proposition}[Uniform torus stability and inverse Jacobian bound]
  \label{prop:pos_stability}
  There exist $\rho \in (0, \rho_0]$, $h_0 > 0$, and $C > 0$ (depending only on $g, A, W_0$, independent of $h$) such that with $L = K_A\rho$ and $\varepsilon = \rho^{-3/2}$, the Jacobian $J = D\mathcal{F}(\tilde{s}^{\mathrm{gl}})$ is invertible for all $h \in (0, h_0]$ and satisfies
  \begin{equation}
    \label{eq:J_inv_bound}
    \|J^{-1}\|_{\ell^2(\T_M^4) \to \ell^2(\T_M^4)} \le C h^{-4}.
  \end{equation}
\end{proposition}

\begin{proof}
  In the splitting~\eqref{eq:u_splitting}, write $w := (H, \psi) \in \Sym^2_4 \times \mathcal{P}$ and represent the symmetric quadratic form $\langle u, J u \rangle$ in block form:
  \[
    J = \begin{pmatrix} A_{\perp\perp} & B_{\perp w} \\ B_{\perp w}^* & C_{ww} \end{pmatrix}.
  \]

  \textbf{Step 1 (Neumann-series invertibility of $A_{\perp\perp}$: no conformal-mode crossing).}
  By Lemma~\ref{lem:step1_form_bound} (for $\rho \in (0, \rho_1]$ and $h \ll \rho^2$), the energy norm $\|\gamma_\perp\|_M = \||M_{\perp\perp}|^{1/2}\gamma_\perp\|_{\ell^2}$ satisfies~\eqref{eq:energy_norm_equiv}--\eqref{eq:4d_sobolev}, and the block $A_{\perp\perp}$ is uniformly invertible on $\Gamma_\perp$ (with no eigenvalue of either sign crossing zero) with Neumann-series bound~\eqref{eq:A_neumann}.

  \textbf{Step 2 (Cross-block estimates for $B_{\perp H}$ and $B_{\perp\psi}$).}
  We bound $\||M_{\perp\perp}|^{-1/2} B_{\perp w} w\|_{\ell^2} = \sup_{\|\gamma_\perp\|_M = 1} |\langle \gamma_\perp, J (m(H) + \widetilde{V}\psi)\rangle|$.
  \begin{itemize}
    \item \emph{Constant-strain coupling $B_{\perp H}$:} Since $\gamma_\perp \perp \mathcal{S}_0$ on $\T_M^4$, the spring pairing equals
    \[
      -\varepsilon h^2 \langle \gamma_\perp, \chi_{\mathrm{ext}} m(H) \rangle
      = \varepsilon h^2 \langle \gamma_\perp, (1 - \chi_{\mathrm{ext}}) m(H) \rangle,
    \]
    which is supported in $B_{5\rho/4}$. Because $\|m(H)\|_{\ell^2(B_{3\rho})} \le C K_A^{-2} \|m(H)\|_{\ell^2}$,~\eqref{eq:4d_sobolev} bounds it by
    \[
      C \varepsilon h^2 K_A^{-2}\|m(H)\|_{\ell^2} \cdot \frac{\rho}{h}\,\|\gamma_\perp\|_M
      = C \rho^{-1/2} K_A^{-2} h \|m(H)\|_{\ell^2} \|\gamma_\perp\|_M.
    \]
    For the Regge pairing $\langle \gamma_\perp, E'(\tilde{s}^{\mathrm{gl}}) m(H) \rangle$, since $M_A m(H) = 0$ we have $E'(\tilde{s}^{\mathrm{gl}}) m(H) = T m(H)$. By Lemma~\ref{lem:step1_form_bound}\textup{(2)}, $T m(H)$ is supported in $B_{3\rho}$ and satisfies $|(T m(H))_e| \le C(h^2/\rho)|H|$ uniformly. Pairing against $\|\gamma_\perp\|_{\ell^2(B_{3\rho})} \le C(\rho/h)\|\gamma_\perp\|_M$ from~\eqref{eq:4d_sobolev} gives at most $C K_A^{-2} h \|m(H)\|_{\ell^2} \|\gamma_\perp\|_M$. Hence
    \begin{equation}
      \label{eq:B_perp_H}
      \bigl\||M_{\perp\perp}|^{-1/2} B_{\perp H} H\bigr\|_{\ell^2} \le C \rho^{-1/2} K_A^{-2} h \|m(H)\|_{\ell^2}.
    \end{equation}
    \item \emph{Displacement coupling $B_{\perp\psi}$:} Fix a smooth radial cutoff $\zeta \in C^\infty(\T_{L_h}^4; [0, 1])$ with $\zeta \equiv 1$ on $B_{1.40\rho}$ and $\supp(\zeta) \subset B_{1.75\rho}$, and split $\psi = \psi_1 + \psi_2$ with $\psi_1 := \zeta\psi$ and $\psi_2 := (1-\zeta)\psi$. Note that both $\psi_1$ and $\psi_2$ lie in $\mathcal{P}$ (since $\zeta \equiv 0$ on $\Omega_{\mathrm{flat}}$), so both satisfy~\eqref{eq:poincare_psi}; moreover, $\psi_1$ is supported strictly inside $B_{1.75\rho}$ (so every edge in the stencil of $E'(\tilde{s}^{\mathrm{gl}})\widetilde{V}\psi_1$ lies wholly inside $B_{2\rho}$ where $\tilde{s}^{\mathrm{gl}} = \tilde{s}^{(N)}$ for small $h$), while $\psi_2$ is supported strictly inside $\Omega^* = \T_{L_h}^4 \setminus \overline{B_{1.30\rho}}$.

    For the interior block $B := E'(\tilde{s}^{\mathrm{gl}})\widetilde{V}$ acting on $\psi_1$, Lemma~\ref{lem:local_expansion}\textup{(1)},\textup{(3)} (\eqref{eq:local_B}--\eqref{eq:local_C}, using~\eqref{eq:formal_res_bound}) gives the exact row-sum bound
    \begin{equation}
      \label{eq:exact_trans_bound}
      \sum_{q} B_{e, q} = O(h^{N+1}) \qquad \forall e \subset B_{2\rho}
    \end{equation}
    and the entrywise expansion $B = h^2 r_x + O(h^3)$ with spatial first differences $O(h^3)$ per lattice step. Subtracting the constant-coefficient operator $h^2 r_{W_0}$, the difference $\delta B := B - h^2 r_{W_0}$ has entrywise size $O((\rho + h)h^2)$, spatial first differences $O(h^3)$, row sums $O(h^{N+1})$, and---by Lemma~\ref{lem:placement_expansion}\textup{(3)}---its $m^*$-projected first moment vanishes at order $h^2$ (since $r_x(0) = 0$ makes the midpoint-to-initial-site shift vanish at order $h^2$, leaving a projected first moment of size $O(h^3)$). Grouping all $15$ edge types at the same initial vertex $p$, writing $\gamma_{\perp,p} = m(H_p) + o_p$ with $\sum_p H_p = 0$ and $\|D_1 H\|_{\ell^2} + \|o\|_{\ell^2} \asymp \|\gamma_\perp\|_M$ by~\eqref{eq:energy_norm_equiv}, substituting the Laurent double-factoring identity~\eqref{eq:laurent_factor} into $\langle m(H), \delta B\psi_1 \rangle$, summing once by parts on $\Delta_i^*$ (and pairing $o$ directly against a single difference $D_1\psi_1$) yields
    \begin{align*}
      \bigl|\langle \gamma_\perp, (B - h^2 r_{W_0})\psi_1 \rangle\bigr|
      &\le C\Bigl((\rho + h)h^2\|D_1 H\|_{\ell^2} + h^3\|H\|_{\ell^2} + (\rho + h)h^2\|o\|_{\ell^2}\Bigr)\|D_1\psi_1\|_{\ell^2} \\
      &\quad + C h^{N+1}\|\gamma_\perp\|_{\ell^2}\|\psi_1\|_{\ell^2}.
    \end{align*}
    Using $\|H\|_{\ell^2} \le C(L/h)\|\gamma_\perp\|_M$ from~\eqref{eq:H_sob_poinc} and $h\|\psi_1\|_{\ell^2} \le C L\|D_1\psi_1\|_{\ell^2}$ yields the projected dual remainder bound
    \begin{equation}
      \label{eq:B_dual_rem}
      \bigl\||M_{\perp\perp}|^{-1/2} P_{\Gamma_\perp}(B - h^2 r_{W_0})\psi_1\bigr\|_{\ell^2} \le C(\rho + h) h^2 \|D_1\psi_1\|_{\ell^2},
    \end{equation}
    while for the frozen operator $h^2 r_{W_0}$ itself (whose image already lies in $\Gamma_\perp$ since $V_0^T r_{W_0} = 0$ and $r_{W_0}(0) = 0$), Lemma~\ref{lem:placement_expansion}\textup{(3)} gives $\||M_{\perp\perp}|^{-1/2} h^2 r_{W_0}\psi_1\|_{\ell^2} \le C h^2 \|D_1\psi_1\|_{\ell^2}$ directly by Plancherel.

    On the exterior piece $\psi_2$ (supported in $\Omega^*$ and interacting with $E'(\tilde{s}^{\mathrm{gl}})$ only inside the collar $B_{3\rho} \setminus B_{1.30\rho}$), passing to Riemannian normal coordinates $z = \Phi_{\mathrm{RNC}}(x)$ of $\tilde{g}$ centered at $x_e$ gives $\tilde{s}^{\mathrm{gl}} = \tilde{s}^{\mathrm{flat}}(z) + O(h^2\rho^{-1})$ and $\widetilde{V}\psi = \partial_\tau\tilde{s}^{\mathrm{flat}}(z(\tau)) + O(h^2\rho^{-1})|\psi|$ on the $O(h)$-star of $e$; since $E'(\tilde{s}^{\mathrm{flat}}(z))\,\partial_\tau\tilde{s}^{\mathrm{flat}}(z) \equiv 0$ identically for arbitrary vertex positions $z$, every entry of $B$ on the collar satisfies $|B_{e,q}| \le C h^2\rho^{-1}$. Differentiating $E_\alpha(\tilde{s}^{\mathrm{gl}}; x_e) = O(h^2\rho^{-1})$ along a constant translation gives row sums $\sum_q B_{e,q} = h\nabla_x E_\alpha(\tilde{s}^{\mathrm{gl}}; x_e) = O(h^3\rho^{-2})$ (including cutoff derivatives). Using~\eqref{eq:poincare_psi} ($h\|\psi_2\|_{\ell^2(\T_M^4)} \le C K_A\rho\|D_1\psi_2\|_{\ell^2(\T_M^4)}$) yields $\|B\psi_2\|_{\ell^2} \le C h^2\rho^{-1}\|D_1\psi_2\|_{\ell^2}$, and pairing against $\|\gamma_\perp\|_{\ell^2(B_{3\rho})} \le C(\rho/h)\|\gamma_\perp\|_M$ gives $|\langle \gamma_\perp, B\psi_2 \rangle| \le C h \|\gamma_\perp\|_M \|D_1\psi_2\|_{\ell^2}$. Finally, the spring $-\varepsilon h^2 \chi_{\mathrm{ext}}$ satisfies (using $0 \le \chi_{\mathrm{ext}} \le 1$ and~\eqref{eq:4d_sobolev})
    \[
      \varepsilon h^2 \bigl|\langle \gamma_\perp, \chi_{\mathrm{ext}} \widetilde{V}\psi \rangle\bigr|
      \le C \varepsilon h^2 \frac{L}{h}\,\|\gamma_\perp\|_M \,\|\chi_{\mathrm{ext}}^{1/2}\widetilde{V}\psi\|_{\ell^2(\T_M^4)}
      = C K_A \rho^{-1/2} h\,\|\gamma_\perp\|_M \,\|\chi_{\mathrm{ext}}^{1/2}\widetilde{V}\psi\|_{\ell^2(\T_M^4)},
    \]
    which keeps the exact weight $\chi_{\mathrm{ext}}^{1/2}$ throughout the ramp $B_{5\rho/4}\setminus B_{1.10\rho}$. Altogether:
    \begin{equation}
      \label{eq:B_perp_psi}
      \bigl\||M_{\perp\perp}|^{-1/2} B_{\perp\psi} \psi\bigr\|_{\ell^2}
      \le C h^2 \|D_1\psi_1\|_{\ell^2} + C h \|D_1\psi_2\|_{\ell^2} + C \rho^{-1/2} h \|\chi_{\mathrm{ext}}^{1/2}\widetilde{V}\psi\|_{\ell^2(\T_M^4)}.
    \end{equation}
  \end{itemize}

  \textbf{Step 3 (Negative-definiteness of the Schur complement $S := C_{ww} - B_{\perp w}^* A_{\perp\perp}^{-1} B_{\perp w}$).}
  Evaluate $\langle w, S w \rangle = \langle w, C_{ww} w \rangle - \langle B_{\perp w} w, A_{\perp\perp}^{-1} B_{\perp w} w \rangle$:
  \begin{enumerate}[label=\textup{(\alph*)}]
    \item \emph{Spring energy and buffered punctured-torus Korn inequality:} By Lemma~\ref{lem:cycle_coercivity}, the spring contribution to $\langle w, C_{ww} w \rangle$ is at most
    \[
      -0.8\,\varepsilon h^2 \|m(H)\|_{\ell^2(\T_M^4)}^2 - \frac12 \varepsilon h^2 \|\chi_{\mathrm{ext}}^{1/2} \widetilde{V}\psi\|_{\ell^2(\T_M^4)}^2,
    \]
    while for $\rho \in (0, \rho_2]$ and $h$ small, Lemma~\ref{lem:buffered_korn}\textup{(1)} (\eqref{eq:buffered_korn_disc}) directly gives
    \[
      \|D_1\psi_2\|_{\ell^2(\T_M^4)}^2 + \|(D_1\zeta)\psi\|_{\ell^2(\T_M^4)}^2 + \frac{h^2}{\rho^2}\|\psi_2\|_{\ell^2(\T_M^4)}^2
      \le C \|\chi_{\mathrm{ext}}^{1/2}\widetilde{V}\psi\|_{\ell^2(\T_M^4)}^2.
    \]

    \item \emph{Elimination of $H$-couplings:} By Lemma~\ref{lem:step1_form_bound}\textup{(2)}, the direct Regge curvature energy of $m(H)$ on $B_{3\rho}$ is at most $C \rho^{-1} K_A^{-4} h^2 \|m(H)\|_{\ell^2}^2 \ll \varepsilon h^2 \|m(H)\|_{\ell^2}^2$ (since $\varepsilon = \rho^{-3/2}$). For the direct $H$--$\psi$ Regge pairing $\langle m(H), B\psi \rangle$, split $\psi = \psi_1 + \psi_2$: on $\psi_1$ (supported strictly inside $B_{1.75\rho}$), testing the same initial-site Laurent expansion~\eqref{eq:laurent_factor} of $B\psi_1$ from Step~2 against the constant strain $m(H)$ (where $\Delta_i H = 0$) leaves only the $O(h^3)$ projected first moment, the $O(h^3)$ spatial-difference term $\Delta_i B$ (Lemma~\ref{lem:local_expansion}\textup{(1)}), and the $O(h^{N+1})$ row sums, giving $|\langle m(H), B\psi_1\rangle| \le C h^3\|m(H)\|_{\ell^2(B_{2\rho})}\|D_1\psi_1\|_{\ell^2} + C h^{N+1}\|m(H)\|_{\ell^2(B_{2\rho})}\|\psi_1\|_{\ell^2} \le \frac{1}{20}\varepsilon h^2 \|m(H)\|_{\ell^2}^2 + C \rho^{3/2} K_A^{-4} h^4 \|D_1\psi_1\|_{\ell^2}^2$; on $\psi_2$, $\|B\psi_2\|_{\ell^2} \le C h^2\rho^{-1}\|D_1\psi_2\|_{\ell^2}$ gives
    \[
      |\langle m(H), B\psi_2\rangle| \le C h^2 \rho^{-1} K_A^{-2}\|m(H)\|_{\ell^2} \|D_1\psi_2\|_{\ell^2}
      \le \frac{\varepsilon}{20} h^2 \|m(H)\|_{\ell^2}^2 + C \rho^{-1/2} K_A^{-4} h^2 \|D_1\psi_2\|_{\ell^2}^2,
    \]
    whose $\|D_1\psi_2\|_{\ell^2}^2$ coefficient is smaller than $\varepsilon h^2 = \rho^{-3/2} h^2$ by a factor of $\rho$.
    In the Schur term $-B_{\perp w}^* A_{\perp\perp}^{-1} B_{\perp w}$, estimates \eqref{eq:A_neumann}, \eqref{eq:B_perp_H}, and \eqref{eq:B_perp_psi} bound every term involving $H$ by
    \[
      \begin{aligned}
        &\Bigl(C \rho^{-1} K_A^{-4} + \frac{\varepsilon}{20}\Bigr) h^2 \|m(H)\|_{\ell^2}^2
        + C \rho^{1/2} K_A^{-4} h^4 \|D_1\psi_1\|_{\ell^2}^2 \\
        &\qquad + C K_A^{-4}\bigl(\rho^{1/2} h^2 \|D_1\psi_2\|_{\ell^2}^2
        + \rho^{-1/2} h^2 \|\chi_{\mathrm{ext}}^{1/2} \widetilde{V}\psi\|_{\ell^2}^2\bigr),
      \end{aligned}
    \]
    every piece of which is strictly dominated by $-0.8\varepsilon h^2 \|m(H)\|_{\ell^2}^2$, $-c_W h^4 \|D_1\psi_1\|^2$, and $-\frac12 \varepsilon h^2 \|\chi_{\mathrm{ext}}^{1/2} \widetilde{V}\psi\|^2$ as $\rho \to 0$ (since $\rho^{1/2}\cdot\rho^{-1} = \rho^{-1/2} \ll \varepsilon = \rho^{-3/2}$).

    \item \emph{Localization of the pure-$\psi$ placement block:} Put $X := \|D_1\psi_1\|_{\ell^2(\T_M^4)}$, $Y := \|D_1\psi_2\|_{\ell^2(\T_M^4)}$, and $Z := \|\chi_{\mathrm{ext}}^{1/2}\widetilde{V}\psi\|_{\ell^2(\T_M^4)}$; by the buffered Korn bound~\eqref{eq:buffered_korn_disc}, $Y \le C Z$. Observe that for any globally symmetric block matrix $M$ ($M_{qp} = M_{pq}^T$, so $M_{qp}^{\mathrm{sym}} = M_{pq}^{\mathrm{sym}}$ where $M_{pq}^{\mathrm{sym}} := \frac12(M_{pq} + M_{pq}^T)$ and $M_{pq}^{\mathrm{skew}} := \frac12(M_{pq} - M_{pq}^T)$) and any $u, v \in (\R^4)^{\T_M^4}$, writing $v_q = v_p + (v_q - v_p)$ and symmetrizing $p \leftrightarrow q$ in the $M^{\mathrm{sym}}$ term yields the exact algebraic identity
    \begin{equation}
      \label{eq:sym_skew_pairing}
      \langle u, M v \rangle
      = \sum_p u_p^T \Bigl(\sum_q M_{pq}\Bigr) v_p
        - \frac12 \sum_{p,q} (u_q - u_p)^T M_{pq}^{\mathrm{sym}} (v_q - v_p)
        + \sum_{p,q} u_p^T M_{pq}^{\mathrm{skew}} (v_q - v_p).
    \end{equation}
    For the direct interior placement operator $C_{\mathrm{pl}} := \widetilde{V}^* E'(\tilde{s}^{\mathrm{gl}}) \widetilde{V}$ on $\psi_1$, Lemma~\ref{lem:local_expansion}\textup{(3)} (\eqref{eq:local_C}) gives $(C_{\mathrm{pl}})_{p, q} = h^4 (P_{x_p})_{p, q} + O(h^5)$, row sums $\sum_q (C_{\mathrm{pl}})_{p, q} = O(h^{N+1})$, and skew parts $(C_{\mathrm{pl}})_{pq}^{\mathrm{skew}} = O(h^5)$ uniformly on $B_{2\rho}$. Hence $D := C_{\mathrm{pl}} - h^4 P_{W_0}$ is globally symmetric with entries $O((\rho + h)h^4)$, row sums $O(h^{N+1})$, and block skew parts $O(h^5)$ on $B_{2\rho}$. Applying~\eqref{eq:sym_skew_pairing} to $(u, v, M) = (\psi_1, \psi_1, D)$ gives
    \[
      \bigl|\langle \psi_1, (C_{\mathrm{pl}} - h^4 P_{W_0})\psi_1\rangle\bigr|
      \le C\bigl((\rho + h) h^4 X^2 + h^5 \|\psi_1\|_{\ell^2} X + h^{N+1}\|\psi_1\|_{\ell^2}^2\bigr)
      \le C(\rho + h) h^4 X^2,
    \]
    where the final step uses $h\|\psi_1\|_{\ell^2} \le C K_A\rho X$ from~\eqref{eq:poincare_psi}. For the direct mixed term $\langle \psi_1, C_{\mathrm{pl}} \psi_2\rangle$, only pairs $(p, q)$ within a fixed finite stencil of $\supp(\psi_1) \subset B_{1.75\rho}$ (hence wholly inside $B_{2\rho}$) contribute; applying~\eqref{eq:sym_skew_pairing} to $(u, v, M) = (\psi_1, \psi_2, C_{\mathrm{pl}})$ with $|(C_{\mathrm{pl}})_{pq}| \le C h^4$, $|(C_{\mathrm{pl}})_{pq}^{\mathrm{skew}}| \le C h^5$, $|\sum_q (C_{\mathrm{pl}})_{pq}| \le C h^{N+1}$, and~\eqref{eq:poincare_psi} gives
    \[
      \bigl|\langle \psi_1, C_{\mathrm{pl}} \psi_2 \rangle\bigr| \le C h^4 X Y \le \frac{c_W}{16} h^4 X^2 + C h^4 Y^2.
    \]
    For the frozen interior stiffness on $\psi_1$, combining the Neumann reduction~\eqref{eq:A_neumann} (relative cost $C\rho^{1/2}$), the dual error~\eqref{eq:B_dual_rem} (relative cost $C(\rho + h)$), and Plancherel's identity over a single finite fundamental domain of discrete wave vectors $\mathcal{K}_M := \frac{2\pi}{M}\{0, 1, \dots, M-1\}^4 \setminus \{0\}$ (noting the $k = 0$ mode contributes zero since $P_{W_0}(0) = 0$ and $r_{W_0}(0) = 0$, even though $\psi_1$ need not have mean zero) together with~\eqref{eq:thm4_kw_hyp} and our $5$-direction $D_1$-norm gives
    \[
      h^4\langle \psi_1, (P_{W_0} - r_{W_0}^* M_{\perp\perp}^{-1} r_{W_0})\psi_1 \rangle
      = h^4 \sum_{k \in \mathcal{K}_M} \hat{\psi}_1(k)^* K_{A, W_0}(k) \hat{\psi}_1(k)
      \le -c_W h^4 X^2.
    \]
    Thus the pure-$\psi_1$ interior Regge-plus-Schur energy is bounded above by $(-c_W + C(\rho^{1/2} + h)) h^4 X^2$.

    Finally, we absorb every remaining pure-$\psi_2$ and cross term from $C_{\mathrm{pl}}$ and $B_{\perp\psi}^* A_{\perp\perp}^{-1} B_{\perp\psi}$ (using~\eqref{eq:B_perp_psi} and $Y \le C Z$):
    \begin{itemize}
      \item the direct exterior Regge term $\langle \psi_2, C_{\mathrm{pl}}\psi_2\rangle = \langle \widetilde{V}\psi_2, B\psi_2\rangle$ satisfies $|\langle \psi_2, C_{\mathrm{pl}}\psi_2\rangle| \le \|\widetilde{V}\psi_2\|_{\ell^2}\|B\psi_2\|_{\ell^2} \le C h^2\rho^{-1} Y^2 \le C\rho^{-1} h^2 Z^2$ (smaller than $\varepsilon h^2 Z^2 = \rho^{-3/2} h^2 Z^2$ by $\rho^{1/2}$);
      \item the pure exterior and spring terms in $B_{\perp\psi}^* A_{\perp\perp}^{-1} B_{\perp\psi}$ are bounded by $C h^2 Y^2 + C\rho^{-1} h^2 Z^2 \le C\rho^{-1} h^2 Z^2$ (again smaller than $\varepsilon h^2 Z^2$ by $\rho^{1/2}$);
      \item the nonlocal Schur cross-term between the interior coupling ($O(h^2 X)$) and the exterior Regge coupling ($O(h Y)$) is bounded by
      \[
        C h^3 X Y \le \frac{c_W}{8} h^4 X^2 + C h^2 Y^2 \le \frac{c_W}{8} h^4 X^2 + C h^2 Z^2,
      \]
      where $\frac{c_W}{8} h^4 X^2$ is absorbed by the interior stiffness $-c_W h^4 X^2$ and $C h^2 Z^2$ is smaller than $\varepsilon h^2 Z^2$ by $\rho^{3/2}$;
      \item the Schur cross-term between the interior coupling ($O(h^2 X)$) and the spring coupling ($O(\rho^{-1/2} h Z)$) is bounded by
      \[
        C\rho^{-1/2} h^3 X Z \le C\rho^{1/4} h^4 X^2 + C\rho^{-5/4} h^2 Z^2,
      \]
      whose first term has relative size $O(\rho^{1/4})$ against $h^4 X^2$ and whose second term is smaller than $\varepsilon h^2 Z^2 = \rho^{-3/2} h^2 Z^2$ by $\rho^{1/4}$.
    \end{itemize}
  \end{enumerate}

  Fixing $\rho \in (0, \min(\rho_1, \rho_2)]$ sufficiently small (and then $h \in (0, h_0]$ small), combining (a)--(c) and using $\|D_1\psi\|_{\ell^2(\T_M^4)} \le X + Y \le X + C Z$ yields the uniform Schur coercivity bound
  \begin{equation}
    \label{eq:schur_coercive}
    -\langle w, S w \rangle
    \ge c_1 h^2 \|m(H)\|_{\ell^2(\T_M^4)}^2 + c_2 h^4 \|D_1\psi\|_{\ell^2(\T_M^4)}^2
    \qquad \forall w = (H, \psi) \in \Sym^2_4 \times \mathcal{P},
  \end{equation}
  with $c_1, c_2 > 0$ independent of $h$.

  \textbf{Step 4 (Inverse norm bound $\|J^{-1}\|_{\ell^2 \to \ell^2} \le C h^{-4}$).}
  Let $J u = f$ with $u = \gamma_\perp + m(H) + \widetilde{V}\psi$, and write $(f_\perp, f_w)$ for the dual components of $f$ in~\eqref{eq:u_splitting}. Eliminating $\gamma_\perp = A_{\perp\perp}^{-1}(f_\perp - B_{\perp w} w)$ gives $S w = f_w - B_{\perp w}^* A_{\perp\perp}^{-1} f_\perp$. By~\eqref{eq:4d_sobolev} and~\eqref{eq:A_neumann}, $\||M_{\perp\perp}|^{1/2} A_{\perp\perp}^{-1} f_\perp\|_{\ell^2} \le C \||M_{\perp\perp}|^{-1/2} f_\perp\|_{\ell^2} \le C h^{-1} \|f\|_{\ell^2}$, while~\eqref{eq:B_perp_H}--\eqref{eq:B_perp_psi} give $\||M_{\perp\perp}|^{-1/2} B_{\perp w} w\|_{\ell^2} \le C h (\|m(H)\|_{\ell^2} + \|D_1\psi\|_{\ell^2})$, so the factors $h$ and $h^{-1}$ cancel. Also $|\langle w, f_w \rangle| = |\langle m(H) + \widetilde{V}\psi, f \rangle| \le C(\|m(H)\|_{\ell^2} + \|D_1\psi\|_{\ell^2})\|f\|_{\ell^2}$ by~\eqref{eq:Vtilde_global}. Pairing $S w$ with $-w$ and applying~\eqref{eq:schur_coercive} and Young's inequality gives
  \[
    c_1 h^2 \|m(H)\|_{\ell^2}^2 + c_2 h^4 \|D_1\psi\|_{\ell^2}^2
    \le C\bigl(\|m(H)\|_{\ell^2} + \|D_1\psi\|_{\ell^2}\bigr)\|f\|_{\ell^2},
  \]
  and therefore $\|m(H)\|_{\ell^2} \le C h^{-3}\|f\|_{\ell^2}$ and $\|D_1\psi\|_{\ell^2} \le C h^{-4}\|f\|_{\ell^2}$.
  Substituting back into $\gamma_\perp = A_{\perp\perp}^{-1}(f_\perp - B_{\perp w} w)$ gives
  \[
    \|\gamma_\perp\|_{\ell^2} \le C h^{-1}\|\gamma_\perp\|_M
    \le C h^{-1}\Bigl(h^{-1}\|f\|_{\ell^2} + h\bigl(\|m(H)\|_{\ell^2} + \|D_1\psi\|_{\ell^2}\bigr)\Bigr)
    \le C h^{-4}\|f\|_{\ell^2}.
  \]
  Since $\|\widetilde{V}\psi\|_{\ell^2} \le C \|D_1\psi\|_{\ell^2}$ by~\eqref{eq:Vtilde_global}, we conclude $\|u\|_{\ell^2} \le \|\gamma_\perp\|_{\ell^2} + \|m(H)\|_{\ell^2} + \|\widetilde{V}\psi\|_{\ell^2} \le C h^{-4}\|f\|_{\ell^2}$, proving~\eqref{eq:J_inv_bound}.
\end{proof}

\subsection{Nonlinear contraction and completion of the proof of Theorem~\ref{thm:main4}}
\label{sec:pos_contraction}

With $\rho > 0$ fixed by Proposition~\ref{prop:pos_stability} and $N = 12$ ($m = 5$) in Proposition~\ref{prop:pos_formal}, we solve $\mathcal{F}(\tilde{s}^{\mathrm{gl}} + u) = 0$ on $\T_M^4$ by the Banach contraction mapping theorem.

\begin{proof}[Proof of Theorem~\ref{thm:main4}]
  By~\eqref{eq:formal_res_bound} and the definition~\eqref{eq:torus_F} of $f^{\mathrm{ext}}$, the residual $\mathcal{F}_e(\tilde{s}^{\mathrm{gl}})$ vanishes identically for all edges outside $B_{5\rho/4}$ (where $\eta_{\mathrm{ext}} \equiv 1$) and satisfies $|\mathcal{F}_e(\tilde{s}^{\mathrm{gl}})| \le C h^{12}$ for all edges in $B_{5\rho/4}$ (where $\tilde{s}^{\mathrm{gl}} = \tilde{s}^{(12)}$). Since $B_{5\rho/4}$ contains at most $C h^{-4}$ edges,
  \begin{equation}
    \label{eq:thm4_res_l2}
    \bigl\|\mathcal{F}(\tilde{s}^{\mathrm{gl}})\bigr\|_{\ell^2(\T_M^4)} \le C_0 h^{10}.
  \end{equation}
  Because $\tilde{s}^{\mathrm{gl}}$ stays uniformly in a compact set of strictly nondegenerate simplex squared edge lengths and $E$ is local and smooth there, the second derivative of $E$ is uniformly bounded: for all $u \in \R^{E(\T_M^4)}$ with $\|u\|_{\ell^\infty(\T_M^4)} \le c_0$,
  \begin{equation}
    \label{eq:thm4_lip}
    \bigl\|D\mathcal{F}(\tilde{s}^{\mathrm{gl}} + u) - J\bigr\|_{\ell^2 \to \ell^2}
    = \bigl\|E'(\tilde{s}^{\mathrm{gl}} + u) - E'(\tilde{s}^{\mathrm{gl}})\bigr\|_{\ell^2 \to \ell^2}
    \le C_2 \|u\|_{\ell^\infty(\T_M^4)} \le C_2 \|u\|_{\ell^2(\T_M^4)}.
  \end{equation}

  Define the modified Newton map $\mathcal{N}(u) := u - J^{-1}\mathcal{F}(\tilde{s}^{\mathrm{gl}} + u)$ on the closed ball $\mathcal{B}_R := \{u \in \R^{E(\T_M^4)} : \|u\|_{\ell^2(\T_M^4)} \le R\}$ of radius $R := h^5$. For all sufficiently small $h > 0$:
  \begin{itemize}
    \item By~\eqref{eq:J_inv_bound} and~\eqref{eq:thm4_res_l2}, $\|\mathcal{N}(0)\|_{\ell^2} = \|J^{-1}\mathcal{F}(\tilde{s}^{\mathrm{gl}})\|_{\ell^2} \le C C_0 h^6 \le \frac12 h^5 = \frac12 R$.
    \item For every $u \in \mathcal{B}_R$, $\|u\|_{\ell^\infty} \le \|u\|_{\ell^2} \le h^5 \le c_0$, and by~\eqref{eq:J_inv_bound} and~\eqref{eq:thm4_lip},
    \[
      \|D\mathcal{N}(u)\|_{\ell^2 \to \ell^2}
      = \bigl\|J^{-1}\bigl(J - D\mathcal{F}(\tilde{s}^{\mathrm{gl}} + u)\bigr)\bigr\|_{\ell^2 \to \ell^2}
      \le C h^{-4} \cdot C_2 h^5 = C C_2 h \le \frac12.
    \]
  \end{itemize}
  Hence $\mathcal{N}$ maps $\mathcal{B}_R$ into itself and is a contraction with constant $\frac12$, yielding a unique fixed point $u_h \in \mathcal{B}_R$ solving $\mathcal{F}(\tilde{s}^{\mathrm{gl}} + u_h) = 0$, with
  \[
    \|u_h\|_{\ell^\infty(\T_M^4)} \le \|u_h\|_{\ell^2(\T_M^4)} \le 2 \|\mathcal{N}(0)\|_{\ell^2} \le 2 C C_0 h^6.
  \]

  Finally, set $s_h := h^2(\tilde{s}^{\mathrm{gl}} + u_h)$ and restrict to the subcomplex $\calT_h(B_\rho)$ consisting of all $4$-simplices of $h\calT$ intersecting the $A$-norm ball $B_\rho(0)$ (which therefore covers all of $B_\rho(0)$ and corresponds under the real-analytic equilibrated diffeomorphism $\Phi^{(0)}$ and linear frame $F$ to a smooth vertex placement of the rescaled periodic Kuhn triangulation inside a neighborhood of $x_0$ in $(M, g)$):
  \begin{enumerate}[label=\textup{(\arabic*)}]
    \item For every interior edge $e$ of $\calT_h(B_\rho)$ (for $h$ sufficiently small, every edge of every simplex meeting $B_\rho$ has midpoint in $B_{1.10\rho}$), $\chi_{\mathrm{ext}}(x_e) = \eta_{\mathrm{ext}}(x_e) = 0$, so $E_e(s_h) = \mathcal{F}_e(\tilde{s}^{\mathrm{gl}} + u_h) = 0$: the unmodified classical 1961 Regge equations~\eqref{eq:classical_regge_intro} hold identically at every interior edge.
    \item By~\eqref{eq:formal_res_bound} and $\|u_h\|_{\ell^\infty} \le C h^6$, the squared edge lengths satisfy
    \[
      \sup_{e \subset \calT_h(B_\rho)} \left|\frac{s_h(e)}{s_{\hat{g}}(e)} - 1\right| \le C h^2,
    \]
    where $s_{\hat{g}}(e) := \dist_g^2(\Phi^{(0)}(hp), \Phi^{(0)}(hq))$ are the exact geodesic squared lengths of $g$ between the embedded vertices. In particular, all $4$-simplices of $(\calT_h(B_\rho), s_h)$ are nondegenerate and uniformly shape-regular. On each $4$-simplex $T \in \calT_h(B_\rho)$, the ten rescaled edge evaluations $h^{-2} s_h(e)$ recover the constant simplex metric $g_h|_T$ via a uniformly bounded linear inverse; since each evaluation differs from $\hat{g}(x_T)$ (at any point $x_T \in T$) by $O(h)$ from variation of $\hat{g}$ across $T$ and $O(h^2)$ from the relative length bound, the induced piecewise-constant Regge metric $g_h$ satisfies $\|g_h - \hat{g}\|_{L^\infty(B_\rho)} \le C h$.
  \end{enumerate}
  Choosing a Euclidean ball $B \subset \R^4$ around $0$ with $\overline{B} \subset B_\rho(0)$, the subcomplex $\calT_h(B)$ is a subcomplex of $\calT_h(B_\rho)$ whose interior edges are interior edges of $\calT_h(B_\rho)$, and all conclusions above restrict immediately to $\calT_h(B)$ and $B$. This completes the proof of Theorem~\ref{thm:main4}.
\end{proof}

\section{Open questions}
\label{sec:questions}

\begin{question}[Compact manifolds]
  \label{q:global}
  Let $(M, g)$ be a compact Ricci-flat Riemannian $4$-manifold that is not flat, for example a K3 surface with a Calabi--Yau metric. Are there triangulations of the whole manifold $M$ with exact solutions of Regge's equations~\eqref{eq:classical_regge_intro} that converge to $g$? Theorem~\ref{thm:main4} is local. The stiffness $K_{F,W}$ is quadratic in $W$, so it degenerates at points where the curvature vanishes, and different points may need different lattice shapes.
\end{question}

\begin{question}[Lorentzian signature]
  \label{q:lorentz}
  Is there a version of Theorem~\ref{thm:main4} for Lorentzian vacuum metrics, for example for the Kasner metrics studied numerically in~\cite{brewin2001convergence}?
\end{question}

\begin{question}[Degree one]
  \label{q:degree_one}
  Does Theorem~\ref{thm:main1} hold for $r = 1$? The consistency error is then $O(h)$, and our Lipschitz bound $O(h^{-1})$ no longer gives a contraction.
\end{question}

\begin{question}[An explicit triangulation]
  \label{q:explicit}
  Find an explicit $\varepsilon \neq 0$ for which $\calT_\varepsilon$ satisfies both \textup{(H1)} and \textup{(H2)}. At $\varepsilon = \frac1{20}$ Proposition~\ref{prop:H2_exact} proves \textup{(H2)}, and \textup{(H1)} at $k = 0$.
\end{question}

\appendix
\section{The cones and the matrices of Proposition~\ref{prop:pos_sign}}
\label{sec:cone_data}

The $23$ cones of Step~2 in the proof of Proposition~\ref{prop:pos_sign} are spanned by the following $15$ vectors, given by their coordinates $(x_1, x_2, x_3, x_4)$ in the normal form~\eqref{eq:weyl_cone}. Only their directions matter for~\eqref{eq:cone_sign}. The program of Step~5 uses positive multiples for which $|W|$ is close to $1$.
\begin{align*}
  v_{1} &= (1, 0, 0, 0), & v_{2} &= (131, 59, 72, 0), & v_{3} &= (131, 59, 0, 72), \\
  v_{4} &= (1, 1, 0, 0), & v_{5} &= (29, 0, 0, 12), & v_{6} &= (1, 0, 1, 0), \\
  v_{7} &= (1, 0, 0, 1), & v_{8} &= (37, 13, 26, 24), & v_{9} &= (1, 1, 2, 0), \\
  v_{10} &= (1, 1, 0, 2), & v_{11} &= (29, 0, 12, 0), & v_{12} &= (49, 49, 39, 0), \\
  v_{13} &= (1, 1, 1, 1), & v_{14} &= (49, 49, 0, 39), & v_{15} &= (111967, 71863, 78000, 40104).
\end{align*}
Table~\ref{tab:cones} lists the cones with the numbers of their four generators and of the matrix $F$. The matrices are in Table~\ref{tab:frames}. All entries are exact.

\begin{table}[htbp]
  \centering
  \small
  \begin{tabular}{@{}rlr@{\qquad}rlr@{\qquad}rlr@{}}
    \hline
    Cone & Generators & $F$ & Cone & Generators & $F$ & Cone & Generators & $F$ \\
    \hline
    1 & $1, 2, 3, 4$ & 1 & 9 & $1, 11, 5, 2$ & 9 & 17 & $2, 3, 12, 15$ & 8 \\
    2 & $5, 6, 7, 2$ & 2 & 10 & $2, 3, 4, 12$ & 10 & 18 & $2, 8, 15, 9$ & 3 \\
    3 & $6, 8, 2, 9$ & 3 & 11 & $2, 7, 3, 8$ & 11 & 19 & $2, 8, 3, 15$ & 16 \\
    4 & $6, 7, 2, 8$ & 4 & 12 & $3, 12, 13, 10$ & 12 & 20 & $15, 12, 9, 13$ & 17 \\
    5 & $7, 3, 8, 10$ & 5 & 13 & $3, 14, 12, 10$ & 13 & 21 & $3, 12, 15, 13$ & 18 \\
    6 & $5, 2, 7, 3$ & 6 & 14 & $3, 4, 12, 14$ & 14 & 22 & $8, 15, 9, 13$ & 17 \\
    7 & $1, 2, 5, 3$ & 7 & 15 & $8, 3, 13, 10$ & 15 & 23 & $8, 3, 15, 13$ & 19 \\
    8 & $11, 6, 5, 2$ & 8 & 16 & $2, 15, 12, 9$ & 3 & & & \\
    \hline
  \end{tabular}
  \caption{The $23$ cones. The entry $i, j, k, l$ stands for the cone spanned by $v_i, v_j, v_k, v_l$.}
  \label{tab:cones}
\end{table}

\begin{table}[htbp]
  \centering
  \scriptsize
  \setlength{\arraycolsep}{1.5pt}
  \setlength{\tabcolsep}{2pt}
  \begin{tabular}{@{}lll@{}}
    $F_{1} = \begin{pmatrix} 0.005 & -1.731 & 1.205 & 0.386 \\ -0.597 & 0.607 & 1.669 & -1.395 \\ -1.275 & -0.092 & -0.062 & -0.225 \\ -1.513 & 0.400 & 0.218 & 1.629 \end{pmatrix}$ & $F_{2} = \begin{pmatrix} 1.844 & -0.187 & -0.162 & -1.590 \\ 0.737 & -1.984 & -0.131 & 1.622 \\ 0.042 & 0.196 & -1.498 & -0.022 \\ -0.004 & 1.632 & -0.634 & 0.306 \end{pmatrix}$ & $F_{3} = \begin{pmatrix} 0.159 & -1.746 & 1.513 & 0.151 \\ -0.121 & 0.455 & 1.387 & -1.611 \\ -1.613 & -0.013 & 0.106 & -0.262 \\ -1.238 & 0.147 & 0.082 & 1.901 \end{pmatrix}$ \\[22pt]
    $F_{4} = \begin{pmatrix} 2.046 & -0.440 & -0.103 & -1.569 \\ 0.492 & -1.895 & -0.117 & 1.594 \\ 0.165 & 0.340 & -1.628 & -0.198 \\ 0.043 & 1.594 & -0.468 & 0.178 \end{pmatrix}$ & $F_{5} = \begin{pmatrix} -0.117 & -0.424 & 1.670 & 0.220 \\ -0.175 & -1.602 & 0.451 & -0.186 \\ 1.813 & -0.217 & -0.309 & -1.341 \\ 0.469 & -1.618 & -0.201 & 1.746 \end{pmatrix}$ & $F_{6} = \begin{pmatrix} 1.684 & -0.159 & -0.109 & -1.426 \\ 0.654 & -1.757 & -0.205 & 1.561 \\ 0.259 & 0.044 & -1.695 & -0.064 \\ 0.210 & 1.492 & -0.706 & 0.381 \end{pmatrix}$ \\[22pt]
    $F_{7} = \begin{pmatrix} 1.834 & -0.325 & -0.122 & -1.485 \\ 0.874 & -1.712 & -0.270 & 1.612 \\ 0.002 & 0.241 & -1.568 & 0.194 \\ 0.364 & 1.235 & -0.435 & 0.418 \end{pmatrix}$ & $F_{8} = \begin{pmatrix} 2.024 & -0.352 & -0.158 & -1.563 \\ 0.655 & -2.048 & -0.145 & 1.730 \\ 0.086 & 0.316 & -1.463 & -0.121 \\ 0.065 & 1.645 & -0.693 & 0.146 \end{pmatrix}$ & $F_{9} = \begin{pmatrix} 0.077 & -1.697 & 1.202 & 0.410 \\ -0.517 & 0.755 & 1.432 & -1.507 \\ -1.392 & -0.170 & 0.116 & -0.247 \\ -1.492 & 0.437 & 0.228 & 1.647 \end{pmatrix}$ \\[22pt]
    $F_{10} = \begin{pmatrix} -0.106 & -1.667 & 1.199 & 0.416 \\ -0.395 & 0.448 & 1.861 & -1.638 \\ -1.325 & -0.046 & 0.136 & -0.332 \\ -1.643 & 0.218 & 0.397 & 1.596 \end{pmatrix}$ & $F_{11} = \begin{pmatrix} 1.627 & -0.229 & -0.158 & -1.349 \\ 0.627 & -1.717 & -0.168 & 1.457 \\ 0.158 & 0.342 & -1.924 & -0.119 \\ 0.076 & 1.605 & -0.576 & 0.318 \end{pmatrix}$ & $F_{12} = \begin{pmatrix} 1.674 & -0.195 & -0.220 & -1.341 \\ 0.468 & -1.693 & -0.151 & 1.693 \\ 0.110 & 0.166 & -1.707 & 0.068 \\ 0.175 & 1.690 & -0.444 & 0.209 \end{pmatrix}$ \\[22pt]
    $F_{13} = \begin{pmatrix} 1.655 & -0.197 & -0.348 & -1.263 \\ 0.394 & -1.522 & -0.191 & 1.815 \\ -0.026 & 0.296 & -1.762 & 0.078 \\ 0.145 & 1.544 & -0.441 & 0.352 \end{pmatrix}$ & $F_{14} = \begin{pmatrix} 1.714 & -0.188 & -0.177 & -1.473 \\ 0.623 & -1.841 & -0.115 & 1.765 \\ 0.007 & 0.324 & -1.509 & 0.122 \\ 0.183 & 1.472 & -0.431 & 0.496 \end{pmatrix}$ & $F_{15} = \begin{pmatrix} 1.830 & -0.183 & -0.341 & -1.420 \\ 0.380 & -1.554 & -0.219 & 1.743 \\ -0.005 & 0.240 & -1.564 & 0.056 \\ 0.180 & 1.628 & -0.431 & 0.316 \end{pmatrix}$ \\[22pt]
    $F_{16} = \begin{pmatrix} -0.087 & -1.658 & 1.602 & 0.093 \\ -0.201 & 0.776 & 1.303 & -1.728 \\ -1.404 & -0.233 & 0.055 & -0.146 \\ -1.342 & 0.156 & 0.126 & 1.813 \end{pmatrix}$ & $F_{17} = \begin{pmatrix} 0.011 & -1.818 & 1.506 & 0.207 \\ -0.023 & 0.430 & 1.621 & -1.891 \\ -1.347 & 0.028 & 0.135 & -0.451 \\ -1.511 & 0.153 & 0.041 & 1.801 \end{pmatrix}$ & $F_{18} = \begin{pmatrix} -0.201 & -0.100 & 1.624 & 0.003 \\ -0.255 & -1.765 & 0.642 & -0.150 \\ 1.716 & -0.372 & -0.009 & -1.459 \\ 0.762 & -1.840 & -0.159 & 1.356 \end{pmatrix}$ \\[22pt]
    $F_{19} = \begin{pmatrix} 1.470 & -0.278 & -0.050 & -1.216 \\ 0.423 & -1.792 & -0.153 & 1.656 \\ 0.187 & 0.158 & -1.730 & -0.002 \\ 0.136 & 1.910 & -0.533 & 0.322 \end{pmatrix}$ \\[22pt]
  \end{tabular}
  \caption{The $19$ matrices $F$.}
  \label{tab:frames}
\end{table}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under the author's supervision and steering, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}